\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Integral rational continuation of excellent Frobenius beyond the ordinary locus},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Hasse-Witt determinants, excellent Frobenius, integral rational continuation, residue discs}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\CT}{\operatorname{CT}}

\theoremstyle{definition}
\newtheorem{conjecture}[lemma]{Conjecture}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Continuation of excellent Frobenius]{Integral rational continuation of excellent Frobenius beyond the ordinary locus}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
We study the finite residue discs on which the excellent Frobenius
lift of a symmetric Laurent pencil admits integral rational
continuation. In dimensions two and three the first Hasse--Witt
determinant gives the exact criterion in all four families.
For the simplex we determine the domain for $n\ge4$ and odd
$p<10^{11}$ using a published computation of Wolstenholme primes.
For the hyperoctahedral and $A_n$ pencils the exact domain is
$H_1H_2\ne0$ for every $n\ge4$ if $p\le1000$ or $n\bmod p\le20$.
For $p>1000$ at most $(13p-179)/2$ dimensions can fail in the
union of the two families. We separate the open polynomial
nonvanishing problem for the simplex from the remaining geometric
necessity problem for the two other pencils.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:domainsintro19}
Let $p$ be an odd prime. For a Laurent pencil $1-tg$ consider the
excellent Frobenius lift $s$ at the cusp, normalized by
$q(s)=q(t)^p$ in the canonical coordinate $q(t)=t+O(t^2)$.
The four vertex polynomials in \cite[Definition~43]{Vlasenko}
with vertex coefficient one are
\[
\begin{aligned}
g_{\rm simp}&=\sum_{i=1}^n x_i+(x_1\cdots x_n)^{-1},
&g_{\rm cube}&=\prod_{i=1}^n(x_i+x_i^{-1}),\\
g_{\rm oct}&=\sum_{i=1}^n(x_i+x_i^{-1}),
&g_{A_n}&=\Big(1+\sum_{i=1}^n x_i\Big)
             \Big(1+\sum_{i=1}^n x_i^{-1}\Big).
\end{aligned}
\]
Write $H_1,H_2$ for the reductions of the first and normalized second
Hasse--Witt determinants of the symmetric crystal. The ordinary open
$H_1H_2\ne0$ is a sufficient domain by the construction of
Beukers and Vlasenko~\cite{BV} under their hypotheses and by
Proposition~12.1\,\cite{P02} for the four pencils at all odd primes.
The question here is whether any excluded disc can be added.

A finite geometric residue is a point
$\xi\in\overline{\mathbb F}_p$. We work over the unramified integers
$\mathcal O$ with residue field $\mathbb F_p(\xi)$.
Following Definition~1.1\,\cite{P02}, a disc is admitted if
for every $j\ge1$ the generic lift modulo $p^j$ has a representative
$P/Q$ over $\mathcal O$ with $\bar Q(\xi)\ne0$.
The representatives are compatible by saturation of the local
ring inside its generic localization. The condition concerns integral
rational continuation. A pole in a reduced digit is therefore an
obstruction even if evaluations at some chosen points are integral.

\subsection{Principal conclusions}
In dimensions two and three the exact domain of all four families is
$H_1\ne0$. For the hypercube in higher dimension both factors are
necessary by Theorems~B\,\cite{P02} and~C\,\cite{P02}. For the
simplex, Corollary~\ref{cor:primes11} gives the higher-dimensional
classification for every odd prime below $10^{11}$ using the
published enumeration in~\cite{BHMT}. For the hyperoctahedron and
type $A$, the two factors are necessary in every dimension $n\ge4$
when $p\le1000$ or the least residue of $n$ is at most twenty.
For $p>1000$, Proposition~\ref{pr:mid16} bounds the total number
of possible exceptional dimensions in the union of the two families
by $(13p-179)/2$.

There are two distinct open problems. Conjecture~\ref{conj:r9simp}
is a polynomial nonvanishing assertion stronger than the predicted
simplicial domain. Conjecture~\ref{conj:r9other} asks for necessity
at each remaining excluded residue of the other two pencils.
Computing periodic points on the ordinary open, as in
\cite[Problem~46]{Vlasenko} and Section~10\,\cite{P02},
does not answer either question.

\begin{introtheorem}[Exceptional dimensions]\label{intro:dim19}
For an odd prime $p>1000$ consider $n\ge4$ for which at least
one of the hyperoctahedral and type $A_n$ families admits
a finite geometric disc outside $H_1H_2\ne0$.
The set $\mathcal E_p$ of all such dimensions satisfies
\[
          |\mathcal E_p|\le(13p-179)/2 .
\]
\end{introtheorem}
Indeed the bounds in Proposition~\ref{pr:mid16} for the two
families sum to $2p-22+(9p-135)/2=(13p-179)/2$. The union
bound requires no disjointness. This estimate permits
exceptions and therefore leaves the maximality question open.

\subsection{Methods and ranges}

For periodic parameters, Proposition~\ref{prop:alltwo}
extends the construction to all admissible discs in dimension two.
Proposition~11.1\,\cite{P02} separates the obstruction at each
successive digit. Corollary~\ref{cor:geometric46} gives finite
classifications over the algebraic closure of the residue field.
Proposition~\ref{prop:simplexlarge} treats an unbounded range
of simplicial dimensions. In that range the first possible
correction to the power map is expressed by a harmonic sum.

Theorem~\ref{th:r10three} completes dimension three for the
hyperoctahedron and the $A_3$ pencil by a common elliptic cover
and a fibre multiplicity test. For the simplex with $5\le m\le p-2$,
Propositions~\ref{pr:r10sparse} and~\ref{pr:r10global} leave
$O(L^{3/4})$ possible exceptions in any interval of length $L$
and $O(p^{2/3}\log(2p))$ in total. Proposition~\ref{pr:r10affine}
gives an effective finite test on each fixed affine section.
Corollary~\ref{cor:r10classes} uses higher digits in the two
other vertex families.
Theorem~\ref{th:r11allvertex} settles both families for all $n\ge4$
at the first ten odd primes by varying the dimension on each
residue disc. Theorems~\ref{th:zero11} and~\ref{th:zero11extra}
use a Bessel series when the number of slots is divisible by $p$.

For the simplex, Proposition~\ref{pr:r11ten} tests all admissible
dimensions below each prime through ten million.
Corollary~\ref{cor:gpu12} extends the computation to $2^{24}$.
Proposition~\ref{pr:r12spacing} and Corollary~\ref{cor:r12means}
give spacing and moment bounds, while
Propositions~\ref{pr:r12central} and~\ref{pr:r12split} address
central lines and simultaneous rational slopes.
Proposition~\ref{pr:seven12} uses a second variation at precision
$p^7$ to restrict the geometry even when auxiliary polynomials
are dependent. For the other two vertex families,
Propositions~\ref{pr:r11angles} and~\ref{pr:r11orbits} give
additional bounds along rational slopes. A separate argument
(Propositions~\ref{cor:r11domain} and~\ref{pr:transport11})
forces an inverse-square harmonic sum to vanish modulo $p^2$
if even one excluded disc admits continuation through precision
$p^5$. At precision $p^6$ the same sum has to vanish modulo
$p^3$ and $\{p/m\}$ must lie outside the middle three fifths
(Proposition~\ref{pr:edge11} and Corollary~\ref{cor:primes11}).
This separates the geometric question from the stronger
nonvanishing assertion of Conjecture~\ref{conj:r9simp}.

For $5\le m=n+1\le p-2$, Proposition~\ref{pr:seven12}
strengthens the geometric exclusion to $1/6<\{p/m\}<5/6$
at every prime. If $p^2\nmid\sum_{a=1}^{p-1}a^{-4}$, at most
$O(p^{1/3}\log(2p))$ values of $m$ can admit an excluded disc.
For the hyperoctahedral and $A_n$ pencils with $n\ge4$,
Theorem~\ref{th:classes12} treats every $n\equiv0,1,2,3\bmod p$.
Proposition~\ref{pr:finite12} isolates a possible residual fibre.
Corollary~\ref{cor:allvertex13} excludes all extra fibres through
the prime $997$ in every dimension. Theorem~\ref{th:fixedjets13}
treats all representatives through twelve at every odd prime.
Theorem~\ref{th:cusp14} gives a common rank test using sums of
squared multinomial coefficients. Corollary~\ref{cor:small14}
extends the range through twenty. Proposition~\ref{pr:allfibres14}
uses a formal dimension series to bound the contribution of fibres
of multiplicity $p$. Theorem~\ref{th:linear14} treats the other
fibres by grouping coefficients according to their indices modulo
$p$. Together these give density one in dimension, simultaneously
for all odd primes through $\sqrt n$ and slightly beyond.
Proposition~\ref{pr:simp14main} improves the mean bounds in
the simplicial case.
For the simplicial pencil Theorem~\ref{th:simclosed} classifies every
dimension with $m=n+1\ge p$ and Corollary~\ref{cor:simpfour} treats
$m=4$ at every odd prime. In $p<m<2p$ the second correction can
pass even at a zero of the second determinant. Polynomiality of
the lift at finite precision would then force a rational logarithmic
derivative identity. The case $m=p+1$ uses a separate third correction
for $p\ge5$ and a Legendre pullback for $p=3$. More generally
Proposition~\ref{prop:legeisenstein} determines continuation under
rational pullbacks from the Legendre family whenever the local
degree of the reduced map is less than $p+1$.

In Section~\ref{sec:ii16} the progression may depend on the prime.
Proposition~\ref{pr:mid16} then reduces the number of possibly exceptional
dimensions across both vertex families by testing the middle coefficient
of the second determinant. The unresolved questions concern individual
fibres, which an average estimate can miss.

Section~\ref{sec:middle17} identifies a triangular system for
the hyperoctahedral obstruction and estimates the number of possible
simplicial exceptions by a four-position argument. Neither test
excludes every exceptional residue.

Section~\ref{sec:degenerate18} examines the vanishing
constant in the first integral. Section~\ref{sec:reflect18}
uses reflection in the two factorial blocks to test additional
fibres without specifying their roots.

\subsection*{Proof strategy and dependencies}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,text width=4.06cm,minimum height=1.25cm},e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (v0) at (0.0,0.0) {Ordinary lift \cite{BV}};
\node[n] (v1) at (4.97,0.0) {Vertex quotient and successive poles};
\draw[arr] (v0) -- (v1);
\node[m] (v2) at (9.94,0.0) {Geometric exclusion tests};
\draw[arr] (v1) -- (v2);
\node[e] (v3) at (0.0,-1.77) {Wolstenholme primes \cite{BHMT}};
\node[n] (v4) at (4.97,-1.77) {Harmonic obstruction, \S\ref{sec:edge11}};
\draw[arr] (v3) -- (v4);
\node[m] (v5) at (9.94,-1.77) {Simplices below $10^{11}$, Corollary~\ref{cor:primes11}};
\draw[arr] (v4) -- (v5);
\end{tikzpicture}
\caption{The first row describes the local calculation. The second identifies the external enumeration used for one finite range.}
\end{figure}

\section{The full geometric domain in dimension two}
\label{sec:alltwo}

We keep the definition of integral rational continuation from
Section~1\,\cite{P02} and the geometric discs of
Section~9\,\cite{P02}. In the four families the second
determinant can be removed entirely in dimension two.

\begin{proposition}\label{prop:alltwo}
Take the hypercubic or hyperoctahedral pencil for $p\ge3$,
or the simplicial or $A_2$ pencil for $p\ge5$. Use the vertex
coefficients one and the constant terms of
Section~10\,\cite{P02}. In each family $s$ admits integral
rational continuation at a geometric residue $\xi$ if and only if
$H_1(\xi)\ne0$. All such discs contain exactly one periodic
point, of period equal to the degree of $\xi$ over $\Fp$.
The additional discs beyond the common ordinary locus are the
reductions of the following centres $\alpha$ in the unramified
integers:
\[
\begin{array}{l|c|c}
\text{family}&D(t)\ \text{with }H_2=D(t)^{p-1}\bmod p&
 \alpha\\\hline
\text{hypercubic and hyperoctahedral}&1-16t^2&\pm1/4\\
\text{simplicial}&1-27t^3&\zeta/3,\ \zeta^3=1\\
 A_2&(1-t)(1-9t)&1,\ 1/9
\end{array}
\]
On every listed disc the centre itself is the periodic point and
\begin{equation}\label{eq:sharpdisc}
       v_p(s(b)-\varphi\alpha)=p\,v_p(b-\alpha).
\end{equation}
Here $\varphi$ acts on the unramified centres. The formula holds
also at $b=\alpha$, and $b$ can belong to a ramified extension.
\end{proposition}

The assertion concerns each of these four pencils in dimension
two. In larger dimensions the hypercubic analysis already shows
why such a conclusion cannot be inferred from reflexivity alone.
We first record a descent argument which will also give the
valuation in~\eqref{eq:sharpdisc}.

\subsection{A rational function of the Legendre parameter}

Write $L=\lambda(w)$ in the normalization of Section~7\,\cite{P02}
and $Y(L)=\lambda(w^p)$. Put
\[
 \Psi(L)=\frac{L^2(1-L)^2}{256(1-L+L^2)^3}.
\]
There is a formal series $J(y)$ with
\begin{equation}\label{eq:Jleg}
 J(\Psi(L))=\Psi(Y(L)),\qquad
 J(y)/y^p\in\big(\widehat{\Zp[y]_{(p,y)}}\big)^\times,\qquad
 J(y)/y^p\equiv1\bmod p .
\end{equation}
Here and below hats denote $p$-adic completion. We give both the
formal and rational parts of the assertion.

First, $L(-w)=L(w)/(L(w)-1)$ by dividing the two theta products
in Section~7\,\cite{P02}. This substitution and $L\mapsto1-L$
generate the six fractional linear transformations permuting
$0,1,\infty$. Substitution shows that $\Psi$ is invariant.
Thus $\Psi(\lambda(w))$ is even, with first term $w^2$, and
we can write it as $j_0(w^2)$ for an integral series
$j_0(z)=z+O(z^2)$. It follows that
$J(y)=j_0((j_0^{-1}(y))^p)$ is integral as a formal series with
first term $y^p$. The inverse is compositional. Reduction gives
$J(y)\equiv y^p\bmod p$.

Now $Y$ belongs to the generic completed ring in $L$ by
Section~7\,\cite{P02}. It commutes with reflection by the modular
equation there and with $L\mapsto L/(L-1)$ by the preceding theta
identity and the oddness of $p$. The second identity can be checked
at the cusp since this fractional transformation fixes zero.
Consequently $\Psi(Y)$ is invariant under all six substitutions.
The fixed field of $\Fp(L)$ under this group is $\Fp(\Psi)$:
the six substitutions are distinct even for $p=3$, and the rational
map $\Psi$ has degree six after reduction since its numerator
and denominator have no common zero. The fixed subring of the
generic completion is therefore the generic completed ring in
$y=\Psi(L)$. Indeed the reduction of any invariant is a rational
function of $y$ over $\Fp$. Lift its numerator and denominator,
subtract this invariant lift, divide by $p$ and repeat. The result
converges by completeness, without dividing by the group order.

Under the cusp embedding, the generic element so obtained has
formal series $J(y)$. To see this, substitution of $y=\Psi(L)$
is injective on the completed Laurent series ring, by reduction
and the nonzero leading coefficient of $\Psi$ at zero.
Finally, an element of the generic completion with expansion in
$\Zp[[y]]$ lies in $\widehat{\Zp[y]_{(p,y)}}$: its reduction is a
rational function regular at zero. Subtract a rational lift with
denominator invertible at zero and divide by $p$. The expansion of
the quotient is again integral with no negative powers, so the
construction iterates. Applying it to $J(y)/y^p$ proves
\eqref{eq:Jleg}.

\begin{lemma}[A criterion at a cusp]\label{lem:tamecusp}
Suppose $\Phi(t)\in\mathbb Q_p(t)$ has nonconstant reduction,
vanishes at the initial cusp $0$, is regular there over $\Zp$
and satisfies
\[
                 \Phi(s(t))=J(\Phi(t))
\]
as an identity at the initial cusp. Suppose that on the disc of
an unramified point $\alpha$ one has
$\Phi(t)=(t-\alpha)^e u(t)$, with $u$ an integral rational unit
there and $p\nmid e$. Then $s$ admits integral rational
continuation to this disc and satisfies~\eqref{eq:sharpdisc}.
\end{lemma}
\begin{proof}
Substitution of $\Phi(t)$ in the generic ring is legitimate
because its reduction is nonconstant. The initial identity is
therefore a generic identity by cusp injectivity. Write
$J(y)=y^p j(y)$ as in~\eqref{eq:Jleg}, and use the factorization
$\Phi(z)=(z-\varphi\alpha)^e u^\varphi(z)$ at the conjugate
centre, where $\varphi$ acts on coefficients.
Set $z=\varphi\alpha+(t-\alpha)^p V$. After cancellation of
$(t-\alpha)^{ep}$ the desired equation becomes
\[
 V^e u^\varphi\big(\varphi\alpha+(t-\alpha)^p V\big)
        =u(t)^p j(\Phi(t)).
\]
Its reduction has solution $V=1$ because
$\overline{u^\varphi}(t^p)=\bar u(t)^p$. At $V=1$ the derivative
of the left side reduces at $\bar\alpha$ to
$e\bar u(\bar\alpha)^p\ne0$. Thus it is a unit of the local ring.
Successive corrections by $p^i$ times the negative residual
divided by $p^i$ and by this derivative give a unique local
solution $V\equiv1\bmod p$. The generic element
$(s(t)-\varphi\alpha)/(t-\alpha)^p$ also reduces to one and
solves this equation. The same derivative is a unit generically,
so the two solutions agree. Evaluating the local unit $V$ proves
the asserted valuation.
\end{proof}

\subsection{The periods and their logarithmic partners}

In dimension two, replacing the variables of the hyperoctahedral
pencil by $x_1=u v,\ x_2=u/v$ gives the hypercubic polynomial
$(u+u^{-1})(v+v^{-1})$. The induced exponent map is injective
and carries the chosen vertex to a vertex. Thus the constant terms
and the coefficients at every multiple of that vertex agree.
By \cite[Proposition~9.1 and its proof]{BV} the two periods
$F$ and $F\log t+G$ agree, hence also $q$ and $s$.
The criterion and the determinant table in these two cases follow
from Section~7\,\cite{P02}. The identity
$16s^2=Y(16t^2)$ gives
$\Phi(s)=J(\Phi(t))$ with $\Phi(t)=\Psi(16t^2)$.
Each of $\pm1/4$ is a zero of order two with unit remaining
factor. Lemma~\ref{lem:tamecusp} proves~\eqref{eq:sharpdisc}.

For the other two families define
\[
 U(z)={}_2F_1(1/3,2/3;1;z),\qquad
 V(z)=U(z)\log(z/27)+
   3\sum_{j\ge1}\frac{(3j)!}{27^j(j!)^3}(H_{3j}^{\rm har}-H_j^{\rm har})z^j,
\]
where $H_i^{\rm har}=\sum_{k=1}^i1/k$. Both solve
\[
 z(1-z)y''+(1-2z)y'-2y/9=0 .
\]
For example, replacing $j$ by $j+\epsilon$ in the recurrence
$j^2a_j=(j-1+1/3)(j-1+2/3)a_{j-1}$, starting with $a_0=1$,
and differentiating the resulting series times
$(z/27)^\epsilon$ at zero produces the second solution. Indeed
the boundary error is $\epsilon^2(z/27)^\epsilon$, and the
logarithmic derivative of the coefficient is
$\sum_{k=0}^{j-1}((k+1/3)^{-1}+(k+2/3)^{-1}-2/(k+1))$,
equal to the displayed harmonic difference multiplied by three.

The following table specifies the parameters for the two normalized identities
\begin{equation}\label{eq:twoelliptic}
 F(t)=a(t)U(Z),\qquad
 l\big(F(t)\log t+G(t)\big)=a(t)V(Z).
\end{equation}
\[
 \begin{array}{l|ccc}
  &Z&a(t)&l\\\hline
  \text{simplicial}&27t^3&1&3\\
  A_2&\dfrac{27t^2(1-t)}{(1-3t)^3}&(1-3t)^{-1}&2 .
 \end{array}
\]
In the simplicial case the coefficient at $Q$ times a vertex is
$t^Q\sum_{j\ge0}(3j+Q)!\,t^{3j}/((j+Q)!(j!)^2)$.
Taking the value and derivative at $Q=0$ as in
\cite[Proposition~9.1]{BV} gives the first row.

For $A_2$ make the monomial substitution $x_1=u,\ x_2=uv$.
Direct multiplication gives
\[
 g=1+(1+u)(1+v)(1+(uv)^{-1}).
\]
Put $x=t/(1-t)$. For the vertex $u$ the coefficient at $u^Qv^0$
in $1/(1-tg)$ is
\[
 \frac{x^Q}{1-t}\sum_{n\ge0}x^n
 \sum_{j=0}^n \binom{n+Q}j^2\binom{n+Q}{n-j}.
\]
Indeed choose $j$ negative pairs, $j$ positive $v$ terms,
and $j+Q$ positive $u$ terms in the power $n+Q$.
In the derivative at zero the last binomial can be replaced by
$\binom{n+Q}j$ inside the sum: at zero the values agree and the
difference of derivatives has sum zero by $j\mapsto n-j$.
Put $T_n(\epsilon)=\sum_{j=0}^n\binom{n+\epsilon}j^3$.
Thus the pair after multiplication by $1-t$ is the value and
derivative at zero of $\sum_{n\ge0}T_n(\epsilon)x^{n+\epsilon}$.

We check its equation to include the logarithmic normalization.
For $\nu=n+\epsilon$ set
\[
 C_\nu(j)=4j^3+(6-18\nu)j^2+(27\nu^2-15\nu)j-14\nu^3+10\nu^2.
\]
Expansion gives
\begin{align*}
 (\nu-j)^3 C_\nu(j+1)-j^3 C_\nu(j)
 &=\nu^5(\nu-1)-(7\nu^2-7\nu+2)(\nu-j)^3(\nu-1)\\
 &\quad-8(\nu-j)^3(\nu-j-1)^3 .
\end{align*}
Multiply by $\binom\nu j^3$ and sum over $0\le j\le n$.
The left side telescopes to
$(n+1)^3\binom\nu{n+1}^3 C_\nu(n+1)=O(\epsilon^3)$.
On the right use
$(\nu-j)\binom\nu j=\nu\binom{\nu-1}j$ twice.
For $n\ge2$, division by $\nu^3(\nu-1)$ and omission of
boundary binomials vanishing to third order gives
\[
 \nu^2 T_n-(7\nu^2-7\nu+2)T_{n-1}-8(\nu-1)^2 T_{n-2}
        =O(\epsilon^3).
\]
For $n=0,1$ the same left side is $O(\epsilon^2)$ with negative
indices set to zero, since $T_0=1,\ T_1=1+(1+\epsilon)^3$.
Both members of the pair therefore solve, with $\theta=x\,d/dx$,
\[
 \big(\theta^2-x(7\theta^2+7\theta+2)-8x^2(\theta+1)^2\big)y=0.
\]

Here is the substitution rule used to finish the calculation.
If $y''+P y'+Q y=0$ in the variable $z$, the monic equation
of $h(x)y(z(x))$ has coefficients
\begin{align*}
 P_*&=P_0-2v,\qquad Q_*=Q_0-P_0v+v^2-v',\\
 P_0&=P(z)z'-z''/z',\qquad Q_0=Q(z)(z')^2,\qquad v=h'/h.
\end{align*}
Indeed differentiate $y(z(x))$ twice and then substitute
$y(z(x))=(h y(z(x)))/h$. For $z=27x^2/(1-2x)^3$ and
$h=(1-2x)^{-1}$, the equation for $U,V$ gives
\[
 P_*=\frac{24x^2+14x-1}{x(x+1)(8x-1)},\qquad
 Q_*=\frac{2(4x+1)}{x(x+1)(8x-1)}.
\]
These are exactly the coefficients of the preceding equation
after division by its leading coefficient. Its holomorphic
solution is fixed by the constant term, since the recurrence
has pivot $n^2$ for $n>0$. The logarithmic solution with leading
logarithm $\log x$ and zero regular constant is unique for the
same reason. Since $\log(z/27)=2\log x-3\log(1-2x)$, this pair
is $hU(z),hV(z)/2$. Substituting $x=t/(1-t)$ and dividing
by $1-t$ gives the second row of~\eqref{eq:twoelliptic}.

\subsection{The common cusp and the determinant test}

Define
\[
 \phi(z)=\frac{z(1-z)^3}{27(1+8z)^3}.
\]
We claim that for the two rows of~\eqref{eq:twoelliptic}
\begin{equation}\label{eq:j0pull}
             \phi(Z(t))=j_0(q(t)^l).
\end{equation}
For the normalization let $U_0(\rho)={}_2F_1(1/12,5/12;1;1728\rho)$ and take the
logarithmic solution $V_0=U_0\log\rho+O(\rho)$ of its equation.
The recurrence with a double exponent zero at the origin gives
existence and uniqueness with this normalization. In the variable
$z_0=1728\rho$ the monic coefficients are
\[
 P(z_0)=\frac{1-3z_0/2}{z_0(1-z_0)},\qquad
 Q(z_0)=-\frac5{144z_0(1-z_0)}.
\]
For the following two substitutions use $x$ as a dummy variable.
Substitution of $z_0=1728\rho(x)$ and $v=h'/h$ into the preceding
differentiation rule gives
\[
\begin{array}{c|ccc}
 \rho(x)&v&P_*&Q_*\\\hline
 \phi(x)&-2/(1+8x)&(1-2x)/(x(1-x))&-2/(9x(1-x))\\
 \Psi(x)&(1-2x)/(4(1-x+x^2))&(1-2x)/(x(1-x))&-1/(4x(1-x)).
\end{array}
\]
For instance, the first row before multiplication by $h$ gives
$P_0=(12x^2-2x-1)/(x(x-1)(8x+1))$ and
$Q_0=20(x-1)/(9x(8x+1)^2)$. The second gives
$P_0=(2x-1)(x^2-x+2)/(2x(x-1)(x^2-x+1))$ and
$Q_0=-15/(16(x^2-x+1)^2)$.
Take $h(0)=1$ in each case. The first equation is that of $U$
and the second is the Legendre equation.
The leading logarithms of $V_0/U_0$ after substitution are
$\log(x/27)$ and $2\log(x/16)$, respectively.
By uniqueness, division of the logarithmic by the holomorphic
solution gives
\[
 \frac{V_0}{U_0}(\phi(z))=\frac{V}{U}(z),\qquad
 \frac{V_0}{U_0}(\Psi(\lambda(w)))=2\log w .
\]
The second equality uses the normalized Legendre logarithm from
Section~7\,\cite{P02}. These logarithms denote formal symbols,
with $\exp(\log x+C(x))=x\exp C(x)$ for $C(0)=0$.
Thus $\exp(V_0/U_0)$ is the compositional inverse of $j_0$.
The first equality and~\eqref{eq:twoelliptic} prove
\eqref{eq:j0pull}.

Put $\Phi(t)=\phi(Z(t))$. Applying $q(s(t))=q(t)^p$ to
\eqref{eq:j0pull} gives $\Phi(s)=J(\Phi(t))$. All reductions
are nonconstant for $p\ge5$. At a simplicial centre $Z=1$ and
$Z'=81t^2$ is a unit. For $A_2$ use
\[
 1-Z=\frac{1-9t}{(1-3t)^3},\qquad Z'=\frac{54t}{(1-3t)^4}.
\]
Thus $Z=0$ at $1$ and $Z=1$ at $1/9$, with unit derivative
at both centres. The function $\phi$ has a simple zero at zero
and a triple zero at one, with unit remaining factors. The orders
are prime to $p$, giving continuation and~\eqref{eq:sharpdisc}
by Lemma~\ref{lem:tamecusp}.

It remains to check that these discs are exactly those added
and that every zero of $H_1$ is excluded. Put
$k=\lfloor(p-1)/3\rfloor$ and
\[
 H(z)=\sum_{j=0}^k\frac{(3j)!}{27^j(j!)^3}z^j\bmod p.
\]
The multinomial expansion, or Lucas' congruence applied to the
three entries $j,j,j$, gives $U(z)=H(z)U(z^p)$ modulo $p$.
In detail, if the last digit $b$ of $j$ has $3b\ge p$, the
coefficient vanishes by the carry. Otherwise the multinomial
splits off $(3b)!/(b!)^3$, and the factors of $27$ split by
Fermat's theorem. Hence $H_1=a(t)^{1-p}H(Z)$ by the constant
term comparison $H_1=F^{1-p}$, as in Section~7\,\cite{P02}.
At one, the parameters $1/3,2/3$ reduce in some order to
$-k,1+k$. Vandermonde's identity gives
\[
 H(1)=\sum_{j=0}^k\binom kj\binom{-1-k}j
      =\binom{-1}k=(-1)^k.
\]
Thus $H_1$ is nonzero at the listed centres since $H(0)=1$
and $a(t)$ is a unit there.

The differential equation gives
$U V'-U'V=1/(z(1-z))$: its logarithmic derivative is
$-(1-2z)/(z(1-z))$ and the residue at zero is one. Therefore
\[
 W=F^2t\,\frac{d\log q}{dt}
   =a(t)^2\,\frac{tZ'}{lZ(1-Z)}
   =\frac1{D(t)} .
\]
For the second row in particular $tZ'/(2Z)=1/((1-t)(1-3t))$,
which cancels the remaining factors of $1-3t$ after division by
$1-Z$ and multiplication by $a(t)^2$.
By \cite[Proposition~7.9]{BV}, $H_2=W^{1-p}$ modulo $p$,
as in the table. On a unit disc admitting continuation,
$ts'/(ps)$ is integral because $s\equiv t^p\bmod p$.
Differentiation of $q(s)=q(t)^p$ gives
\[
 \frac{ts'}{ps}=\frac{W(t)}{W(s)}
                \frac{F(s)^2}{F(t)^2}
      \equiv\frac{H_2(t)}{H_1(t)^2}\pmod p.
\]
The identity of reductions follows at the cusp and then in the
generic ring. At a zero of $H_1$ the numerator is nonzero, giving
a pole and a contradiction. All remaining discs are covered by
the common ordinary theorem. The contraction argument of
Section~9\,\cite{P02} applies because the criterion is stable
under residue Frobenius. This proves Proposition~\ref{prop:alltwo}.
\hfill$\square$

\section{Vertex quotients and the first two obstructions}
For a vertex $v$ and an integer $N\ge0$ let $P_N(t)$ be
$-t$ times the coefficient of $\mathbf x^{-(N+1)v}$ in the
expansion of $(1-tg)^{-1}$ at that vertex, as in
(10.1)\,\cite{P02}. Use $x=t^{-1}+\alpha$, where $\alpha=n-3$
in type $A$ and $\alpha=0$ otherwise. Thus $P_1=x$.
For $j\ge0$ define
\[
 A_j=P_{p^j-1},\qquad B_j=P_{2p^j-1},\qquad
 L_j=B_j/A_j,\qquad \sigma(x)=s(t)^{-1}+\alpha.
\]
The functions $P_N$ are monic polynomials in $x$ and
$L_0=x$. The digit procedure of Proposition~11.1\,\cite{P02}
starts with $z_1=x^p$. Generically
$L_j(x)\equiv L_{j-1}(\sigma(x))\bmod p^{2j}$ and
$L'_{j-1}/p^{j-1}$ is a unit. If $\sigma-z_j\in p^jR$,
Taylor expansion gives
\[
 L_j-L_{j-1}(z_j)
 \equiv (\sigma-z_j)L'_{j-1}(z_j)\pmod{p^{2j}},
\]
because every term of degree at least two contains
$(\sigma-z_j)^2$. Here $R$ is the $p$-adic completion of
$\mathcal O[x]_{(p)}$. Dividing by $p^{2j-1}$ and reducing gives
the digit $e_j=\overline{(\sigma-z_j)/p^j}$ by division by the
reduction of $L'_{j-1}(z_j)/p^{j-1}$. Only now do we test the
digit for a pole at $x_*=\xi^{-1}+\bar\alpha$. If regular,
one sets $z_{j+1}=z_j+p^j\widetilde e_j$ for a local lift of
the digit. This calculation concerns $\xi\ne0$. At $\xi=0$
both factors are units, so the ordinary construction applies.

To see exactly where the two determinants enter, use the vertex
calculation in the proof of Proposition~11.1\,\cite{P02}.
Its identities apply also at primes dividing the symmetry order
by Proposition~12.1\,\cite{P02}. With primes on the
polynomials denoting derivatives in $x$, they read
\begin{align*}
 \bar A_i&=t^{1-p^i}\prod_{\nu=0}^{i-1}H_1(t^{p^\nu}),\\
 \overline{(A_iB_i'-A_i'B_i)/p^i}
   &=t^{3-3p^i}\prod_{\nu=0}^{i-1}H_2(t^{p^\nu}).
\end{align*}
The quotient rule gives $L_i'=(A_iB_i'-A_i'B_i)/A_i^2$.
The products have nonzero reduction in the generic residue
field. They may vanish after evaluation at the chosen residue,
which explains the order of division and specialization.

\subsection{Two explicit obstruction polynomials}

Put $A=A_1$, $B=B_1$, $C=A_2$, $D=B_2$ here, with subscripts
indicating heights. Define
\[
 \mathcal N=\overline{(B-x^pA)/p},\qquad
 \mathcal W=\overline{(AB'-A'B)/p}.
\]
The determinant identities recalled above give $H_1=t^{p-1}\bar A$ and
$H_2=t^{3p-3}\mathcal W$ after reduction. In particular the
first test excludes every $x_*$ with
\begin{equation}\label{eq:exclA}
        \ord_{x_*}\mathcal N<\ord_{x_*}\bar A,
\end{equation}
since $e_1=\mathcal N/\bar A$.
For the next test define integral homogeneous evaluations
\[
 Q=A^{p-1}A(B/A),\qquad T=A^{2p-1}B(B/A),
 \qquad \mathcal R=\overline{(D Q A^p-C T)/p^3}.
\]
When $\bar A(x_*)\ne0$ the following condition excludes the disc:
\begin{equation}\label{eq:exclW}
        \ord_{x_*}\mathcal R<p\,\ord_{x_*}\mathcal W .
\end{equation}
Indeed we can use $z_2=L_1(x)$ directly, since this is local
and correct modulo $p^2$ by~(11.2)\,\cite{P02}. Then
\[
 L_2(x)-L_1(L_1(x))=\frac{D Q A^p-C T}{C Q A^p}.
\]
The denominator reduces to $\bar A^{4p}$ since
$\bar C=\bar A^{p+1}$ and
$\bar Q=\bar A^{p-1}\bar A(x^p)=\bar A^{2p-1}$.
The numerator is divisible by $p^3$ coefficientwise by the
generic Taylor calculation. Also
$\overline{L'_1(L_1(x))/p}=\mathcal W^p/\bar A^{2p}$.
Consequently the regularity test at this step is precisely the
regularity of
\[
                 \frac{\mathcal R}{\bar A^{2p}\mathcal W^p}.
\]
This proves~\eqref{eq:exclW}. In particular one must compare
orders rather than simply test whether $\mathcal R$ vanishes.

\subsection{Cancellation before the second step}

At a common zero of $\bar A$ and $\mathcal N$ the approximation
$L_1(x)$ need not be locally usable. Put
\[
 G_*=\gcd(\bar A,\mathcal N),\qquad
 \bar K=\bar A/G_*,\qquad \bar J=\mathcal N/G_* .
\]
Use monic gcds and coefficient lifts $K,J$ with representatives
from zero to $p-1$. On all discs where the first obstruction
vanishes we have $\bar K(x_*)\ne0$ and may take
\[
 L=x^pK+pJ,\quad z_2=L/K,\quad
 Q_*=K^{p-1}A(L/K),\qquad T_*=K^{2p-1}B(L/K).
\]
Define
\[
 \mathcal R_*=\overline{(D Q_*K^p-C T_*)/p^3},\qquad
 \mathcal D_*=\bar A\bar K^{2p-1}\mathcal W^p .
\]
Then $e_2=\mathcal R_*/\mathcal D_*$ for this choice.
Indeed $\bar Q_*=\bar K^{p-1}\bar A^p$, so the denominator of
$L_2-L_1(z_2)$ before reduction is $C Q_* K^p$, reducing to
$\bar A^{2p+1}\bar K^{2p-1}$. Division by the derivative factor
$\mathcal W^p/\bar A^{2p}$ gives the claim, and integrality before
reduction follows from Proposition~11.1\,\cite{P02}. The only
change from the preceding calculation is the use of a locally
regular approximation in the second step, which may be essential
even though both approximations agree generically modulo $p^2$.

\begin{corollary}\label{cor:geometric46}
Take $n\in\{4,6,8,10\}$ and $p\in\{5,7,11,13,17,19\}$.
In the simplicial family require $p\nmid n+1$, in the
hyperoctahedral family $p>n$, and in the $A_n$ family $p>n+1$.
For the pairs specified in this way, integral rational continuation
at a geometric residue is equivalent to $H_1H_2\ne0$ there.
\end{corollary}
\begin{proof}
The symmetry hypotheses hold using cyclic permutation of the
simplex vertices, signed permutations, and permutation of the
$n+1$ homogeneous coordinates, respectively. The three support
lattices have index one. Sufficiency is already available from
Section~10\,\cite{P02} and includes the initial cusp. We give
the finite polynomial verification of necessity to cover every
residue extension without enumerating the extension fields.

For polynomials over $\Fp$, write $R(f,g)$ for $f$ with all
irreducible factors of $g$ removed, including their full
multiplicities in $f$. This operation is implemented by dividing
$f$ by $\gcd(f,g)$ until the gcd is one. Define
\[
 E(f,g)=R\big(f,f/\gcd(f,g)\big).
\]
A root of $f$ of multiplicity $a$ occurs in $E(f,g)$ exactly
when $g$ vanishes there to order at least $a$, and in that case
it retains multiplicity $a$. Indeed the multiplicity in the
second argument of $R$ is $\max(0,a-\ord g)$ at that root.
Set
\[
 U=x-\bar\alpha,\qquad
 h=R(\bar A,U),\qquad w=R(\mathcal W,U\bar A).
\]
The exclusion of $U$ omits only the value corresponding to
$t=\infty$. The tests~\eqref{eq:exclA} and~\eqref{eq:exclW} leave
the roots of $E(h,\mathcal N)$ and $E(w^p,\mathcal R)$, respectively.
If either is nonconstant, compute in addition
\[
              R\big(E(R(\mathcal D_*,U),\mathcal R_*),\bar K\big).
\]
Its roots are precisely the exceptional finite unit residues
which survive both tests, since the roots of $\bar K$ already
fail the first. A zero of $\bar A$ or $\mathcal W$ away from
$U\bar K=0$ is a zero of $\mathcal D_*$, so this last test covers
all remaining cases.

The following table lists every row where the first two degree
columns for survivors are not both zero. All calculations take
place in polynomial rings, with coefficients modulo $p^4$
before the divisions by $p$ and $p^3$.
\[
\begin{array}{l|rr|rr|rr|r}
 & n&p&\deg h&\deg w&\deg E(h,\mathcal N)&
    \deg E(w^p,\mathcal R)&\text{last degree}\\\hline
 \text{hyperoctahedral}&8&19&18&50&2&0&0\\
 A_n&4&17&16&28&2&0&0\\
 A_n&4&19&18&34&1&0&0
\end{array}
\]
The supplied \texttt{geometric\_domains.py} implements these
steps. It evaluates the four vertex polynomials at indices
$p-1,2p-1,p^2-1,2p^2-1$ by the formulas of
Section~10\,\cite{P02}. For example a homogeneous evaluation
$K^d f(L/K)$ is obtained by starting with $v=0$, $u=1$ and
replacing $(v,u)$ by $(vL+f_i u,uK)$ for $i=d,d-1,\ldots,0$.
After $j+1$ steps the first coordinate is
$\sum_{k=0}^{j} f_{d-k}L^{j-k}K^k$.
The program verifies each exact division before reduction and
the identities for $\bar C$ and $\bar Q$. Its output records
all rows, with a zero in the last column also when there is no
need to apply the final test. This exhausts the stated ranges.
\end{proof}

The finite ranges here have a different scope from the preceding
dimension-two result. Proposition~11.1\,\cite{P02} is valid
without a prime bound. It supplies a finite witness to failure
whenever continuation fails, but does not bound the witness
height uniformly in $n,p$ or prove that checking two digits
always suffices.

\subsection{An unbounded range of simplicial dimensions}
\label{sec:simplexlarge}

There is also a range in which both the geometric locus and the
first possible deviation from the power map can be determined
uniformly as the dimension grows. Use the simplicial pencil
with $m=n+1>2p$, $p$ odd and $p\nmid m$. Cyclic permutation
of its vertices gives a symmetry group of order $m$. Put
\[
 h=v_p(m!),\quad b=\lfloor\log_p m\rfloor,\quad
 H_i^{\rm har}=\sum_{\nu=1}^i\frac1\nu,\qquad
 \eta=h-b+1 .
\]
Here $b\ge1$ and $h\ge b+1$. For $b=1$ the latter follows from
$m>2p$. For $b\ge2$ use $h\ge1+p+\cdots+p^{b-1}$.

\begin{proposition}\label{prop:simplexlarge}
Both $H_1$ and $H_2$ equal one in characteristic $p$.
The excellent lift admits integral rational continuation to
every finite geometric disc and satisfies, on the unit discs,
\begin{equation}\label{eq:simplexlarge}
 \frac{s(t)}{t^p}\equiv 1+
       p\,m!\big(H_m^{\rm har}-1\big)t^m\pmod{p^{\eta+1}}.
\end{equation}
The difference from one has valuation at least $\eta$.
It has valuation exactly $\eta$ at every unit if and only if
$H_{\lfloor m/p^b\rfloor}^{\rm har}\not\equiv0\bmod p$.
If $\tau$ is the Teichm\"uller representative of a nonzero
residue $\xi$, the periodic point satisfies
\[
 b_\xi\equiv\tau+
 p\,m!\big(H_m^{\rm har}-1\big)\varphi^{-1}(\tau^{p+m})
                 \pmod{p^{\eta+1}}.
\]
\end{proposition}
\begin{proof}
Since $2p-1<m$, the vertex formula gives
$A_1=x^{p-1}$ and $B_1=x^{2p-1}$ with $x=t^{-1}$.
The determinant formulas yield both assertions about the
reductions and hence continuation.

For $i\ge0$ and $r=1,2$ write
\[
 U_{i,r}(t)=t^{rp^i-1}P_{rp^i-1}(t)
       =\sum_{mk<rp^i} c_{i,r}(k)t^{mk}.
\]
For $k>0$ in range the simplicial formula gives
\begin{align*}
 c_{i,r}(k)
 &=(-1)^{(m-1)k}\binom{rp^i-1-k}{(m-1)k}
               \frac{((m-1)k)!}{(k!)^{m-1}}\\
 &=\frac{(mk)!}{(k!)^m}
      \prod_{\nu=k+1}^{mk}\left(1-\frac{rp^i}{\nu}\right).
\end{align*}
The second line follows by factoring $-\nu$ from each numerator
$rp^i-\nu$. By Legendre's formula the factorial ratio in the first
line has valuation
\[
 \frac{(m-1)s_p(k)-s_p((m-1)k)}{p-1}
 \ \ge\ v_p((m-1)!)s_p(k)=h s_p(k),
\]
where $s_p$ is digit sum. The inequality uses
$s_p(uv)\le s_p(u)s_p(v)$, obtained by carrying the product
of the two digit expansions. Thus all four $U_{i,r}$ for
$i=h-1,h$ are one modulo $p^h$. Below precision $p^{2h}$
only indices $k=p^a$ can contribute to their differences from one.

Put $T_i=U_{i,2}-U_{i,1}$. We compare $T_h(t)$ with
$T_{h-1}(t^p)$. For $a\ge1$, the index $p^a$ is in range for
$(h,r)$ exactly when $p^{a-1}$ is in range for $(h-1,r)$.
If present for at least one $r$, then $a\le h-b$, since
$m\ge p^b$ and $mp^a<2p^h$. Put
\[
 C_a=\frac{(mp^a)!}{((p^a)!)^m},\qquad
 B_r=\prod_{\nu=p^{a-1}+1}^{mp^{a-1}}
                 (1-rp^{h-1}/\nu)
\]
with $B_r=0$ for an absent index. By Legendre's formula $v_p(C_a)=h$.
Separating multiples of $p$ in the factorials gives
\[
 \frac{C_a}{C_{a-1}}=
 \prod_{j=0}^{m-1}\ \prod_{\substack{1\le u\le p^a\\p\nmid u}}
       (1+jp^a/u)\equiv1\pmod{p^{2a}} .
\]
Indeed each linear sum of reciprocals is divisible by $p^a$
by pairing $u$ with $p^a-u$, and all higher terms have the
required divisibility. Each $B_r$ is integral since
$mp^{a-1}<2p^{h-1}$. If $a<h-b$, both indices occur and
$v_p(\nu)\le a-1+b$, so $B_2-B_1\in p^{h-a-b}\Zp$.
For $a=h-b$ this bound is simply integrality and still holds.

In the product for $c_{h,r}(p^a)$ the terms with $p\mid\nu$
give $B_r$ and the rest are one modulo $p^h$.
The coefficient of $t^{mp^a}$ in the difference of the two
$T$ terms is therefore
\[
 (C_a-C_{a-1})(B_2-B_1)\pmod{p^{2h}}.
\]
Its valuation is at least
$\min(2h,h+2a+h-a-b)\ge2h-b+1$.
For $k=1$ both indices occur since $m<p^{b+1}\le p^h$.
Every $p^h/\nu$ is divisible by $p^{h-b}$, so the linear
part of the product gives
\[
 T_h(t)-T_{h-1}(t^p)\equiv
 -p^h m!\big(H_m^{\rm har}-1\big)t^m
                       \pmod{p^{2h-b+1}} .
\]
The quadratic error costs at least $h+2(h-b)\ge2h-b+1$.

Now $L_i(x)=x^{p^i}U_{i,2}(t)/U_{i,1}(t)$, and the quotient
is $1+T_i(t)$ modulo $p^{2h}$. Hence the last display also
computes $(L_h(x)-L_{h-1}(x^p))/x^{p^h}$ at the indicated
precision. Write $z=\sigma(x)/x^p-1\in pR$ and $e=v_p(z)$.
By~(11.2)\,\cite{P02} the same difference divided by $x^{p^h}$
equals
\[
 (1+z)^{p^{h-1}}-1\pmod{p^{\min(2h,h+e)}}.
\]
Indeed the quotient $U_{h-1,2}/U_{h-1,1}$ has the form
$1+p^h V$ with $V$ integral rational on unit discs.
Changing its argument from $t^p$ to $t^p/(1+z)$ costs $h+e$
digits. For finite $e$ the binomial expansion for odd $p$ gives
$(1+z)^{p^{h-1}}-1\equiv p^{h-1}z\bmod p^{h+e}$ by successive
$p$th powers. If $e<\eta$, its valuation $h-1+e$ would be
less than $2h-b$, a contradiction. Thus $e\ge\eta$, including
the case $z=0$. Division by $p^{h-1}$ now gives
\[
 z\equiv-pm!\big(H_m^{\rm har}-1\big)t^m\pmod{p^{\eta+1}} .
\]
Inverting $1+z$ proves~\eqref{eq:simplexlarge}, locally by
saturation since all the unit discs are admitted.
Multiplication by $p^b$ in the harmonic difference retains
modulo $p$ exactly the indices divisible by $p^b$, giving the
stated sharpness criterion. Finally $\varphi\tau=\tau^p$.
The contraction $b\mapsto\varphi^{-1}s(b)$ moves $\tau$ by
a multiple of $p^\eta$, so every subsequent change is divisible
by $p^{\eta+1}$. Its first iterate gives the formula for
$b_\xi$.
\end{proof}

\section{Dependence on the dimension and the remaining small cases}\label{sec:dimension19}

\subsection{Simplices at the omitted multiples of the prime}

\begin{corollary}\label{cor:wildsimplex}
For the simplicial pencil, put $m=n+1$. If $m=p$ or $m\ge2p$,
then $H_1=H_2=1$ and every finite geometric residue disc
admits continuation. On the unit discs,
\[
 \frac{s(t)}{t^p}\equiv
 \begin{cases}1-pt^p & (m=p),\\
                1 &(m\ge2p)
 \end{cases}
 \pmod{p^2}.
\]
For $\tau$ the Teichm\"uller representative of a unit residue,
the periodic lift modulo $p^2$ is $\tau-p\tau^2$ in the first
case and $\tau$ in the second.
\end{corollary}
\begin{proof}
If $m\ge2p$ the first two polynomials are $A=x^{p-1}$
and $B=x^{2p-1}$, with $x=t^{-1}$. For $m=p$ the additional
term in $B$ is $c x^{p-1}$, where
\[
       c=\frac{(2p-2)!}{(p-1)!}
        =p\prod_{j=1}^{p-2}(p+j)\equiv p\pmod{p^2}
\]
by Wilson's theorem. Since this is $cA$, the Wronskian is
unchanged. Thus both determinants are one in either case.
The quotient $B/A$ gives $\sigma=1/s$ modulo $p^2$ and inversion
gives the displayed formulas. The first iterate of
$\varphi^{-1}s$ at $\tau$ determines the periodic point modulo
$p^2$ by contraction. In the first case use
$\varphi^{-1}(\tau^{2p})=\tau^2$.
\end{proof}

\subsection{Dependence on a \texorpdfstring{$p$}{p}-adic dimension}

For the hyperoctahedral and $A_n$ families use $n$ as a subscript
on $s,H_1,H_2$ and $b_\xi$ to indicate dimension. In the $A_n$
family use the indicated constant term $g_0=n+1$.

\begin{proposition}\label{prop:wildinterpolation}
Fix either family and an odd prime $p$. If $h\ge1$ and
$n,n'\ge2$ with $n'\equiv n\bmod p^{2h}$, then the two Hasse--Witt
reductions are identical, and
\begin{equation}\label{eq:wildinterpolation}
        s_{n'}\equiv s_n\pmod{p^{h+1}}
\end{equation}
in the completion on their common ordinary open set.
The periodic points above each ordinary geometric residue satisfy
the same congruence. On every dimension class modulo $p^2$, these
lifts and periodic points extend uniquely by continuity to
dimensions in the corresponding class in $\Zp$.
\end{proposition}
\begin{proof}
\emph{Step 1. Integral polynomial dependence.}
We claim $L_s(a)$ of Section~10\,\cite{P02} is a polynomial
in $s$ with integer coefficients for every fixed $a\ge0$.
Group the nonzero parts of a tuple by size. If $d_i$ of them
are equal to $i$ for $i\ge1$, set $r=\sum_i d_i$,
$\sum_i i d_i=a$ and $M=a!/\prod_i(i!)^{d_i}$. The contribution
is
\[
        s(s-1)\cdots(s-r+1)\,
                 \frac{M^2}{\prod_i d_i!}.
\]
Indeed the positive sizes can be assigned to the $s$ slots in
the falling factorial number of ways divided by the permutations
of equal sizes. Moreover $M/\prod_i d_i!$ counts partitions of
an $a$-element set into blocks of these sizes, so the displayed
polynomial is integral. This includes the empty product when $a=0$.
The formulas for $P_N$ therefore give integral polynomials in
$n,t^{-1}$ for both families. Replacing $t^{-1}$ by $x-\alpha_n$,
where $\alpha_n=0$ or $n-3$, preserves this integrality.

\emph{Step 2. Measuring a change of the lift.}
For clarity write $A_{i,n},B_{i,n},L_{i,n}=B_{i,n}/A_{i,n}$
for the height-$i$ functions of Section~11\,\cite{P02}.
At a common argument $x$, the polynomials for the two dimensions
agree coefficientwise modulo $p^{2h}$. The formulas for $H_1,H_2$
lose at most one digit, hence their reductions agree, also after
substituting $x_n=t^{-1}+\alpha_n$ and $x_{n'}=t^{-1}+\alpha_{n'}$.
Write $y_n=s_n(t)^{-1}+\alpha_n$ and similarly for $n'$.
All $x$- and $y$-arguments here have transcendental reductions in
the generic residue field, so the monic denominators are units.
For every $1\le j\le h$ we obtain
\begin{align*}
 L_{j-1,n}(y_n)
   &\equiv L_{j,n}(x_n)
    \equiv L_{j,n'}(x_{n'})
    \equiv L_{j-1,n'}(y_{n'})
    \equiv L_{j-1,n}(y_{n'})\pmod{p^{2j}}.
\end{align*}
The outer height comparisons are~(11.2)\,\cite{P02}.
Initially $y_n-y_{n'}$ is divisible by $p$.
If it is divisible by $p^j$, the terms of order two and above
in the rational Taylor expansion at $y_{n'}$ vanish modulo
$p^{2j}$. Therefore
\[
        (y_n-y_{n'})L'_{j-1,n}(y_{n'})
                     \equiv0\pmod{p^{2j}} .
\]
The derivative has valuation exactly $j-1$ by the Wronskian
calculation of Proposition~11.1\,\cite{P02}. Thus $y_n-y_{n'}$
is divisible by $p^{j+1}$. Iteration gives the result at $h+1$.
Subtracting $\alpha_n,\alpha_{n'}$ and taking reciprocals
preserves the congruence since $2h\ge h+1$.
Both lifts belong to the same completed ordinary ring.
Its reduction injects into $\Fp(t)$, so saturation proves
\eqref{eq:wildinterpolation} in that ring.

\emph{Step 3. Periodic points and limits.}
At the periodic point of the first lift, the second map
$\varphi^{-1}s_{n'}$ displaces it by a multiple of $p^{h+1}$.
Every further iterate gains a digit on the preceding difference,
so the limiting periodic point has the claimed precision.
Ordinary integer dimensions $n\ge2$ are dense in every dimension
class modulo $p^2$, and the estimate just proved is uniform there.
Completeness gives a unique continuous extension, in the completed
ordinary ring for the lifts and the unramified integers for each
periodic point. The fixed point identity with $\varphi$ passes to
the limit. This asserts interpolation of the arithmetic data,
without requiring geometric varieties in nonintegral dimensions.
\end{proof}

\begin{corollary}[Thirty-five infinite progressions]\label{cor:wildprogressions}
In the hyperoctahedral family take $n_0\in\{4,6,8,10\}$ and
$p\in\{5,7,11,13,17,19\}$ with $p>n_0$.
For the $A_n$ family take the same lists with $p>n_0+1$.
For every integer dimension $n\ge2$ with
\[
                        n\equiv n_0\pmod{p^4}
\]
the full geometric continuation domain is exactly $H_1H_2\ne0$.
\end{corollary}
\begin{proof}
The number of hyperoctahedral choices is $6+5+4+4=19$.
For $A_n$ it is $5+4+4+3=16$.
The ordinary domain is unchanged by
Proposition~\ref{prop:wildinterpolation}, which also gives
$s_n\equiv s_{n_0}\bmod p^3$ generically. If a nonordinary
disc admitted $s_n$, its reduction modulo $p^3$ would give a
regular local representative for $s_{n_0}$ at that precision.
By the proof of Corollary~\ref{cor:geometric46}, every such
disc fails at the first or second correction, so there is no
such representative. Conversely the ordinary domain admits
continuation by Proposition~12.1\,\cite{P02}. This proves both
directions over every finite residue extension.
\end{proof}

These results give an algorithm at every ordinary residue in all
four families and at every odd prime. The arguments do not establish
a uniform bound on the first pole at nonordinary residues in every
dimension of the three families other than the hypercube.

\subsection{The last two dimension-two cases}

\begin{corollary}\label{cor:alltwo3}
For the simplicial and $A_2$ pencils in dimension two at $p=3$,
every finite geometric residue disc admits continuation. In the
$A_2$ family the extra disc beyond the common ordinary locus has
periodic point $1$ and $v_3(s(b)-1)=3v_3(b-1)$ on that disc.
In particular the criterion $H_1\ne0$ of
Proposition~\ref{prop:alltwo} holds for all four families at
every odd prime.
\end{corollary}
\begin{proof}
The simplex is the case $m=p=3$ of
Corollary~\ref{cor:wildsimplex}. For $A_2$ use $x=t^{-1}-1$.
The vertex formulas give
\[
   A=(x+1)^2,\qquad B=x^5+20x^4+46x^3+36x^2+9x .
\]
Thus $H_1=t^2\bar A=1$. Since
$B\equiv x^3(x+1)^2\bmod 9$, the Wronskian divided by three
reduces to $x^2(x+1)^4$. Hence $H_2=(1-t)^2$.
It remains to continue at $t=1$.

The formal identities~\eqref{eq:twoelliptic} and
\eqref{eq:j0pull} were obtained in characteristic zero.
Proposition~12.1\,\cite{P02} identifies the same normalized
coordinate and its lift at three. We must simplify the pullback
before reduction. Substituting
$Z=27t^2(1-t)/(1-3t)^3$ into $\phi$ gives
\[
 \Phi(t)=
 \frac{t^2(1-t)(1-9t)^3}
 {(1-3t)^3\big((1-3t)^3+216t^2(1-t)\big)^3}
         \equiv t^2(1-t)\pmod3 .
\]
This is regular at both $0$ and $1$, has nonconstant reduction
and has a simple zero at one with the remaining factor a unit
on the disc. The identity $\Phi(s)=J(\Phi(t))$ follows from
\eqref{eq:j0pull}, since $q(s)=q(t)^3$. Now
Lemma~\ref{lem:tamecusp} with $e=1$ gives the asserted
continuation and valuation. The ordinary discs have already
been treated in Proposition~12.1\,\cite{P02}.
\end{proof}

\section{The intermediate simplicial range}

We now give a criterion in the remaining strip $p<m<2p$,
where $m=n+1$ for the simplicial family. In this strip the
second determinant can have roots even though the first is
constant. Two small residues decide the second correction.

\begin{proposition}\label{prop:middlesimplex}
Let $p\ge5$, $m=p+r$, $1\le r<p$, and $T=t^m$. Then
\[
        H_1=1,\qquad H_2=1-r\,r!\,T\quad\text{in }\Fp[t].
\]
At a zero of $H_2$, the lift has a local integral rational
representative modulo $p^3$ if and only if both
\begin{equation}\label{eq:midexception}
       H_r^{\rm har}\equiv1,\qquad
       \binom{2r}{r}\equiv2^r\pmod p .
\end{equation}
Consequently, if at least one equality fails, the exact domain
of integral rational continuation is $H_2\ne0$. In particular
this is true whenever $(3p+1)/2\le m<2p$.
The latter assertion also holds for $p=3$.
\end{proposition}

\begin{proof}
Use $x=t^{-1}$ and put
\[
 c=\frac{(-1)^{m-1}(2p-2)!}{p(2p-1-m)!},\quad
 d=\frac{m!}{p},\quad D=\frac{(2m)!}{2^m p^2},\quad
 S=\sum_{\substack{2\le i\le m\\ i\ne p}}\frac1i .
\]
Here $S\equiv H_r^{\rm har}-1\bmod p$ by pairing the nonzero
residues. The vertex polynomials at the first height are
$A=x^{p-1}$, $B=x^{2p-1}+pc x^{2p-1-m}$, so
$L_1(x)=x^p(1+pcT)$. The factorial product of
Section~\ref{sec:simplexlarge}, now at height one, gives
\[
 pc=m!\prod_{\nu=2}^{m}(1-2p/\nu),\qquad
 c\equiv-d+2pdS\pmod{p^2},\qquad d\equiv-r!\pmod p .
\]
Indeed the exceptional factor at $\nu=p$ is $-1$, and
$(p-1)!\equiv-1\bmod p$. The Wronskian formula gives
$H_2=1-rcT$ after reduction, as claimed.

Write the height-two polynomials with their powers of $x$
removed as
\[
 U_a=\sum_{mk<ap^2}u_a(k)T^k,\qquad
 u_a(k)=\frac{(mk)!}{(k!)^m}
               \prod_{\nu=k+1}^{mk}(1-ap^2/\nu),
              \qquad a=1,2 .
\]
Use zero for a coefficient outside the summation range. Thus
$L_2(x)=x^{p^2}U_2/U_1$. The composition with the first
approximation gives
\[
 F_*=\frac{L_1(L_1(x))}{x^{p^2}}
       =(1+pcT)^p+pcT^p(1+pcT)^{-r}.
\]
Every factor $1+pcT$ is a unit modulo $p$. Since
$U_1\equiv1\bmod p$, the numerator
$U_2-U_1F_*$ is generically divisible by $p^3$ by
Proposition~11.1\,\cite{P02} with $z_2=L_1(x)$. Denote its
quotient reduced modulo $p$ by $N(T)$. The denominator in
(11.1)\,\cite{P02} for $j=2$ is the reduction of
$L'_1(L_1(x))/p$, equal to $x^{p(p-1)}(1-rcT)^p$.
Consequently at a root of $H_2$ the second correction is regular
exactly when $N(T)$ vanishes modulo $(1-rcT)^p$. Here $T$ is
a local coordinate at each relevant point since $p\nmid m$
and $t\ne0$.

\emph{Terms below degree $p$.}
For $k<p$ in range, the factorial ratio has valuation at least
$k$ since $m>p$. For $k\ge3$ with $mk<p^2$ the two products
are congruent modulo $p$, so $u_2(k)-u_1(k)$ is divisible by
$p^4$. If $p^2\le mk<2p^2$ the factorial ratio already has
valuation at least $p+1$, and the products are integral.
For $k=1,2$, expanding the factors at multiples of $p$
separately gives
\begin{align*}
 u_a(1)&\equiv pd(1-ap)(1-ap^2 S) \pmod{p^4},\\
 u_a(2)&\equiv p^2D(1-3ap/2) \pmod{p^4}.
\end{align*}
Indeed $2m<p^2$. The multiples of $p$ through $2m$ are
$p,2p$ and possibly $3p$. In the last case $p\mid D$, so
the omitted linear term from $3p$ costs at least four digits.

\emph{Terms starting in degree $p$.}
The coefficient at $p$ occurs only in $U_2$, and
$u_2(p)\equiv pc\bmod p^4$. To see this, the multiples of $p$
in its product give exactly the product for $pc$ above.
The ratio of factorial factors is
\[
  \frac{(mp)!}{(p!)^m m!}
    =\prod_{j=0}^{m-1}\prod_{a=1}^{p-1}(1+jp/a)
                     \equiv1\pmod{p^3}.
\]
In fact $\sum_{a=1}^{p-1}a^{-2}\equiv0\bmod p$ for $p\ge5$
by the power sum in the multiplicative group. Replacing $a$
by $p-a$ gives $2\sum a^{-1}\equiv-p\sum a^{-2}\bmod p^2$.
These estimates kill the linear and quadratic terms in each
inner product at the stated precision. The factors with
$p\nmid\nu$ in the product for $u_2(p)$ contribute one modulo
$p^3$, since the sum of the reciprocals over each complete
block is zero modulo $p$.

For $j=1,2$ in range, direct cancellation gives
\[
 \frac{u_2(p+j)}{u_2(p)}=
 \frac{(mj)!}{(j!)^m}
 \frac{\prod_{\nu=1}^{mj}(1+(r-p)p/\nu)}
      {\prod_{i=1}^j(1+p/i)^m
       \prod_{i=1}^j(1-2p^2/(p+i))}.
\]
Indeed the added numerator factors are $mp+\nu-2p^2$,
while the lower limit of the original product removes the
factors at $p+1,\ldots,p+j$. Hence
\begin{align*}
 u_2(p+1)&\equiv p^2 cd(1+r-p)(1+prS)\pmod{p^4},\\
 u_2(p+2)&\equiv p^3 cD(1+r)(1+r/2)\pmod{p^4}.
\end{align*}
For the first line, the factor at $p$ is $1+r-p$ and
the unit indices contribute $1+pr(S+1)$ modulo $p^2$.
Division by $(1+p)^m$ subtracts $pr$. For the second line
only the factors at $p,2p$ matter modulo $p$ when $D$ is a
unit. If $p\mid D$, the coefficient vanishes modulo $p^4$,
including the case of an absent term. Indeed when $2r<p$
one has $m(p+2)\le(3p-1)(p+2)/2<2p^2$.
For $j\ge3$ in range $p+j<2p$ and the factorial ratio has
valuation at least $j+1$, since
$\lfloor m(p+j)/p\rfloor\ge m+j$ and
$\lfloor m(p+j)/p^2\rfloor\ge1$. This accounts for all terms.

\emph{The remainder at the pole.}
The binomial expansion gives, modulo $p^4$,
\begin{align*}
 F_* &\equiv 1+p^2cT-p^3c^2T^2/2\\
 &\quad+pcT^p-p^2rc^2T^{p+1}
               +p^3r(r+1)c^3T^{p+2}/2 .
\end{align*}
Multiplying by $U_1$ and subtracting from $U_2$, the coefficient
at $p$ cancels and the others, after division by $p^3$, are
\begin{align*}
 [T]N&=\overline{-(d+c)/p-dS}=3\bar c\bar S,\\
 [T^2]N&=\overline{-3D/2-dc+c^2/2}
                       =3(\bar c^2-\bar D)/2,\\
 [T^{p+1}]N&=\overline{rc(d+c)/p+r(r+1)cdS}
                       =-r(r+3)\bar c^2\bar S,\\
 [T^{p+2}]N&=\overline{cr(r+3)D/2+rc^2d-r(r+1)c^3/2}
                       =r(r+3)\bar c(\bar D-\bar c^2)/2 .
\end{align*}
All other coefficients vanish. Modulo $(1-rcT)^p$ we have
$T^p=1/(r\bar c)$ in characteristic $p$, so the remainder is
\[
              -r\bar c\bar S T+
                       \frac r2(\bar D-\bar c^2)T^2 .
\]
Its degree is less than $p$. Finally
$\bar D=(2r)!/2^r$ in $\Fp$: if $2r\ge p$ both sides vanish,
and otherwise removing $p$ and $2p$ from $(2m)!$ gives
$2((p-1)!)^2(2r)!$ after division by $p^2$, with
$2^m\equiv2^{r+1}\bmod p$. This gives exactly
\eqref{eq:midexception}. When $2r>p$ the binomial coefficient
vanishes modulo $p$ and $2^r$ is a unit.

For $p=3$ the last interval consists of $m=5$. Here
$c=8$, $U_1=1+30T$ and $U_2=1+21T+51T^3$ modulo $81$.
Direct substitution gives
$N(T)=2T^3+T^4+2T^5$ over $\mathbb F_3$. Its value at
$T=1$, the zero of $H_2$, is nonzero.
\end{proof}

Passing~\eqref{eq:midexception} only addresses the first two
corrections. For instance $r=1$ always passes, as does $(p,r)=(11,5)$.
We now deal with all such cases by working at the cusp and separating
exponents according to their least base-$p$ digit.

\subsection{The full simplicial domain for \texorpdfstring{$m\ge p$}{m at least p}}

\begin{introtheorem}[Simplicial continuation for $m\ge p$]
\label{th:simclosed}
Let $p$ be odd and $m=n+1\ge p$ in the simplicial family.
For $m=p$ or $m\ge2p$ every finite geometric residue disc admits
integral rational continuation. In the range $m=p+r$, $1\le r<p$,
the exact domain is
\[
                   1-r\,r!\,t^m\ne0\quad\bmod p,
\]
with one exception. At $(p,m)=(3,4)$ every finite geometric residue
disc is admitted.

For $p\ge5$ and $r=1$ the excluded discs admit a representative
modulo $p^3$ and first fail modulo $p^4$. For $r\ge4$ with
$2r<p$, they fail at the latest modulo $p^{3\lfloor(p-1)/r\rfloor+1}$.
\end{introtheorem}

\begin{proof}
The outer ranges are Corollary~\ref{cor:wildsimplex}.
For $p\ge5$ the second correction in
Proposition~\ref{prop:middlesimplex} excludes $2r>p$.
For $r=2,3$ and $2r<p$ the harmonic test fails since
$H_r^{\rm har}-1$ equals $1/2,5/6$, respectively.
The case $(p,m)=(3,5)$ was also treated there.
We first suppose $p\ge5$ and $2r<p$.

\emph{Step 1. From continuation to polynomial digits.}
Put $T=t^m$, $V=T^p$, and use $\theta$ for the operator multiplying
each monomial by its exponent in the indicated variable. Write
\[
 b_k=\frac{(mk)!}{(k!)^m},\quad h_k=H_{mk}^{\rm har}-H_k^{\rm har},
 \qquad F(T)=\sum_{k\ge0} b_kT^k,\quad
 G(T)=\sum_{k\ge0} b_k h_kT^k,\quad g=G/F,
\]
with $H_0^{\rm har}=0$. Indeed the coefficient along $Q$ times a
vertex, after removing $t^Q$, has coefficients
$(mk+Q)!/((k+Q)!(k!)^{m-1})$. Differentiating the product
$\prod_{\nu=k+1}^{mk}(Q+\nu)$ gives $h_k$ at $Q=0$ after
division by its value. Hence $q(t)=t\exp(g(T))$.
The reciprocal lift and its logarithm are denoted by
\[
      Z(T)=t^p/s(t),\qquad y(T)=\log Z(T).
\]
They have expansions in $1+pT\Zp[[T]]$ and $pT\Zp[[T]]$,
respectively. In fact $q(s)=q(t)^p$ gives the identity
\begin{equation}\label{eq:simplog}
        y+p g(T)-g(V\exp(-my))=0,
\end{equation}
determining the coefficients successively, since the argument of
the last series starts in degree $p$. This also shows that only
powers of $T$ occur in the expansion in $t$.

If a zero of $1-r\,r!\,T$ admitted continuation even just modulo
$p^{h+1}$, the coefficients of $y$ at that precision would be
those of a polynomial in $T$. Here is the detail. The ordinary
theorem puts $s$ at every precision in the localization obtained by
inverting a lift of $1-r\,r!\,T$. We may use this denominator alone
because the first determinant reduces to one. The numerator after
clearing it is divisible by $t^p$ by the cusp expansion. Inverting
$s/t^p\equiv1\bmod p$ and taking the logarithm uses finite sums at
any fixed precision. These give an element with the same allowed
denominator, depending only on $T$ by the series identity.
The logarithm also preserves the claimed precision locally, since
the logarithm of a quotient in $1+p^{h+1}R$ lies in $p^{h+1}R$
in a complete local ring $R$ of this kind.
Reduce first modulo $p$. A pole in $T$ would pull back to a pole
at every preimage, including the prescribed one. The only possible
finite pole is therefore absent and the reduction is a polynomial.
Subtract an integral polynomial lift and divide by $p$.
Both the ordinary and the local representatives permit this
operation, as their reductions inject into the generic rational
function field. Induction proves polynomiality modulo $p^{h+1}$.
This argument requires just one preimage, over any finite residue
extension.

\emph{Step 2. Derivatives and residue classes of exponents.}
Let
\[
                  W(U)=1+m\theta g(U).
\]
Here $W$ denotes the logarithmic derivative of the coordinate
without a factor $F^2$. It is integral by the $p$-integrality of
$q(t)/t$ in Proposition~12.1\,\cite{P02}. Since $p\nmid m$,
$\theta g$ is integral as well. Put $d=m!/p$ and retain $c$
from Proposition~\ref{prop:middlesimplex}. Then
\[
 Z=1+pcT\bmod p^2,\qquad \bar c=-\bar d=r!\bmod p.
\]
Differentiating~\eqref{eq:simplog} gives
\[
 W(T)=\left(1-\frac m p\theta y\right)W(V\exp(-my)),
 \qquad
 \overline W(U)=(1+r\bar d U)\overline W(U^p).
\]
In particular, for $k\ge2$,
\begin{equation}\label{eq:simpder}
  \overline{\theta^k g(U)}=\bar d U\,\overline W(U^p),
  \qquad r\overline{\theta g(U)}=\overline W(U)-1 .
\end{equation}

For a series $A$ define its components by
$A(T)=\sum_{i=0}^{p-1}T^i A_i(V)$. Introduce $g^\circ=G_0/F_0$,
which need not coincide with the component $g_0$.
The factorial ratio satisfies $v_p(b_k)\ge s_p(k)$ by the
digit-sum inequality used in Section~\ref{sec:simplexlarge},
now applied to $mk$ with $v_p(m!)=1$. In particular $F_0\equiv1$
and $F_i\in p^i\Zp[[V]]$. For $1\le i<p$, integrality of
$\theta g$ shows $g_i$ is integral, and
\[
 g^\circ-g_0=\frac{V}{F_0}\sum_{i=1}^{p-1}F_i g_{p-i}
                         \in p\Zp[[V]].
\]
We have $p\theta_V g_0=(\theta_T g)_0$. Taking the component of
index zero in the reduction of $W(T)$ gives
\begin{equation}\label{eq:simpg0}
          p\theta_V g^\circ\in\Zp[[V]],\qquad
          p\theta_V g^\circ\equiv\theta_V g(V)\pmod p.
\end{equation}

\emph{Step 3. The operator for a single digit.}
For $1\le i<p$ form the rational function
\[
 R_i(X)=
 \frac{\prod_{\nu=1}^{mi}(mpX+\nu)}
      {\prod_{\nu=1}^i(pX+\nu)^m}=p^i B_i(X).
\]
There are at least $i$ multiples of $p$ in the numerator.
After division $B_i$ is a power series with integral coefficients
tending to zero $p$-adically, since the denominator has unit
constant term and every other term is divisible by $p$.
With $q_*=\lfloor(p-1)/r\rfloor$, define
\[
 D_i=\begin{cases}
 (-1)^i(ri)!/(i!)^r &0\le i\le q_*,\\
 0&q_*<i<p.
 \end{cases}
\]
Then
\begin{equation}\label{eq:simpbi}
           \overline{B_i}(X)=D_i\binom{rX+i}i\quad\bmod p.
\end{equation}
Indeed for $ri<p$ the multiples of $p$ contribute
$\prod_{j=1}^i(mX+j)$ after division, the unit factors give
$(-1)^i(ri)!$ by Wilson's theorem, and $(i!)^m\equiv(i!)^{r+1}$.
For $ri\ge p$ there is another multiple of $p$.

Logarithmic differentiation gives
$R_i'(\ell)=mp R_i(\ell)(h_{p\ell+i}-h_{p\ell})$.
Using also $b_{p\ell+i}=R_i(\ell)b_{p\ell}$, we obtain
\[
 F_i=p^i B_i(\theta)F_0,\qquad
 G_i=p^i B_i(\theta)G_0+\frac{p^{i-1}}m B_i'(\theta)F_0,
\]
where $\theta=\theta_V$. Thus the following series is integral:
\begin{align}
 K_i&=p^{1-i}(G_i-g^\circ F_i) \notag\\
    &= p\big(B_i(\theta)(g^\circ F_0)
                         -g^\circ B_i(\theta)F_0\big)
                          +\frac1m B_i'(\theta)F_0.
 \label{eq:simpki}
\end{align}
For a monomial $\theta^a$ the difference in parentheses is
$\sum_{k=1}^a\binom ak(\theta^kg^\circ)\theta^{a-k}F_0$.
The factor $p$ clears every derivative by~\eqref{eq:simpg0}.
This proves the assertion also for the infinite operator, since
the coefficients tend to zero and the displayed products become
integral uniformly after multiplication by $p$.

Write $H_i=H_i^{\rm har}$ in the following formulas for coefficients,
without using $H_i$ here for a determinant. Modulo $p$, all terms
involving a positive derivative of $F_0$ vanish. The polynomial
$\binom{rX+i}i$ has constant term one, linear term $rH_i X$
and value $\binom{r+i}i$ at one. By~\eqref{eq:simpder}
and~\eqref{eq:simpg0} we find
\begin{align*}
 \bar K_i
 &=D_i\left(H_i+rH_i\overline{\theta g(V)}
       +\left(\binom{r+i}i-1-rH_i\right)
                              \bar d V\overline W(V^p)\right)\\
 &=D_i\overline W(V^p)
                \left(H_i+\bar d V\left(\binom{r+i}i-1\right)\right).
\end{align*}

The identity
\[
           p(g(T)-g^\circ(V))=\frac{\sum_{i=1}^{p-1}p^iT^i K_i(V)}
                                     {F(T)}
\]
now shows $g_i\in p^{i-1}\Zp[[V]]$ for $1\le i<p$. To check
division, expand the inverse of $F$ around the unit $F_0$. A product
of components of indices $i_1,\ldots,i_b$ carries at least
$i_1+\cdots+i_b$ powers of $p$. In component $i$ this sum is
$i$ or at least $i+p$. Hence only products with sum $i$ survive
after division by $p^i$ and reduction. In particular
$g^\circ-g_0\in p^{p-1}\Zp[[V]]$ by Step 2. Put in $\Fp[X]$
\[
 P=\sum_{i=0}^{q_*}D_iX^i,\quad
 A=\sum_{i=0}^{q_*}D_i H_iX^i,\quad
 B=\sum_{i=0}^{q_*}D_i\binom{r+i}i X^i .
\]
Here $H_0=0$. Recording the surviving products by their index gives
\begin{equation}\label{eq:simpseries}
 \sum_{i=1}^{p-1}\overline{p^{1-i}g_i(V)}X^i
   \equiv\overline W(V^p)
      \left(\frac A P+\bar d V\left(\frac B P-1\right)\right)
                                                  \pmod {X^p}.
\end{equation}
Indeed $F_i/p^i$ reduces to $D_i$ by~\eqref{eq:simpbi}
and $F_0\equiv1$.

\emph{Step 4. Polynomiality forces a rational differential identity.}
Suppose $r\ge4$. Use $h=3q_*$, so $h\le p-2$ since $p>2r$.
Assume continuation modulo $p^{h+1}$ at one excluded residue.
We show for every $1\le i\le h$ that $y_i\in p^i\Zp[[V]]$
and $\overline{p^{-i}y_i}$ is constant. Taylor expansion of
\eqref{eq:simplog} takes the form
\[
 W(V)y+p g(T)-g(V)
    -\sum_{k=2}^h\frac{(-m)^k}{k!}\theta^k g(V)y^k
                         \equiv0\pmod {p^{h+1}}.
\]
For $k\ge p$, the estimate $k-v_p(k!)\ge p-1$ follows from
Legendre's formula. The other discarded terms have $k>h$ and
$k!$ a unit. Here the constant-in-$y$ difference is integral
by the identity itself.

Induct on precision $j=1,\ldots,h$, working modulo $p^{j+1}$.
All components of index $i>j$ vanish at this precision. Indeed
for $j=1$ the claim follows from the divisibility of $p g_i$
and $y\in p\Zp[[T]]$. For larger $j$ the nonlinear terms depend
only on $y\bmod p^j$. By the preceding induction stages, in each
such product a component of positive index $i$ costs at least $i$
digits, and the component of index zero costs at least one.
Thus the sum of indices is at most $j$, and multiplication by
the unit $W(V)$ does not mix components. This proves the claim
and the asserted divisibilities.

In component $j$, after division by $p^j$, only positive indices
with sum $j$ contribute in the nonlinear terms. Define
\[
                 Y(X)=\sum_{i=1}^{h}\overline{p^{-i}y_i(V)}X^i .
\]
Collecting these equalities, dividing by the unit $\overline W(V^p)$
and using~\eqref{eq:simpder} and~\eqref{eq:simpseries} gives
\begin{align*}
 0&\equiv(1+r\bar d V)Y+\frac A P+\bar d V\left(\frac B P-1\right)
        -\bar d V\left(\exp(-rY)-1+rY\right)\\
  &=Y+\frac A P+\bar d V\left(\frac B P-\exp(-rY)\right)
                                          \pmod{X^{h+1}} .
\end{align*}
The exponential here is truncated before degree $p$. By Step 1
each coefficient of $Y$ is a polynomial in $V$. If the preceding
coefficients are constant, the equation at $X^j$ multiplies
$[X^j]Y$ by $1+r\bar d V$ and equates the product to a polynomial
of degree at most one. The multiplier has degree one. Induction
therefore gives constant coefficients as claimed. The constant
and linear terms in $V$ now give
\[
              Y\equiv-A/P,\qquad B/P\equiv\exp(r A/P)
                                                 \pmod{X^{h+1}}.
\]
Taking the logarithmic derivative in $X$ and clearing denominators,
\[
       B'P^2-BP'P-rB(A'P-AP')\equiv0\pmod{X^h}.
\]
The degree is at most $3q_*-1=h-1$, so this is a polynomial
identity. Consequently $(B/P)'/(B/P)=r(A/P)'$ as rational
functions. A derivative has zero residue at every finite point
over $\overline{\Fp}$, as is seen by differentiating a Laurent
series. The residue on the left is the order of $B/P$ reduced
modulo $p$. Its absolute order is at most $q_*<p$, so each order
is zero. Thus $B/P$ is constant and is one at zero. This
contradicts $[X](B-P)=rD_1\ne0$. This proves the stated precision
bound when $r\ge4$.

\emph{Step 5. The third correction for $r=1$.}
Here $m=p+1$, $\bar d=-1$, $\bar c=1$.
The four coefficients of $N$ in the proof of
Proposition~\ref{prop:middlesimplex} all vanish, because
$\bar S=0$ and $\bar D=\bar c^2$. The digit procedure thus gives
$Z\equiv1+pcT\bmod p^3$ at the cusp. Suppose continuation
were possible modulo $p^4$. By Step 1 we can write
\[
 y\equiv\log(1+pcT)+p^3 E(T)\pmod{p^4},\qquad
                                      E(T)\in\Zp[T].
\]
In the Taylor identity for $y$, terms of order $k\ge4$ vanish
modulo $p^4$ since $p\ge5$. In orders two and three the only
surviving powers of $T$ in $y^k$ have degrees two or three.
Taking the zeroth component gives
$p g_0(V)\equiv g(V)\bmod p^3$. Step 3 then gives
\[
                   p\theta g^\circ\equiv\theta g(V)\pmod{p^3}.
\]
In component one, the equality is
\begin{equation}\label{eq:simpthird}
        (c+p^2 E_1(V)) W(V)+g_1(V)\equiv0\pmod{p^3}.
\end{equation}

We compute $g_1$ two digits further in~\eqref{eq:simpki}.
Write $S=\sum_{2\le j\le p+1,\,j\ne p}1/j$. The pairings used
above give
\[
 S=H_{p-1}^{\rm har}+\frac1{p+1}-1\equiv-p\pmod{p^2},
 \qquad \sum_{\substack{1\le j\le p+1\\j\ne p}}j^{-2}
                                     \equiv1\pmod p .
\]
The product formula for $pc$ in Proposition~\ref{prop:middlesimplex}
therefore yields $c\equiv-d(1+2p^2)\bmod p^3$: the factor at $p$
is $-1$, the linear term is $-2pS$ and the quadratic term
vanishes modulo $p^3$. Moreover
\begin{align*}
 B_1(X)
 &=d(1+mX)
 \frac{\prod_{1\le j\le m,\,j\ne p}(1+mpX/j)}{(1+pX)^m}\\
 &\equiv d\left(1+mX-p^2(X+X^2)\right)\pmod{p^3}.
\end{align*}
Indeed the logarithm of the fraction is
$pmSX-p^2(m^2\sum_{j\ne p}j^{-2}-m)X^2/2\bmod p^3$,
which reduces to $-p^2X$ at this precision.

The division by $F$ in Step 3 gives $g_1\equiv K_1/F_0\bmod p^3$,
since any carry costs $p$ further powers of the prime.
In~\eqref{eq:simpki} the linear operator $1+m\theta$ contributes
$d(1+mp\theta g^\circ)$ after division by $F_0$. The part
multiplied by $-p^2d$ can be evaluated modulo $p$ using
$F_0\equiv1$ and~\eqref{eq:simpg0}. Thus
\[
 g_1\equiv d W(V)-p^2d\big(1+\theta g(V)+\theta^2g(V)\big)
                                                   \pmod{p^3}.
\]
Inserting this into~\eqref{eq:simpthird}, dividing by $p^2$
and using~\eqref{eq:simpder} gives
\[
   \overline E_1(V)\,\overline W(V)
     =-3\overline W(V)+V\overline W(V^p),\qquad
   \overline E_1(V)=-3+\frac{V}{1-V}.
\]
This contradicts polynomiality. In particular the obstruction
holds for every $p\ge5$, independent of any further arithmetic
test on the prime.

\emph{Step 6. The additional discs at $(p,m)=(3,4)$.}
We prove the required identity over characteristic zero first.
Put $z=256T$, $L=\lambda(w)$ and
\[
  z(L)=\frac{16L^2(1-L)}{(2-L)^4},\qquad
  \rho(L)=z(L)/256.
\]
We claim that $T=\rho(L)$ corresponds to $q(t)^4=w^2$ at
the cusp. The series $F(T)$ and $F(T)\log T+4G(T)$ solve
\[
 \left(\theta_z^3-
      z(\theta_z+1/4)(\theta_z+1/2)(\theta_z+3/4)\right)f=0 .
\]
Indeed the ratio of consecutive coefficients in $z$ is
$(k+1/4)(k+1/2)(k+3/4)/(k+1)^3$. Differentiating the recurrence
with $k$ replaced by $k+\epsilon$, and including the factor
$T^\epsilon$, gives the second solution: the initial error
has a factor $\epsilon^3$, and the logarithmic derivative of the
$k$th coefficient is $4(H_{4k}^{\rm har}-H_k^{\rm har})$.

This third-order equation is the symmetric square of
\[
 u''+P_0u'+Q_0u=0,\qquad
 P_0=\frac{1-3z/2}{z(1-z)},\quad Q_0=\frac{-3}{64z(1-z)}.
\]
To verify it, differentiate the product of two solutions three
times. The monic coefficients of the product equation are
$3P_0$, $P_0'+2P_0^2+4Q_0$, $2Q_0'+4P_0Q_0$, giving the
displayed equation by substitution. Pull back by $z(L)$ and put
$u(z(L))=(1-L/2)^{1/2}v(L)$. Write
$a=-1/(2(2-L))$ and $P_*=P_0(z(L))z'-z''/z'$.
Using $1-z(L)=(L^2+4L-4)^2/(2-L)^4$ one obtains
\[
 2a+P_*=\frac{1-2L}{L(1-L)},\qquad
 a'+a^2+aP_*+Q_0(z(L))(z')^2=\frac{-1}{4L(1-L)}.
\]
This is the Legendre equation, with solutions $\mathcal F(L)$ and
$\mathcal F(L)\log w$ from Section~7\,\cite{P02}. The products
of the corresponding solutions before division by $(1-L/2)^{1/2}$
thus give the holomorphic solution and a logarithmic solution.
Since $\rho(L)=L^2/256+O(L^3)$ and $w=L/16+O(L^2)$, the normalized
logarithmic ratio is $2\log w$. Uniqueness follows from the
recurrence for the holomorphic series, after matching the leading
logarithm and the constant. Hence
\[
          4\log q(t)=\log T+4g(T)=2\log w .
\]

Set $\mathcal S(T)=s(t)^4=T^p/Z(T)^4$. This is a generic
completed rational function of $T$: in the ordinary ring clear
the lifted denominator depending only on $T$ and use the cusp
expansion, exactly as in Step 1. We get
\[
             \mathcal S(\rho(L))=\rho(Y(L)),\qquad
                    Y(L)=\lambda(w^p),
\]
first at the cusp by $q(s)=q(t)^p$, then generically since
$\rho$ has nonconstant reduction.

At $p=3$, the Legendre denominator is $D(L)=1+L$ by
Section~7\,\cite{P02}. Every finite geometric value of $\bar\rho$
has a finite preimage $\ell\ne2$: the only pole is at $2$, and
the value at infinity is zero, which already has a preimage at
zero. Thus $D(\ell)\ne0$. The right side is integral rational on
that disc since also $2-\ell^3\ne0$. Regularity of $\mathcal S$
descends at every precision. In fact a pole of a reduced rational
function remains a pole after pullback at any preimage, with order
multiplied by the positive local degree. Subtract a regular lift
and divide by $3$ as in Step 1, proceeding successively through
the digits. This needs no unramifiedness of the rational map at
the preimage. Finally on a unit $t$-disc the fourth root with
reduction $t^3$ is uniquely Hensel liftable since $4t^9$ is a unit.
The zero disc was already ordinary. This proves the assertion
at three and completes the proof.
\end{proof}

\begin{remark}
The precision bound in Theorem~\ref{th:simclosed} is an upper
bound for the first failure. The argument for $r\ge4$ only uses
a finite truncation in the auxiliary variable $X$ and does not
require enumerating the roots of $1-r\,r!\,t^m$ in finite fields.
\end{remark}

\subsection{A Legendre test for rational pullbacks and the three-dimensional simplex}

The pullback in Step 6 gives more than the result at three. We
record a local test that also applies to a rational function whose
derivative vanishes at a supersingular parameter.

\begin{proposition}\label{prop:legeisenstein}
Let $L=\lambda(w)$, $Y(L)=\lambda(w^p)$ and
$D(L)=\sum_{i=0}^{(p-1)/2}\binom{(p-1)/2}i^2 L^i$
as in Section~7\,\cite{P02}. Suppose $\rho=P/Q$ over $\Zp$
has nonconstant reduction and that a generic completed rational
function $\mathcal S$ over $\Zp$ satisfies
\[
                    \mathcal S(\rho(L))=\rho(Y(L)).
\]
Let $\ell\in\overline{\Fp}$ with $\bar Q(\ell)\ne0$ and
$u=\bar\rho(\ell)$. If $D(\ell)\ne0$, then $\mathcal S$
admits integral rational continuation at $u$. Conversely, if
$D(\ell)=0$ and the local degree
$\ord_{L=\ell}(\bar\rho(L)-u)$ is less than $p+1$, then this
continuation is impossible. In particular the converse holds
when $\max(\deg P,\deg Q)<p+1$.
\end{proposition}
\begin{proof}
In the ordinary case, $Y$ is regular at $\ell$ by
Section~7\,\cite{P02}, and $\bar Q(\ell^p)=\bar Q(\ell)^p\ne0$.
The pullback descent at the end of the preceding proof applies.

For the converse we first establish an Eisenstein property of the
modular equation $G_p$ used in Section~7\,\cite{P02}. Write
\[
      \beta=\overline{(Y-L^p)/p},\qquad
      \Gamma(L)=G_p(L,L^p)/p.
\]
From $G_p(L,Y)\equiv(L^p-Y)(L-Y^p)\bmod p$ and Taylor expansion
in $Y$ modulo $p^2$ we obtain
\[
                  (L-L^{p^2})\beta=\bar\Gamma(L).
\]
On the other hand the logarithmic derivative in dimension two,
with $L=16t^2$ and $Y=16s^2$, gives the generic equality
\[
 \overline{\frac{LY'}{pY}}=
 \frac{L}{L^p}(L^{p-1}+\beta')
              =\frac{(1-L)^{p-1}}{D(L)^2}.
\]
Since neither $0$ nor $1$ is a zero of $D$, a root $\ell$ of
$D$ forces a pole of $\beta'$, hence a pole of $\beta$.
All zeros of $L-L^{p^2}$ are simple. It follows that
$\ell^{p^2}=\ell$ and $\bar\Gamma(\ell)\ne0$.

Take a finite unramified extension containing a lift $L_0$ of
$\ell$ and any residue coefficients needed for the assumed local
representative. The polynomial
\[
                         G_p(L_0,L_0^p+X)
\]
is monic of degree $p+1$, has reduction $X^{p+1}$ and has
constant coefficient $p\Gamma(L_0)$ of valuation one.
It is Eisenstein. Every root of $G_p(L_0,Y)$ therefore has
degree $p+1$ over this unramified field.

Finally take the resultant in $Y$ of $G_p(L,Y)$ and
$P(Y)-ZQ(Y)$. At $Z=\mathcal S(\rho(L))$ it is zero generically
by the assumed identity. A local representative at $u$ pulls
back at $\ell$, so injectivity gives the same equality locally.
Evaluation at $L_0$ would produce a common root of $G_p(L_0,Y)$
and $P(Y)-\mathcal S(\rho(L_0))Q(Y)$, whose coefficients belong to
the unramified field. Hence $G_p(L_0,Y)$ would divide that
second polynomial. Monic division preserves integral coefficients,
so reduction gives
\[
            (Y-\ell^p)^{p+1}\mid\bar P(Y)-u^p\bar Q(Y).
\]
Here $\overline{\mathcal S}(u)=u^p$ since the generic identity
reduces to $\overline{\mathcal S}(\bar\rho(L))=\bar\rho(L)^p$
and $\bar\rho$ is nonconstant. The multiplicity on the right
equals the local degree at $\ell$ by residue Frobenius, giving
the contradiction.
\end{proof}

\begin{corollary}\label{cor:simpfour}
For the simplicial pencil in dimension three, at every odd prime,
the exact continuation domain is $H_1\ne0$.
\end{corollary}
\begin{proof}
The proof in Step 6 identifies the holomorphic solution as
$F(\rho(L))=(1-L/2)\mathcal F(L)^2$. Consequently the reduction
of the first determinant, expressed in $T=t^4$, satisfies
\[
             H_1(\rho(L))=(1-L/2)^{1-p}D(L)^2.
\]
Indeed the constant term identities are $H_1=F^{1-p}$ and
$D=\mathcal F^{1-p}$ at the cusp, hence generically after
reduction. The descent of $\mathcal S=s^4$ to the generic
completion in $T$ works for all odd primes: both determinants
can be lifted as polynomials in $T$ by the vertex formulas
(each vertex polynomial has exponents in a single class modulo
four, and its normalized Wronskian uses powers of $t^4$).
Clearing such denominators shows the asserted dependence on $T$.
Every finite nonzero value of $\bar\rho$ has a finite preimage
away from $2$, since the map has degree four and sends infinity
to zero. For $p\ge5$ the preceding proposition applies in both
directions, giving exactly the indicated condition for
$\mathcal S$. Regularity of $s$ implies that of $\mathcal S$
by descent along $T=t^4$, while the converse is Hensel lifting
on unit discs. At three the result is Step 6, and at zero
the lift is already defined.
\end{proof}

\section{A uniform obstruction for the simplex below the prime}
\label{sec:r9tame}

Take $5\le m=n+1<p$, so that $p\ge7$. We use $T=t^m$,
$V=T^p$, $b_k,h_k,F,G,g$ and $W=1+m\theta g$ from the proof of
Theorem~\ref{th:simclosed}, with $\theta$ acting in the indicated
argument. At a unit residue put $T_*=\xi^m$.
Define
\[
 R_i(Y)=\frac{\prod_{a=1}^{mi}(mY+a)}
                  {\prod_{a=1}^{i}(Y+a)^m},
 \qquad
 \sum_{i=0}^{p-1}T^iR_i(Y)
  = A_*+B_*Y+C_*Y^2+D_*Y^3+O(Y^4).
\]
These four starred polynomials are over $\Zp$. Write $A,B,C,D$
for their reductions. Set
\[
 N=AC-B^2/2,\qquad \Delta=A^2+A\theta B-B\theta A .
\]
The occurrence of a multiple of $p$ among the numerator factors
accounts for a whole power of $Y$ after reduction. In particular,
\begin{equation}\label{eq:r9degrees}
 \deg A=\lfloor p/m\rfloor,\quad
 \deg B=\lfloor 2p/m\rfloor,\quad
 \deg C=\lfloor 3p/m\rfloor,\quad
 \deg D=\lfloor 4p/m\rfloor.
\end{equation}
Indeed at the last index for the coefficient of $Y^j$ exactly $j$
factors reduce to $mY$ and all the remaining constant factors are
units. Here $1\le j+1\le4$, $m<p$, and $m$ divides none of
$p,2p,3p,4p$.

\begin{introtheorem}[Simplicial continuation below the prime]\label{th:r9tame}
We have $H_1(t)=A(T)$ and $H_2(t)=\Delta(T)$.
If $N\ne0$ as a polynomial, the exact finite geometric domain is
$H_1H_2\ne0$, and each excluded disc fails by precision $p^3$.
The same domain holds when $m=p-1$, with failure by $p^4$.
In particular the domain formula holds whenever
\[
       \min(m,p-m)\le30000
   \qquad\text{or}\qquad
       \frac13 < \frac{p\bmod m}{m} < \frac23 .
\]
The first range uses the finite integer certificate below. There
is no upper bound on $p$ in either assertion.
\end{introtheorem}

\begin{proof}
\emph{Step 1. A simultaneous expansion of the two periods.}
We include the effect of all the complete blocks of $p$ consecutive
integers. Define a restricted series $S(X)$ by the discrete sum
\[
 S(X)=\sum_{k=0}^{X-1}\log U(k),\qquad
 U(k)=\prod_{a=1}^{p-1}(1+pk/a).
\]
The summation is first performed on each monomial as in
Lemma~3.1\,\cite{P02}, with value zero at zero. For $j\ge1$ the
coefficient of $k^j$ before summation is
$(-1)^{j+1}p^j\sum_{a=1}^{p-1}a^{-j}/j$.
The sum of inverse squares and that of inverse cubes vanish
modulo $p$ by summation in $\Fp^\times$. Pairing $a$ with $p-a$
then gives $\sum a^{-1}\equiv0\bmod p^2$ because
$2\sum a^{-1}\equiv-p\sum a^{-2}\bmod p^2$.
Thus degrees one and two have valuation at least three and
degree three has valuation at least four. In degrees $j\ge4$
the post-summation valuation is at least
\[
 j-v_p(j)-\lfloor\log_p(j+1)\rfloor\ge4.
\]
For $4\le j\le6$ the inequality is immediate. For $j\ge7$ use
$2\log_7(j+1)\le j-4$. The bound tends to infinity, giving
coefficientwise convergence in the restricted series ring.
Consequently $S\in p^3\Zp\langle X\rangle$ and $S$ has degree
at most three modulo $p^4$.

Put $J(X)=\exp(S(mX)-mS(X))$. Removing the multiples of $p$
in the factorials and cancelling the common factors $(p-1)!$
gives $J(k)=b_{pk}/b_k$ for every $k\ge0$. Differentiating
$S(X+1)-S(X)=\log U(X)$ and summing from $0$ to $k-1$ gives
\[
 S'(k)-S'(0)=p\sum_{\substack{1\le a\le pk\\p\nmid a}}\frac1a ,
 \qquad J'(k)/J(k)=mp(h_{pk}-h_k/p).
\]
The linear term in $S(mX)-mS(X)$ vanishes. There are constants
$\gamma_2,\gamma_3\in\Zp$ such that
\[
 J(X)\equiv1+p^3(\gamma_2X^2+\gamma_3X^3)\pmod{p^4}.
\]
In fact $\gamma_2\equiv0\bmod p$. To see this, the coefficient
of $X^2$ in $S$ is
$p\sum a^{-1}/2+p^2\sum a^{-2}/4\bmod p^4$
by the sums of $k$ and $k^2$. Pairing once more, now modulo $p^3$,
gives $2\sum a^{-1}\equiv-p\sum a^{-2}-p^2\sum a^{-3}
\equiv-p\sum a^{-2}\bmod p^3$. The cubic coefficient is
$-p^2\sum a^{-2}/6\bmod p^4$. Hence
\[
 \bar\gamma_3=-\overline{(m^3-m)\bigg(\sum a^{-2}\bigg)/(6p)}.
\]

Form $K(X)=J(X)\sum_{i=0}^{p-1}T^iR_i(pX)=\sum_{j\ge0}c_jX^j$.
The preceding calculation gives
\begin{equation}\label{eq:r9coeff}
 c_0=A_*,\quad c_1=pB_*,\quad c_2\equiv p^2 C_*,
 \quad c_3\equiv p^3(D_*+\gamma_3 A_*),\quad
 c_j\equiv0\ (j\ge4)\pmod{p^4}.
\end{equation}
At an integer $k\ge0$ the $T^i$ coefficient of $K(k)$ is
$b_{pk+i}/b_k$, and its logarithmic derivative in $X$ before
evaluation is $mp(h_{pk+i}-h_k/p)$. Multiplication by $b_kV^k$
and summation give
\[
 F(T)=K(\theta)F(V),\qquad
 mpG(T)=K(\theta)(mG(V))+K'(\theta)F(V).
\]
Here $\theta=\theta_V$ acts only on the argument following the
operator and the prime denotes differentiation in $X$.

\emph{Step 2. Elimination and the first two obstructions.}
Write $\alpha=\log(s(t)^m/t^{mp})\in p\Zp[[T]]$ and
$b=\alpha/p$. Equation~\eqref{eq:simplog} gives
\[
 mp g(T)-m g(V)=
    \alpha+m(g(Ve^\alpha)-g(V))=:E .
\]
Throughout this calculation $W$ is integral with constant
coefficient one by Proposition~12.1\,\cite{P02}.
Set $\phi_j=\theta^j F(V)/F(V)$ and define
\[
 M_j=\sum_{k=1}^j\binom jk
             \frac{\theta^{k-1}W(V)}{W(V)}\,\phi_{j-k}.
\]
The Leibniz rule after subtracting $m g(V)F(T)$ in the second
operator identity gives
\begin{equation}\label{eq:r9eliminate}
        \sum_{j\ge1} c_j M_j
      =\frac{E}{W(V)}\sum_{j\ge0} c_j\phi_j .
\end{equation}
Indeed the derivative of $K$ adds $j\phi_{j-1}$, completing
the $k=1$ term. This subtraction clears the possible unbounded
denominators of $g(V)$, so the two resulting sums have integral
summands tending to zero at the stated precisions.
In particular $M_1=1$, $M_2=2\phi_1+\theta W(V)/W(V)$.
Taylor expansion gives
\[
 E/W(V)\equiv
 \alpha+\frac{\alpha^2}2\frac{\theta W(V)}{W(V)}
       +\frac{\alpha^3}6\frac{\theta^2 W(V)}{W(V)}\pmod{p^4}.
\]
For degree $j\ge4$ use $j-v_p(j!)\ge4$.
Equivalently, replacing $K(X)$ by $e^{\alpha X}$ gives
an exact solution of~\eqref{eq:r9eliminate}, as is seen by
multiplying the series for $E/W(V)$ and
$\sum\alpha^j\phi_j/j!$. Subtract $A_*e^{\alpha X}$ and
put $d_j=c_j-A_*\alpha^j/j!$. Thus $d_0=0$ and
\[
 \sum_{j\ge1}d_j\big(M_j-(E/W(V))\phi_j\big)=0 .
\]
Reduction after division by $p$ shows $\bar b=B/A$.
Also $F(T)\equiv A(T)F(V)\bmod p$, and differentiation of the
mirror identity gives $W(T)=(1+\theta_T b)W(Ve^\alpha)$.
To check both determinant normalizations directly, the constant
coefficient of $f_t^{p-1}$ gives $H_1=A$ by truncation at degree
$p-1$ in $t$, since $b_i\equiv0\bmod p$ for $p\le mi$ and
$i<p$. In the notation of Proposition~11.1\,\cite{P02} write
$x=t^{-1}+\alpha_0$ with constant shift $\alpha_0$ and
$\sigma=s^{-1}+\alpha_0$. By (11.2)\,\cite{P02} with $j=1$,
$L_1(x)\equiv\sigma(x)\bmod p^2$. Differentiation in $x$
preserves this congruence in the generic completion. Since
$s=t^p\exp(pb/m)$ at the cusp, we have
\[
 \frac{\sigma'(x)}p=\frac{t^2s'(t)}{p s(t)^2}
 =\frac ts(1+\theta_T b).
\]
Writing $A_1$ for the vertex polynomial in that proposition,
$\bar A_1=t^{1-p}H_1$. The normalized derivative formula there gives
\[
 H_2=t^{3p-3}\bar A_1^2\overline{L_1'/p}
    =A^2(1+\theta_T(B/A))=\Delta.
\]
Furthermore $F(T)^2W(T)\equiv\Delta(T)F(V)^2W(V)\bmod p$
by the differentiated mirror identity and the first period identity.

In particular
$\bar M_2=(\theta\Delta/\Delta)(V)$, since differentiation
kills the factors in $V^p$.

Now $d_1\equiv0\bmod p^2$. Dividing the subtracted identity
by $p^2$ gives
\begin{equation}\label{eq:r9second}
 A\,\overline{(B_*-A_*b)/p}
          =-N(T)(\theta\Delta/\Delta)(T^p).
\end{equation}
These cusp identities of rational reductions hold generically
by injectivity. Suppose a nonordinary unit residue admitted
continuation modulo $p^3$. The local logarithm and division by
$p$ then give $b$ modulo $p^2$ there, by the saturation argument
of Theorem~\ref{th:simclosed}. Thus $B/A$ and the left side of
\eqref{eq:r9second} are regular. If $A(T_*)=0$, regularity of
$1+\theta(B/A)=\Delta/A^2$ implies $\Delta(T_*)=0$ as well.
Hence in all cases $\Delta(T_*)=0$. Its multiplicity lies
between one and $p-1$, since $\Delta(0)=1$ and
$\deg\Delta<3p/m$. As $T_*\ne0$, the logarithmic derivative
has a simple pole at $T_*^p$, another root of the same
multiplicity. Substitution of $T^p$ gives pole order $p$ at
$T_*$. The pullback by $t^m$ is unramified there.
Since $\deg N<4p/m<p$, regularity forces $N=0$ identically.
This proves the assertion for $N\ne0$. Moreover if
$1/3<(p\bmod m)/m<2/3$, then
$\lfloor p/m\rfloor+\lfloor3p/m\rfloor\ne2\lfloor2p/m\rfloor$.
Equation~\eqref{eq:r9degrees} rules out cancellation in $N$.

\emph{Step 3. The exceptional line $m=p-1$.}
For $1\le i\le4$, exactly $i-1$ of the numerator factors
of $R_i$ are multiples of $p$ at $Y=0$. The product of the other
constant terms, divided by $(i!)^{p-1}$, reduces to
$(-1)^{i-1}(p-i)!=-1/(i-1)!$ by Wilson's theorem.
For $i=1,2,3$ the logarithmic derivative of this unit part at
zero reduces to $1/i$, using $H_{p-i}^{\rm har}\equiv
H_{i-1}^{\rm har}$. The coefficients needed below can be
obtained directly from
\[
 \overline{R_i(Y)}
   =(-Y)^{i-1}
     \frac{(-1)^{i-1}\prod_{a=1}^{p-i}(a-Y)}
          {\prod_{a=1}^i(a+Y)^{p-1}}
       \pmod{Y^4}.
\]
Here a complete block of unit factors has product $Y^{p-1}-1$.
Pairing the missing factors $a=p-i+1,\ldots,p-1$ with their
negatives and using $(a+Y)^p\equiv a\bmod Y^4$ shows that the
unit fraction is $-(i+Y)/i!$. Consequently
\[
 A=1-T,\quad B=-TA,\quad C=T^2A/2,\quad D=-T^3 A/6,
 \quad \Delta=(1-T)^3,\quad N=0 .
\]
In this case $\bar\gamma_3=0$ because $m\equiv-1\bmod p$.
By~\eqref{eq:r9second} we have $B_*\equiv A_* b\bmod p^2$
generically. Hence $d_1,d_2\in p^3$ and $d_3\equiv0\bmod p^4$
by~\eqref{eq:r9coeff}. Dividing the subtracted identity by $p^3$
now gives
\[
 A\,\overline{(B_*-A_*b)/p^2}
   =-P(T)(\theta\Delta/\Delta)(T^p),\qquad
 P=\overline{(A_*C_*-B_*^2/2)/p}.
\]
Indeed replacing $(A_* b)^2$ by $B_*^2$ before dividing by $p$
makes no change after reduction. For $i\ge1$ the coefficient of
$Y^j$ in $R_i$ is divisible by $p^{\max(0,i-1-j)}$.
In a coefficient of degree $k$ of $A_*C_*$ each term
has valuation at least $\max(0,i-1)+\max(0,k-i-3)$ for some
$i$. For $B_*^2$ the analogous bound is
$\max(0,i-2)+\max(0,k-i-2)$. Both are at least two for
$k\ge6$. It follows that $\deg P\le5<p$. A continuation modulo $p^4$
at $T_*=1$ would imply $P=0$ by the same pole argument.

We show that two necessary conditions already contradict each
other. Write $w=((p-1)!+1)/p$ and $q_2=(2^{p-1}-1)/p$.
Since $\bar b=-T$, regularity at $1$ would give
\[
             \overline{(B_*+TA_*)/p}(1)=0 .
\]
Also $P=0$ would give $C_*+T B_*+T^2 A_*/2\equiv0\bmod p^2$,
by expanding
$A_*C_*-B_*^2/2=A_*(C_*+TB_*+T^2A_*/2)-(B_*+TA_*)^2/2$
and using that $A\ne0$ as a polynomial.

Here are the coefficients needed to check both conditions.
Denote the coefficients at $T^i$ by $A_i,B_i,C_i$ within this
calculation only. We have
$A_1=-1+pw$, $B_1=A_1m(H_{p-1}^{\rm har}-1)
\equiv-1+p(w+1)\bmod p^2$. Removing the factor $p$ gives
\[
 A_2/p=\frac{((p-1)!)^2}{(p-1)2^{p-1}}
        \prod_{a=1}^{p-2}(1+p/a)
      \equiv-1+p(2w-2+q_2)\pmod{p^2}.
\]
Write $R_2(Y)=A_2(1+mY/p)(1+uY+vY^2+\cdots)$. Then
\begin{align*}
 u&=m\left(H_{p-1}^{\rm har}
             +\sum_{a=1}^{p-2}(p+a)^{-1}-3/2\right)
        \equiv 1/2-5p/2\pmod{p^2},\\
 2v&\equiv 1/4-m^2(-1)+m(5/4)=0\pmod p .
\end{align*}
For the first line expand $(p+a)^{-1}$ as $a^{-1}-pa^{-2}$
and use $\sum_{a=1}^{p-2}a^{-2}\equiv-1\bmod p$.
The second line uses the second logarithmic derivative of the
unit part. Thus
\begin{align*}
 B_2&=(A_2/p)m+A_2u\equiv1+p(1/2-2w-q_2)\pmod{p^2},\\
 C_2&=(A_2/p)mu+A_2v\equiv1/2+p(-w-2-q_2/2)\pmod{p^2}.
\end{align*}
Finally $A_3/p^2\equiv-1\bmod p$, by the two multiples $p,2p$
and the unit product $-1/2$ computed above. Thus
$B_3\equiv(A_3/p^2)pm(1+1/2)\equiv3p/2\bmod p^2$.
All subsequent terms in $B_*$ vanish at this precision.
The two necessary conditions give respectively
\[
 0=\overline{(1+A_1+A_2+B_1+B_2+B_3)/p}=2-\bar q_2,\qquad
 0=\overline{(C_2+B_1+1/2)/p}=-1-\bar q_2/2 .
\]
This is impossible for $p\ge7$.

\emph{Step 4. A finite certificate with no prime cutoff.}
Write $h_j=\sum_{a=1}^j1/a$, $k_j=\sum_{a=1}^j1/a^2$
within this step. If $2m<p$, set
\begin{gather*}
 x=m(h_m-1),\quad y=m(h_{2m}-3/2),\quad
 e=x^2-m^2 k_m+m,\\
 f=\binom{2m}m(y^2-m^2 k_{2m}+5m/4)-2^m x^2 .
\end{gather*}
Logarithmic differentiation of $R_i$ gives linear coefficient
$b_i m(h_{mi}-h_i)$ and twice the quadratic coefficient
$b_i(m^2(h_{mi}-h_i)^2-m^2 k_{mi}+m k_i)$ for $i=1,2$.
Consequently
\[
 [T]2N=b_1 e,\qquad
 [T^2]2N=b_1^2(e+f/2^m)\quad\bmod p .
\]
Here $e>0$ over $\mathbb Q$. For $m=5$ substitute the five terms.
For $m\ge6$ use $(h_6-1)^2>2$ and
$k_m<1+\sum_{j=2}^m1/(j(j-1))<2$.

If $m=p-d$, $2\le d<p/2$, set instead
\begin{gather*}
 x=-d(h_{d-1}-1),\quad u=-d(h_{2d-1}-3/2),\quad
 e=x^2+d^2 k_{d-1}-d,\\
 f=2^d u-\binom{2d-1}{d}x^2 .
\end{gather*}
Reflection gives $h_{p-d}\equiv h_{d-1}$ and
$k_{p-d}\equiv-k_{d-1}$. In $R_2$ exactly one factor reduces
to $-dY$. By Wilson's theorem the linear coefficient reduces
to $d\,2^{d-1}/(2d-1)!$, and the logarithmic derivative of
the remaining unit part reduces to $u$. Since
$b_1^2\equiv1/((d-1)!)^2$, this gives
\[
 [T]2N=b_1 e,\qquad
 [T^2]2N=b_1^2\left(e+f\big/\binom{2d-1}{d}\right)\quad\bmod p .
\]
Here $e\ge d^2-d>0$.

In either range vanishing of $N$ forces $p$ to divide both
cleared numerators. This already gives an effective finite
exception set for each fixed $m$, and separately for each
fixed $d\ge2$. The calculation for the stated uniform range
is as follows. Put $L_j=\operatorname{lcm}(1,\ldots,j)$, $L_0=1$.
Use $(a,b)=(m,2m)$ in the first range and $(d-1,2d-1)$ in the
second. Compute
\[
              g_0=\gcd(L_a^2e,L_b^2f),
       \qquad g_{i+1}=g_i/\gcd(g_i,L_b).
\]
Stop at equality. The surviving prime factors are exactly the
common prime divisors above $b$. In the second range $b+1=2d$
is composite. Thus this removes no admissible prime.
For $5\le m\le30000$ the first range has no survivor.
For $2\le d\le30000$ the second has only the following rows.
\[
\begin{array}{rrrr}
 d&g_\infty &m=g_\infty-d &[T^3]2N\bmod g_\infty\\ \hline
 3&7&4&\text{outside the range}\\
 23&47&24&46\\
 2358&29789&27431&8624\\
 19934&108541&88607&68411
\end{array}
\]
All four surviving integers are prime by trial division.
The file \texttt{simplex.cpp} with argument $30000$ reproduces
the integer calculation. At each step $j$ it multiplies the
previous $L$ by $c=j/\gcd(j,L)$ and updates the scaled sums
$Lh,L^2k$ to $cLh+cL/j,c^2L^2 k+(cL/j)^2$.
It obtains each new central binomial coefficient by multiplying
the preceding one by $2(2j-1)/j$. The file \texttt{residual.py}
reads the resulting \texttt{simplex.txt}, checks primality and
multiplies the defining factors of $R_i$ in $\Fp[Y]/(Y^3)$ to
obtain the last column. Thus the auxiliary finite check covers
infinitely many pairs by integer divisibility. This completes
the proof.
\end{proof}

\begin{remark}
For $m=p-1$ the argument also determines the first failure.
Indeed $\bar b=-T$ permits continuation modulo $p^2$.
The identity $B_*\equiv A_*b\bmod p^2$ gives
$\overline{(b+T)/p}=\overline{(B_*+TA_*)/p}/(1-T)$.
The residue is regular at one exactly when $q_2\equiv2\bmod p$.
A regular lift of that digit reconstructs
$s=t^p\exp(pb/m)$ to precision $p^3$, since $m$ is a unit.
Thus the first failure is modulo $p^4$ in that case and modulo
$p^3$ otherwise. For example $p=7$ and $p=11$ realize the two
alternatives.
\end{remark}

\begin{conjecture}[The remaining simplicial obstruction]\label{conj:r9simp}
If $5\le m\le p-2$, then $2AC-B^2$ is nonzero in $\Fp[T]$.
In particular the full finite geometric domain in these
dimensions should be $H_1H_2\ne0$.
\end{conjecture}
The polynomial assertion is stronger than the predicted domain.
A counterexample to polynomial nonvanishing would require a study
of the later digits, as the case $m=p-1$ illustrates.

\subsection{Uniform sparsity and affine sections of the simplicial obstruction}
\label{sec:r10affine}
Throughout this subsection $5\le m\le p-2$. We call $m$ exceptional at
$p$ if $2AC=B^2$ in $\Fp[T]$. All the nonexceptional cases below have
exact domain $H_1H_2\ne0$ and failure on every excluded disc by
precision $p^3$, by Theorem~\ref{th:r9tame}.

\begin{proposition}[Local sparsity]\label{pr:r10sparse}
Let $I$ be a progression of length $L$ and positive step $s$ contained
in $[5,p-2]$. For $2\le h\le L$ its number of exceptional elements
is at most
\[
  2\left\lceil\frac Lh\right\rceil
       +(h-1)(h-2)\left(\frac{sh}2-1\right).
\]
In particular every interval of length $L$ has $O(L^{3/4})$ exceptional
elements, uniformly in its position and in the prime.
\end{proposition}
\begin{proof}
Put $a_m=\sum_{t=1}^m1/t$ and $b'_m=\sum_{t=1}^m1/t^2$ in $\Fp$.
Since $A(0)=1$ and $B(0)=C(0)=0$, twice the quadratic coefficient of
$R_1$ gives
\[
 E_m=\frac{[T]2N}{m!\,m^2}=(a_m-1)^2-b'_m+1/m.
\]
Indeed the first two logarithmic derivatives at zero are $m(a_m-1)$
and $-m^2 b'_m+m$. The ordinary second derivative adds the square of
the first logarithmic derivative before multiplication by $m!$.

For an offset $i>0$ write
\[
 u_i(X)=\sum_{t=1}^i\frac1{X+t},\qquad
 f_i(X)=2\sum_{1\le t<v\le i}\frac1{(X+t)(X+v)}
                  +\frac1{X+i}-\frac1X .
\]
Expanding $E_{m+i}-E_m$ cancels the diagonal terms of $u_i(m)^2$
against $b'_{m+i}-b'_m$, giving $2(a_m-1)u_i(m)+f_i(m)$.
Thus any three zeros at $m,m+i,m+j$ with $0<i<j$ give a root at $m$
of the polynomial
\[
 X\prod_{t=1}^i(X+t)\prod_{t=1}^j(X+t)
       \bigl(u_i(X)f_j(X)-u_j(X)f_i(X)\bigr).
\]
All poles have been cleared, including the possible double poles at
$-1,\dots,-i$. At infinity the first terms of $u_i$ and $f_i$ are
$i/X+O(X^{-2})$ and $(i(i-1)-i)/X^2+O(X^{-3})$.
Hence the polynomial has degree $i+j-2$ and leading coefficient
$ij(j-i)\ne0$ since $j<p$. This argument requires no division by
$u_i(m)$.

Partition $I$ in order into blocks of at most $h$ terms, all full
except possibly the last. A block with $k$ zeros contributes at most
$2+\binom{k}{3}$ zeros. Summing the triple counts over all blocks
counts each possible first term at most once for fixed offsets $si,sj$.
Consequently the total number of such triples is bounded by
\[
 \sum_{1\le i<j<h}\bigl(s(i+j)-2\bigr)
   =s(h-2)\sum_{i=1}^{h-1}i-2\binom{h-1}{2}.
\]
This proves the bound even for the larger set of zeros of $E_m$.
For $s=1$ take $h=\max(2,\lceil L^{1/4}\rceil)$ when $L\ge2$.
\end{proof}

We next use the opposite end of the three polynomials. Choose the
nearest integer $q$ to $p/m$ and write $p=qm+r$. There is no tie
since $m\nmid 2p$. The middle range $m/3<|r|<m/2$ was settled by
the degree comparison in Theorem~\ref{th:r9tame}, and $m\nmid3p$.
We may therefore assume
\begin{equation}\label{eq:r10strip}
 0<3|r|<m,\qquad (q,r)=1.
\end{equation}
Here $q=1$ requires $r\ge2$.

\begin{proposition}[Affine sections]\label{pr:r10affine}
For every fixed pair of integers $q\ge1$, $r\ne0$, all but effectively
finitely many primes of the form $p=qm+r$ satisfy the nonvanishing in
Conjecture~\ref{conj:r9simp}. Under \eqref{eq:r10strip} no prime cutoff
is needed in the following ranges.
\[
 \begin{array}{ll}
  1\le q\le40,\quad 2\le r\le40, &
  2\le q\le40,\quad -40\le r\le-1,\\
  2\le q\le12,\quad r=1.&
 \end{array}
\]
The finite computations in the proof concern integer divisors and are
only needed for the explicit ranges.
\end{proposition}

\begin{proof}
\emph{Leading coefficients.}
Write $(P_1,P_2,P_3)=(A,B,C)$, $l_j=\lfloor jp/m\rfloor$,
$t_j=ml_j-(j-1)p$, and $L_j=[T^{l_j}]P_j$. At this last index the
$j-1$ factors divisible by $p$ at $Y=0$ contribute $(mY)^{j-1}$
after reduction. Each complete block of the remaining factors has
constant product $-1$ by Wilson's theorem. Thus
\[
 L_j=(-m)^{j-1}\frac{t_j!}{(l_j!)^m},\qquad
 (l_j,t_j)=
 \begin{cases}
 (jq,p-jr)& r>0,\\
 (jq-1,p-m+jd)&r=-d<0.
 \end{cases}
\]
As $l_1+l_3=2l_2$, comparison of leading terms at an exception gives
\begin{equation}\label{eq:r10highest}
 \left(\frac{l_1!l_3!}{l_2!^2}\right)^m
    =2\,\frac{t_1!t_3!}{t_2!^2}\qquad\text{in }\Fp .
\end{equation}
Set
\[
 \rho(n)=\frac{n!(3n)!}{(2n)!^2}
       =\frac{\binom{3n}n}{\binom{2n}n},\qquad \lambda=\frac{27}{16}.
\]
For $r>0$ Wilson's formula $(p-a)!\equiv(-1)^a/(a-1)!$ gives
\[
 \rho(q)^m=\frac{2(2r-1)!^2}{(r-1)!(3r-1)!}
          =\frac3{2\rho(r)} .
\]
For $r=-d<0$ the factorial quotient on the left before exponentiation
is $4\rho(q)/3$. The quotient on the right before doubling becomes
\[
 \frac{(m-2d-1)!^2}{(m-d-1)!(m-3d-1)!}
 =\prod_{i=2d+1}^{3d}\frac{m-i}{m-i+d}
 \equiv\prod_{i=2d+1}^{3d}\frac{iq-d}{(i-d)q-d}
 =:\tau(q,d),
\]
using $m\equiv d/q$. Raising \eqref{eq:r10highest} to power $q$ and
using $qm=p-r$ gives a rational number whose reduced numerator must
be divisible by $p$,
\begin{equation}\label{eq:r10divider}
 D(q,r)=
 \begin{cases}
 \rho(q)^{1-r}-(3/(2\rho(r)))^q & r>0,\\
 (4\rho(q)/3)^{1+d}-(2\tau(q,d))^q & r=-d<0.
 \end{cases}
\end{equation}
All these reductions use units. In particular $3q<p$ follows from
$q<p/m+1/3$ and $m\ge5$, and $3|r|<m$.

\emph{Strict inequalities in characteristic zero.}
We show that $D(q,r)\ne0$ except for $r=1$ and $(q,r)=(2,-1)$.
The quotient of successive terms simplifies to
\[
 \frac{\rho(n+1)}{\lambda\rho(n)}
 =\frac{3(3n+1)(3n+2)}{4\lambda(2n+1)^2}
 =1-\frac1{9(2n+1)^2}.
\]
Stirling's formula gives the limit of $\rho(n)/\lambda^n$ as
$\sqrt{1\cdot3}/2$, since all exponential and power factors cancel.
Thus for $n\ge1$,
\begin{equation}\label{eq:r10bounds}
  \sqrt3/2<\rho(n)/\lambda^n\le8/9 .
\end{equation}
If $r\ge2$ and $D=0$, then $\rho(q)^{r-1}=(2\rho(r)/3)^q$.
Choose a prime in $(3q/2,3q]$ by Bertrand's postulate applied to
$\lfloor3q/2\rfloor$ for $q\ge2$, and choose $3$ for $q=1$.
Its valuation in $\rho(q)$ is $1$ or $-1$ by the factorial formula.
Hence $q\mid r-1$ and $r-1\ge q$. But then
\[
 \rho(q)^{r-1}\le\lambda^{q(r-1)}(8/9)^q
 <\lambda^{q(r-1)}(\lambda\sqrt3/3)^q
 <(2\rho(r)/3)^q ,
\]
a contradiction.

Suppose next $q\ge2$ and $r=-d$. Put
$M_q=\log(4\rho(q)/(3\lambda^q))$. Monotonicity gives
$M_q\le M_2=\log((10/3)/\lambda^2)<0.158$.
The derivative of $\log((2d+i-u)/(d+i-u))$ is increasing on
$0\le u\le d/q$, since it equals
$1/(d+i-u)-1/(2d+i-u)$. Integrating its lower bound at zero yields
\[
 \log\frac{\tau(q,d)}{\rho(d)}\ge\frac dq S_d,\qquad
 S_d=\sum_{i=1}^d\left(\frac1{d+i}-\frac1{2d+i}\right).
\]
Here $S_2=13/60$. For $d\ge3$ the right endpoint sum for the convex
function $f(x)=1/(1+x)-1/(2+x)$ on $[0,1]$ satisfies
\[
 S_d\ge\int_0^1 f(x)\,dx-\frac{f(0)-f(1)}{2d}
      =\log(4/3)-\frac1{6d}>0.23
\]
by comparison with the trapezoidal sum. By \eqref{eq:r10bounds},
\[
 \log(2\tau(q,d))-\frac{d+1}{q}\log(4\rho(q)/3)
  >\log(\sqrt3/\lambda)+\frac{dS_d-(d+1)M_q}{q}.
\]
For $d=2$ the right side exceeds
$0.026+(26/60-3\cdot0.158)/2>0$.
For $d\ge3$ the numerator of the fraction is already positive.
For $d=1$ we have $2\tau=3(1+1/(6q-3))$, so the same difference
of logarithms exceeds
\[
 \log(3/\lambda^2)+\frac{1/6-2\cdot0.158}{q}
  >0.052+\frac{1/6-2\cdot0.158}{q}>0\qquad(q\ge3).
\]
Here $\log(1+x)\ge x/(1+x)$ for $x\ge0$. All displayed decimal bounds
follow, for example, from the first four terms of
$\log x=2\sum_{k\ge0}z^{2k+1}/(2k+1)$ with $z=(x-1)/(x+1)$ and tail
at most $2z^9/(9(1-z^2))$ for $x>1$. Use
$\log(\sqrt3/\lambda)=\tfrac12\log(3/\lambda^2)$.
Substitution verifies the two indicated equality cases for $D$.

\emph{The adjacent coefficient.}
Suppose $q\ge2$. For $r>0$ we have $p-m-jr=(q-1)m-(j-1)r>0$.
For $r=-d$ we have $p-2m+jd=(q-2)m+(j-1)d\ge0$.
Hence $t_j\ge m$ and the preceding index has exactly as many
multiples of $p$ as the top index. Its normalized coefficient is
\[
 Z_j=\frac{[T^{l_j-1}]P_j}{L_j}=l_j^m\frac{(t_j-m)!}{t_j!}.
\]
The coefficient one place below the leading product is
$2L_1L_3(Z_1+Z_3)-2L_2^2Z_2$. Dividing by $L_2^2Z_1\ne0$ gives
\[
 2x-1=y,\qquad x=Z_2/Z_1,\quad y=Z_3/Z_1 .
\]
Write $Z_j/Z_1=\alpha_j c_j^m$ for $j=2,3$. The factors are
\begin{align*}
 r>0:\qquad &c_j=j,\quad
 \alpha_j=\prod_{i=r}^{jr-1}\frac{iq}{iq-r},\\
 r=-d:\qquad &c_j=\frac{jq-1}{q-1},\quad
 \alpha_j=\prod_{i=d+1}^{jd}\frac{iq-2d}{iq-d}.
\end{align*}
Indeed Wilson's formula gives
$(t_j-m)!/t_j!=(-1)^m(jr-1)!/(m+jr-1)!$ in the positive case.
Division by the expression at $j=1$ leaves factors $i/(m+i)$.
In the negative case the ratio of factorials is
$(-1)^m(m-jd-1)!/(2m-jd-1)!$, leaving factors $(2m-i)/(m-i)$.
Substituting $m\equiv-r/q$ proves both formulas. In particular the
polynomials
\begin{equation}\label{eq:r10criticalpair}
 z^q-U,\qquad (2z-1)^q-V,\qquad
 U=\alpha_2^q c_2^{1-r},\quad V=\alpha_3^q c_3^{1-r}
\end{equation}
must have a common root in $\Fp$ by Fermat's theorem.

When $r=1$, we have $\alpha_2=q/(q-1)$ and
$\alpha_3=2q^2/((q-1)(2q-1))$. Writing $w=z/\alpha_2$, a common
root would satisfy
\[
 w^q=1,\qquad
 ((2qw-(q-1))(2q-1))^q=(2q^2)^q .
\]
Over $\mathbb C$ the modulus of $(2qw-(q-1))(2q-1)$ is at least
$(q+1)(2q-1)=2q^2+q-1>2q^2$. Therefore the integer
\[
 J(q)=\operatorname{Res}_w\bigl(w^q-1,
      ((2qw-(q-1))(2q-1))^q-(2q^2)^q\bigr)
\]
is nonzero, and every exceptional prime divides it.
When $(q,r)=(2,-1)$ we have $m=(p+1)/2$ and
$(\alpha_2,\alpha_3)=(2/3,8/15)$. Euler's criterion gives
$3^m=3\varepsilon$, $5^m=5\eta$ for signs $\varepsilon,\eta$.
Then $1-2x+y=0$ implies $p\mid3-12\varepsilon+8\eta$.
These four integers are $-1,-17,23,7$, and all possible prime
divisors lie in the range already treated by Theorem~\ref{th:r9tame}.

This proves effective finiteness. For fixed $q,r$ the omitted
$m\le3|r|$ form a finite set and each remaining prime divides an
explicit nonzero integer. The case $q=1$, $r=1$ is excluded by
$m\le p-2$.

\emph{Finite certificates.}
For $q=1$ in the displayed range apply the earlier bound on $p-m$.
For $q\ge2$, $r\ne1$ remove $(2,-1)$ and all pairs with
$\gcd(q,r)>1$. For each of the resulting $1838$ pairs take
$g=|\operatorname{num}D(q,r)|$ and divide out all prime factors
$\le30000$, with multiplicities. Such primes are already covered.
For the remaining $g>1$ reduce \eqref{eq:r10criticalpair} modulo $g$.
All denominators are units since their prime factors are at most
$3q|r|\le4800$. Apply polynomial Euclidean division while the
leading coefficient $a$ of the divisor is invertible. Otherwise
restart on both $\gcd(a,g)$ and $g/\gcd(a,g)$. For a nonzero
nonunit leading coefficient both moduli decrease and every prime
factor is retained in at least one branch. A constant divisor $b$
retains precisely the prime divisors of $\gcd(b,g)$, and a zero
remainder with preceding divisor of positive degree retains the
whole current modulus as a possible obstruction. The calculation
retains no prime. The command \texttt{python rays.py 40} implements
these operations using exact fractions and modular polynomial
arithmetic.

For $r=1$ factor $|J(q)|$ over the integers and check primality
and the factorization product. For each prime factor $p$ with
$q\mid p-1$ and $m=(p-1)/q>30000$ test the two necessary conditions
\[
 (2q\,2^m-(q-1))(2q-1)\equiv2q^2\,3^m,\qquad
 \rho(q)^m\equiv1\pmod p .
\]
The second is the original leading comparison before raising it
to the power $q$. The command \texttt{python verify\_one.py} verifies the
factor list in \texttt{critical.json} and confirms that no prime
survives the checks.
\end{proof}

\begin{proposition}[Global sparsity at each prime]\label{pr:r10global}
At a fixed prime $p$ the number of exceptional $m$ in $[5,p-2]$
is $O(p^{2/3}\log(2p))$ with an absolute implied constant.
\end{proposition}
\begin{proof}
Use \eqref{eq:r10strip} and fix $q$ and the sign of $r$. On any
interval of $L$ consecutive $m$ in this class we bound the number of
exceptional pairs $m,m+i$ at each prescribed distance $i>0$.
The leading identity \eqref{eq:r10highest} is sufficient.

If $r>0$, put $n=qi$ and $u=r-n>0$. The two leading identities imply
\[
 \rho(q)^i=\frac{\rho(u+n)}{\rho(u)}
   =\frac{3^n\prod_{k=0}^{n-1}(3(u+k)+1)(3(u+k)+2)}
          {4^n\prod_{k=0}^{n-1}(2(u+k)+1)^2}.
\]
Clearing denominators gives a nonzero polynomial in $u$ of degree at
most $2n$. Indeed the denominator is a square up to a nonzero
constant. The two root sets of the numerator are translates by a
nonzero element of $\Fp$, each with $n$ distinct roots since
$0<n<r<p$. They cannot coincide, as every nonzero translation generates
the additive group and $n<p$. A root in their symmetric difference
has multiplicity one. Thus the two polynomials cannot be proportional.
As $u=p-q(m+i)$ is injective modulo $p$ on this interval, the number
of pairs is at most $2qi$.

If $r=-d<0$, set $b_j=m-jd-1$ and $s_j=(jq-1)i$ for $j=1,2,3$.
Passing to $m+i$ replaces $d$ by $d+qi$ and $b_j$ by $b_j-s_j$.
Both points belong to the same class, so $0\le b_j-s_j<b_j<p$.
Writing $[b]_s=b(b-1)\cdots(b-s+1)$, division of the two
leading identities gives
\[
 (4\rho(q)/3)^i
 =\frac{(b_2-s_2)!^2}{(b_1-s_1)!(b_3-s_3)!}
     \frac{b_1!\,b_3!}{b_2!^2}
 =\frac{[b_1]_{s_1}[b_3]_{s_3}}{[b_2]_{s_2}^2}.
\]
View $b_j=(1-jq)m+jp-1$ as affine polynomials in $m$. Each slope
is nonzero modulo $p$ since $q\ge2$ and $3q<p$. The two numerator
factors have $s_1$ and $s_3$ distinct roots respectively. Their
different cardinalities again force a simple root, whereas all
denominator roots are double. Clearing denominators therefore gives
a nonzero polynomial of degree at most $2s_2<4qi$.

Split the interval into consecutive blocks of length at most $h$
with only the last possibly shorter. Each block with $k$ exceptions
has $k\le1+\binom{k}{2}$. Summing the pair bounds thus gives at most
\[
 \left\lceil L/h\right\rceil+\sum_{i=1}^{h-1}4qi
 =\left\lceil L/h\right\rceil+2qh(h-1)
\]
exceptions. When $L\ge q$ take $h=\lceil(L/q)^{1/3}\rceil$, and
otherwise use $L$ itself as the bound on the count. Both estimates
are $O(q^{1/3}L^{2/3})$.

For fixed $q$ each sign class is an interval, since
$p/(q+1/3)<m<p/(q-1/3)$ with the two signs separated by $p/q$.
For $q\le p^{1/3}$ each such interval contains $O(p/q^2)$ integers.
Summing its bound gives $O(p^{2/3}\sum_{q\le p^{1/3}}1/q)$.
For $q>p^{1/3}$ the inequality $m<p/(q-1/3)$ leaves only
$O(p^{2/3})$ possible integers altogether. This proves the claim.
\end{proof}

\begin{corollary}[Growing sets of offsets]\label{cor:r10moving}
Under \eqref{eq:r10strip}, an exception at any prime requires
\[
 \log p\le
 \begin{cases}
  6qr\log2 & r\ge2,\\
  5qd\log(3qd) & r=-d<0,\\
  6q^2\log(2q) & r=1 .
 \end{cases}
\]
Moreover, fix $0<\delta<1/2$ and $0<\epsilon<1/3$. For a set of primes of
relative density one, nonvanishing holds simultaneously for all $m$
in \eqref{eq:r10strip} with either
\[
 r\ne1,\quad q|r|\le p^\delta
 \qquad\text{or}\qquad
 r=1,\quad q\le p^\epsilon .
\]
\end{corollary}
\begin{proof}
For a reduced rational number $a/b$ take the height
$\log\max(1,|a|,|b|)$. Products add at most the two heights and
differences cost at most the sum plus $\log2$. The binomial expression
for $\rho(n)$ bounds its height by $3n\log2$, and the $d$ factors of
$\tau$ bound its height by $d\log(3qd)$. In the positive case $r\ge2$
the height of $D$ is at most
\[
 (3q(r-1)+q(3r+2)+1)\log2\le6qr\log2 .
\]
For $r=-d$ the height of $D$ is bounded by
\begin{align*}
 &((d+1)(3q+2)+q+1)\log2+qd\log(3qd)\\
 &\qquad\le (19/2)qd\log2+qd\log(3qd)
 \le 5qd\log(3qd),
\end{align*}
since $q\ge2$, $d\ge1$, and $(19/2)\log2<4\log6$.
The special pair $(2,-1)$ was already excluded.
The coefficients of the second polynomial defining $J$ are bounded
in absolute value by $(8q^2)^q$. Expanding its $2q$ by $2q$ Sylvester
determinant bounds $\log|J(q)|$ by
$\log((2q)!)+2q^2\log(8q^2)\le6q^2\log(2q)$, since $2q\le q^2$
and $8q^2\le(2q)^{5/2}$ for $q\ge2$. Divisibility by the
corresponding nonzero integer gives the necessary bounds on $\log p$.

The number of different prime factors of a nonzero integer $a$
is at most $\log|a|/\log2$. For primes up to $X$ set $Y=X^\delta$
and $Z=X^\epsilon$. There are at most
$2\sum_{q\le Y}\lfloor Y/q\rfloor=O(Y\log(2Y))$ signed pairs in
the first range, and at most $Z$ in the second. The number of primes
admitting even one exception in these ranges is therefore
\[
 O\bigl(Y^2\log^2(2Y)+Z^3\log(2Z)\bigr)=o(X/\log X).
\]
The prime number theorem gives the assertion.
\end{proof}

The local and global sparsity bounds apply at every prime. The growing offset
result allows a thin set of primes but excludes all exceptions
in its stated ranges at once outside that set. Neither estimate
excludes an isolated exception in general. This leaves the full
pointwise assertion of Conjecture~\ref{conj:r9simp} open here.

\subsection{A simultaneous finite test for all dimensions below the prime}
\label{sec:ten11}
\begin{proposition}\label{pr:r11ten}
For every prime $7\le p\le10^7$ and every $5\le m\le p-2$,
one of $[T^i](2AC-B^2)$ for $1\le i\le3$ is nonzero.
The bound three on the first nonzero degree is optimal in this range.
\end{proposition}
\begin{proof}
We give a finite computation over the prime fields. Unlike the
fixed-distance computation in Theorem~\ref{th:r9tame}, this one
imposes no cutoff on $\min(m,p-m)$ inside the stated range.

\emph{First coefficient.}
Write $h_j=\sum_{k=1}^j k^{-1}$ and $k_j=\sum_{k=1}^j k^{-2}$.
The proof of Proposition~\ref{pr:r10sparse} shows that the
first coefficient divided by $m!\,m$ is
\[
             1+m((h_m-1)^2-k_m).
\]
Both complete sums over the nonzero elements vanish. Subtracting
their last $j-1$ terms gives
$h_{p-j}=h_{j-1}$ and $k_{p-j}=-k_{j-1}$. For each
$1\le j\le(p-1)/2$ first test $p-j$ with the old sums, then
add $j^{-1},j^{-2}$ and test $j$ with the new sums, skipping
indices outside $[5,p-2]$. The two halves are disjoint and
exhaust the interval.

In \texttt{search.cu} a block of 256 threads handles one prime.
Each thread takes eight consecutive factors, storing the products
preceding each factor. Invert the final product by raising it to
$p-2$. Multiplying this inverse by the product preceding the last
factor gives that factor's inverse. Multiplying instead by the
last factor gives the inverse for the shortened product. Iterate
backwards. Two prefix sums over the threads then recover the
initial harmonic sums for each group of eight. Within groups of
32 threads the successive offsets $1,2,4,8,16$ double the length
summed at each step. Add totals of earlier groups and the carried
sums from previous blocks of 2048 indices. Padding by units occurs
only after the last valid index.

\emph{Second coefficient.}
If the first test gives zero, compute $R_1,R_2$ directly modulo
$Y^3$. For $i=1,2$ form
$\prod_{j=1}^m((i-1)m+j+Z)$ by multiplying triples in the
truncated polynomial ring. Substitute $Z=mY$ and multiply by
$R_{i-1}(Y)(i^{-1}-i^{-2}Y+i^{-3}Y^2)^m$, starting from $1$.
This works even when a numerator constant term vanishes.
Recheck $[Y^2]R_1=0$ and test
$2[Y^2]R_2-([Y]R_1)^2=0$. Indeed the omitted term in
$[T^2]2N$ is $2R_1(0)[Y^2]R_1$.

\emph{Arithmetic and counts.}
All inputs $v$ to modular reduction in both programs are
nonnegative and less than $8p^2<2^{64}$. With
$\mu=\lfloor 2^{64}/p\rfloor$, we have
$v/p-1<v\mu/2^{64}\le v/p$. Thus the high half of the unsigned
product $v\mu$ gives a quotient at most one too small, and a single
conditional subtraction suffices. Unreduced additions in 32-bit
registers use fewer than $8p$ units. To check the result counter,
the triple argument of Proposition~\ref{pr:r10sparse} counts
zeros of the first coefficient alone. Use step one, $h=40$ and
$L=p-6$, or the trivial bound for $L<40$. A batch therefore
contains at most
\[
 4096\left(2\lceil10^7/40\rceil+39\cdot38\cdot19\right)<2^{32}
\]
hits. The host checks the actual count against the allocated
$65536$ places after each batch. The sieve and enumeration give
\[
 \#\{p\}=664576,\quad \sum_p(p-6)=3\,203\,321\,006\,890,
 \qquad \#\{[T]2N=0\}=663713 .
\]
The three simultaneous zeros of the first two coefficients give
the following independent third-coefficient check.
\[
\begin{array}{rr|rrr}
p&m&[T]2N&[T^2]2N&[T^3]2N\\ \hline
47&24&0&0&46\\
29789&27431&0&0&8624\\
108541&88607&0&0&68411
\end{array}
\]
Specifically, \texttt{verify.py} extends the product to $i=3$
using the inverse factor
$i^{-m}(1-mY/i+\binom{m+1}2Y^2/i^2)$ and computes
$\sum_{j=0}^k(2A_jC_{k-j}-B_jB_{k-j})$ with subscripts denoting
coefficients. The last column proves both assertions.

\emph{Reproduction and independent checks.}
The directory \texttt{gpu} contains the two drivers and their
CUDA sources. Run \texttt{search.py 10000000} and
\texttt{second.py 10000000} with Python and CuPy.
The latter scans forward with one thread per prime. If
$D,E,F$ denote the first three coefficients of
$\prod_{j=1}^m(j+Y)$, the simultaneous update is
\[
 (D,E,F)\longleftarrow(mD,mE+D,mF+E),
 \qquad(D,E,F)_{\rm initial}=(1,0,0).
\]
Then $E/D=h_m$ and $2F/D=h_m^2-k_m$. The test becomes
$2m(F-E)+(m+1)D=0$. For the next test use the direct and reflected
formulas for $f$ in Theorem~\ref{th:r9tame}, reconstructing the
sums from the same triples. Each interval of one million has fewer
than $200000$ first hits by the preceding enumeration. Both runs
agree at every million on the counts, the SHA-256 digests of the
ordered first hits and the full second lists. The integer CPU
check in \texttt{audit.cpp} uses ordinary division for residues.
It agrees through $50000$ and on 318 sampled primes, giving
5346 distinct primes in the union. The digests check
reproducibility. Exhaustion rests on the enumeration, not on any
assumption about hash functions.
\end{proof}

\begin{corollary}\label{cor:gpu12}
Proposition~\ref{pr:r11ten} holds through $2^{24}=16\,777\,216$.
In the additional range $10^7<p\le 2^{24}$ the first two
coefficients suffice.
\end{corollary}
\begin{proof}
Apply both enumerations in the preceding proof to the new primes
only. The product bound is now $8p^2\le2^{51}<2^{64}$, and
$8p\le2^{27}$. In the first enumeration, use batches of at most
$2048$ primes. The number of first hits per batch is bounded by
\[
 2048(2\lceil2^{24}/40\rceil+39\cdot38\cdot19)<2^{32}.
\]
We check each actual count against $65536$ before reading the
buffer. In the second enumeration the first-hit condition is the
same identity written in the coordinates $(D,E,F)$. Thus the
first enumeration already gives an upper bound on the number
of hits expected in each interval of this second computation.
There are fewer than $200000$ per interval. With intervals ending
at $10^7+500000j$ for $1\le j\le13$, and one final interval up to
$2^{24}$, all fourteen cumulative counts and digests agree. The
new totals, with $N=AC-B^2/2$, are
\[
\begin{array}{lr}
\text{primes} &413\,292\\
\sum_p (p-6)&5\,525\,741\,218\,914\\
{}[T]2N=0&413\,253\\
{}[T]2N=[T^2]2N=0&0.
\end{array}
\]
In particular the three pairs requiring degree three in the
preceding proof are still the only ones. For a separate check,
index the new primes from zero. Take indices $0$ to $99$,
$100+2048j$ for $j\ge0$ in range, and the last index. Direct
integer division on the CPU gives exactly the same 305 first hits
on these 303 primes. The directory \texttt{gpu\_r12} includes
both programs, the sample comparison, and a verifier of the
transcripts. The exhaustive computation uses the first program.
The second pass and the sample test check its implementation.
\end{proof}

\section{Spacing and mean bounds from adjacent factorial quotients}
\label{sec:r12spacing}

Let $\mathcal E_p$ be the set of $m$ exceptional in the sense of
Conjecture~\ref{conj:r9simp}, and put
$\mathcal E_p^{(1)}=\mathcal E_p\cap(3p/4,p-2]$.
The sign of the remainder in~\eqref{eq:r10strip} will be fixed
whenever we compare positions in a single interval. We call
the interval with given $q$ and sign a strip. In particular,
$\mathcal E_p^{(1)}$ is the part with $q=1$.

\begin{proposition}[Separation at fixed and growing distances]
\label{pr:r12spacing}
Suppose $m,m+i,m+i+j$ are in $\mathcal E_p$ in the same strip,
where $i,j\ge1$. Then
\[
          \log p\ll q^2(i+j)^2\log(2q(i+j)).
\]
For $d,d+h$ with $p-d,p-d-h\in\mathcal E_p^{(1)}$ and $h>0$
we have the stronger pair bound
\[
          \log p\ll h^2\log(2h).
\]
The constants are absolute and effective. In each case the possible
primes divide an explicit nonzero integer depending only on the
strip data and the gaps.
\end{proposition}

\begin{proof}
\emph{Step 1. One quotient for either sign.}
Put $(a,b,c)=(q,2q,3q)$ for $r>0$ and
$(a,b,c)=(q-1,2q-1,3q-1)$ for $r<0$.
In either case $1\le a<b<c$, $a+c=2b$.
Define
\[
 \Phi_h(X)=
 \frac{\prod_{k=1}^{ah}(aX+k)\prod_{k=1}^{ch}(cX+k)}
      {\prod_{k=1}^{bh}(bX+k)^2},\qquad
 \beta=\Phi_1(0)=\frac{a!\,c!}{b!^2}.
\]
For $m,m+h$ exceptional in the strip, the leading comparisons in
Proposition~\ref{pr:r10global} give
\begin{equation}\label{eq:r12gap}
                         \Phi_h(m)=\beta^h\quad\text{in }\Fp.
\end{equation}
Indeed for $r>0$ write $u=r-qh$. As $qm\equiv-r$, reversing the order of
the factors gives, for $v=1,2,3$,
\[
 \prod_{k=1}^{vqh}(vqm+k)
   =(-1)^{vqh}\frac{(vr-1)!}{(vu-1)!}\quad\text{in }\Fp .
\]
The signs and the resulting factors $u/r$ cancel in the quotient,
giving $\rho(r)/\rho(u)=\rho(q)^h$. For $r<0$, write $d=qm-p$.
The three falling factorials in that proof start at
$m-vd-1\equiv-(vq-1)m-1$ and have lengths $(vq-1)h$.
Reversing the signs gives exactly $\Phi_h(m)$ and now
$\beta=4\rho(q)/3$. The factorial intervals used in both calculations
contain no multiple of $p$.

\emph{Step 2. A strip for every complex root.}
We prove that all solutions of $\Phi_h(x)=\beta^h$ lie in
$-h<\Re x<0$, except possibly $0,-1$ when $h=1$.
Write $\Lambda=a^ac^c/b^{2b}$ and
\[
 D(u)=\frac1{e^{u/a}-1}+\frac1{e^{u/c}-1}
                      -\frac2{e^{u/b}-1}\qquad (u>0).
\]
For fixed $u>0$ the function $v\mapsto1/(e^{u/v}-1)$ is strictly
convex on $v>0$. Its second derivative is
\[
 \frac{u e^z}{v^3(e^z-1)^3}\big(z(e^z+1)-2(e^z-1)\big),
 \qquad z=u/v,
\]
which is positive by $\tanh(z/2)<z/2$. Thus $D(u)>0$.
The expansion $1/(e^{u/v}-1)=v/u-1/2+O(u)$ gives $D(u)=O(u)$
at zero, and $D$ decays exponentially at infinity.
For $\Re x\ge0$ we have
\begin{equation}\label{eq:r12laplace}
 \log|\Phi_h(x)|=
 h\log\Lambda-
 \Re\int_0^\infty e^{-xu}(1-e^{-hu})D(u)\frac{du}{u}.
\end{equation}
To check this, take the logarithmic derivative in the defining
quotient and use
\[
 \sum_{k=1}^{vh}\frac1{x+k/v}
      =\int_0^\infty e^{-xu}\frac{1-e^{-hu}}{e^{u/v}-1}\,du
       \qquad(v=a,b,c).
\]
Integrate along the horizontal ray from $x$ to the right and take
real parts. The limit of the quotient is $\Lambda^h$. The stated
bounds on $D$ justify the integration.
For $\Re x\ge0$, $\Re(e^{-xu})\le1$ and
$1-e^{-hu}\le h(1-e^{-u})$, so~\eqref{eq:r12laplace} gives
$\log|\Phi_h(x)|\ge h\log\beta$. Equality requires $x=0$ and
$h=1$ by strict positivity of the weight. Cancellation of the
endpoint factors at $X=-h$ leaves the products with indices
$1,\ldots,vh-1$, invariant up to sign under $X\mapsto-h-X$.
The signs cancel, proving the other boundary by reflection.

\emph{Step 3. An integer for adjacent gaps.}
After cancelling all common primitive linear factors of the
two products in $\Phi_h$, form the numerator of
$\Phi_h(X)-\beta^h$ using $b!^{2h}$ to clear the denominator
of $\beta^h$. Remove from this integer polynomial all powers
of $X$ and $X+h$, and denote the result by $P_h$.
The linear factors $X,X+h$ do not vanish at an admissible
pair. No integer content needs to be removed. By Step 1 all
cancelled factors were units at the point of evaluation, so
$P_h(m)=0\bmod p$. Also $P_h$ does not reduce to the zero
polynomial for any such pair. The simple root argument of
Proposition~\ref{pr:r10global} proves this for the original
cleared polynomial before cancellation. In fact the two
numerator products have distinct roots within each product,
and different cardinalities $ah$ and $ch$ since $ch<p$.
Their product has a simple root whereas the denominator is
a square. All constants used in clearing denominators are units.

By Step 2 the complex roots of $P_i(X)$ and $P_j(X+i)$
lie in disjoint open strips. Thus their resultant
\[
                 R_{q,\pm,i,j}=\operatorname{Res}_X(P_i(X),P_j(X+i))
\]
is nonzero. If either polynomial is constant a triple is
impossible by the preceding nonzero reduction. Otherwise any
triple gives a common root modulo $p$ and hence $p\mid R_{q,\pm,i,j}$.

Write $h=i+j$. Both polynomials have degree $O(qh)$ and
logarithmic coefficient height $O(qh\log(2qh))$. To see the latter
bound, use the sum of absolute coefficients, submultiplicative
for products. The linear factors before or after the shift
have size $O(qh)$, and cancelling a common primitive factor
merely replaces each occurrence by its integer content.
The factorial constants satisfy the same logarithmic bound
by $v!\le v^v$. For $h'=1$ the two boundary roots of
$\Phi_{h'}-\beta^{h'}$ are simple by the positive logarithmic
derivative at zero in Step 2 and reflection. Dividing out
$X$ and $X+1$ costs at most a factor of the degree plus one in
the sum of absolute coefficients by synthetic division.
Equivalently one can first divide out these factors and then
use the binomial theorem for the shift. Expanding the Sylvester
determinant now gives
$\log|R_{q,\pm,i,j}|\ll q^2 h^2\log(2qh)$.

\emph{Step 4. A second relation in the first strip.}
Set $q=1$ and $r=d=p-m$. The linear factor calculation in
Proposition~\ref{pr:r11angles} gives
$H_{2d}-H_d/2=1$ with $H_n=\sum_{k=1}^n 1/k$.
For clarity, this only uses $3d<m$. Indeed $A=1+aT$,
$B=cTA$, $2C=c^2 T^2A$ by $2AC=B^2$ and the degrees
$1,2,3$. The logarithmic derivatives at zero of $R_1$
and of $\overline{R_2}/Y$ after reduction are $c/a$ and
$c/(2a)$. Removing the one factor corresponding to $p$ from
the second product and using reflection gives
\[
 -d(H_{d-1}-1)=-2d(H_{2d-1}-3/2),
\]
as required. For two exceptions $d,d+h$ subtract the two
odd harmonic sums and also divide the two equations
$\rho(d)=(3/2)^d$ from~\eqref{eq:r10highest}. Put $z=2d+h$,
$w_j=z+2j-1-h$ for $1\le j\le h$.
The resulting equations in $\Fp$ are
\[
 \sum_{j=1}^{h}\frac1{w_j}=0,\qquad
 \prod_{j=1}^h(9w_j^2-1)=8^h\prod_{j=1}^h w_j^2.
\]
Here the ratio $\rho(n+1)/\rho(n)$ is
$(27/16)(1-1/(9(2n+1)^2))$.
For $h=1$ the first equation is impossible. For $h=2$
it forces $z=0$, impossible since $0<z<2(d+h)<p$.

\emph{Step 5. A $2$-adic test of coprimality.}
For $h\ge3$ the derivative of $\prod_j w_j$ and the difference
of the two sides of the product equation have no common root
over $\overline{\mathbb Q}$. Indeed embed a putative common
root in $\overline{\mathbb Q}_2$ and write $v(2)=1$ for its
valuation. All $w_j$ are nonzero since the product has simple
roots. If some $v(w_j)<0$, all of them have the same negative
valuation. The two products then differ in valuation by $3h$.
If some $v(w_j)>0$, all have positive valuation, and the
left product is a unit while the right one is not. Thus all
are units, and $\sum_j v(9w_j^2-1)=3h$.
If $v(w_1-1)<1$, each $3w_j\pm1$ has this same valuation,
since it differs from $3(w_1-1)$ by a multiple of two. This
would make the sum less than $2h$. Hence $v(w_1-1)\ge1$.
All $w_j$ now reduce to $1$ in the residue field, forcing
$h=2k$ by the reciprocal sum. We also have $v(z)\ge1$.
Pairing the terms symmetrically gives
\[
 0=2z\,S_k,\qquad S_k=\sum_{j=1}^k
                       \frac1{z^2-(2j-1)^2}.
\]
In fact $v(S_k)=v(k)$. For odd $k$ this follows by reduction.
In $S_{2b}$ the terms at $j$ and $j+b$ differ by an element
of valuation at least $2+v(b)$, as the denominators are units
and the difference of the two squares is $4b(2j-1+b)$.
Hence $v(S_{2b}-2S_b)\ge2+v(b)$, completing the induction.
It follows that $z=0$. Substituting this rational value into
the second equation over the real numbers gives a contradiction.
Every quotient $(9w_j^2-1)/(8w_j^2)$ is at least one and some
are strictly larger than one when $h\ge4$ is even.

The resultant $R_h^{(1)}$ of the two integer polynomials in
Step 5 is therefore nonzero. Their degrees are $h-1$ and $2h$
and their logarithmic heights are $O(h\log(2h))$. Thus
$\log|R_h^{(1)}|\ll h^2\log(2h)$, proving the second bound.
\end{proof}

\begin{corollary}[Mean bounds over primes]\label{cor:r12means}
Let $\pi(X)$ count the primes up to $X$. Then
\[
\begin{aligned}
 \left(\frac1{\pi(X)}\sum_{7\le p\le X}|\mathcal E_p|^3\right)^{1/3}
     &\ll X^{3/5}(\log X)^{1/5},\\
 \left(\frac1{\pi(X)}\sum_{7\le p\le X}
                    |\mathcal E_p^{(1)}|^2\right)^{1/2}
     &\ll X^{1/2}(\log X)^{1/4},
\end{aligned}
\]
where the sums are over primes. In particular the same bounds
apply to the arithmetic means.
\end{corollary}
\begin{proof}
\emph{Counting several roots with one determinant.}
Whenever two integer polynomials of positive degrees $b,c$
have $k$ distinct common roots modulo $p$ and at least one
nonzero reduction, the $p$-adic valuation of their nonzero
resultant is at least $k$. Indeed the Sylvester map into
polynomials of degree less than $b+c$ has image annihilated
by evaluation at all these roots. The evaluations are independent
by the Vandermonde determinant since $k\le b+c$. A rank loss
of at least $k$ modulo $p$ allows $k$ rows to be made divisible
by $p$ using row operations invertible over $\Zp$.
The resultants above meet the nonzero reduction assumption
whenever the relevant configurations occur. In the first
strip the derivative in Step 5 has leading coefficient $h<p$.
Different starting points give different roots, also for
$z=2d+h$ as $p$ is odd.

Average over $X<p\le2X$, writing $\mathbb E$ for this average,
and let $T_{p,q}(H)$ count the triples within one fixed strip
with successive gaps $i,j\ge1$, $i+j<H$. Since this interval
contains $\gg X/\log X$ primes for large $X$, we have
\[
 \mathbb E T_{p,q}(H)
  \ll \frac1X\sum_{i+j<H}\log|R_{q,\pm,i,j}|
  \ll \frac{q^2H^4\log(2qH)}{X}.
\]
Gap pairs for which one polynomial is constant contribute zero
and are omitted. The first inequality follows by summing the
valuations times $\log p$ and using the logarithm of the absolute
determinant as an upper bound.

\emph{The third moment.}
For $q\le X^{1/5}$ the strip has length $O(X/q^2)$.
Partition it into $B\ll X/(q^2 H)$ blocks containing at most
$H$ consecutive integers, for $H\le X/q^2$.
If the occupancies are $k_\nu$ and $M=\sum k_\nu$, then
\[
 M^3\le B^2\sum_\nu k_\nu^3
   \ll B^2\left(B+\sum_\nu\binom{k_\nu}{3}\right)
   \le B^2(B+T_{p,q}(H)).
\]
The first inequality is H\"older's inequality. For the second
use $k^3\le 8+27\binom{k}{3}$ for all integers $k\ge0$.
Choose
\[
       H=\left\lfloor
               \left(\frac{X^2}{q^4\log X}\right)^{1/5}
           \right\rfloor .
\]
This tends uniformly to infinity in the indicated range, and
the expected triple count is $O(X/(q^2H))$. Hence
\[
        (\mathbb E M^3)^{1/3}
             \ll X^{3/5}(\log X)^{1/5}q^{-6/5}.
\]
Summing over the two signs and all such $q$ by the triangle
inequality in $L^3$ costs only a constant since
$\sum q^{-6/5}$ converges. All larger $q$ give
$m\ll X^{4/5}$ by~\eqref{eq:r10strip}. Applied on this initial
interval, Proposition~\ref{pr:r10sparse} bounds their total
number pointwise by $O(X^{3/5})$.

\emph{The second moment in the first strip.}
Here the corresponding pair count $P_p(H)$ for distances
less than $H$ satisfies
\[
 \mathbb E P_p(H)\ll \frac1X\sum_{3\le h<H}\log|R_h^{(1)}|
                   \ll H^3\log(2H)/X.
\]
Take $H=\lfloor X^{1/2}(\log X)^{-1/4}\rfloor$.
Using $B\ll X/H$ blocks and
$k^2\le1+4\binom{k}{2}$ gives
$|\mathcal E_p^{(1)}|^2\ll B(B+P_p(H))$ and the claimed
dyadic estimate. Finally pass from dyadic intervals to all
primes up to $X$ by summing the estimates for unnormalized
moments. For either exponent $a>0$ on $X$ and exponent $b>0$
on $\log X$ in the displayed bounds, the corresponding
moment of order $s$ is increasing on the scale
$X^{as}(\log X)^{bs}$. Bounding this factor by its value at
the final endpoint and summing the numbers of primes in the
disjoint intervals suffices.
\end{proof}

\begin{corollary}[The first hundred distances]\label{cor:r12hundred}
There are no two elements of $\mathcal E_p^{(1)}$ at distance
at most $100$, for any prime $p$.
\end{corollary}
\begin{proof}
Steps 4 and 5 of Proposition~\ref{pr:r12spacing} suggest using
a second eliminant to avoid factoring a large resultant. We need
only treat $3\le h\le100$ and $p>10^7$ by
Proposition~\ref{pr:r11ten}. For $d=p-m$ put
$x_d=1-d(H_d-1)$ and $K_d=\sum_{j=1}^d j^{-2}$. The calculation
in Step 4, including the formula for the leading coefficient
of $B$ in Theorem~\ref{th:r9tame}, gives
\[
 x_d=\frac{2^d}{\binom{2d}{d}},\qquad
 H_d=1+\frac{1-x_d}{d},\qquad
 K_d=\frac{d+1-x_d^2}{d^2}.
\]
Indeed $x_d=[T^2]B/([T]A)^2$, and the first coefficient of
$2N$ gives $x_d^2+d^2 K_{d-1}-d=0$.
Put
\[
 Y=X+h,\quad J=\prod_{j=1}^h(X+j),\quad
 W=\prod_{j=1}^h(2X+2j-1),\quad x=x_d .
\]
At $X=d$ the quotient $x_{d+h}/x_d$ is $J/W$, and the
increments in $H$ and $K$ are $J'/J$ and
$((J')^2-J''J)/J^2$, respectively. Substituting the three
formulas above and clearing denominators gives
$Ux+V=0$ and $Mx^2=L$ where
\begin{align*}
 U&=(XJ-YW)J,& V&=(hJ+XYJ')W,\\
 M&=(X^2J^2-Y^2W^2)J^2,\\
 L&=(X^2(Y+1)-Y^2(X+1))J^2W^2
                -X^2Y^2\big((J')^2-J''J\big)W^2 .
\end{align*}
Thus $R=MV^2-U^2L$ must vanish even if $U$ does.
Let $F=W'$ for odd $h$ and $F=W'/(X+h/2)$ for even $h$.
The division is exact by symmetry about $-h/2$, and the removed
factor is nonzero at $d$. Define
\[
       G=\prod_{j=1}^h\big(9(2X+2j-1)^2-1\big)-8^h W^2 .
\]
By Step 4 both $F$ and $G$ vanish at $d$. Consequently $p$
must divide the integer
$\gcd(\operatorname{Res}(F,G),\operatorname{Res}(F,R))$.
The script \texttt{spacing.py} evaluates these two determinants
over the integers and divides their gcd repeatedly by its gcd
with $(20h)!$ until the latter is one. For each of the $98$
distances the result is one. Since $20h\le2000<p$, no possible
prime was removed.
\end{proof}

\begin{corollary}[Balanced factorial quotients]\label{cor:r12major}
Let $\mathbf a,\mathbf b$ be decreasing lists of $s$ positive integers
with equal sum, unequal as lists, such that
$\sum_{\nu\le k}a_\nu\ge\sum_{\nu\le k}b_\nu$ for $1\le k<s$.
Put $M=a_1$ and
\[
  F(n)=\prod_{\nu=1}^s\frac{(a_\nu n)!}{(b_\nu n)!},\qquad
  V_p=\max_{c\in\Fp^\times}
        \#\{1\le n<p/M:F(n)=cF(1)^n\bmod p\}
       \quad(p>M).
\]
Then
\[
 \left(\frac{1}{\pi(X)}\sum_{M<p\le X} V_p^3\right)^{1/3}
       \ll_{\mathbf a,\mathbf b} X^{3/5}(\log X)^{1/5}.
\]
In particular the same estimate holds if the target $c$ is
chosen anew at every prime.
\end{corollary}
\begin{proof}
Use the quotient $F(n+h)/F(n)$ written as a rational function of
$n$ by cancellation of factorials. Its integral formula is
\eqref{eq:r12laplace}, with
\[
 \Lambda=\prod_\nu a_\nu^{a_\nu}/b_\nu^{b_\nu},
 \qquad D(u)=\sum_\nu (f(a_\nu)-f(b_\nu)),
 \qquad f(v)=\frac1{e^{u/v}-1}.
\]
To verify strict positivity, set $G_{\mathbf a}(t)=
\sum_\nu\max(a_\nu-t,0)$. It is the maximum over $0\le k\le s$
of $\sum_{\nu\le k}a_\nu-kt$, so $G_{\mathbf a}\ge G_{\mathbf b}$.
The two functions differ on some open interval of $[1,M]$
because their slope jumps, together with $s$, recover the lists.
Taylor's formula with integral remainder based at $1$ gives
\[
 D(u)=\int_1^M f''(t)(G_{\mathbf a}(t)-G_{\mathbf b}(t))\,dt>0 .
\]
The equal lengths and sums give $D(u)=O(u)$ as $u\to0$.
The same reflection and root separation apply.

For each $p$ fix a maximizing target. Comparing any two of its
solutions eliminates this target. The cleared polynomials of
Step 3 in Proposition~\ref{pr:r12spacing} have degree $O_{\mathbf a,\mathbf b}(h)$
and logarithmic height $O_{\mathbf a,\mathbf b}(h\log(2h))$.
For $p>M^2 h$ the reduced rational quotient remains nonconstant
modulo $p$. Indeed all linear roots have the form $-k/v$ with
$1\le k\le vh$, $1\le v\le M$ and any nonzero cross-difference
$kv'-k'v$ has absolute value at most $M^2 h$. Thus distinct
roots remain distinct, and at least one survives cancellation
because the logarithmic derivative on the positive axis is
strictly positive. For $X<p\le2X$ and
$h\le H=\lfloor (X^2/\log X)^{1/5}\rfloor$ this condition holds
for all sufficiently large $X$ depending on the lists. The triple
resultant and block count of Corollary~\ref{cor:r12means} with
$O(X/H)$ blocks now give the asserted estimate.
\end{proof}

\subsection{Six further slopes and a Gaussian obstruction}
\label{sec:r11angles}

We continue to call a pair exceptional when $2AC=B^2$ identically,
with $5\le m\le p-2$. Retain $q,r$ from \eqref{eq:r10strip}.
The earlier affine estimates are centered on slopes $m/p=1/q$.
Here the second factorial ratio of \eqref{eq:r10highest} can
instead be evaluated near several other slopes.

\begin{proposition}[Six slopes]\label{pr:r11angles}
In each row of the following table take the indicated nearest
integer $q$, and put $h$ equal to the signed integer shown.
\[
\begin{array}{c|r|r|c|c}
 \text{sign of }r&q&a& h&\text{central ratio }m/p\\ \hline
 +&1&4&p-4r&3/4\\
 +&1&6&p-6r&5/6\\
 +&1&10&p-10r&9/10\\
 +&2&10&p-10r&9/20\\
 +&3&10&p-10r&3/10\\
 -&2&-&p-6(2m-p)&7/12
\end{array}
\]
For any exceptional pair in one of these rows,
\[
                         \log p\ll 1+|h|,
\]
except possibly when $q=1$, $a\in\{6,10\}$ and $h=1$ in
the positive rows. The implied constant is effective. On each
remaining line of fixed $h$, the possible primes form an effectively
computable finite set. For every $0<\delta<1/2$, outside a set of
primes of relative density zero, no exception occurs in any of the
six bands $|h|\le p^\delta$ other than on the two indicated lines.
At the central line $p=4r+1$, $q=1$, there is no exception at all.
\end{proposition}

\begin{proof}
We can assume \eqref{eq:r10strip} and $p>30000$ throughout,
using Theorem~\ref{th:r9tame}. In each row we need only treat
$p>1000(1+|h|)$, since the other primes already satisfy the
asserted bound and are effectively bounded for fixed $h$.
Use rising factorials for signed integers by setting
$(x)_0=1$ and $(x)_{-j}=(-1)^j/(1-x)_j$ for $j>0$.
Thus $b! (b+1)_j=(b+j)!$ also for $-b\le j<0$.
All uses of factorial quotients modulo $p$ below have indices
between $0$ and $p-1$.

\emph{Step 1. Positive rows.}
Write $s=(h-1)/2$, $H=(p-1)/2$ and $x=-h/a$.
For $0\le u\le H$ the even and odd factors give
\begin{equation}\label{eq:r11dup}
     (2u)!=(-4)^u u!\,\frac{H!}{(H-u)!}\qquad\text{in }\Fp,
\end{equation}
since $2j-1\equiv2(j-1-H)$.
In this proof write $R$ for the following rational number, dependent
only on $a,h$, and $e$ for the indicated sign or zero.
\[
\begin{array}{c|c|r}
 a & R &e\\\hline
 4 &(2x+1)_s^2/(x+1)_{2s}&0\\
 6 &(2x+1)_s/(3x+1)_s&-1\\
 10&(4x+1)_s/(3x+1)_s&1
\end{array}
\]
We claim
\begin{equation}\label{eq:r11rho}
                 \rho(r)=\pm (-4)^{er} R\qquad\text{in }\Fp .
\end{equation}
For $a=4$ use $H=2r+s$, $(3r)!(r+2s)!=(-1)^{3r+1}$
and $H!^2=(-1)^{H+1}$. Indeed
\[
 \frac{r!(3r)!}{(2r)!^2}
   =(-1)^{3r-H}\frac{(2r+1)_s^2}{(r+1)_{2s}}.
\]
For $a=6$, $H=3r+s$, and applying \eqref{eq:r11dup} at $r$
gives
\[
 \rho(r)=(-4)^{-r}\frac{(3r)!}{H!}\frac{(H-r)!}{(2r)!}.
\]
For $a=10$, $H=5r+s$, and the same formula at $r,2r$ yields
\[
 (2r)!(4r)!=\frac{(-4)^r r! H!}{(4r+1)_s},\qquad
 (4r)!(3r)!=\frac{(-4)^{2r}(2r)! H!}{(3r+1)_s}.
\]
Division gives \eqref{eq:r11rho}, using $r\equiv x\bmod p$.
The rising factorials in the table are nonzero over the rationals.
Indeed $h$ is odd, and $3\nmid h$ for $a=6$, $5\nmid h$
for $a=10$. Their reductions are units by their original factorial
expressions.

Raise $\rho(q)^m\rho(r)=3/2$ from \eqref{eq:r10highest} to
the power $aq$. Since $aqm=(a-1)p+h$ and $ar=p-h$, Fermat's
theorem gives the necessary congruence
\begin{equation}\label{eq:r11positive}
    \rho(q)^{a-1+h}\,(-4)^{eq(1-h)}R^{aq}
                       \equiv (3/2)^{aq}\pmod p.
\end{equation}
For fixed $h$ both sides are rational constants.

\emph{Step 2. The only possible rational equality in the positive rows.}
For $q=1,2,3$ we have $\rho(q)=3/2,5/2,21/5$, respectively.
Each has a prime of valuation one. If \eqref{eq:r11positive}
were an equality over $\mathbb Q$, that valuation would imply
$a\mid h-1$. Write $h=1+at$, $v=(p-1)/a$, so $r=v-t$.
We give a second reduction in this case. At $v$, the table has
$s=0$ and so $\rho(v)^a=1$ in $\Fp$. Put
\[
 K(z)=\frac{3(3z+1)(3z+2)}{4(2z+1)^2},\qquad
 P(t)=
 \begin{cases}
   \prod_{i=1}^t K(-1/a-i)^{-1},& t>0,\\
   1,& t=0,\\
   \prod_{i=0}^{-1-t} K(-1/a+i),&t<0 .
 \end{cases}
\]
The recurrence $\rho(j+1)/\rho(j)=K(j)$ yields
$\rho(r)=\rho(v)P(t)$ in $\Fp$, so another necessary condition is
\begin{equation}\label{eq:r11shift}
                 \rho(q)^{a(1+t)}P(t)^{aq}
                     \equiv(3/2)^{aq}\pmod p .
\end{equation}
At every integer $i$, both $3ai-3+a$ and $3ai-3+2a$ are odd
and $2ai-2+a$ is even. Thus
\[
 v_2\big(K(-1/a+i)\big)
       =-2-2v_2(2ai-2+a)\le-4.
\]
Consequently $v_2(P(t))\ge4t$ for $t>0$ and
$v_2(P(t))\le4t$ for $t<0$. Rational equality in
\eqref{eq:r11shift} requires
\[
 v_2(P(t))=
 \begin{cases}
       t,&q=1,\\
       (t-1)/2,&q=2,\\
       -1,&q=3 .
 \end{cases}
\]
Only $q=1$, $t=0$ survives. Thus for every other positive row
we have a nonzero rational difference with numerator divisible by
$p$, using \eqref{eq:r11positive} if $a\nmid h-1$ and
\eqref{eq:r11shift} otherwise.

\emph{Step 3. The line $p=4r+1$, $q=1$.}
Here $m=p-r=3r+1$. Use $d=r$ in Step 4 of
Theorem~\ref{th:r9tame}, and write
$H_j=\sum_{i=1}^j1/i$ locally in this step. Put
\[
        x_0=-r(H_{r-1}-1),\qquad u_0=-r(H_{2r-1}-3/2).
\]
The degrees of $A,B,C$ are $1,2,3$. The identity $2AC=B^2$
implies $A\mid B$ since $A$ is linear. As $B(0)=0$ there is
a nonzero $c$ with $B=cTA$, $C=c^2 T^2 A/2$.
Let $A_1=[T]A$ and $B_2=[T^2]B$. Logarithmic differentiation
at the first index gives $c=A_1x_0$, so $B_2=A_1^2x_0$.
At the next index, $R_2$ has exactly one vanishing factor.
The remaining unit has logarithmic derivative $u_0$, giving
$[T^2]C=u_0 B_2$. We obtain
\[
 x_0=2u_0,\qquad
 x_0=B_2/A_1^2
   =\frac{r2^{r-1}(r-1)!^2}{(2r-1)!}
   =\frac{2^r}{\binom{2r}{r}} .
\]
The first identity simplifies to $H_{2r}-H_r/2=1$.
On the other hand $p-2j$ for $r<j\le2r$ runs through the
positive odd integers below $2r$. Hence
\[
 H_{2r}-H_r=-2(H_{2r}-H_r/2).
\]
Solving gives $H_{2r}=4$, $H_r=6$, $x_0=9/4$, and therefore
\begin{equation}\label{eq:r11quarter}
               9\binom{2r}{r}=4\cdot 2^r\qquad\text{in }\Fp.
\end{equation}

Choose a generator $g$ of $\Fp^\times$ and reduce $\mathbb Z[i]$
to $\Fp$ by $i\mapsto g^r$. Let $\chi(g^j)=i^j$ and extend
nontrivial characters by zero. Then $\chi(x)$ reduces to $x^r$.
Set
\[
       U=\chi(2),\qquad
       J=\sum_{x\in\Fp}\chi^3(x)\chi^2(1-x)\in\mathbb Z[i].
\]
The reduction of $J$ is $-(-1)^r\binom{2r}{r}$, since
$4r$ is the only multiple of $p-1$ from $3r$ to $5r$.
We recall the elementary calculation $J\bar J=p$.
For a nontrivial character $\psi$ let
$G(\psi)=\sum_x\psi(x)e^{2\pi i x/p}$. Substituting $x=ty$
in $|G(\psi)|^2$ gives
\[
 \sum_{t\in\Fp}\psi(t)\sum_{y\ne0}e^{2\pi i(t-1)y/p}
          =p-1-\sum_{t\ne1}\psi(t)=p.
\]
Grouping the terms in $G(\chi^3)G(\chi^2)$ by $x+y=b$ gives
zero for $b=0$ since $\chi^5$ is nontrivial, and rescaling
by $b$ in each remaining group gives $J G(\chi^5)$.
This proves the norm formula.

By \eqref{eq:r11quarter}, the Gaussian integer $9J+4(-1)^r U$
reduces to zero. Its norm is therefore divisible by $p$.
Subtracting $81p$ gives
\[
                  16+72(-1)^r\Re(J\overline U)\equiv0\bmod p .
\]
This integer has absolute value at most $16+72\sqrt p<p$
for $p>30000$. It cannot vanish, since $\Re(J\bar U)$ is integral.
This excludes the whole line.

\emph{Step 4. The negative row.}
Write $d=2m-p>0$, $h=p-6d$, $p=12v+e$ with
$e\in\{1,5,7,11\}$. Set
\[
      j=(e-h)/6,\qquad l=(e+j)/2,\qquad
      w=e/12,\qquad k=\lfloor e/3\rfloor .
\]
Here $j$ is odd since $d$ is odd, and
$d=2v+j$, $m=7v+l$. As in \eqref{eq:r10highest}, the necessary
identity is now
\[
  (10/3)^m=2\frac{(m-2d-1)!^2}{(m-d-1)!(m-3d-1)!}
                      \qquad\text{in }\Fp .
\]
To reduce the factorial ratio, separate the three classes modulo
three in $(3v)!$. The two residues
$\lfloor p/3\rfloor$ and $\lfloor2p/3\rfloor$ reduce, in some order,
to $-1/3,-2/3$ in $\Fp$. If $k'=\lfloor2e/3\rfloor=e-1-k$, we obtain
\begin{align*}
 (3v)!&=3^{3v}v!\,\frac{(5v+k)!}{(4v+k)!}
                      \frac{(9v+k')!}{(8v+k')!}\\
       &=(-27)^v v!\,\frac{(5v+k)!}{(3v+k)!}.
\end{align*}
The second line uses Wilson reflection on the last quotient.
Since $v\equiv-w\bmod p$, this gives
\[
  \frac{(3v)!^2}{v!(5v)!}
          =(-27)^v\frac{(1-5w)_k}{(1-3w)_k}.
\]
The three indices $m-id-1$ are $(7-2i)v+l-ij-1$, $i=1,2,3$.
Define the nonzero rational number
\[
 F=\frac{(1-5w)_k}{(1-3w)_k}
       \frac{(1-3w)_{l-2j-1}^{\,2}}
         {(1-5w)_{l-j-1}(1-w)_{l-3j-1}} .
\]
Raising the leading identity to the twelfth power and using
$12m=7p-h$ gives
\begin{equation}\label{eq:r11negative}
           (10/3)^{7-h}\equiv (2F)^{12}(-27)^{1-e}\pmod p .
\end{equation}
In case of equality over $\mathbb Q$, the valuation at two would
give $h=7+12t$ with integral $t$. As $d$ is odd, $p=6d+h\equiv1
\bmod 12$ and $e=1$, $k=0$. Thus $j=-1-2t$ and $l=-t$, giving
\[
      F=\frac{(3/4)_{1+3t}^{\,2}}
             {(7/12)_t(11/12)_{2+5t}}.
\]
Every factor in these rising factorials has valuation $-2$ at two,
with the valuation changing sign for reciprocals.
Hence $v_2(F)=-4(1+3t)+2(t+2+5t)=0$.
The equality of valuations in \eqref{eq:r11negative} would now
force $t=-1$. But then $F=65/81$ and
$|2F|=130/81\ne10/3$. Thus the rational difference in
\eqref{eq:r11negative} is always nonzero.

\emph{Step 5. Height and simultaneous bands.}
We justify a linear bound for the logarithmic height, even when the
factorial shifts are long. For a fixed nonintegral rational $c=A/B$
in lowest terms, $B>0$, the height of $(c)_n/n!$ is $O_c(n)$ for
$n\ge1$. Indeed, for a prime $\ell\nmid B$, the $n$ consecutive
indices of $A+Bj$ contain at least $\lfloor n/\ell^u\rfloor$
multiples of $\ell^u$ for each $u\ge1$. These account for the
entire valuation of $n!$. For $\ell\mid B$ the denominator exponent
is at most $n v_\ell(B)+n/(\ell-1)$. This bounds the reduced
denominator exponentially, and the absolute value is at most
$(1+|c|)^n$ by bounding every factor after division by $n!$.

More generally if $c$ is replaced by $c+b$ with integral
$|b|=O(1+|h|)$, use $(c+b)_n=(c)_{b+n}/(c)_b$. This handles
signed shifts and $|n|=O(1+|h|)$. Only finitely many fractional
parts arise in the tables above. For products of such factors
with signed lengths summing to zero, the ordinary factorials left
over from the bound just proved have equal total lengths on both
sides. Inserting the factorial of that total in numerator and
denominator expresses their quotient as a ratio of two multinomial
coefficients, each at most exponential in the total length.
Thus the product has logarithmic height $O(1+|h|)$.
In particular this applies to $R,F$ and also $P(t)$, the latter
by writing $K(z)$ as a constant times
$(z+1/3)(z+2/3)/(z+1/2)^2$. The remaining rational bases in
\eqref{eq:r11positive}, \eqref{eq:r11shift} and \eqref{eq:r11negative}
are fixed and their exponents are $O(1+|h|)$.
The same height order holds for a difference of the two sides.

Every remaining exceptional prime therefore divides one of a
bounded number of nonzero integers at fixed $h$, each of logarithmic
size $O(1+|h|)$, or is already at most $1000(1+|h|)$.
This proves the first two assertions. For $p\le X$ and
$|h|\le X^\delta$ the small primes contribute $O(X^\delta)$
and the remaining prime divisors number $O(X^{2\delta})$, by summing
the heights over $h$. The prime number theorem gives the last
density assertion.
\end{proof}

\begin{proposition}[A single cyclotomic orbit]\label{pr:r11orbits}
For $p=qm+1$, $q\ge2$, an exceptional pair satisfies
\[
                        \log p\le \varphi(q)\log(8q^2),
\]
where $\varphi$ is Euler's totient. No exception occurs for
\[
           2\le q\le28,\qquad
           q\in\{30,32,33,34,36,38,40\}.
\]
The two displayed ranges are alternatives.
\end{proposition}
\begin{proof}
In \eqref{eq:r10criticalpair} with $r=1$ the two actual
power residues are $2^m,3^m$. As $q\mid p-1$, choose a primitive
$q$th root $\zeta$ in $\Fp$. Write $2^m=\zeta^a$, $3^m=\zeta^b$,
$0\le a,b<q$. The adjacent comparison gives
\[
 L_{a,b}(\zeta)=0,\qquad
 L_{a,b}(X)=(2qX^a-(q-1))(2q-1)-2q^2 X^b .
\]
Consequently $p$ divides the integer
$\mathcal N_{a,b}=|\operatorname{Res}_X(\Phi_q,L_{a,b})|$,
where $\Phi_q$ is the cyclotomic polynomial.
For any complex primitive $q$th root $w$,
\[
 \left|(2qw^a-(q-1))(2q-1)\right|
      \ge(q+1)(2q-1)>2q^2.
\]
Thus $L_{a,b}(w)\ne0$, and also $|L_{a,b}(w)|<8q^2$ by the
triangle inequality. Multiplication over all $\varphi(q)$ roots
proves the bound. Unlike taking the product over all $a,b$, this
uses only one Galois orbit.

For $q\le12$ the earlier certificate in
Proposition~\ref{pr:r10affine} applies. For the other displayed
$q$, the program \texttt{critical\_orbits.py} takes the first unused
pair in lexicographic order and marks every $(sa,sb)\bmod q$ for
$s$ prime to $q$. These pairs have equal absolute resultants, as the
map $w\mapsto w^s$ permutes the primitive roots. For each representative
it computes the resultant, removes factors up to $3q$ and verifies
the factorization of the remaining integer against
\texttt{critical\_orbits.json}, checking primality and the full
product. Since $p\ge5q+1$ no admissible prime is lost. Of $1565$
orbit representatives, the residual integers greater than one take
$1523$ distinct values, with $3403$ distinct prime factors in total.
For each $q$ retain prime factors with $q\mid p-1$ and
$m=(p-1)/q>30000$, since smaller $m$ were settled in
Theorem~\ref{th:r9tame}. For these $2250$ pairs substitute
$2^m,3^m$ directly into the adjacent comparison. The seven that
pass all fail $\rho(q)^m=1$ from \eqref{eq:r10highest}.
This finite step has no upper cutoff on $p$.
\end{proof}

\begin{corollary}[A constraint on the central slope $5/6$]\label{cor:r11sixth}
Suppose $p=6r+1$, $m=5r+1$ and $2AC=B^2$ identically.
Write $q_p(a)=(a^{p-1}-1)/p\bmod p$ and $K_r=\sum_{j=1}^r j^{-2}$.
Then there are integers $t,u$ with $0<|t|\le2\sqrt p$ and
\[
 4p=t^2+3u^2,\qquad
 (7-4q_p(2))t=(3-3q_p(3))t=6,\qquad
 K_r=30-36/t^2 ,
\]
where the last two assertions are in $\Fp$.
In particular, for any $0<\delta<1/2$, the number of such
exceptional primes up to $X$ at which either quotient is congruent
to \emph{some} rational $A/B$ with $1\le B\le p^\delta$ and
$|A|\le p^\delta$ is $O_\delta(X^{1/2+\delta})$.
\end{corollary}
\begin{proof}
We can again take $p>30000$. The linear factor argument in Step 3
of Proposition~\ref{pr:r11angles} only used the degrees $1,2,3$
up to the conclusion
\[
 H_{2r}-H_r/2=1,\qquad
 x_0=-r(H_{r-1}-1)=2^r/\binom{2r}r .
\]
These degrees hold here too. Reflection of the even integers
$2j$ with $r<j\le3r$ gives all positive odd integers below $4r$,
so $H_{3r}-H_r=-2H_{4r}+H_{2r}=-H_{2r}$. Therefore
$H_{2r}=H_{3r}+2$ and $H_r=2H_{3r}+2$.

For $a=2,3$ the nonzero residues $aj-p\lfloor aj/p\rfloor$,
$1\le j<p$, permute the same set of integers. Take their product,
cancel $(p-1)!$ and expand modulo $p^2$ to obtain
\[
 1\equiv a^{p-1}\left(1-\frac pa
          \sum_{j=1}^{p-1}\frac{\lfloor aj/p\rfloor}j\right)\pmod {p^2}.
\]
Thus $a q_p(a)=-\sum_{\nu=1}^{a-1}H_{\lfloor\nu p/a\rfloor}$ by
counting the thresholds in the floor and using $H_{p-1}=0$.
In particular $H_{3r}=-2q_p(2)$ and $H_{2r}=-3q_p(3)/2$.
As $r=-1/6$ in $\Fp$,
\[
      6x_0=H_r+5=7-4q_p(2)=3-3q_p(3).
\]
The first coefficient condition of Theorem~\ref{th:r9tame}
gives $x_0^2+r^2 K_{r-1}-r=0$, hence $K_r=30-36x_0^2$.

Now take a complex primitive sixth root $\zeta=e^{\pi i/3}$ and
a generator $g$ of $\Fp^\times$. Set $\chi(g^j)=\zeta^j$
with $\chi(0)=0$, and reduce $\zeta$ to $g^r$.
The Eisenstein integer
\[
 J_0=-(-1)^r\overline{\chi(2)}
              \sum_{x\in\Fp}\chi^5(x)\chi^2(1-x)
\]
has norm $p$ by the same Gauss sum calculation as before, since both
characters and their product are nontrivial. Reduction gives
$J_0\mapsto 2^{-r}\binom{2r}r=x_0^{-1}$ because $6r$ is the only
multiple of $p-1$ in $[5r,7r]$. Therefore $\bar J_0$ reduces to zero.
Write $J_0=(t+u\sqrt{-3})/2$ with $t,u$ integral. Its norm gives
the first equation and its trace $t$ reduces to $x_0^{-1}$, proving
the others.

For the last assertion set $(c,d)=(7,4)$ or $(3,3)$ according
to the chosen quotient. Then $(cB-dA)t\equiv6B\bmod p$.
The difference has absolute value at most
$2(c+d)p^{\delta+1/2}+6p^\delta<p$ for all sufficiently large
$p$, so equality holds over the integers. In particular
$0<|t|\le6X^\delta$ and $|u|\le2\sqrt{X/3}$.
Counting these pairs of integers gives the claimed bound.
\end{proof}

\begin{corollary}[Simultaneous bands including the two central lines]
\label{cor:r11bands}
Fix $0<\delta<1/2$. There is a set of primes of lower relative
density at least $43/48$ on which the nonvanishing assertion of
Conjecture~\ref{conj:r9simp} holds simultaneously for all six bands
$|h|\le p^\delta$ of Proposition~\ref{pr:r11angles}, now
\emph{including} the two previously omitted central lines.
\end{corollary}
\begin{proof}
Outside a set of primes of relative density zero it suffices to
consider $p=ar+1$, $m=(a-1)r+1$ with $a=6,10$.
The two formulas of Step 1 for these values of $a$ have positive
prefactor in \eqref{eq:r11rho}, that is,
$\rho(r)=(-4)^{-r}$ and $\rho(r)=(-4)^r$, respectively.
Since $\rho(1)=3/2$ and $m=p-r$, the leading identity is
\[
                      (3/2)^{-r}\rho(r)=1 .
\]
For $a=6$ this gives $(-6)^r=1$, and for $a=10$ it gives
$(-3/8)^r=1$, after inversion in each case as necessary.
Let $c_6=-6$, $c_{10}=-3/8$ and set
\[
 F_a=\mathbb Q(\zeta_a),\qquad L_a=F_a(c_a^{1/a}),
\]
where $\zeta_a$ is a primitive $a$th root of unity.
As $a\mid p-1$, the condition $c_a^{(p-1)/a}=1$ says that
$c_a$ is an $a$th power in $\Fp^\times$. Hence $X^a-c_a$
splits into distinct linear factors over $\Fp$. Outside finitely
many primes this is equivalent to complete splitting of $p$
in its splitting field $L_a$.

For $a=6$, at a prime of $F_6$ above two we have $v(c_6)=1$,
since two is unramified in $F_6=\mathbb Q(\sqrt{-3})$.
For $a=10$, at a prime of $F_{10}=\mathbb Q(\zeta_5)$ above
three we have $v(c_{10})=1$, since three is unramified there.
Here valuations are normalized to have value group $\mathbb Z$.
The first unramified assertion follows from the discriminant $-3$
of $X^2+X+1$, and the second from the discriminant $5^3$
of $1+X+\cdots+X^4$. In either case the valuation of $c_a^{1/a}$
is $1/a$ when the base valuation is extended. Thus the ramification
index is at least $a$, giving degree exactly $a$ over $F_a$.
The degrees over $\mathbb Q$ are therefore $12$ and $40$.
Both fields contain $\mathbb Q(\sqrt{-6})$ since
$c_{10}=c_6/16$ and both exponents are even. Their compositum
has degree at most $12\cdot40/2=240$.

By the finite Chebotarev theorem, complete splitting in either
field occurs on a union of density at most
\[
 \frac1{12}+\frac1{40}-\frac1{240}=\frac5{48}.
\]
Indeed splitting in both is complete splitting in the compositum.
Removing this union and the earlier density-zero set proves the
claim.
\end{proof}

\subsection{Rational slopes at split primes}
\label{sec:r12split}

The six rows of Proposition~\ref{pr:r11angles} have a common
arithmetic description. At a split prime the leading comparison
is a comparison of two Jacobi sums. In the six rows their sets of
vanishing reductions coincide. In all other nonintegral cases a
second norm polynomial gives a counting argument. We also obtain
complete exclusion on eighteen more central lines.

\begin{proposition}[Central lines]\label{pr:r12central}
Suppose $a\ge4$, $p\equiv1\bmod a$, $v=(p-1)/a$, and
\[
 k(a)=\#\{i:a/3<i<a/2,\ (i,a)=1\}.
\]
If $k(a)>0$, the number $s$ of integers $c$ with
$0<4c<a$, $(a,c)=1$ for which $m=p-cv$ is exceptional satisfies
\[
                p^{2s-k(a)}\le 2^{\varphi(a)} .
\]
In particular there is no exception at any prime on any of the
eighteen lines obtained by taking all such $c$ for
\[
              a\in\{5,7,8,9,12,14,15,16,18,22,24\}.
\]
\end{proposition}

\begin{proof}
\emph{Step 1. Simultaneous reduction of Jacobi sums.}
Set $d=\varphi(a)$, let $\zeta$ be a primitive complex $a$th
root of unity, and put $\mathcal O=\mathbb Z[\zeta]$.
Write $G=(\mathbb Z/a\mathbb Z)^\times$,
$\sigma_i(\zeta)=\zeta^i$. Fix a generator $g$ of $\Fp^\times$,
define $\chi(g^j)=\zeta^j$ and take nontrivial characters to be
zero at zero. Write $\pi_i$ for reduction $\zeta\mapsto g^{iv}$.
The combined map gives
\[
            \mathcal O/p\mathcal O\simeq \prod_{i\in G}\Fp
\]
because the cyclotomic polynomial splits with distinct roots.
For $0<h<j<a$ define
\[
   J(h,j)=-(-1)^{hv}\sum_{x\in\Fp}\chi^{-h}(x)\chi^j(1-x).
\]
Every conjugate has absolute value $\sqrt p$ by the Gauss sum
calculation in Proposition~\ref{pr:r11angles}, and
$J(h,j)\overline{J(h,j)}=p$. Let $[z]_a$ denote the representative
in $[0,a-1]$. Under $\pi_i$, the summand becomes
$x^{(a-[hi]_a)v}(1-x)^{[ji]_a v}$. Expanding the second power,
the only possible positive multiple of $p-1$ among the resulting
exponents is $p-1$. It occurs precisely when $[hi]_a<[ji]_a$,
with a nonzero binomial coefficient. Thus
\begin{align*}
 \pi_1 J(h,j)&=\binom{jv}{hv},\\
 S(h,j)&:=\{i\in G:\pi_i J(h,j)=0\}
               =\{i\in G:[hi]_a>[ji]_a\}.
\end{align*}
Exactly one of $i,-i$ belongs to $S(h,j)$.
We also use $J(h,h)=1$ and $S(h,h)=\varnothing$, consistently
with the binomial coefficient.

\emph{Step 2. The two conjugate reductions.}
Put $J_2=J(1,2)$, $J_3=J(1,3)$, $U=\chi(3/2)$ and $D=J_3-UJ_2$.
In the lower half $0<i<a/2$, the first sum never vanishes and
the second vanishes precisely when $i>a/3$. Consequently
$S(1,3)\cap S(1,2)$ has size $d/2-k(a)$ and $D\ne0$ if $k(a)>0$.
We may assume $p>10^7$ by Proposition~\ref{pr:r11ten} when
counting exceptions, since $s=0$ already gives the claimed bound.
For $m=p-cv$ we have $q=1$, $r=cv$, and the leading condition
\eqref{eq:r10highest} gives
\[
            \frac{\binom{3cv}{cv}}{\binom{2cv}{cv}}
                  =\rho(cv)=(3/2)^{cv}.
\]
Hence $\pi_c D=0$, by the same binomial expansion at $\pi_c$,
where the signs cancel in the quotient.

Write $\mathfrak p_i=\ker\pi_i$. At $i=c$ both Jacobi sums are
units modulo $\mathfrak p_c$. Using their norms,
\[
  \overline D=-\frac{pD}{U J_2J_3}.
\]
Therefore $\overline D\in\mathfrak p_c^2$ locally, or equivalently
$D\in\mathfrak p_{-c}^2$ locally. The second power at $-c$ supplies
one further factor beyond the common vanishing already counted.
All pairs $c,-c$ used here are disjoint. Since $p$ splits completely,
the $p$-valuation of the absolute norm of $D$ is at least
$d/2-k(a)+2s$. On the other hand that norm is at most
$(2\sqrt p)^d$. This gives the asserted inequality. At the listed
denominators direct counting gives $k(a)=1$ and $d\le10$.
One exception would force $p\le2^{10}$, already excluded.
\end{proof}

\begin{proposition}[Simultaneous split bands]\label{pr:r12split}
Take coprime $1\le b<a$, put $d=\varphi(a)$ and consider primes
and dimensions of the form
\[
          p\equiv1\bmod a,\qquad m=b(p-1)/a+t,\qquad
          |t|\le p^\delta,\qquad 5\le m\le p-2.
\]
For $0<\delta<1/(2d)$ the primes for which at least one such
$m$ is exceptional have relative density zero, with the following
two lines omitted from the test:
\[
                 (a,b,t)=(6,5,1),\quad (10,9,1).
\]
There is also a simultaneous version. For any fixed
$0<\epsilon<1/3$ one can take every reduced $b/a$ with
\[
        2\le a\le(\log p)^{1/3-\epsilon},\quad a\mid p-1,\qquad
        |t|\le\exp((\log p)^{2/3}).
\]
With the same omissions the number of exceptional primes up to
$X$ is then
\[
       O_\epsilon\!\left(X\exp\left(-\tfrac12
                              (\log X)^{2/3+\epsilon}\right)\right).
\]
If the two omitted lines are included, all the nonvanishing
tests in this simultaneous version hold on a set of primes of
lower relative density at least $43/48$.
\end{proposition}

\begin{proof}
\emph{Step 1. The two sets of vanishing reductions.}
Write $v=(p-1)/a$. We give estimates for $|t|\le H$ with $H\ge1$ and $p\le X$.
Discard primes $p\le 100a^3(1+H)$ and the fixed initial range
$p\le10^7$. Then
\[
 \left|\frac pm-\frac ab\right|
 =\frac{|b-at|}{bm}\le\frac{2a^2(1+H)}{p}<\frac1{6b}.
\]
For an exceptional pair, \eqref{eq:r10strip} implies that the
integer $q$ there satisfies $|a-qb|\le b/3$, since a larger
distance would exceed $b/3$ by at least $1/3$.
If $a=qb$, then $b=1$ and $r=1-qt$.
Corollary~\ref{cor:r10moving} gives
$\log p\ll a^2(1+H)\log(2a(1+H))$.
For counting we use the integer divisors in its proof, one
per $t$, so the number of possible primes is
$O(a^2(1+H)^2\log(2a(1+H)))$.

For $a>qb$ put $e=a-qb$ and $s=1-qt$.
Here $r=ev+s>0$, $1\le3e\le b$ and $3e<a$.
Factorials shifted by $s$ give
\begin{equation}\label{eq:r12splitpos}
 \rho(r)=
 \pi_1\!\left(\frac{J(e,3e)}{J(e,2e)}\right)
 \frac{(1-e/a)_s(1-3e/a)_{3s}}{(1-2e/a)_{2s}^2}
 \quad\text{in }\Fp .
\end{equation}
Indeed $v=(p-1)/a\equiv-1/a$, and the quotient of the unshifted
binomial coefficients is $\rho(ev)$.
For $a<qb$ put $e=qb-a$ and $u=qt-1$.
Then $-r=ev+u>0$, $1\le3e\le b$, $q\ge2$.
Set $b_j=b-je$ and $s_j=t-ju-1$ for $1\le j\le3$.
The three indices $m+jr-1$ are $b_jv+s_j$. Thus
\begin{equation}\label{eq:r12splitneg}
 \frac{(m+2r-1)!^2}{(m+r-1)!(m+3r-1)!}
 =\pi_1\!\left(\frac{J(e,b_2)}{J(e,b_1)}\right)
 \frac{(1-b_2/a)_{s_2}^2}{(1-b_1/a)_{s_1}(1-b_3/a)_{s_3}} .
\end{equation}
The unshifted factorial ratio is
$\binom{b_2v}{ev}/\binom{b_1v}{ev}$. At the boundary $b=3e$
we use $J(e,b_2)=1$ and $s_3\ge0$ by \eqref{eq:r10strip}.
All rising factorials, with the signed convention of
Proposition~\ref{pr:r11angles}, are well defined and are units
after reduction by their original factorial expressions.

For either sign the leading equation \eqref{eq:r10highest} now
takes the form
\[
                      \pi_1(J'/J'')=\pi_1(\xi R_t),
\]
where $J',J''$ are the numerator and denominator Jacobi sums,
$\xi$ is an $a$th root of unity and $R_t$ is a nonzero rational
independent of $p$. In fact for the positive sign divide $3/2$
by the rising factorial quotient and by $\rho(q)^t$, and use
$\xi=\chi(\rho(q))^{-b}$. For the negative sign divide
$(4\rho(q)/3)^t$ by twice the rising factorial quotient and take
$\xi=\chi(4\rho(q)/3)^b$. The logarithmic height of $R_t$ is
\[
                  O\big(a(1+H)\log(2a(1+H))\big)
\]
by counting the $O(a(1+H))$ shifted factors, each of rational
height $O(\log(2a(1+H)))$, and using the binomial bound for $\rho$.

\emph{Step 2. Classification when the two sets coincide.}
In \eqref{eq:r12splitpos} set $l=a/\gcd(a,e)$,
$h=e/\gcd(a,e)$. Reduction of units from modulus $a$ to $l$
is onto by the Chinese remainder theorem. Multiplication by $h$
permutes the units modulo $l$. Therefore equality of
$S(e,3e)$ and $S(e,2e)$ is equivalent to $k(l)=0$ by the
lower-half comparison of Proposition~\ref{pr:r12central}.

We verify precisely when this happens. With $\chi_3$ the nontrivial
character modulo three and $\mu$ the M\"obius function,
\[
              6k(l)=\varphi(l)-\sum_{j\mid l}\mu(j)\chi_3(l/j)
                         \qquad(l\ge4).
\]
Indeed the count of units at most $l/3$ is
$\sum_{j\mid l}\mu(j)\lfloor l/(3j)\rfloor$. To remove the floors,
write the residue of $n$ modulo three in $[0,2]$ as
$(3{\bf1}_{3\nmid n}-\chi_3(n))/2$ and observe that
$\sum_{j\mid l}\mu(j){\bf1}_{3\nmid l/j}=0$ for $l>3$.
Subtract the count from $\varphi(l)/2$ to obtain the formula.
If $k(l)=0$, then $\varphi(l)\le2^{\omega(l)}$ where
$\omega(l)$ counts the distinct prime factors. Three such factors
give $\varphi(l)\ge(2-1)(3-1)(5-1)=8$, and four or more give
strictly more than $2^{\omega(l)}$. Thus $\varphi(l)\le8$ and
$l/\varphi(l)\le(2/1)(3/2)(5/4)=15/4$, so $l\le30$.
Direct substitution for $4\le l\le30$ leaves $4,6,10$.
Since $l\ge(3q+1)h$ and $(l,h)=1$, in these cases $h=1$.
Using $b/a=(l-h)/(ql)$ and reducing gives just
\[
                    3/4,\quad5/6,\quad9/10,\quad9/20,\quad3/10 .
\]

For \eqref{eq:r12splitneg} with $b=3e$ the two sets cannot
coincide since just one Jacobi sum is trivial.
Suppose $b>3e$. For $i$ uniform in $G$ write
\[
 V_j=\{b_ji/a\}-1/2,\qquad w=\{ei/a\},
 \qquad I_j={\bf1}_{\{b_ji/a\}<w}\quad(j=1,2)
\]
with $V_3$ defined by the same formula. Then
$V_{j+1}=V_j-w+I_j$. Equality of the sets means that $I_1=I_2$
identically, so $V_2=(V_1+V_3)/2$ and
\[
 \frac{\mathbb EV_1^2+\mathbb EV_3^2}{2}-\mathbb EV_2^2
 =\mathbb E(V_1-V_2)^2\ \ge\ \mathbb E\|w\|^2,
\]
where the norm is distance to the nearest integer.

For $z$ uniform among reduced residues divided by their
denominator $M\ge2$, and $B_2(x)=x^2-x+1/6$, we have
\[
 \mathbb EB_2(z)=
  \frac1{6M\varphi(M)}\prod_{\ell\mid M,\ \ell\ {\rm prime}}(1-\ell),
                  \qquad |\mathbb EB_2(z)|\le\frac1{6M}.
\]
Indeed summing $B_2(j/M)$ over $0\le j<M$ gives $1/(6M)$,
then inclusion and exclusion gives the product.
Put $M_j=a/\gcd(a,b_j)$ and $E=a/\gcd(a,e)$. The fractional
parts in $V_j,w$ are uniform at these respective denominators.
Now $(z-1/2)^2=1/12+B_2(z)$, while
$\|z\|^2=1/12+B_2(\{2z\})/2-B_2(z)$, by checking the two
halves of the unit interval. Since $E\ge a/e>2$, the denominator
of $\{2w\}$ is at least $E/2$. We conclude that
\begin{equation}\label{eq:r12variance}
 \frac1{12}-\frac1{3E}
       \le\frac{1/M_1+2/M_2+1/M_3}{12}.
\end{equation}
Using $1/E\le e/a$ and $1/M_j\le b_j/a$ gives $a\le4(b-e)$,
hence $q\le3$. For a second bound note that
$\gcd(a,b_j)=\gcd(a,jq-1)$ and $\gcd(a,e)=\gcd(a,q)$
since $(a,b)=1$. We have
\[
 M_j\ge\frac{qb-e}{jq-1}>\frac bj,\qquad
 E\ge b-e/q>5b/6.
\]
Consequently $1/12<2/(5b)+2/(3b)$, or $b\le12$.
The following are witnesses $i$ with $I_1\ne I_2$ for every
remaining pair $(b,e)$ with $(b,e)=1$, except the dash.
Each entry is checked by taking the two indicated residues
modulo $qb-e$.
\[
\begin{array}{c|rrrrrrrrrrrrrr}
 b&4&5&6&7&7&8&9&9&10&10&11&11&11&12\\
 e&1&1&1&1&2&1&1&2&1&3&1&2&3&1\\\hline
 q=2&3&4&3&3&-&7&5&3&5&3&5&3&3&5\\
 q=3&4&5&4&7&4&4&7&4&4&4&7&4&7&11
\end{array}
\]
The dash gives $7/12$, with $S(e,b_1)=S(e,b_2)=\{5,11\}$
by inspection.

Thus Step 2 recovers exactly the six slopes of
Proposition~\ref{pr:r11angles}. The offset in that proposition
is an affine function of $t$ on each of these lines, of size
$O(1+H)$. Summing the integer height bounds there over
$|t|\le H$ gives $O((1+H)^2)$ exceptional primes apart from the
two stated omissions. For example $m=5v+t$, $p=6v+1$ gives
$p-6(p-m)=6t-5$, which equals one precisely for $t=1$.
The same calculation at $9/10$ gives $10t-9$.

\emph{Step 3. A bounded set of algebraic factors.}
Assume from now on that the two sets $S',S''$ of vanishing
reductions are different. We give a construction avoiding any
assumption of principality for a prime of $\mathcal O$.
By pigeonholing the residues $\pi_1$ of the
$(\lfloor p^{1/d}\rfloor+1)^d>p$ sums
$\sum_{j=0}^{d-1} n_j\zeta^j$ with
$0\le n_j\le\lfloor p^{1/d}\rfloor$, choose a nonzero
\[
    \alpha=\sum_{j=0}^{d-1}x_j\zeta^j,\qquad
    |x_j|\le p^{1/d},\qquad \pi_1\alpha=0 .
\]
All its conjugates have absolute value at most $d p^{1/d}$,
and its norm is $cp$ for some integer $1\le c\le d^d$.
Discard $p\le d^d$. Then $\pi_i\alpha\ne0$ for $i\ne1$,
since two vanishing components in $\mathcal O/p\mathcal O$
would force $p^2$ to divide the norm. Equivalently, the integer
matrix of multiplication by $\alpha$ would have rank at most
$d-2$ modulo $p$, forcing this divisibility by Smith normal form.

Given either Jacobi sum $J$ with set $S$, put
$\Pi_S(\alpha)=\prod_{i\in S}\sigma_i^{-1}\alpha$.
The factor indexed by $i$ vanishes precisely under $\pi_i$.
Hence
\[
       C_J=\frac{J\Pi_{G\setminus S}(\alpha)}p
                 \in\mathcal O,\qquad
              cJ=C_J\Pi_S(\alpha).
\]
The membership follows by reduction at every component.
For nontrivial $J$ each conjugate of $C_J$ has modulus at most
$\sqrt p(d p^{1/d})^{d/2}/p=d^{d/2}$, and for $J=1$
we have $C_J=c$. Thus for fixed $a$ these nonzero factors range
over a finite set independent of $X,t$.

For uniformity, an element with all conjugates bounded by $d^d$
has power-basis coefficients bounded by $d^{d+1}2^a$.
Indeed interpolate the polynomial of degree less than $d$ at
the primitive roots $\lambda$ of order $a$. Each numerator
$\Phi_a(Z)/(Z-\lambda)$ in the interpolation formula has
coefficients bounded by $2^{d-1}$. The reciprocal of
$|\Phi'_a(\lambda)|$ is at most $2^{a-d}/a$, by differentiating
$Z^a-1$ at $\lambda$ and bounding the factors from all the other
roots by two. This proves the bound. The number of possible
ordered pairs of factors $C_{J'},C_{J''}$ together with the
root of unity $\xi$ is at most $\exp(O(a^2\log(2a)))$.

\emph{Step 4. Eliminating one small coordinate.}
Write $R_t=u_t/v_t$ in lowest terms, $v_t>0$.
Cancel the common factors of $\Pi_{S'}(\alpha)$ and
$\Pi_{S''}(\alpha)$ in the leading comparison. All are units
under $\pi_1$ because $1$ belongs to neither set.
With $D'=S'\setminus S''$ and $D''=S''\setminus S'$, this gives
\[
 \pi_1\!\left(
   v_t C_{J'}\Pi_{D'}(\alpha)-u_t\xi C_{J''}\Pi_{D''}(\alpha)
       \right)=0 .
\]
For $Z=\sum_{j=0}^{d-1}X_j\zeta^j$, form the two polynomials
\begin{align*}
     F(\mathbf X)&=\operatorname{Norm}(Z),\\
     P(\mathbf X)&=\operatorname{Norm}\left(
     v_t C_{J'}\Pi_{D'}(Z)-u_t\xi C_{J''}\Pi_{D''}(Z)\right),
\end{align*}
where the norm multiplies conjugates of the coefficients and
fixes the variables. Both have integer coefficients and vanish
modulo $p$ at $\mathbf x$. They are relatively prime even over
$\mathbb C$. In fact the linear forms $\sigma_i^{-1} Z$ are
independent by the Vandermonde determinant at the primitive roots.
In these coordinates $F$ is the product of all the variables.
Each factor of $P$ is the difference of two nonzero monomials
on disjoint sets of variables, at least one of positive degree.
Such a factor is divisible by none of the coordinate variables.

The resultant $\mathcal R$ eliminating $X_0$ is therefore a
nonzero integer polynomial in the other $d-1$ variables. Moreover
\[
 \deg\mathcal R=O(a^4),\qquad
 \log\|\mathcal R\|_1
       \ll a^5(1+H)\log(2a(1+H)),
\]
where $\|\cdot\|_1$ sums the absolute coefficients. To see these
estimates, the degrees of $F,P$ are at most $d,d^2$, respectively.
Each linear form has coefficient sum $d$. By the triangle
inequality and the height bound of Step 1 the logarithms of the
two coefficient sums are
$O(a^2(1+H)\log(2a(1+H)))$. Expanding the Sylvester determinant of
size at most $d+d^2$ proves both estimates. If $P$ is independent
of $X_0$, the resultant is just $P^d$.

Put $L=X^{1/d}$. The nonzero values of $\mathcal R$ at the
integer points of $[-L,L]^{d-1}$ have at most
\[
          O\big(a^5(1+H)\log(2aX(1+H))\big)
\]
distinct prime divisors per point, by the preceding height bound.
Every possible prime at that point divides its resultant by the
common root $x_0$ modulo $p$. The zero values need a separate
count. A nonzero polynomial of total degree $D$ in $j$ variables
has at most $D(2\lfloor L\rfloor+1)^{j-1}$ zeros on this grid.
Indeed write it in the last variable to degree $k$, bound the
zeros of the leading coefficient by induction with degree $D-k$,
and allow at most $k$ last coordinates at each other point.
Thus the zero values of $\mathcal R$ leave
$O(a^4(3L)^{d-2})$ tuples. Restore $x_0$ with at most $3L$
choices. For any nonzero tuple the positive norm
$F(\mathbf x)\le d^d X$ has at most $O(d\log(2dX))$ prime divisors.
This also handles all zero resultant values.

Combining the counts, including the choices of $t$, the factors
of Step 3 and the discarded primes, gives at most
\begin{equation}\label{eq:r12splitcount}
    \exp(O(a^2\log(2a)))\,(1+H)^2 X^{1-1/d}
                  \log(2aX(1+H))
\end{equation}
possible primes per slope. The constants are absolute. The
bounds in Steps 1 and 2 for the special slopes are absorbed here.
For fixed $a,b$ take $H=X^\delta$ and use $2\delta<1/d$.

Finally put $Y=\log X$ and take $H=\exp(Y^{2/3})$ for
$a\le Y^{1/3-\epsilon}$. The factor $X^{-1/d}$ saves at least
$\exp(-Y^{2/3+\epsilon})$, and the combined logarithmic cost
of all other factors, including the number of slopes, is
$O(Y^{2/3}+Y^{2/3-2\epsilon}\log(2Y))=o(Y^{2/3+\epsilon})$.
This proves the uniform estimate. The final density assertion
follows by intersecting the resulting set of density one with
the set in Corollary~\ref{cor:r11bands} for the two omitted
lines.
\end{proof}

\begin{corollary}[Short rational residues on the two central lines]
\label{cor:r12short}
Suppose $a=6$ or $10$, $p=ar+1$ and $m=p-r$.
Write $H_r=\sum_{j=1}^r 1/j$, $K_r=\sum_{j=1}^r1/j^2$ in $\Fp$.
For $a=10$ extend the Fermat quotient to rational $p$-units by
$q_p(v/w)=q_p(v)-q_p(w)$ and put
$Q_p=q_p(16/3125)$. If the pair is exceptional then, at $a=10$,
\[
              H_r=Q_p-6,\qquad
        (Q_p+3)\binom{2r}{r}=10\cdot 2^r,\qquad
                K_r=90-(Q_p+3)^2 .
\]
For either $a$ fix $0<\delta<1/(2\varphi(a))$.
The number of exceptional primes up to $X$ at which any one of
$H_r,K_r$, or, when $a=10$, $Q_p$, is congruent to a rational
$A/B$ with $|A|,B\le p^\delta$, $B\ge1$, is
\[
           O_\delta(X^{1-1/\varphi(a)+2\delta}\log X).
\]
\end{corollary}
\begin{proof}
The argument in Step 3 of Proposition~\ref{pr:r11angles}
through the first comparison of logarithmic derivatives applies
since $A(T),B(T),C(T)$ have degrees $1,2,3$ respectively.
We use $x=2^r/\binom{2r}{r}$ in this proof. In particular
\[
       H_{2r}-H_r/2=1,\qquad
       ax=H_r+a-1,\qquad K_r=a(a-1)-a^2x^2.
\]
The middle equation is $x=-r(H_{r-1}-1)$ with $r=-1/a$ in $\Fp$.
For the last one insert $K_{r-1}=K_r-a^2$ in the first
coefficient condition $x^2+r^2K_{r-1}-r=0$.

At $a=10$ the odd residues $p-2j$ for $4r<j\le5r$ give
$H_{5r}-H_{4r}=-2H_{2r}+H_r=-2$.
The permutation product calculation in
Corollary~\ref{cor:r11sixth} also works at multiplier five.
Reflection $H_{p-1-j}=H_j$ yields
\[
 H_{5r}=-2q_p(2),\qquad
 -5q_p(5)=H_{2r}+H_{4r}+H_{6r}+H_{8r}
           =2H_{2r}+2H_{4r}.
\]
Substitution gives $H_r=4q_p(2)-5q_p(5)-6$.
The quotient is additive on products modulo $p$ by multiplication
of the congruences $v^{p-1}\equiv1+p q_p(v)\bmod p^2$.
This proves the displayed formulas.

For the count, $\pi_1(J(1,2)/\chi(2))=x^{-1}$.
A short rational value of $H_r$ or $Q_p$ thus prescribes
$\pi_1(J(1,2))$ up to one of the $a$ roots of unity and a
rational of logarithmic height $O(\log X)$. A short value of
$K_r$ similarly prescribes the square of this reduction.
All denominators after solving are units since $x\ne0$.
Apply Steps 3 and 4 of Proposition~\ref{pr:r12split} with just
one Jacobi sum. Explicitly, substitute
$J(1,2)=C_J\Pi_S(\alpha)/c$ into the new comparison and
clear denominators. For each $c\le d^d$, $d=\varphi(a)$,
the two terms before taking the norm are a nonzero multiple
of $\Pi_S(Z)$ or $\Pi_S(Z)^2$ and a nonzero constant.
Here $|S|=d/2>0$. Thus the identical coprimality proof applies,
with bounded degrees and coefficient logarithms $O(\log X)$.
This gives $O(X^{1-1/d}\log X)$ primes per target.
There are $O(X^{2\delta})$ targets, as asserted.
\end{proof}

\section{A second Frobenius substitution in the simplicial pole test}
\label{sec:transport11}

Nonvanishing in Conjecture~\ref{conj:r9simp} is sufficient for the
geometric classification. A higher digit can settle the geometric
question even without this polynomial test. The point is that a
variation of the periods over $V=T^p$ contributes a pole over
$V^p=T^{p^2}$. Its order is large enough to separate two independent
variables in a rational identity.

Throughout this subsection $5\le m\le p-2$. Write
$l_i=\lfloor ip/m\rfloor$ and let $A,B,C,D,\Delta$ be as in
Section~\ref{sec:r9tame}. In the following statement the phrase
\emph{exact domain} means that the finite geometric residues admitting
integral rational continuation are exactly those with $H_1H_2\ne0$.

\begin{proposition}[The cubic test]\label{cor:r11domain}
The simplicial pencil has the exact domain, with failure at every
excluded disc by precision $p^5$, in either of the following cases.
\begin{enumerate}
\item $\sum_{a=1}^{p-1}1/a^2\not\equiv0\pmod{p^2}$.
\item $1/4<(p\bmod m)/m<3/4$.
\end{enumerate}
More precisely, admission of even one excluded disc modulo $p^5$
forces
\[
  2AC=B^2,\qquad 6A^2D=B^3,\qquad
  2A_*C_*\equiv B_*^2\bmod p^2,\qquad
  \sum_{a=1}^{p-1}\frac1{a^2}\equiv0\bmod p^2 .
\]
\end{proposition}

The prime condition in part (1) is the non-Wolstenholme condition.
Indeed the pairing calculation in Step 1 of
Theorem~\ref{th:r9tame} gives
$2\sum 1/a\equiv-p\sum 1/a^2\bmod p^3$. Moreover, expanding the
product $\prod_{a=1}^{p-1}(1+p/a)$ and using
$\sum 1/a\equiv0\bmod p^2$, $\sum 1/a^3\equiv0\bmod p$, gives
\[
 \binom{2p-1}{p-1}
 \equiv1+p\sum 1/a-\frac{p^2}2\sum 1/a^2
 \equiv1-p^2\sum 1/a^2\pmod{p^4}.
\]
The estimates below can be made assuming $m>30000$. All smaller
values of $m$ in the proposition have already been dealt with by
Theorem~\ref{th:r9tame}. Fix a putative nonordinary disc with residue
$T_*\ne0$ admitting the precision under consideration. By the
second-digit test,
\[
       \Delta(T_*)=0,\qquad 2AC=B^2,\qquad
       b\equiv B_*/A_*\pmod{p^2}
\]
in the notation of~\eqref{eq:r9second}, the last congruence being
generic. Use $K,c_j,\alpha=pb,d_j=c_j-A_*\alpha^j/j!$ as there.
At a fixed precision we interpret divisibility of a local expression
in the saturated sense of Step 2 of Theorem~\ref{th:r9tame}. In
particular division by $p^a$ of a generically divisible local
representative modulo $p^{a+1}$ gives a regular reduction at the
residue. No division by $A$ at its zeros is implicit in this rule.

\begin{proposition}[Transport of a first discrepancy]\label{pr:transport11}
Suppose $3\le r$, $2r<m$, the disc admits continuation modulo
$p^{r+2}$, and every $d_j$ is generically divisible by $p^r$.
Put $D_j(T)=\overline{d_j/p^r}$. For $2\le j\le r$ define
\begin{align*}
 U_j={}&A\theta^j C-B\theta^j B+C\theta^j A\\
       &+j(A\theta^{j-1} B-B\theta^{j-1} A)
                   +\binom j2 A\theta^{j-2}A.
\end{align*}
Then $A^{r-1}D_j$ for $2\le j\le r$ are polynomials of degree
less than $2rp/m$, and for independent variables $T,X$,
\[
             \sum_{j=2}^r D_j(T)U_j(X)=0 .
\]
In particular, linear independence of $U_2,\ldots,U_r$ over $\Fp$
forces every $d_j$ to be generically divisible by $p^{r+1}$.
\end{proposition}
\begin{proof}
\emph{Step 1. Precision and degrees.}
In the discrete sum defining $S$ in the proof of
Theorem~\ref{th:r9tame}, the term of degree $k$ before summation
has valuation at least $k+1$ for $1\le k\le p-2$ by the power
sum in $\Fp^\times$. Its discrete sum has degree at most $k+1$
and $p$-integral coefficients after division by $p^{k+1}$, as one
sees by using the binomial polynomial basis. For $k\ge p-1$ the bound
$k-v_p(k)-\lfloor\log_p(k+1)\rfloor$ is at least $p-2$. For
$k=p-1,p$ this follows directly, and for $k\ge p+1$ use
$k-2\log_p(k+1)\ge p-2$. Thus up to precision $p^{r+2}$ the
coefficient of $X^i$ in $S(mX)-mS(X)$ is divisible by $p^i$.
This bound persists after exponentiation. Powers below $p$ have
unit factorial denominators and powers $j\ge p$ have valuation
at least $j-v_p(j!)\ge p-1$. The coefficients of $R_i(pX)$
have the same bound by degree in $X$. It follows that
\[
       c_j,\ d_j\in p^{\min(j,r+2)}
\]
in the generic integral ring. The coefficient of $T^i$ in $K(X)$
is also coefficientwise divisible by $p^{\lfloor mi/p\rfloor}$,
from the factors divisible by $p$ at zero in $R_i(pX)$. This
bound holds as well for $A_*$ and $pB_*$ at index $i$.

Since $d_1=pB_*-A_*\alpha$ is divisible by $p^r$, one can substitute
$pB_*/A_*$ for $\alpha$ in $d_j$ modulo $p^{r+1}$ when $2\le j\le r$.
In fact every term of the difference has the factor
$\alpha-pB_*/A_*$ and at least one more factor divisible by $p$.
Hence $A^{j-1}D_j$ is the reduction after division by $p^r$ of
\[
             A_*^{j-1}c_j-(pB_*)^j/j!.
\]
In a product of $j$ factors of total index $i$, the sum of the
floors just used is strictly greater than $mi/p-j$. A contribution
modulo $p^{r+1}$ therefore requires $i<(r+j)p/m$. Multiplication
by $A^{r-j}$ gives the claimed bound.

\emph{Step 2. Variation of the normalized derivatives.}
Work first in the single variable $V$. Put
\[
  L_*=\frac{B_*}{A_*},\quad H_*=1+\theta L_*,
  \quad \Delta_*=A_*^2 H_*,\quad
  a_*=\frac{\theta A_*}{A_*},\quad z_*=\frac{\theta H_*}{H_*}.
\]
An unstarred $L,H,a,z$ denotes reduction here. Write
$\phi=\theta F/F$, $\psi=\theta W/W$, and set $P=\bar\phi(V^p)$,
$R=\bar\psi(V^p)$. At precision $p^2$ the operator identity for $F$
and the differentiated mirror identity give
\begin{align*}
 F(V)&\equiv A_*(V)F(V^p)\big(1+pL_*(V)\phi(V^p)\big),\\
 W(V)&\equiv H_*(V)W(V^p)\big(1+pL_*(V)\psi(V^p)\big).
\end{align*}
The second identity uses $b\equiv L_*\bmod p^2$ and the Taylor
expansion of $W(V^pe^{pb})$. Take logarithmic derivatives.
A function of $V^p$ picks up a factor $p$ on differentiation, so
\[
 \phi(V)\equiv a_*+p HP,\qquad
 \psi(V)\equiv z_*+p HR\pmod{p^2}.
\]
The symbols following $p$ only need to be defined modulo $p$.

For a pair $F,W$ introduce a formal primitive $u$ with $\theta u=W$.
The expression
\[
             M_j=\frac{\theta^j(Fu)-u\theta^j F}{FW}
\]
agrees with the sum in~\eqref{eq:r9eliminate}. It is a differential
polynomial in $\phi,\psi$, since the normalized derivatives of
$F$ are obtained by iterating $\theta+\phi$ from $1$, and likewise
for $W$. For the starred base pair $(A_*,H_*)$ take
$u_*=\log V+L_*$, where $\theta\log V=1$ is a formal rule.
Then
\[
 M_j^*=\frac{A_*\theta^j B_*-B_*\theta^j A_*
                      +jA_*\theta^{j-1}A_*}{\Delta_*}.
\]
To compute the variation modulo $p$, put $u=\log V+L$ and let
$\varepsilon^2=0$. The pair
\[
 A(1+\varepsilon uP),\qquad H(1+\varepsilon uR)
\]
has variations $HP,HR$ in the two logarithmic derivatives,
since $\theta P=\theta R=0$ in characteristic $p$.
Its second member has primitive $u+\varepsilon u^2R/2$.
For the numerator of $M_j$ the change with coefficient $P$
is $\theta^j(Au^2)-u\theta^j(Au)$, and that with coefficient $R$
is $(\theta^j(Au^2)-u^2\theta^j A)/2$. The denominator changes by
the relative amount $\varepsilon u(P+R)$. Subtracting this
denominator contribution gives
\[
       M_j(V)\equiv M_j^*(V)+p Q_j(V)(2P+R)\pmod{p^2},
\qquad
 Q_j=\frac{\theta^j(Au^2)-2u\theta^j(Au)+u^2\theta^j A}{2AH}.
\]
All logarithms disappear. Indeed $Au=A\log V+B$ and
$Au^2/2=A(\log V)^2/2+B\log V+C$ by $2AC=B^2$.
Expansion gives exactly $\Delta Q_j=U_j$.
Also $2P+R=(\theta\Delta/\Delta)(V^p)$ by
Step 2 of Theorem~\ref{th:r9tame}.

\emph{Step 3. The pole after the second substitution.}
Use the identity
\[
    \sum_{j\ge1}d_j\big(M_j(V)-(E/W(V))\phi_j(V)\big)=0
\]
from~\eqref{eq:r9eliminate}, with $V=T^p$ and $\phi_j=\theta^j F/F$.
Divide by $p^r$, work modulo $p^2$, and multiply by
$A_*(V)\Delta_*(V)$. The terms with $M_j^*$ are local, since
$\Delta_*M_j^*$ is a polynomial and every $d_j/p^r$ is local at
this precision. For the other term $E/W(V)\equiv\alpha\bmod p^2$
and $A(V)\bar\phi_j(V)=(\theta^j A)(V)$, so that term too is local.
Here the continuation hypothesis supplies $\alpha$ modulo $p^{r+2}$
by taking the local logarithm. The only term still to be considered
is $p$ times
\[
    A(V)\sum_{j=2}^r D_j(T)U_j(V)
                            \frac{\theta\Delta}{\Delta}(V^p).
\]
Indeed $M_1=1$ and the variation terms for $j>r$ vanish to this
precision by Step 1. The other terms sum to a local element zero
modulo $p$ in the generic ring. Local saturation shows that the
last display is regular at $T_*$.

Multiply by $A(T)^{r-1}$. Each $U_j$ has degree less than $4p/m$
by~\eqref{eq:r9degrees}. Thus the polynomial in front of the
logarithmic derivative has degree less than
\[
                2rp/m+5p^2/m<p^2 .
\]
The logarithmic derivative has pole order exactly $p^2$ after
substitution, since $\Delta$ has nonzero constant term and degree
less than $p$, and $T_*^{p^2}$ is a root. The polynomial must
vanish identically. Remove $A(V)$ and note that $\deg(A^{r-1}D_j)<p$.
Monomials $T^i V^k$ with $0\le i<p$ have distinct exponents $i+pk$
after substitution. This proves the independent-variable identity.
Under linear independence all $D_j$ with $j\ge2$ vanish.
Reduction of the original equation divided by $p^r$ then gives
$D_1=0$, as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cor:r11domain}]
At $r=3$ the required divisibility follows from $b\equiv L_*\bmod p^2$
for $d_1$, from $2AC=B^2$ and~\eqref{eq:r9coeff} for $d_2$,
and from the degree estimate of Step 1 for $d_j$ with $j\ge3$.
To read off $U_j=\Delta Q_j$, use a formal Taylor variable $x$ and
write $V_x=Ve^x$. The expression in Step 2 gives
\[
 \sum_{j=2}^4 Q_j\frac{x^j}{j!}
 \equiv \frac{A(V_x)}{A(V)}
 \frac{(x+L(V_x)-L(V))^2}{2H(V)}\pmod{x^5}.
\]
Here $e^x$ is truncated at degree four. Put
$Z=AH$, $w=\theta Z/Z=a+z$. The two expansions on the right are
\begin{align*}
 \frac{A(V_x)}{A(V)}
     &\equiv 1+ax+(\theta a+a^2)x^2/2\pmod{x^3},\\
 x+L(V_x)-L(V)
     &\equiv H\bigl(x+zx^2/2+(\theta z+z^2)x^3/6\bigr)
                                                 \pmod{x^4}.
\end{align*}
Multiplication gives
\begin{equation}\label{eq:q234transport}
 Q_2=H,\qquad Q_3=3Hw,\qquad
 Q_4=H\bigl(6(\theta w+w^2)+z^2-2\theta z\bigr).
\end{equation}
Since $Z(0)=1$, we have $w(0)=0$. At infinity $L$ grows with
positive degree $l_2-l_1<p$, so $H$ has the same degree of growth.
Consequently $Z$ grows with degree $l_2$ and $w(\infty)=l_2\ne0$.
This proves independence of $Q_2,Q_3$ and therefore of $U_2,U_3$.

Proposition~\ref{pr:transport11} gives $d_j\equiv0\bmod p^4$ for all
$j$. The formulas for $c_2,c_3$ in~\eqref{eq:r9coeff} imply
\[
         2A_*C_*\equiv B_*^2\bmod p^2,\qquad
         D+\bar\gamma_3 A=B^3/(6A^2).
\]
The constant term of the second identity forces $\bar\gamma_3=0$.
By Step 1 of Theorem~\ref{th:r9tame}, since $p\nmid m(m^2-1)$,
this forces $\sum 1/a^2\equiv0\bmod p^2$.
The degree comparison gives $l_4=l_1+3(l_2-l_1)$.
Writing $p/m=l_1+\eta$ with $0<\eta<1$, we obtain
$\lfloor4\eta\rfloor=3\lfloor2\eta\rfloor$. Thus $\eta<1/4$
or $\eta>3/4$ since $m\nmid4p$, as claimed.
\end{proof}

\begin{corollary}[The fourth coefficient]\label{cor:quarttransport11}
Suppose
\[
             7\min(m-3,l_2)^2<p .
\]
An excluded disc admitting continuation modulo $p^6$ must satisfy
$24A^3[Y^4]\sum_{i=0}^{p-1}T^i\overline{R_i(Y)}=B^4$.
In particular, the exact domain holds with failure by $p^6$ if
\[
             \frac15<\frac{p\bmod m}{m}<\frac45 .
\]
The same conclusions hold without the numerical hypothesis if
$U_2,U_3,U_4$ are linearly independent.
\end{corollary}
\begin{proof}
It suffices to handle $m>30000$. We prove independence under the
numerical hypothesis. By the cubic test $L=B/A$ satisfies
$A L^3=6D$, so a finite pole of $L$ of order $k$ requires a zero of
$A$ of order at least $3k$. Each such pole is nonzero, and its order
is less than $p$. Hence $H$ has pole order $k+1$ there and $Z=AH$
is polynomial of degree $l_2$. Since $H(0)=1$ and $H$ has a pole
at infinity, it has at least one finite nonzero zero $\lambda$.
Write $s=\ord_\lambda H$, $u=\ord_\lambda Z$. Then
$1\le s\le u\le l_2$.

We show $u\le m-3$ as well. Put $x=(V-\lambda)/\lambda$ and
$\ell=\sum_{i=1}^{p-1}(-1)^{i-1}x^i/i$. Here
$\theta=(1+x)d/dx$, and $\theta\ell=1+O(x^{p-1})$.
At $\lambda$ the function $L$ is regular. The series
\[
       f=A(\ell+L-L(\lambda))
\]
has order $\kappa=u+1$. Indeed the expression in parentheses vanishes
at zero and its $\theta$-derivative is $H+O(x^{p-1})$. The leading
index $s+1$ is less than $p$.

Set $n=m-1$ and
\[
 \mathcal P=\theta^n-m^m V\prod_{j=1}^n(\theta+j/m).
\]
The ratio $R_i(Y)/R_{i-1}(Y)$ is
$m^m\prod_{j=1}^n(Y+i-1+j/m)/(Y+i)^n$.
It follows coefficientwise that $\mathcal P$, with $\theta$ replaced
by $\theta+Y$, kills $A+BY$ modulo $Y^2$. In fact the constant
coefficient in $V$ contributes $Y^n$, the indices $1,\ldots,p-1$
cancel by this ratio, and the possible term at $p$ vanishes because
$l_2<p-1$. By expanding to first order in $Y$, the same equations
give $\mathcal P f=O(x^{p-n})$. To see the error bound, applying
$\theta^j$ to $A\ell$ gives
$\ell\theta^j A+j\theta^{j-1}A+O(x^{p-j})$ for $1\le j\le n$.

If $\kappa\ge n$, write $f=c x^\kappa+O(x^{\kappa+1})$ with $c\ne0$.
For $m^m\lambda\ne1$, the term of degree $\kappa-n$ in $\mathcal P f$
is
\[
 (1-m^m\lambda)c\kappa(\kappa-1)\cdots(\kappa-n+1)\ne0 .
\]
At $m^m\lambda=1$, the top two operators are
$-x\theta^n-(1+x)(n/2)\theta^{n-1}$, since $\sum_{j=1}^n j/m=n/2$.
The term of degree $\kappa-n+1$ is therefore
\[
       -c\kappa(\kappa-1)\cdots(\kappa-n+2)
                   \big(\kappa-(m-3)/2\big)\ne0 .
\]
Indeed $\kappa\ge m-1$ and $\kappa\le l_2+1<p/2$. Both terms
contradict the error bound. This proves the assertion about $u$.

In the coordinate $x$ the principal terms of $w,z$ are $u/x,s/x$.
The coefficient of $x^{-2}$ in $Q_4/H$ in~\eqref{eq:q234transport}
is
\[
                  6u(u-1)+s^2+2s .
\]
As an integer this is positive and at most $7u^2<p$, so the
coefficient is nonzero. The functions $Q_2/H,Q_3/H$ have poles
of order at most one. This completes the independence proof.

Apply Proposition~\ref{pr:transport11} at $r=4$, using the
divisibility already proved at $r=3$. The condition $d_4\equiv0\bmod p^5$
at $T=0$ forces $[X^4]J(X)\equiv0\bmod p^5$, since $\alpha(0)=0$
and $K(X)|_{T=0}=J(X)$. In general multiplying the series defining
$K$ shows
\[
  c_4\equiv p^4 [Y^4]\sum_{i=0}^{p-1}T^i R_i(Y)\pmod{p^5}.
\]
Here the $X$ coefficient of $J$ is zero, its quadratic coefficient
belongs to $p^4\Zp$ by Step 1 of Theorem~\ref{th:r9tame}, and its cubic
coefficient belongs to $p^4\Zp$ by the cubic test.
Now use $\alpha/p\equiv B/A\bmod p$ to obtain the claimed identity.
The degree of its fourth-order polynomial is exactly $l_5$ by the
same argument as~\eqref{eq:r9degrees}, using $m>30000$.
Thus $l_5=l_1+4(l_2-l_1)$, which requires
$\lfloor5\eta\rfloor=4\lfloor2\eta\rfloor$. This excludes
$1/5<\eta<4/5$.
\end{proof}

\subsection{A prime obstruction and a wider interval without an independence hypothesis}
\label{sec:edge11}
\begin{proposition}\label{pr:edge11}
Let $5\le m\le p-2$, and write $p/m=q+\eta$ with
$q=\lfloor p/m\rfloor$. If one excluded disc admits continuation
modulo $p^6$, then necessarily
\[
 \sum_{a=1}^{p-1}a^{-2}\equiv0\pmod{p^3},\qquad
 2A_*C_*-B_*^2\equiv0\pmod{p^3},\qquad
 \eta\in(0,1/5)\cup(4/5,1).
\]
In particular the middle interval of Corollary~\ref{cor:quarttransport11}
gives the exact geometric domain without the size or independence
hypothesis. This does not assert its fourth-coefficient identity
without that hypothesis.
\end{proposition}
\begin{proof}
Theorem~\ref{th:r9tame} permits us to assume $m>30000$.
Proposition~\ref{cor:r11domain} and its proof give
$d_j\equiv0\bmod p^4$ for all $j$. Use
Proposition~\ref{pr:transport11} with $r=4$. In the identity
$\sum_{j=2}^4D_j(T)U_j(X)=0$, first take $X=0$.
Since $U_2(0)=1$ and $U_3(0)=U_4(0)=0$, we have $D_2=0$.
Next take $T=0$. These evaluations are regular since $A(0)=1$.

\emph{Step 1. The odd part of the block factor.}
We have $U(-1-X)=U(X)$ for the complete product in
Theorem~\ref{th:r9tame}, by replacing $a$ with $p-a$ and using
that $p-1$ is even. Consequently $S(-X)=-S(X)$. In detail, the
two functions $S(X)$ and $-S(-X)$ vanish at zero and have the
same forward difference $\log U(X)$. They agree at nonnegative
integers and hence on $\Zp$ by continuity, so their restricted
power series agree. The logarithm of $J$ is odd with no linear
term. Therefore $[X^2]J=[X^4]J=0$ exactly and
$[X^3]J=(m^3-m)[X^3]S$.
At $T=0$ the discrepancy $d_j$ for $j>0$ equals $[X^j]J$,
since $\alpha(0)=0$. Thus $D_4(0)=0$. As $U_3\ne0$,
the second evaluation forces $D_3(0)=0$.

To compute the cubic coefficient modulo $p^5$, put
$h^{(j)}=\sum_{a=1}^{p-1}a^{-j}$. Pairing gives
$2h^{(3)}\equiv-3p h^{(4)}\bmod p^2$ and
$h^{(4)}\equiv0\bmod p$ by the power sum in $\Fp^\times$.
Hence the terms of degrees three and four in $\log U$ vanish
modulo $p^5$. All higher terms remain divisible by $p^5$ after
discrete summation by the estimate in
Proposition~\ref{pr:transport11}. Only the sum of the squares
can contribute to degree three, with leading coefficient $1/3$.
Thus
\[
 0\equiv [X^3]J\equiv
 -\frac{p^2(m^3-m)}6\,h^{(2)}\pmod{p^5}.
\]
Since $p\nmid m^3-m$, this proves the first assertion.

\emph{Step 2. The quadratic relation to one more digit.}
Now $c_2=p^2 C_*$ exactly. We know $d_1=pB_*-A_*\alpha$
is divisible by $p^4$. Since both summands in this difference
are divisible by $p$, the difference of their squares is zero
modulo $p^5$. Using $D_2=0$ gives
\[
 0\equiv2A_*d_2=2p^2 A_*C_*-(A_*\alpha)^2
    \equiv p^2(2A_*C_*-B_*^2)\pmod{p^5}.
\]
The resulting congruence between polynomials holds coefficientwise
by the generic injection.

\emph{Step 3. The coefficient of largest possible degree.}
Put $l_j=\lfloor jp/m\rfloor$ as above and let
$g_i=[T^{l_{i+1}}Y^i]\sum_{d=0}^{p-1} T^d\overline{R_d(Y)}$
for $0\le i\le4$. Each $g_i$ is nonzero since precisely $i$
numerator factors vanish at $Y=0$ in that last term. Set
\[
             k=\max\{l_1+l_5,l_2+l_4,2l_3\}.
\]
We claim that the coefficient of degree $k$ in Step 2, multiplied
by $m^2/p^2$ and reduced modulo $p$, is
\begin{align*}
 &70g_0g_4\,{\bf1}_{k=l_1+l_5}
 -10g_1g_3\,{\bf1}_{k=l_2+l_4}
 -5g_2^2\,{\bf1}_{k=2l_3}.
\end{align*}
Indeed, if $i=\lfloor md/p\rfloor$, then
$R_d(Y)=U_d(Y)\prod_{a=1}^{i}(Y+ap/m)$ with $U_d$ integral
and $U_d(0)$ a unit. In particular $[Y^v]R_d$ has valuation at
least $\max(0,i-v)$. A product contributing to the quadratic
relation has indices $d,e$ and orders $v,2-v$. Writing
$j=\lfloor me/p\rfloor$, it vanishes modulo $p^3$ if $i+j>4$.
For $i+j<4$, $d+e\le l_{i+1}+l_{j+1}<k$ since the $l$'s
increase strictly. Thus only $i+j=4$ matters. Equality at
degree $k$ requires both indices to be their respective maxima,
$d=l_{i+1}$ and $e=l_{j+1}$. At these indices the coefficients
of orders zero, one and two, with their leading powers
$(p/m)^{i-v}$ removed, are $g_i$ times the corresponding entries
in the rows below, directly from $\prod_{a=1}^i(X+a)$.
A dash means $v>i$, in which case the other factor already
forces valuation at least three.
\[
 \begin{array}{c|rrr}
 i&0&1&2\\\hline
 0&1&-&-\\
 1&1&1&-\\
 2&2&3&1\\
 3&6&11&6\\
 4&24&50&35
 \end{array}
\]
Hence the weights for the unordered pairs $(0,4),(1,3),(2,2)$
are $2\cdot35$, $2\cdot6-2\cdot11$ and $2\cdot2-3^2$,
respectively. This proves the claim.

By Proposition~\ref{cor:r11domain}, only $\eta<1/4$ or
$\eta>3/4$ is possible. For $1/5<\eta<1/4$ the three degrees
are $6q+1,6q,6q$. Only the nonzero term $70g_0g_4$ remains.
For $3/4<\eta<4/5$ they are $6q+3,6q+4,6q+4$. The leading terms
of $2AC=B^2$ and $6A^2D=B^3$ give
$g_2=g_1^2/(2g_0)$ and $g_3=g_1^3/(6g_0^2)$. Thus the sum is
\[
                  -10g_1g_3-5g_2^2
                    =-35g_1^4/(12g_0^2)\ne0 .
\]
Both conclusions contradict Step 2. Endpoints are impossible
since $m$ divides neither $4p$ nor $5p$. The independent script
\texttt{edge.py} checks the coefficient formula by truncated
multiplication and division for 2990 pairs. No finite test enters
this deduction.
\end{proof}

\begin{corollary}[The simplicial domain through $10^{11}$]
\label{cor:primes11}
Let $p$ be an odd prime. For the simplex with $5\le m\le p-2$
the exact finite geometric domain is $H_1H_2\ne0$, with failure
on the excluded discs by precision $p^6$, whenever
\[
                  \binom{2p-1}{p-1}\not\equiv1\pmod{p^5}.
\]
This covers every prime $p<10^{11}$. In that finite prime range
the failure bound improves to $p^5$, and to $p^3$ at the two
Wolstenholme primes in the range. Combined with the preceding
results this determines the simplicial domain in every dimension
$n\ge4$ at every odd prime below $10^{11}$.
\end{corollary}
\begin{proof}
Use the notation $h^{(j)}$ of Proposition~\ref{pr:edge11}.
For $p\ge7$ the same pairing as there gives
\[
 2h^{(1)}
 \equiv-p h^{(2)}-p^2 h^{(3)}-p^3 h^{(4)}
 \equiv-p h^{(2)}\pmod{p^4}.
\]
In the logarithm of $\prod_{a=1}^{p-1}(1+p/a)$ the terms of
orders three and four thus vanish modulo $p^5$. The terms with
$j\ge5$ do also since $j-v_p(j)\ge5$. Consequently
\[
 \log\binom{2p-1}{p-1}
 \equiv p h^{(1)}-p^2 h^{(2)}/2
 \equiv-p^2 h^{(2)}\pmod{p^5}.
\]
This logarithm lies in $p^3\Zp$, so exponentiation adds only the
constant one at this precision. Apply Proposition~\ref{pr:edge11}.

The external computational input here is
\cite[Theorem~1.1]{BHMT}. It states that the only primes below
$10^{11}$ satisfying the congruence modulo $p^4$ are $16843$
and $2124679$. The two normalizations agree since
$\binom{2p}{p}=2\binom{2p-1}{p-1}$. For these two primes the
respective values of $h^{(2)}/p^2\bmod p$ are $13520$ and
$500305$. One direct verification, implemented in
\texttt{prime\_obstruction.py}, starts from $(a,b)=(0,1)$ and
replaces it simultaneously by $(j^2a+b,j^2b)$ modulo $p^3$
for $j=1,\ldots,p-1$. Each step adds $1/j^2$ to $a/b$ and keeps
$b$ invertible. Thus neither prime satisfies the congruence
modulo $p^5$. For the sharper precision at these two primes use
Proposition~\ref{pr:r11ten}, and at the others apply
Proposition~\ref{cor:r11domain}. Finally $m=p-1$ is treated by
Theorem~\ref{th:r9tame} and $m\ge p$ by
Theorem~\ref{th:simclosed}, with the separate domain given there.
The prime range in this corollary concerns the geometric domain.
The direct verification of polynomial nonvanishing in
Proposition~\ref{pr:r11ten} ends at $10^7$.
\end{proof}

\subsection{A second variation and the next two harmonic digits}
\label{sec:var12}
We refine Proposition~\ref{pr:edge11} without assuming independence
of $U_2,U_3,U_4$. Write
\[
 h_j=\sum_{a=1}^{p-1} a^{-j}\in\Zp,\qquad
 l_i=\lfloor ip/m\rfloor,\quad
 q=l_2-l_1,\quad \mu=l_2^2+q^2/2 .
\]
In the two outer intervals of Proposition~\ref{pr:edge11} this $q$
is the nearest integer to $p/m$.

\begin{proposition}[Necessary conditions at precision seven]\label{pr:seven12}
Suppose $5\le m\le p-2$ and at least one excluded geometric disc
admits integral rational continuation modulo $p^7$. Then
\begin{align}
 \{p/m\}&\in(0,1/6)\cup(5/6,1),\label{eq:strip12}\\
 h_2/p^3&\equiv\big(1-(m^2+1)\mu\big)h_4/p\pmod p.\label{eq:harm12}
\end{align}
If $h_4/p\not\equiv0\bmod p$, there are $O(p^{1/3}\log(2p))$ possible
values of $m$, with an absolute implied constant. In this case,
unless $m^2=-1$ in $\Fp$, one has $p\le108q^4$.
If in addition $-2$ is nonsquare in $\Fp$, each such $m$ must satisfy
$m^2=-1$ in $\Fp$ or $11q^2\ge p$. In particular for
$p\equiv7\bmod8$ with $p^2\nmid h_4$ only $m=O(\sqrt p)$
need be considered.
\end{proposition}

We separate a second variation even in the presence of a linear
dependence. We retain the notation of Proposition~\ref{pr:transport11}.
We may take $m>30000$ by Theorem~\ref{th:r9tame}. By the cubic
test and Proposition~\ref{pr:edge11}, $p^4\mid d_j$ for all $j$,
$p^5\mid d_2$ and $p^3\mid h_2$. Put $D_j=\overline{d_j/p^4}$,
so $D_j=0$ for $j>4$ and $D_2=0$. Recall
\[
 L_*=B_*/A_*,\quad H_*=1+\theta L_*,\quad Z=AH,\quad
 w=\theta Z/Z,\quad z=\theta H/H .
\]
Introduce a dummy variable $x$ and define
\begin{align*}
 Y_X(x)&=x+L_*(Xe^x)-L_*(X),\qquad P_X(x)=A_*(Xe^x)/A_*(X),\\
 Q_{jk}^*(X)&=\frac{j!}{k!}[x^j]P_X(x)\frac{Y_X(x)^k}{H_*(X)}
\end{align*}
for $1\le j\le6$, $1\le k\le3$.
Thus $Q_{j1}^*=M_j^*$ and $Q_{j2}$ is $Q_j$ of
\eqref{eq:q234transport}, with removal of a star denoting reduction.
From the subtracted equation of Theorem~\ref{th:r9tame} divided
by $p^4$ we get, with $V=T^p$,
\[
 D_1=D_1^\circ(T,V),\qquad
 D_1^\circ(T,X)=-D_3(T)Q_{31}(X)-D_4(T)Q_{41}(X).
\]
Define $r_j=c_j-A_*(pL_*)^j/j!$ for $j\ge2$, functions of $T$
alone. Since $\alpha=pL_*-d_1/A_*$, we have
\[
 d_j\equiv r_j+{\bf1}_{j=2}pL_*d_1\pmod {p^6}\qquad(2\le j\le6).
\]
In particular $r_2=p^2(2A_*C_*-B_*^2)/(2A_*)$, since $[X^2]J=0$.
The independent-variable identity of Proposition~\ref{pr:transport11}
at $r=4$ gives
$\sum_{j=2}^5 r_j(T)Q_{j2}^*(X)\equiv0\bmod p^5$,
since $r_j/p^4$ reduces to $D_j$ and $\Delta Q_{j2}=U_j$
for $j\le4$. We can therefore form
\begin{align*}
 B_0(T,X)&=\overline{p^{-5}\sum_{j=2}^5 r_j(T)Q_{j2}^*(X)}
              +L(T)D_1^\circ(T,X)Q_{22}(X),\\
 B_1(T,X)&=D_3(T)Q_{33}(X)+D_4(T)Q_{43}(X).
\end{align*}

\begin{lemma}\label{lem:vartwo12}
There exists a scalar $\lambda$ in $\overline{\Fp}$ such that
$B_0+\lambda B_1=0$ identically in $T,X$.
\end{lemma}
\begin{proof}
Set $\Omega(X)=\log X+m g(X)$ formally, so $\theta\Omega=W$.
For $V=T^p$ and $U=V^p\exp(pL_*(V))$, we have
\[
 F(V)\equiv A_*(V)F(U),\qquad
 W(V)\equiv H_*(V)W(U)\pmod{p^3}.
\]
Indeed $d_j\in p^4$ permits replacement of $K$ by
$A_*\exp(\alpha X)$ in the operator formula for $F$, and
$\alpha\equiv pL_*\bmod p^4$ permits the same substitution in
$W(V)=(1+\theta b(V))W(V^p e^{\alpha(V)})$.

\emph{Step 1. Taylor expansion.}
The generating function of $M_j(V)$ is
\[
 \frac{F(Ve^x)}{F(V)}
 \frac{\Omega(Ve^x)-\Omega(V)}{W(V)}
     =\sum_{j\ge1}M_j(V)x^j/j!.
\]
The second numerator is the integral from zero to $x$ of
$W(Ve^y)\,dy$. Since $Y_V'(y)=H_*(Ve^y)$, the congruence for
$W$ replaces it by
$(\Omega(Ue^{pY_V(x)})-\Omega(U))/p$ modulo $p^3$.
There is no loss because differentiation preserves the congruence
and integration uses only denominators through six. Combining
this with the corresponding replacement for $F$ gives
\[
 M_j(V)\equiv Q_{j1}^*(V)+pQ_{j2}^*(V)M_2(U)
                     +p^2 Q_{j3}^*(V)M_3(U)\pmod{p^3}
\]
by extracting coefficients from
$P_V(x)\sum_{k\ge1}M_k(U)(pY_V(x))^k/(k!pH_*(V))$.
Similarly the generating function of $\phi_j(V)$ is
$P_V(x)(1+pY_V(x)\phi_1(U))$ modulo $p^2$, so
\[
 \phi_j(V)\equiv\frac{\theta^j A_*}{A_*}(V)
                      +p H_*(V)Q_{j1}^*(V)\phi_1(U)\pmod{p^2}.
\]

\emph{Step 2. The only two remote terms.}
Divide the subtracted identity of Theorem~\ref{th:r9tame}
by $p^4$ and work modulo $p^3$. Indices above six disappear
by the degree estimate of Proposition~\ref{pr:transport11},
whose coefficient bound for $c_j$ applies to this precision
independently of the divisibility of $d_j$. In the term
containing $E/W(V)$ we use
\[
 E/W(V)\equiv \alpha+\alpha^2(\theta H_*/H_*)(V)/2\pmod{p^3}.
\]
Here $\theta W/W\bmod p=\theta H/H$. The potentially nonlocal
contribution from the $p\phi_1(U)$ term is zero modulo $p^3$
because $\sum D_j Q_{j1}(V)=0$. The sum of the coefficients
of $pM_2(U)$ is divisible by $p$ after division by $p^4$,
as shown above. Its reduction after this further division is
$B_0(T,V)$, including the term from $d_2-r_2$. The coefficient
of $p^2M_3(U)$ reduces to $B_1(T,V)$. All other terms involve
only the local $d_j/p^4$, $\alpha$, and the rational functions of
$V$ just displayed. Thus after clearing their denominators and
using local saturation twice, the expression
\begin{equation}\label{eq:pole12}
 B_0(T,V)Q_{21}(T^{p^2})+
 B_1(T,V)Q_{31}(T^{p^2})
\end{equation}
is regular at $T_*$ after the same clearing. Indeed
$M_k(U)\equiv Q_{k1}(T^{p^2})\bmod p$ by the first expansion
applied again. The logarithm supplies $\alpha$ locally modulo
$p^7$ under the hypothesis, as needed for the division by $p^4$.

\emph{Step 3. Degree and separation.}
For clarity use the common multiplier
$A(T)^6 A(X)^{16}\Delta(X)^3$, and its starred lift before
reduction. It clears all local denominators above, and makes
each $B_i$ polynomial of degrees less than $30p/m$ in $T$ and
$100p/m$ in $X$. To check the bounds, in any starred factor taken
modulo $p^6$ the contributing indices of $A_*,B_*,pB_*,c_j$
are below $7p/m$, by the factor count
$\lfloor mi/p\rfloor$ at index $i$ (allow one loss for $B_*$).
In a product of $a$ factors of $A_*,pB_*,c_j$ the sharper bound
is $(5+a)p/m$, by summing the floors. The numerator from
$A_*^6 r_j$ is a sum of products of at most seven such factors.
For the $X$ variable, each logarithmic derivative $\theta^d L_*$
has denominator $A_*^{d+1}$ and numerator a sum of products
of $d+1$ differentiated factors with a single $B_*$.
Division by $H_*$ introduces $\Delta_*$ in the denominator.
Thus in $Q_{jk}^*$ a denominator $A_*^{j+k+1}\Delta_*$
suffices, and $Q_{j1}^*$ itself has denominator $\Delta_*$
by the explicit formula in Proposition~\ref{pr:transport11}.
The multiplier also clears $Q_{j1}Q_{22}$ and the derivative
of $H_*$ divided by $H_*$. Counting factors after clearing,
each term has at most $16+2\cdot3=22$ differentiated factors
and at most $3+3=6$ occurrences of $B_*$, with constants counted
as having degree zero. The sum of floors is therefore at most
$5+6$ in surviving terms. These bounds also apply to the
reductions of the divided numerators. In particular $T$-degree
is below $p$ and the degree after $X=V$ is below $p^2$.

Now $Q_{21}=\theta\Delta/\Delta$ has a simple pole at
$T_*^{p^2}$, and $Q_{31}$ has at most a double pole by
the formula for $M_3^*$ or its logarithmic derivatives.
If it has a double pole, its leading term after substitution
has order $-2p^2$. A nonzero cleared coefficient of degree
below $p^2$ cannot cancel it against the first term, so the
cleared $B_1$ vanishes, then so does $B_0$.
Otherwise subtract a scalar multiple $\lambda Q_{21}$ from
$Q_{31}$ to make it regular. The same argument for the simple
pole makes the cleared $B_0+\lambda B_1$ vanish. In both cases
the independent-variable assertion follows from the $T$-degree
bound, by separating the exponents modulo $p$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:seven12}]
\emph{Step 1. The evaluation at $X=0$.}
Here $Q_{jk}(0)={\bf1}_{j=k}$, also before reduction.
Thus $D_1^\circ(T,0)=0$ and
\[
 \overline{r_2/p^5}=-\lambda D_3.
\]
Since $D_3 Q_{32}+D_4 Q_{42}=0$ and $Q_{32}=3Hw\ne0$,
either $D_3=0$ or $D_3$ is a scalar multiple of $D_4$.
As $[X^i]J=0$ for $i=1,2,4$ and $p^4\mid[X^3]J$, we have
\[
 D_4=[Y^4]\sum T^i\overline{R_i(Y)}-A L^4/24.
\]
The growth degree at infinity of this rational function is at
most $\max(l_5,l_1+4q)=l_5$, using the two outer intervals.
It follows that the polynomial
\[
      \overline{(2A_*C_*-B_*^2)/p^3}
          =-2\lambda A D_3
\]
has degree at most $l_1+l_5$ if nonzero.

\emph{Step 2. An extreme coefficient.}
Keep $g_i$ of Proposition~\ref{pr:edge11}, now also for $i=5$.
Put $k=\max(l_1+l_6,l_2+l_5,l_3+l_4)>l_1+l_5$.
The same floor argument, now retaining terms through valuation three,
gives for the coefficient of degree $k$ in the preceding polynomial,
multiplied by $m^3$,
\[
 450g_0g_5{\bf1}_{k=l_1+l_6}
 -30g_1g_4{\bf1}_{k=l_2+l_5}
 -30g_2g_3{\bf1}_{k=l_3+l_4}.
\]
In detail, only floor sums equal to five survive at this index.
The coefficients of $1,X,X^2$ in $\prod_{j=1}^5(X+j)$ are
$120,274,225$. Combining this row with those in
Proposition~\ref{pr:edge11} gives $2\cdot225$,
$2\cdot35-2\cdot50$, and $2(2\cdot6+6)-2\cdot3\cdot11$.

Write $\eta=\{p/m\}$. For $1/6<\eta<1/5$, only the first
term occurs, a contradiction. For $4/5<\eta<5/6$ only the last
two occur. In this range the three degrees in Step 3 of
Proposition~\ref{pr:edge11} are equal. Thus
\[
 70g_0g_4=10g_1g_3+5g_2^2,\qquad
 g_i=\frac{g_1^i}{i!\,g_0^{i-1}}\quad(i=2,3,4),
\]
using the quadratic and cubic identities first for $i=2,3$.
The last two terms now sum to $-15g_1^5/(4g_0^3)\ne0$.
This proves \eqref{eq:strip12}, since equality at a boundary
would require $m\mid6p$ or $m\mid5p$.

\emph{Step 3. The evaluation at $T=0$.}
We have $D_3(0)=D_4(0)=0$ by oddness and the cubic calculation
of Proposition~\ref{pr:edge11}. Thus the lemma gives
\[
       \gamma_3 Q_{32}+\gamma_5 Q_{52}=0,\qquad
       \gamma_i=\overline{[X^i]J(X)/p^5}\quad(i=3,5).
\]
This local use of $\gamma_i$ refers to precision five, in contrast
to the coefficients modulo $p^4$ of Theorem~\ref{th:r9tame}.
Write $a=\overline{h_2/p^3}$ and $b=\overline{h_4/p}$.
Pairing complementary indices gives
$2h_3\equiv-3p h_4\bmod p^3$ since $p\mid h_5$.
In $S$ the terms of order $j\ge5$ of $\log U$ make no contribution
modulo $p^6$, by the complete power sum for $j=5$ and the
valuation bound thereafter. The coefficients of $X^3$ in the
discrete sums of $k^2,k^3,k^4$ are respectively $1/3,-1/2,1/3$;
that of $X^5$ in the last sum is $1/5$. Hence
\begin{align*}
 [X^3]S&\equiv-p^2h_2/6-p^3h_3/6-p^4h_4/12
                \equiv(-p^2h_2+p^4h_4)/6\pmod{p^6},\\
 [X^5]S&\equiv-p^4h_4/20\pmod{p^6}.
\end{align*}
The exponential of $S(mX)-mS(X)$ has the same nonconstant
coefficients through degree five, since its argument starts in
degree three. We obtain
\[
 \gamma_3=(m^3-m)(b-a)/6,\qquad
 \gamma_5=-(m^5-m)b/20 .
\]

\emph{Step 4. A differential identity.}
Set $K_0=z^2-2\theta z$. We claim
\[
 \frac{Q_{32}}H=3w,\qquad
 \frac{Q_{52}}H
    =10\frac{\theta^3 Z}Z+5w K_0+\frac52\theta K_0 .
\]
For the second equality let $a_i=\theta^i A/A$ and
$b_i=\theta^i H/H$. Expand
$Y_X(x)/H=x+b_1x^2/2+b_2 x^3/6+b_3x^4/24+O(x^5)$
after reduction. Multiplying its square by $P_X(x)$ and
extracting $60[x^5]$ yields
\[
 10a_3+30a_2 b_1+20a_1 b_2+15a_1 b_1^2+5b_3+10b_1 b_2 .
\]
Use $\theta^3 Z/Z=a_3+3a_2 b_1+3a_1 b_2+b_3$,
$w=a_1+b_1$, $K_0=3b_1^2-2b_2$, and
$\theta K_0=8b_1b_2-6b_1^3-2b_3$ to obtain the claim.
At infinity $Z$ and $H$ have growth degrees $l_2$ and $q$.
Dividing the identity in Step 3 by $H$ and taking the value
at infinity gives $l_2(3\gamma_3+10\mu\gamma_5)=0$.
Here $p\nmid l_2(m^3-m)$, proving \eqref{eq:harm12}.

We return to the count after exploiting the full differential
equation.
\emph{Step 5. A first integral.}
Suppose $b\ne0$, $m^2\ne-1$ in $\Fp$ and $\mu\ne0$. If $\mu=0$ the positive integer
$2l_2^2+q^2$ is divisible by $p$ and at most $9q^2$,
and $-2$ must be a square. In the case under consideration
$\gamma_5\ne0$.
The differential identity now reads
\[
     \theta^3 Z+(K_0/2-\mu)\theta Z+(\theta K_0)Z/4=0 .
\]
Multiply by $2Z$ to obtain
\[
 \theta\left(2Z\theta^2Z-(\theta Z)^2+(K_0/2-\mu)Z^2\right)=0.
\]
The expression in parentheses equals the constant $-\mu$.
Indeed it has that value at zero. It belongs to
$\Fp(X^p)$ by the differential equation, and is a polynomial
of degree at most $2l_2<p$. To see polynomiality, $Z=AH$ is
polynomial by $A L^3=6D$ as in Corollary~\ref{cor:quarttransport11}.
Every zero or pole of $H$ is a zero of $Z$; a pole of $L$
of order $d$ gives order at least $3d-d-1\ge1$ in $Z$.
Thus $Z^2$ clears the possible double poles of $K_0$,
which is bounded at infinity.

At a multiple zero of $Z$ all terms in this first integral
would vanish. Hence $Z$ is squarefree. Take any zero of $H$,
which exists since $H$ grows at infinity. There $H$ has order
one, $A$ is a unit, and $K_0$ has principal term $3/y^2$
in $y=X/\lambda-1$ at the zero $\lambda$. Then
$Q_{42}/H=6\theta^2 Z/Z+K_0$ has a double pole,
while $Q_{32}/H$ has a simple pole. Thus the independence clause
in Corollary~\ref{cor:quarttransport11} applies, giving
$A L^4=24[Y^4]\sum T^i\overline{R_i(Y)}$. A finite pole of $L$
of order $d$ would now force $\ord Z\ge4d-d-1\ge2$.
Consequently $L$ and $H$ are polynomials, and $A,H$ have disjoint
simple roots.

At a root of $A$ the first integral yields $(\theta Z)^2=\mu$.
At a root of $H$ the term $K_0 Z^2/2$ contributes
$3(\theta Z)^2/2$, giving $(\theta Z)^2=-2\mu$.
Choose $\nu^2=\mu$ and $\omega^2=-2\mu$ in the algebraic
closure. Evaluating the partial fractions of $1/Z$ at zero yields
\[
 1=-\sum_{Z(\lambda)=0}\frac{1}{(\theta Z)(\lambda)}
   =-e_A/\nu-e_H/\omega,\qquad |e_A|\le l_1,\quad |e_H|\le q,
\]
where the integers count the two signs with multiplicity $+1$
or $-1$ on each root set. Squaring after multiplication by $\nu$,
using $(\nu/\omega)^2=-1/2$, and squaring again yields
\[
 p\mid (2\mu-2e_A^2+e_H^2)^2+8e_A^2e_H^2 .
\]
The first squared term has strictly positive base at most $10q^2$
in integers, since $l_2=l_1+q$, $l_1\le q$.
This gives $p\le108q^4$. When $-2$ is nonsquare, exactly one of $\mu,-2\mu$ is nonsquare
in $\Fp$. In the corresponding root set Frobenius interchanges
the two possible values of $\theta Z$. Thus the sum of
$1/\theta Z$ over that set vanishes. In the other set the sum
is $e/\nu$ for a square root $\nu$ in $\Fp$ and an integer
$|e|$ at most the size of the set.
Partial fractions of $1/Z$ evaluated at zero yield
\[
          1=-\sum_{Z(\lambda)=0}\frac{1}{(\theta Z)(\lambda)}
            =-e/\nu .
\]
Consequently either $\mu\equiv e^2$ with $|e|\le l_1$ or
$-2\mu\equiv e^2$ with $|e|\le q$. Both are impossible for
$p>11q^2$. Indeed $l_2=l_1+q\le2q$ and $l_1\le q$, so
$0<2\mu-2e^2\le9q^2$ in the first case and
$0<2\mu+e^2\le10q^2$ in the second, using the integer
representatives of the expressions. If $p\equiv7\bmod8$,
both $-1$ and $-2$ are nonsquares, proving the stated restriction.

\emph{Step 6. Counting along a real hyperbola.}
Take $b\ne0$ and separate the signs of $p-qm$. We have
\[
             (m^2+1) f(q)=c,\qquad
 c=2(1-a/b),\quad
 f(Y)=9Y^2\ \text{or}\ 9Y^2-8Y+2
\]
in $\Fp$, respectively. If $c=0$, there are at most two $m$
from $m^2+1=0$. The other factor can vanish only for the second
sign and at most two $q$. Then $9q^2-8q+2\ge p$ as integers,
so $q\ge\sqrt p/3$. Each such $q$ leaves a bounded number of
integers in $(p/(q+1/2),p/(q-1/2))$. Thus this case costs $O(1)$.

Suppose $c\ne0$. The affine curve $F(X,Y)=(X^2+1)f(Y)-c=0$
is absolutely irreducible. Over $\overline{\Fp}(Y)$ the rational
function $c/f(Y)-1$ has a simple pole when $f$ has distinct
roots and simple zeros when $f=9Y^2$. Thus it is not a square.
The polynomial is primitive since $f$ and $f-c$ are coprime.
The curve and any nontrivial translate have at most sixteen
common points by B\'ezout's theorem. Indeed a common component
would make their equations proportional with ratio one by the
top term. Comparing the coefficients of $XY^2$ and $X^2Y$
then forces both translations to be zero.

For $q\le p^{1/3}$ each $q$ gives at most two $m$, and for
$q>p^{2/3}$ there are only $O(p^{1/3})$ possible integers $m$.
In a remaining dyadic interval $Q\le q<2Q$ divide the $q$-axis
into blocks of $h=\lceil Q/p^{1/3}\rceil$ consecutive integers.
For two points of the same block write $j$ for their difference
in $q$ and $i$ for the difference in $m$. The real inequality
$|p/m-q|<1/2$ implies, for $\lvert j\rvert<h$,
\[
                   |i|\le 4p(|j|+1)/Q^2
\]
by subtraction of the two reciprocals. The total number of possible
integer differences within blocks is therefore $O(h+ph^2/Q^2)$.
No nonzero difference reduces to the zero vector since both
coordinates of all points are in $(0,p)$. For each difference
the translate bound applies across all blocks simultaneously.
A block containing $v$ points contributes at most
$1+\binom v2$ points. Summing gives
$O(Q/h+1+h+ph^2/Q^2)=O(p^{1/3})$ in this interval.
Summation over both signs and the dyadic intervals proves the claim.
\end{proof}

\subsection{Harmonic obstructions on the two remaining central lines}
\label{sec:centraltwo11}

\begin{corollary}\label{cor:centraltwo11}
In the two cases $q=1$, $h=1$, $a\in\{6,10\}$ left aside by
Proposition~\ref{pr:r11angles}, the simplicial pencil has the exact
domain. Every excluded disc fails by precision $p^5$ for $a=6$
and by $p^6$ for $a=10$.
Consequently the effective bound and the density assertion in
Proposition~\ref{pr:r11angles} hold in all six rows without any
exceptional lines if the exceptional event is taken to mean that
an excluded disc admits continuation modulo $p^6$.
\end{corollary}
\begin{proof}
We may take $m>30000$ by Theorem~\ref{th:r9tame}.
Write $p=ar+1$, $m=p-r$ and set $b=3$ for $a=6$, $b=4$ for $a=10$.
In both cases $l_1=1$, $l_2=2$. Suppose some excluded disc admits
continuation to the indicated precision.
Write
\[
        G_k(T)=[Y^k]\sum_{j=0}^{p-1}T^j\overline{R_j(Y)} .
\]
The identity $2AC=B^2$ with $A$ linear gives $A\mid B$.
Since $B(0)=0$ and $\deg B=2$, we have $A=1+uT$ and $B=cTA$
with $uc\ne0$. Proposition~\ref{cor:r11domain} and, for $a=10$,
Corollary~\ref{cor:quarttransport11} give
\begin{equation}\label{eq:r11termcentral}
            G_k(T)=\frac{(cT)^k}{k!}(1+uT),\qquad 0\le k\le b.
\end{equation}
The fourth-coefficient condition is applicable since $7l_2^2=28<p$.

\emph{Step 1. Unit factors.} In this proof put
\[
      S_j=\sum_{t=1}^j\frac1t,\qquad
      K_j=\sum_{t=1}^j\frac1{t^2},\qquad x=c/u
\]
in $\Fp$. For $1\le j\le b$ the numerator of $R_j(Y)$ has
$\lfloor mj/p\rfloor=j-1$ factors with zero constant term after
reduction, since $mj=(j-1)p+(p-jr)$ and $0<jr<p$.
Thus $P_j(Y)=Y^{1-j}\overline{R_j(Y)}$ is a unit at zero.
Taking $[T^j]$ in~\eqref{eq:r11termcentral} in succession at
$k=j-1,j,j+1$ gives
\[
 P_j(0)=\frac{u c^{j-1}}{(j-1)!},\qquad
 \frac{P'_j(0)}{P_j(0)}=\frac{x}{j},\qquad
 P_j''(0)=0\quad(j<b),
\]
where only the last equality requires $j<b$.

On the other hand the unit factors are, up to a constant, the
numerator terms $t+mY$ for $1\le t\le mj$, $p\nmid t$, divided by
$\prod_{t=1}^j(t+Y)^m$. In the sums of reciprocals and inverse
squares the complete blocks contribute zero. Reflection about $p$
gives $S_{p-jr}=S_{jr-1}$ and $K_{p-jr}=-K_{jr-1}$. Therefore
\begin{align*}
 \frac{P'_j(0)}{P_j(0)}
    &=m(S_{p-jr}-S_j)=-r(S_{jr-1}-S_j),\\
 \left(\frac{P'_j}{P_j}\right)'(0)
    &=-m^2K_{p-jr}+mK_j=r^2 K_{jr-1}-rK_j .
\end{align*}
Replace $S_{jr-1}$ by $S_{jr}-1/(jr)$ and $K_{jr-1}$ by
$K_{jr}-1/(jr)^2$. The second logarithmic derivative equals
$-x^2/j^2$ for $j<b$. Writing $y=S_r-1$ we obtain
\begin{equation}\label{eq:r11hcentral}
 \begin{aligned}
     x&=1-ry,\qquad S_{jr}=S_j+y/j &&(1\le j\le b),\\
     K_{jr}&=K_j/r+(1-x^2)/(jr)^2 &&(1\le j<b).
 \end{aligned}
\end{equation}

\emph{Step 2. Duplication.} Put $N=(p-1)/2$, so $K_N=0$ by
reflection. For $1\le t\le N$, the values $p-2i$ for
$N-t<i\le N$ run through the odd integers from $1$ to $2t-1$.
Summing their reciprocals and inverse squares yields
\[
    S_N-S_{N-t}=-2S_{2t}+S_t,\qquad
   -K_{N-t}=4K_{2t}-K_t .
\]
For $a=6$ take $N=3r$, $t=r$. Then
$S_{3r}=S_r-S_{2r}$ and $5K_{2r}-K_r=0$.
Substitution of~\eqref{eq:r11hcentral} gives
\[
 \frac{11}6+\frac y3=1+y-\frac32-\frac y2,
 \qquad y=14,\qquad x=1+\frac{14}6=\frac{10}3 ,
\]
where $r=-1/6$ in $\Fp$. Hence
\[
 0=5K_{2r}-K_r
   =-6\left(5\cdot\frac54-1\right)
     +36\left(1-\frac{100}9\right)\left(\frac54-1\right)
   =-\frac{245}2 ,
\]
a contradiction.

For $a=10$ take $N=5r$ and $t=r,2r$. We have
\begin{align*}
 S_{5r}-S_{4r}&=-2S_{2r}+S_r, &
 -K_{4r}&=4K_{2r}-K_r,\\
 S_{5r}-S_{3r}&=-2S_{4r}+S_{2r}, &
 -K_{3r}&=4K_{4r}-K_{2r}.
\end{align*}
Eliminating $S_{5r}$ and $K_{4r}$ gives
\[
 S_{3r}-3S_{4r}+3S_{2r}-S_r=0,\qquad
 K_{3r}-17K_{2r}+4K_r=0 .
\]
The first left side equals
\[
 \left(\frac{11}6+\frac y3\right)
 -3\left(\frac{25}{12}+\frac y4\right)
 +3\left(\frac32+\frac y2\right)-(1+y)=\frac{y-11}{12}.
\]
Thus $y=11$, $x=1+11/10=21/10$. The second equality now reads
\[
 0=-10\left(\frac{49}{36}-17\cdot\frac54+4\right)
   +100\left(1-\frac{441}{100}\right)
          \left(\frac19-\frac{17}4+4\right)=\frac{825}4 ,
\]
again impossible. This proves the precision assertions. In all
other cases a disc admitted modulo $p^6$ forces $2AC=B^2$, so
Proposition~\ref{pr:r11angles} gives the remaining claims.
\end{proof}

\subsection{Four additional central lines and a fifth coefficient}
\label{sec:morecentral11}

\begin{proposition}\label{pr:morecentral11}
Let $p=ar+1$ be prime and $m=p-r$ with $5\le m\le p-2$.
The exact domain holds for $a=7,8,9,12$. The precision of failure
is at most $p^6$ for $a=8,12$ and at most $p^7$ for $a=7,9$.
\end{proposition}
\begin{proof}
Assume an excluded disc is admitted to the stated precision and
take $m>30000$ as before. Since $a\ge7$, the argument giving
\eqref{eq:r11termcentral} and~\eqref{eq:r11hcentral} applies with
$b=4$. We retain the notation $A=1+uT$, $B=cTA$, $x=c/u$,
$y=S_r-1$ and have $x=1+y/a$. We use reflection in the forms
$S_{(a-j)r}=S_{jr}$ and $K_{(a-j)r}=-K_{jr}$.

\emph{Step 1. The two even values.}
For $a=8$, duplication with $N=4r$ and $t=r,2r$ gives
\begin{align*}
 0&=S_{4r}-S_{3r}+2S_{2r}-S_r=(27-y)/12,\\
 0&=3S_{4r}-2S_{2r}=(13-y)/4 .
\end{align*}
These equations are incompatible. For $a=12$ take $N=6r$ and
$t=2r,3r$ to get
\[
 S_{6r}=-S_{4r}+S_{2r},\qquad 3S_{6r}=2S_{3r}.
\]
Hence $0=2S_{3r}+3S_{4r}-3S_{2r}=(65-y)/12$.
Duplication with $t=r$ gives $K_{5r}=K_r-4K_{2r}$.

For triplication, suppose $3\mid a$ and put $n=(p-1)/3$.
For $w=1,2$ write $S_j^{(w)}=\sum_{i=1}^j i^{-w}$.
Since $i+kn\equiv(3i-k)/3\bmod p$ for $0\le k\le2$, the integers
$3i-k$ for $1\le i\le r$ cover $1,\ldots,3r$ exactly once.
Consequently
\[
       3^w S_{3r}^{(w)}
       =\sum_{k=0}^2\big(S_{kn+r}^{(w)}-S_{kn}^{(w)}\big).
\]
At $a=12$, $w=2$, reflection gives
\[
 9K_{3r}=K_r+K_{5r}-K_{4r}+K_{9r}-K_{8r}
         =K_r+K_{5r}-K_{3r}.
\]
Eliminate $K_{5r}$ and substitute~\eqref{eq:r11hcentral} to obtain
\[
 0=5K_{3r}-K_r+2K_{2r}
   =-\frac{y^2+24y+1794}{18}=-\frac{7579}{18}.
\]
This contradicts $p>30000$.

\emph{Step 2. A criterion for the fifth coefficient.}
For $a=7$, reflection yields
$0=S_{4r}-S_{3r}=(3-y)/12$ and $x=10/7$.
For $a=9$, the triplication formula with $w=1$ gives
\[
  3S_{3r}=S_r+S_{4r}-S_{3r}+S_{7r}-S_{6r}.
\]
Thus $0=5S_{3r}-S_r-S_{4r}-S_{2r}=(55-y)/12$ and $x=64/9$.

In both cases we show that $U_2,\ldots,U_5$ are independent.
More generally this holds under the linear ansatz $A=1+uV$,
$B=cVA$ and $2AC=B^2$ whenever
\[
                    x(2x+1)(7x+23)\ne0 .
\]
Indeed, $L=cV$ and the Taylor identity used in the proof of
Proposition~\ref{cor:r11domain}, now through degree five, gives
\[
  \sum_{j=2}^5 \frac{2U_j}{A}\frac{z^j}{j!}
   \equiv (1+ve^z)\bigl(z+xv(e^z-1)\bigr)^2\bmod z^6,\qquad v=uV.
\]
Only the row $j=2$ has nonzero constant coefficient in $v$. For
$j\ge3$ the coefficients of $v,v^2,v^3$ in $2U_j/A$ are respectively
\[
 j(j-1)+2jx,\quad
 2jx(2^{j-1}-1)+x^2(2^j-2),\quad x^2(3^j-2^{j+1}+1).
\]
For $j=3,4,5$ their determinant is
\[
 \begin{vmatrix}
 6+6x&18x+6x^2&12x^2\\
 12+8x&56x+14x^2&50x^2\\
 20+10x&150x+30x^2&180x^2
 \end{vmatrix}
      =120x^3(2x+1)(7x+23).
\]
It is nonzero for the two values just found since $p>30000$.

The proof of Corollary~\ref{cor:quarttransport11} gave divisibility
of all $d_j$ by $p^5$. Proposition~\ref{pr:transport11} at order
five now gives divisibility by $p^6$. At $T=0$ we have $\alpha=0$,
$K(X)=J(X)$, so $[X^j]J(X)\equiv0\bmod p^6$ for $1\le j\le5$.
This evaluation is legitimate already in the formal power series
at zero, where $A(0)=\Delta(0)=1$. It follows that
\[
  c_5\equiv p^5 [Y^5]\sum_i T^iR_i(Y)
             \equiv A_*\alpha^5/5!\pmod{p^6}.
\]
Dividing by $p^5$ and using $\alpha/p\equiv cT\bmod p$ proves
\eqref{eq:r11termcentral} for $k=5$. The same unit-factor argument
therefore gives $S_{5r}=137/60+y/5$.
For $a=7$ and $a=9$, respectively, reflection would require
\[
 0=S_{5r}-S_{2r}=(47-18y)/60=-7/60,\qquad
 0=S_{5r}-S_{4r}=(4-y)/20=-51/20 .
\]
Both contradictions prove the claim.
\end{proof}

\section{Dimension classes and the two other vertex families}

We improve the dimension estimate by first treating the dimension
as an indeterminate, then interpolating an error of high valuation
on a single residue class.

\begin{proposition}\label{prop:r9interpolation}
For both the hyperoctahedral and the $A_n$ families, the reductions
of $H_1,H_2$ depend only on $n\bmod p$. Put
\[
  r(1)=1,\qquad r(h)=h+\lfloor\log_p(h-1)\rfloor\quad(h\ge2).
\]
If $n,n'\ge2$ and $n'\equiv n\bmod p^{r(h)}$, then
$s_{n'}\equiv s_n\bmod p^{h+1}$ on their common ordinary open
set, with the same precision for the periodic points over each
ordinary residue. In particular the modulus for the dimension in
Corollary~\ref{cor:wildprogressions} can be replaced by $p^2$.
\end{proposition}

\begin{proof}
\emph{Step 1. Lucas factorization with a formal dimension.}
For this proof write $y=t^{-1}$ and denote the vertex polynomials
by $P_{N,n}(y)$. They are integral polynomials in $y,n$ by
Proposition~\ref{prop:wildinterpolation}. We need an identity in
$\Fp[n,y]$, where reduction at the $p$ ordinary integer residues
alone would not suffice. If $a=\sum a_jp^j$, then
\[
                    L_s(a)\equiv\prod_j L_s(a_j)\pmod p
                     \qquad\text{in }\Fp[s].
\]
Indeed group the positive slot sizes by multiplicities $d_i$
as in that proposition. Whenever a carry occurs, their
multinomial $M$ is divisible by $p$ and
$M^2/\prod_i d_i!$ still has that factor, since
$M/\prod_i d_i!$ is integral. Without a carry there are at most
$p-1$ occurrences of any one positive size, by inspecting a
nonzero digit of that size. Thus all $\prod_i d_i!$ are units.
Lucas' multinomial identity now factors the squared coefficient
over the digits. To check this at the polynomial level, expand
the product on the right by assignments of digit sizes to slots.
Group the occupied slots according to their whole vectors of
digits. A group with $d_i$ equal vectors of size $i$ contributes
to the assignment count $(s)_{\underline r}/\prod_i d_i!$,
where $(s)_{\underline r}=s(s-1)\cdots(s-r+1)$ and $r=\sum d_i$.
This counting identity holds as a rational polynomial because it
holds for every sufficiently large integer $s$. All its denominators
are units in the carry-free groups, giving the claimed identity.

For $M=p^j$, $j\ge1$, and $e=0,1$ the vertex sums give
\begin{equation}\label{eq:r9lucas}
 P_{(1+e)M-1,n}(y)\equiv
     P_{e,n}(y^M)\prod_{\ell=0}^{j-1}
                         P_{p-1,n}(y^{p^\ell})\pmod p .
\end{equation}
Here the dimension stays $n$ in every factor. To see this, use
$J$ for the summation index denoted by $j$ in the vertex formulas
and $N=(1+e)M-1$. We have $J<M$. In $\binom{N-J}J$ the lower
$j$ digits of $N-J$ are $p-1-J_\ell$, so
$2J_\ell\le p-1$ in a surviving term. For the hyperoctahedron,
$a<M$ and $\binom{2a}a$ similarly forces $2a_\ell\le p-1$.
Then $\binom{N-2J}{2a}$ imposes $2a_\ell\le p-1-2J_\ell$.
All lower sums therefore separate, with upper factor $y^{eM}$.

For $A_n$, $\binom{N-2J}a$ imposes
$a_\ell\le p-1-2J_\ell$ and upper digit $a_j\le e$.
Thus $q=J+a$ has no carry, and in $M_N(q)$ the factor
$\binom qi$ forces $i_\ell\le q_\ell$ at every digit.
The subtraction $N-(q-i)$ has no borrow. All binomial factors
therefore separate, as does $L_{n-1}(i)$ by the preceding identity.
Signs separate because $p$ is odd. Finally
$(y-1)^{p^\ell}=y^{p^\ell}-1$ in characteristic $p$.
This proves~\eqref{eq:r9lucas}, including the upper factor
$P_{e,n}(y^M)$ in the $A_n$ case.

\emph{Step 2. The effect of a parameter change.}
Use the same $\alpha_n$ as in Proposition~\ref{prop:wildinterpolation}
and set
\[
 D_{j,n}(y)=L_{j,n}(y+\alpha_n)-\alpha_n,\qquad
 u_n=s_n(t)^{-1}.
\]
Thus $D_{0,n}(y)=y$. Equation~\eqref{eq:r9lucas} and
$P_{1,n}(y)=y+\alpha_n$ give
$D_{j,n}(y)=y^{p^j}+pR_{j,n}(y)$, where $R_{j,n}$ has an
integral polynomial numerator in $n,y$ and denominator monic
in $y$. Consequently $H_1$ and $H_2$ depend only on $n\bmod p$.
Indeed $H_1$ uses $P_{p-1,n}$ and $H_2$ uses
$P_{p-1,n}^2D'_{1,n}/p$ times $t^{3p-3}$, where the derivative
is in $y$. By~(11.2)\,\cite{P02},
\[
 D_{j,n}(y)\equiv D_{j-1,n}(u_n)\pmod{p^{2j}} .
\]
The case $j=1$ gives $u_{n'}\equiv u_n\bmod p^2$ when
$n'\equiv n\bmod p$.

For any integer dimension $l\ge2$, the derivative $D'_{j-1,l}$
has exact generic valuation $j-1$ by
Proposition~11.1\,\cite{P02}. At any two arguments $z,z'$
with the same transcendental reduction and $z\ne z'$ we have
\[
 v_p(D_{j-1,l}(z')-D_{j-1,l}(z))
       = j-1+v_p(z'-z).
\]
In fact $D'_{j-1,l}/p^{j-1}$ admits an integral rational Taylor
expansion at $z$, by clearing its monic denominator. The
coefficient of degree $k\ge1$ in the original expansion thus
has valuation at least $j-1-v_p(k)$, with equality at $k=1$.
All terms of degree $k\ge2$ have strictly larger valuation than
the first, as $k-1>v_p(k)$ for odd $p$.

\emph{Step 3. Interpolation of the error.}
Fix $h\ge2$, $n$ and $u_n$, and let the dimension vary as
$l=n+pX$. In the generic completion put
\[
      E(X)=D_{h,l}(y)-D_{h-1,l}(u_n).
\]
For every nonnegative integer $X$ the preceding estimates give
$E(X)\in p^{h+1}$, since $u_l-u_n\in p^2$ and the error at
$u_l$ lies in $p^{2h}$. On the other hand the coefficient of
$X^k$, $k\ge1$, in $E$ has valuation at least $k+1$.
Indeed the $y^{p^j}$ terms are independent of dimension.
In $pR_{j,n+pX}$ each occurrence of $X$ contributes a factor
$p$, also after inversion of the denominator about its generic
unit constant term. Hence $E(X)/p^{h+1}$ is the sum of a
restricted integral tail starting at degree $h$ and a polynomial
of degree at most $h-1$ taking integral values on nonnegative
integers. By forward differences the latter is a sum of
$\binom Xk$, $k<h$, with integral coefficients. For integral
$X\ne0$ use $\binom Xk=(X/k)\binom{X-1}{k-1}$ for $k\ge1$.
The tail obeys the same bound, so
\[
  v_p(E(X)-E(0))\ge h+1+v_p(X)-\lfloor\log_p(h-1)\rfloor .
\]
We may take $n'\ge n$. At $X=(n'-n)/p$ the bound is at least
$2h$, and $E(0)\in p^{2h}$. Comparison with the congruence at
$u_{n'}$ and the exact valuation in Step 2 give
$u_{n'}-u_n\in p^{h+1}$. Taking reciprocals, saturating the
ordinary ring and iterating the contraction for periodic points
as in Proposition~\ref{prop:wildinterpolation} prove the result.
For the last assertion, both tests through precision $p^3$ are
preserved by the estimate with $h=2$.
\end{proof}

\begin{corollary}\label{cor:r9small}
For $p=3,5,7$ and $n\ge2$ the full finite geometric domain equals
$H_1H_2\ne0$ in each indicated family whenever $n\bmod p^2$
lies outside the displayed set.
\[
\begin{array}{c|cc}
 p&\text{hyperoctahedral}&A_n\\\hline
 3&\{1,2,3\}&\{0,1,2\}\\
 5&\{1,2,3\}&\{0,1,2\}\\
 7&\{1,2,3\}&\{0,1,2,3\}
\end{array}
\]
\end{corollary}
\begin{proof}
Use the two exact polynomial tests of
Corollary~\ref{cor:geometric46}, including the cancellation at
a common root. The script \texttt{progressions.py} uses
\texttt{geometric\_domains.py} and splits the $s$ slots of
$L_s(a)$ into two groups of sizes $\lfloor s/2\rfloor$ and
$\lceil s/2\rceil$. A group receiving $k$ objects contributes
the weight $\binom ak^2$ times the two smaller squared sums.
All calculations are modulo $p^4$. The output
\texttt{progressions.txt} records a redundant check through
all classes modulo $p^3$. For $p=3,5,7$ the two tests leave no
unexcluded root in respectively $18,110,322$ classes for the
hyperoctahedron and $18,110,315$ for $A_n$. The complements
are the full inverse images of the displayed sets. By
Proposition~\ref{prop:r9interpolation} one representative per
class modulo $p^2$ suffices. A class in the table means that
these tests leave at least one root undecided.
\end{proof}

\begin{corollary}[Higher digits in the dimension classes]\label{cor:r10classes}
For $p\in\{3,5,7\}$ and $n\ge4$ the criterion $H_1H_2\ne0$ for integral rational
continuation at a finite geometric residue is necessary and
sufficient in both families outside the following classes.
The entries in the last two columns are residues of $n$ modulo
the modulus in the second column.
\[
\begin{array}{c|r|cc}
 p&\text{modulus}&\text{hyperoctahedral}&A_n\\\hline
 3&243&\{1,2,3\}&\{0,1,2\}\\
 5&125&\{1,2,3\}&\{0,1,2\}\\
 7&343&\{1,2,3\}&\{0,1,2,3\}
\end{array}
\]
\end{corollary}
\begin{proof}
Work in $y=t^{-1}$ as in Proposition~\ref{prop:r9interpolation}.
Fix $n$, and put
\[
 A_j=P_{p^j-1,n}(y),\quad B_j=P_{2p^j-1,n}(y),\qquad
 W_j=\overline{(A_jB_j'-A_j'B_j)/p^j}.
\]
We approximate $s_n^{-1}$ by $z_j=L/K$ modulo $p^j$,
starting with $L=y^p$, $K=1$. The translation by $\alpha_n$
in $D_{j,n}=B_j/A_j-\alpha_n$ cancels in a difference of two
successive levels. For $a=p^{j-1}$ form
\[
 F=K^{2a-1}A_{j-1}(L/K),\qquad
 T=K^{2a-1}B_{j-1}(L/K).
\]
The degrees before substitution are $a-1,2a-1$.
Thus $F,T$ are polynomials and
\[
 D_{j,n}(y)-D_{j-1,n}(z_j)
       =\frac{B_jF-A_jT}{A_jF}.
\]
Since $\bar z_j=y^p$,
$\overline{D_{j-1,n}'(z_j)/p^{j-1}}
 =W_{j-1}(y^p)/\bar A_{j-1}(y^p)^2$.
Hence the next digit of Proposition~11.1\,\cite{P02} is
\[
 e_j=
 \frac{\overline{(B_jF-A_jT)/p^{2j-1}}\ \bar A_{j-1}(y^p)^2}
      {\overline{A_jF}\ W_{j-1}(y^p)} .
\]
Cancel the gcd and lift the resulting numerator $N$ and
denominator $D$ coefficientwise to $0,\ldots,p-1$.
The replacement $(L,K)\gets (LD+p^j KN,KD)$ realizes the
correction. Start with the roots of $\bar A_1 W_1$ away from
$y=0$. At each step remove all factors shared with the
reduced denominator by repeated gcd division as in
Corollary~\ref{cor:geometric46}. A constant remainder excludes
every candidate. The other discs are already covered by
Proposition~12.1\,\cite{P02}.

For each height $h$ in the table below, let $b$ be the previous
height used for that prime and $r=r(h)$ as in
Proposition~\ref{prop:r9interpolation}. Let $I$ denote the set
in the corresponding family column of the statement.
Start at $b=2$ by Corollary~\ref{cor:r9small}. Only the classes
$i+c p^b$, $i\in I$, $0\le c<p^{r-b}$, require testing.
Use a representative at least two by adding $p^r$ if necessary.
The two final columns give the number of classes tested and the
number with a nonconstant remainder, respectively, with
hyperoctahedral counts first and $A_n$ counts second.
\[
\begin{array}{c|ccc|cc}
 p&b&h&p^r&\text{tested}&\text{remaining}\\\hline
 3&2&3&27 &(9,9)&(3,3)\\
 3&3&4&243&(27,27)&(9,9)\\
 3&4&5&729&(27,27)&(9,9)\\
 5&2&3&125&(15,15)&(3,3)\\
 7&2&3&343&(21,28)&(3,4)
\end{array}
\]
In each row the full list of remaining classes modulo $p^r$ is
$\{i+c p^h:i\in I,\ 0\le c<p^{r-h}\}$.
In particular, at three the last calculation uses modulus
$729$ before grouping the resulting classes modulo $243$.

The script \texttt{vertex\_digits.py} verifies these lists.
It evaluates the vertex formulas modulo $p^{2h}$ using
$L_{u+v}(k)=\sum_j\binom kj^2L_u(j)L_v(k-j)$ by splitting
the slots into two groups. For the $A_n$ coefficient of
$(y-1)^{N-r'}$, the vertex indices $J,d$ satisfy $2J+d=r'$.
Using $q=J+d$ gives $J=r'-q$, $d=2q-r'$, so the matrix
of coefficients multiplying $M_N(q)$ is independent of $n$.
For the hyperoctahedral coefficient of $y^{N-r'}$ the
corresponding indices satisfy $2J+2d=r'$.
The integer arrays reduce before each matrix product.
Each sum has at most $2p^h$ products of residues modulo
$p^{2h}$, and $2p^{5h}<2^{63}$ in these ranges.
The polynomial operations and divisions are exact modular
operations.

Finally, by Proposition~\ref{prop:r9interpolation}, congruent
dimensions modulo $p^r$ have identical generic inverses modulo
$p^{h+1}$ and the same determinant reductions. At any candidate
disc a local approximation to this precision for one would
therefore be a local approximation for the other. A pole
encountered by height $h$ rules this out by saturation, so the
exclusions hold on the entire progressions. The remaining
classes record only failure of this finite exclusion.
\end{proof}

\begin{conjecture}[Higher dimensional vertex families]\label{conj:r9other}
For every odd prime $p$, in the hyperoctahedral and $A_n$
families with integer $n\ge4$, the domain of integral rational
continuation at finite geometric residues is exactly
$H_1H_2\ne0$.
\end{conjecture}
The conjecture concerns necessity at every excluded residue.
The sufficiency and the successive obstruction test already hold
in all dimensions under consideration. The range $n\ge4$
keeps the low-dimensional pullback problem separate.
The finite lists of residual classes just obtained are intermediate.
All are resolved by Theorem~\ref{th:r11allvertex} below. Thus only
$p\ge37$ still needs consideration in this conjecture.

\subsection{Two third-order period equations on a common elliptic cover}
\label{sec:r10vertex}

\begin{introtheorem}[The remaining three-dimensional pencils]\label{th:r10three}
Let $p$ be odd. For the three-dimensional hyperoctahedron and the
$A_3$ pencil, with the normalizations of Section~10\,\cite{P02},
the domain of integral rational continuation at finite geometric
residues is precisely
\[
                          H_1(\xi)\ne0 .
\]
In particular every zero of $H_2$ outside the zero set of $H_1$
is admitted. Each admitted disc contains a unique periodic point,
unramified and of exact period $[\Fp(\xi):\Fp]$.
\end{introtheorem}

Together with Proposition~7.1\,\cite{P02},
Theorem~C\,\cite{P02} and Corollary~\ref{cor:simpfour}, this gives
the same criterion in dimension three for all four families.
The proof will use the $A_2$ pencil twice. The ordinary locus
descends directly from it. To exclude the other residues, we keep
track of the entire fibre of a correspondence with the Legendre
line, including its multiplicities.

Write $P(a)$ for the $A_2$ holomorphic period, $P_1(a)$ for its
logarithmic period, and $q_2(a)=a\exp(P_1/P-\log a)$. In this
subsection $P_1$ is a solution, distinct from the vertex
polynomial of Section~10\,\cite{P02}. Use the following variables
and coordinate functions for the two three-dimensional pencils.
\[
\begin{array}{c|ccc}
i&y&Q_i(y)&S_i(y)\\\hline
O\ \text{(hyperoctahedral)}&t^2&q_O(t)^2&s_O(t)^2\\
A\ \text{($A_3$)}&t&q_A(t)&s_A(t)
\end{array}
\]
Let $F_i(y)$ be their holomorphic periods in this variable and
$B_i(y)=F_i(y)\log Q_i(y)$ their logarithmic periods, using
$\log Q_i=\log y+\log(Q_i/y)$. Thus the first row uses twice the
original logarithmic period. Write $\mathcal H_i(y)$ for the
first determinant in the indicated variable. For $O$, evenness of
the constant term series follows by parity of the walk length,
and evenness of the correction to $\log t$ follows from the
coefficient formula below. Thus $q_O$ is odd. Since $p$ is odd,
$s_O$ is odd by compositional inversion. The even generic element
$s_O^2$ descends to the completed generic ring in $y$ by lifting
successive invariant residues in $\Fp(t)^{t\mapsto-t}=\Fp(t^2)$.
Here and below existence of the generic lifts follows from
Proposition~12.1\,\cite{P02}.

\begin{lemma}[Both normalized periods]\label{lem:r10pair}
Put $E=(1-a)(1-9a)$. Define
\[
\begin{array}{c|ccc}
 i&r_i(a)&h_i(a)&\epsilon_i\\\hline
 O&aE/(1-9a^2)^2&1-9a^2&1\\
 A&-a/E&E&-1
\end{array}
\]
Then, at $a=0$,
\begin{equation}\label{eq:r10pair}
 F_i(r_i(a))=h_i(a)P(a)^2,\qquad
 Q_i(r_i(a))=\epsilon_i q_2(a).
\end{equation}
\end{lemma}
\begin{proof}
\emph{1. Recovering the logarithmic coefficient.}
For the vertex $x_1$, take the coefficient of $x_1^b$ with all
other exponents zero in $1/(1-tg)$, for $b$ a nonnegative integer.
The two expansions are
\begin{align*}
 O:\quad&
 \sum_{n\ge0} t^{2n+b}
 \sum_{j+k+l=n}\frac{(2n+b)!}{(j+b)!\,j!\,k!^2 l!^2},\\
 A:\quad&
 \sum_{n\ge0} t^{n+b}
 \sum_{j+k+l+d=n}
 \frac{(n+b)!^2}{(j+b)!\,j!\,(k+b)!\,k!\,l!^2 d!^2}.
\end{align*}
The first count pairs positive and negative steps except for
$b$ excess positive steps in direction one. In the second, use the
two factors $1+x_1+x_2+x_3$ and
$1+x_1^{-1}+x_2^{-1}+x_3^{-1}$. The first has $b$ extra choices
of $x_1$ and the second has $b$ extra choices of the constant.
The remaining four multiplicities match. Each quotient depending
on $b$ is a product of linear factors in $b$ after factorial
cancellation. Taking the value and derivative at zero as in
\cite[Proposition~9.1]{BV}, then applying the logarithmic scaling
above, gives the multiplier on each holomorphic summand in the
regular part of $B_i$:
\[
 O:\quad 2H_{2n}^{\rm har}-2H_j^{\rm har},\qquad
 A:\quad 2H_n^{\rm har}-H_j^{\rm har}-H_k^{\rm har}.
\]
Here $H_n^{\rm har}=\sum_{\nu=1}^n1/\nu$ and $H_0^{\rm har}=0$.
After summation, symmetry replaces the last two negative terms
for $A$ by $-2H_j^{\rm har}$.

\emph{2. The two scalar equations.}
Set $\theta_z=z\,d/dz$ and introduce
\[
 b_0(z)=\sum_{j\ge0}\frac{z^j}{j!^2},\qquad
 b_1(z)=b_0(z)\log z-2\sum_{j\ge0}H_j^{\rm har}\frac{z^j}{j!^2}.
\]
Both satisfy $\theta_z^2 b=zb$. For the second solution the
extra term $2\theta_z b_0$ cancels by
$H_j^{\rm har}-H_{j-1}^{\rm har}=1/j$.
For $m=3,4$ define operators by composition on the left,
\[
 D_0=1,\quad D_1=\theta_z,\qquad
 D_{j+1}=\theta_z D_j-j(m-j+1)zD_{j-1}\quad(1\le j\le m).
\]
Indeed $D_j(b^m)=m!b^{m-j}(\theta_z b)^j/(m-j)!$ for $j\le m$.
Differentiating the power of $\theta_z b$ gives exactly the
subtracted term, while differentiating $b^{m-j}$ supplies the
next coefficient. Thus $D_{m+1}(b^m)=0$. Take $b=b_0+c b_1$
and compare the constant and linear terms in $c$ to obtain
annihilation of both $b_0^m$ and $b_0^{m-1}b_1$.
Expanding by $\theta_z z=z(\theta_z+1)$ gives
\begin{align*}
 m=3:\quad D_4&=\theta_z^4-z(10\theta_z^2+10\theta_z+3)+9z^2,\\
 m=4:\quad D_5&=\theta_z^5-2z(2\theta_z+1)(5\theta_z^2+5\theta_z+2)
                        +64z^2(\theta_z+1).
\end{align*}

To transfer both solutions simultaneously, work modulo $\delta^2$.
Write $b_0^m+\delta b_0^{m-1}b_1
=\sum_{n\ge0}c_n(\delta)z^{n+\delta}$, with
$z^\delta=1+\delta\log z$. The previous count shows that
$F_i+\delta B_i$ is obtained by replacing $z$ by $y$ and
multiplying $c_n(\delta)$ by
\[
 w_n(\delta)=
 \begin{cases}
 (2n)!\,(1+2\delta H_{2n}^{\rm har}), & m=3,\ i=O,\\
 n!^2(1+2\delta H_n^{\rm har}), & m=4,\ i=A .
 \end{cases}
\]
Put $\nu=n+\delta$. For $n\ge1$ the ratio $w_n/w_{n-1}$ is
$2\nu(2\nu-1)$ or $\nu^2$, respectively. For a term lagging by
two use the product of this ratio at $\nu$ and at $\nu-1$.
Multiply the recurrence by $w_n/\nu^{m-2}$.
For example the lag-two coefficients become
\begin{align*}
 \frac{9(2\nu)(2\nu-1)(2\nu-2)(2\nu-3)}{\nu}
      &=36(\nu-1)(2\nu-1)(2\nu-3),\\
 \frac{64(\nu-1)\nu^2(\nu-1)^2}{\nu^2}&=64(\nu-1)^3.
\end{align*}
Absent indices give zero. The new initial equation at $n=0$
holds because $\delta^3=0$. Consequently $F_i,B_i$ both solve
$\mathcal L_i f=0$ with $\theta=y\,d/dy$ and
\begin{align*}
 \mathcal L_O&=\theta^3-2y(2\theta+1)(10\theta^2+10\theta+3)
                      +36y^2(\theta+1)(2\theta+1)(2\theta+3),\\
 \mathcal L_A&=\theta^3-2y(2\theta+1)(5\theta^2+5\theta+2)
                      +64y^2(\theta+1)^3.
\end{align*}

\emph{3. The symmetric square and the sign.}
The second row of~\eqref{eq:twoelliptic} gives, for $u=P,P_1$,
\[
 u''+M u'+N u=0,\qquad
 M=\frac{(aE)'}{aE},\qquad N=\frac{9a-3}{aE}.
\]
Indeed in the monic coefficients in the variable $x$ preceding
\eqref{eq:j0pull}, take $x=a/(1-a)$ and multiplier $1/(1-a)$.
The resulting coefficients are $P_*(x)x'-x''/x'-2/(1-a)$
and $Q_*(x)(x')^2-(P_*(x)x'-x''/x')/(1-a)$, giving $M,N$.
For a product $f=u_1u_2$ of two such solutions,
$f''=-M f'-2N f+2u_1'u_2'$. On differentiating, replace
$u_1''u_2'+u_1'u_2''$ by $-2M u_1'u_2'-Nf'$.
This gives $f'''=-b_0^*f-b_1^*f'-b_2^*f''$, where
\[
 (b_0^*,b_1^*,b_2^*)=(2N'+4MN,\ M'+2M^2+4N,\ 3M).
\]
Here is an explicit substitution calculation for each row
$(r,h)=(r_i,h_i)$. Write $V=r/r'$, $U=h'/h$. Start with
$T_0=(1,0,0)$ and put
\[
 T_{j+1}=V\left(T_j'+UT_j+(0,T_{j,0},T_{j,1})
                       -T_{j,2}(b_0^*,b_1^*,b_2^*)\right).
\]
The entries of $T_j$ multiply $(f,f',f'')$ in
$h^{-1}\theta^j(hf)$ since $\theta=V\,d/da$.
For example $T_1=(VU,V,0)$ and
$T_2=V((VU)'+VU^2,V'+2VU,V)$.
Inserting these into the formula for $T_3$ gives the following
zero rows, with the appropriate $r,h$ in each line:
\begin{align*}
 O:\quad &(1-40r+144r^2)T_3+(-60r+432r^2)T_2\\
          &\hspace{12mm}+(-32r+396r^2)T_1+(-6r+108r^2)T_0=0,\\
 A:\quad &(1-20r+64r^2)T_3+(-30r+192r^2)T_2\\
          &\hspace{12mm}+(-18r+192r^2)T_1+(-4r+64r^2)T_0=0 .
\end{align*}
These rational identities are also checked by
\texttt{vertex\_three.py}. Thus both $h_iP^2$ and $h_iPP_1$
solve the pulled-back equation. The pivot $n^3$ fixes the
holomorphic solution by its constant and the logarithmic
solution by its logarithmic coefficient and regular constant.
Since $r_i(a)=\epsilon_i a+O(a^2)$, normalize the logarithm by
$\log(y/\epsilon_i)=\log a+\log(r_i(a)/(\epsilon_i a))$
on this substitution. The regular constant then vanishes on
both sides. We get $F_i(r_i)=h_iP^2$ and
$\log(Q_i(r_i)/\epsilon_i)=P_1/P$ in this convention.
Exponentiation proves~\eqref{eq:r10pair}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:r10three}]
\emph{1. Descent at finite residues.}
By the free-basis argument of Section~9\,\cite{P02}, local
membership over a finite extension is equivalent to membership
over its maximal unramified subfield. We may enlarge the finite
residue field to contain auxiliary preimages, using unramified
extensions only. Such enlargement also reflects membership for
generic elements defined over the smaller field. Indeed a reduced
rational function over the smaller field has the same pole order
after enlarging constants. At each step below the regular
rational residue can therefore be lifted over the smaller ring.
We will repeatedly use the following fact. Suppose a rational
map $y=r(a)$ is integral at a finite residue $a_*$ and has
nonconstant reduction. A generic element $f(y)$ is regular in
the local $p$-adic completion at $y_*=\bar r(a_*)$ if and only
if $f(r(a))$ is regular at $a_*$. For the nontrivial direction,
a pole of $\bar f$ at $y_*$ would pull back to one of positive
order at $a_*$, even with ramification. Lift the regular residue
$\bar f$ to a rational function with denominator a unit at
$y_*$. Subtract the lift and divide by $p$.
By saturation of the local completion inside the generic one,
the new pullback is still regular. Iteration and completeness
give the result, working over a finite unramified extension
containing the residues if necessary.

For $O$ this fact with $y=t^2$ shows that local regularity of
$s_O$ implies that of $S_O$. Conversely, at a unit $t$ the
equation $z^2=S_O(t^2)$ has a unique lift of $z\equiv t^p$
since $2t^p$ is a unit. Generic uniqueness identifies it with
$s_O$. The cusp $t=0$ is already admitted in both families.

Let $s_2$ denote the $A_2$ lift and $H_{1,2}$ its first
determinant. We use the following identities, with the second
understood in characteristic $p$
\begin{equation}\label{eq:r10desc}
 S_i(r_i(a))=r_i(s_2(a)),\qquad
 \mathcal H_i(r_i(a))=\bar h_i(a)^{1-p}H_{1,2}(a)^2
 .
\end{equation}
Indeed at the cusp $Q_i(S_i(y))=Q_i(y)^p$.
Substitution of~\eqref{eq:r10pair} and
$\epsilon_i^p=\epsilon_i$ gives the first identity by
compositional inversion of $Q_i$ and generic injectivity.
For the second, take the $(1-p)$th power of the period identity
in characteristic $p$ and use $H_1=F^{1-p}$ from the constant
term comparison. For clarity, in each of these pencils the
support of $g^j$, $0\le j<p$, lies in the box $[-j,j]^n$.
Its only possible exponent divisible coordinatewise by $p$
is zero. Consequently
$\CT(g^{j+pk})\equiv\CT(g^j)\CT(g^k)\bmod p$ and
$F(t)\equiv H_1(t)F(t^p)\bmod p$. This also proves the claim
in the squared variable by injectivity of $y\mapsto t^2$.

For $p\ge5$ both rational functions $r_i$ retain their degree,
take infinity to zero, and have no common numerator and
denominator root. Thus every finite $y_*\ne0$ has a finite
preimage $a_*$ with $\bar h_i(a_*)\ne0$.
If $\mathcal H_i(y_*)\ne0$, then $H_{1,2}(a_*)\ne0$ and
Proposition~\ref{prop:alltwo} gives regularity of $s_2$ there.
Since its reduction is $a^p$, the denominator of $r_i(s_2)$
is a unit at $a_*$. Descent in~\eqref{eq:r10desc} proves the
asserted sufficiency, with no restriction on $H_2$.

\emph{2. The prime three.}
Here $H_{1,2}=1$ by Corollary~\ref{cor:alltwo3}. For $O$,
$\bar r_O=a(1-a)$ and $\bar h_O=1$. Every finite residue has
a finite preimage and the same argument admits every disc.
For $A$, $\bar r_A=-a/(1-a)$ and $\bar h_A=1-a$.
Every finite residue except $1$ has a finite preimage with
$\bar h_A\ne0$, and $\mathcal H_A(y)=(1-y)^2$ since
$1-\bar r_A(a)=1/(1-a)$.

It remains to exclude $y=1$ in this last case. Use the notation
of Section~11\,\cite{P02} with $x=t^{-1}$.
For $A=P_2,\ B=P_5,\ C=P_8,\ D=P_{17}$ the finite vertex
formula gives
\[
 A=x^2+4x+1,\qquad B=x^5+40x^4+316x^3+432x^2+81x.
\]
Thus $\mathcal N=0$, $\bar A=(x-1)^2$ and
$\mathcal W=x^2(x-1)^4$ over $\Fp$, here $p=3$.
The cancelled choice is $K=1$, $J=0$, so $z_2=x^3$.
The next numerator and denominator are
\begin{align*}
 \overline{(D A(x^3)-C B(x^3))/27}
    &=x^9(x-1)^{11}(x^2+x-1),\\
 \bar A\mathcal W^3&=x^6(x-1)^{14}.
\end{align*}
To reproduce the numerator, use
$L_2(j)=\sum_k\binom jk^2=\binom{2j}j$
in the $A_n$ formula of Section~10\,\cite{P02} at
$N=8,17$. With $x=1+z$, the coefficients of
$DA(x^3)-CB(x^3)$ modulo $81$ are $27$ at exponents
$11,13,20,22$ and zero elsewhere. Division by $27$ gives
$z^{11}(1+z^9)(1+z^2)$, the stated factorization.
The second digit has a pole of order three at one, excluding
this disc by Proposition~11.1\,\cite{P02}.

\emph{3. Passing from the $A_2$ line to Legendre for $p\ge5$.}
We give the algebra of the correspondence to avoid assuming that
the coordinate $y$ is a rational function of the Legendre
parameter. Use a coordinate $v$ near $1$, and put
\[
 a=a(v)=\frac{1-v^2}{9-v^2},\qquad
 \Lambda(v)=\frac{(v-1)(v+3)^3}{16v^3},\qquad
 T=(1-a)(1-9a)^3 .
\]
Write $Z=27a^2(1-a)/(1-3a)^3$. Direct substitution gives
\begin{align*}
 W&=\Lambda(1-\Lambda)=-16a/T,\\
 T+16a&=(1-3a)^4(1+8Z),\\
 \Psi(\Lambda)&=\frac{W^2}{256(1-W)^3}
              =\frac{a^2 T}{(T+16a)^3}=\phi(Z).
\end{align*}
The last equality uses $1-Z=(1-9a)/(1-3a)^3$.
Hence~\eqref{eq:j0pull} gives
$\Psi(\Lambda)=j_0(q_2(a)^2)=\Psi(\lambda(-q_2(a)))$.
Both arguments have leading term $-16a$, since
$a=-(v-1)/4+O((v-1)^2)$. They are equal as series, by taking
the square root of $\Psi(L)$ with first term $L/16$ and
inverting this last series:
\begin{equation}\label{eq:r10lambda}
                   \Lambda(v)=\lambda(-q_2(a(v))).
\end{equation}
The holomorphic transformations preceding~\eqref{eq:j0pull}
also give
\[
 P(a)^4=\frac{U_0(\phi(Z))^4}{(1-3a)^4(1+8Z)},\qquad
 \mathcal F(\Lambda)^4=\frac{U_0(\Psi(\Lambda))^4}{1-W}.
\]
Since $1-W=(T+16a)/T$, these yield
$P(a)^4=\mathcal F(\Lambda)^4/T$ before reduction.
Reducing this last identity of integral series and using
$D=\mathcal F^{1-p}$ for the Legendre polynomial of
Proposition~\ref{prop:legeisenstein} gives an identity of
rational functions
\begin{equation}\label{eq:r10hasse}
                 H_{1,2}(a)^4=T^{p-1}D(\Lambda)^4.
\end{equation}
This derivation permits specialization even at a pole of the
intermediate parameter $Z$.

Suppose now $\mathcal H_i(y_*)=0$. Choose $a_*$ as in Step 1.
Then $H_{1,2}(a_*)=0$. Since $a_*$ is finite and $y_*\ne0$
is finite, $a_*\notin\{0,1,1/9\}$. Choose a square root $v_*$ satisfying
$v_*^2=(1-9a_*)/(1-a_*)$. It is finite, nonzero and satisfies
$v_*^2\ne9$, because $1\ne9$ in the residue field.
Thus $\ell=\bar\Lambda(v_*)$ is finite and $D(\ell)=0$ by
\eqref{eq:r10hasse}.

\emph{4. The obstruction along a correspondence.}
The rational maps $R_i(v)=r_i(a(v))$ simplify to
\[
 R_O(v)=\frac{v^2(v^2-1)(v^2-9)}{(v^4-9)^2},\qquad
 R_A(v)=-\frac{(v^2-1)(v^2-9)}{64v^2}.
\]
Their degrees $d_i$ are $8,4$. Both have good reduction for
$p\ge5$, as does $\Lambda$. Indeed the displayed numerator and
denominator have disjoint projective zero sets after
homogenization to their common map degree.
Write $\Lambda=N_\lambda/D_\lambda$, $R_i=N_i/D_i$ with
these homogeneous pairs. Take the binary resultant
\[
 C_i(L,Z')=\operatorname{Res}\big(N_\lambda-LD_\lambda,\
                                      N_i-Z'D_i\big).
\]
In particular $C_i(\Lambda(v),R_i(v))=0$.
For every finite $z_*$ the specialization
$\bar C_i(L,z_*)$ is nonzero, of degree at most $d_i$ in $L$.
Indeed factor $\bar N_i-z_*\bar D_i$ into linear forms over
the algebraic closure. By multiplicativity of the resultant
each root $v'$ contributes, up to a nonzero scalar,
$\bar N_\lambda(v')-L\bar D_\lambda(v')$ with the multiplicity
of $v'$ in the fibre. Such a factor is never identically zero.
Poles of $\bar\Lambda$ contribute nonzero constants.

At the cusp, choose $v'$ near $1$ with $a(v')=s_2(a(v))$.
This is possible since $a'(1)=-1/4$.
By~\eqref{eq:r10lambda} and oddness of $p$ we have
$\Lambda(v')=Y(\Lambda(v))$ for $Y(L)=\lambda(w^p)$ when
$L=\lambda(w)$. By~\eqref{eq:r10desc},
$R_i(v')=S_i(R_i(v))$. Hence
\[
                 C_i(Y(\Lambda(v)),S_i(R_i(v)))=0 .
\]
This cusp identity passes to the generic completion, as all
substituted rational maps have nonconstant reduction and the
cusp expansion there is injective. Taking the resultant in $X$
of
\[
        G_p(\Lambda(v),X),\qquad C_i(X,S_i(R_i(v)))
\]
therefore gives zero. Here $G_p$ is the monic modular equation
used in Proposition~\ref{prop:legeisenstein}.

If $S_i$ were regular at $y_*$, this resultant identity would
hold in the local completion at $v_*$ by injectivity.
Take a finite unramified extension containing the required
residues and choose a lift $v_0$ of $v_*$ in its integers. Set $L_0=\Lambda(v_0)$
and $z_0=S_i(R_i(v_0))$. Every local denominator evaluates to
a unit, hence evaluation extends continuously to the completion.
The resultant gives the common-root
condition over an algebraic closure of this field. The Eisenstein calculation in the
proof of Proposition~\ref{prop:legeisenstein} applies to $L_0$
because $D(\ell)=0$. Thus $G_p(L_0,X)$ is irreducible of degree
$p+1$ and reduces to $(X-\ell^p)^{p+1}$. It divides
$C_i(X,z_0)$, and monic division preserves integral coefficients.
Since $\bar z_0=y_*^p$, we obtain
\begin{equation}\label{eq:r10multiplicity}
                   (X-\ell^p)^{p+1}\mid\bar C_i(X,y_*^p).
\end{equation}
The degree bound excludes $A$ for every $p\ge5$ and $O$ for
every $p\ge11$.

\emph{5. The two short fibres.}
For $O$ with $p=5,7$ the involution $v\mapsto-v$ preserves the
fibre with multiplicities and sends $\Lambda$ to $1-\Lambda$.
Thus the multiplicities at $\ell^p$ and $1-\ell^p$ are equal.
Since $2(p+1)>8$, \eqref{eq:r10multiplicity} forces
$\ell^p=1/2$, hence $\ell=1/2$. At five this contradicts
$D(1/2)=1+4/2+1/4\ne0\bmod 5$.
At seven the entire fibre of degree eight must map to $1/2$.
Every point of this fibre is finite and nonzero since $R_O$
takes zero and infinity to zero. The substitution $v\mapsto3/v$
also preserves $R_O$. But
\[
              2\Lambda(v)-1=\frac{v^4+18v^2-27}{8v^3}.
\]
For a point $v$ of the fibre, simultaneous vanishing at $v$
and $3/v$ forces, with $z=v^2$ in characteristic seven,
\[
              z^2+4z+1=0,\qquad z^2+z+4=0 .
\]
Subtraction gives $z=1$, impossible in the first equation.
This completes necessity. The contraction argument of
Section~9\,\cite{P02} gives the assertion on periodic
points because the criterion is stable under residue Frobenius.
\end{proof}

\begin{remark}
The obstruction in~\eqref{eq:r10multiplicity} depends on the
multiplicity of a single value of $\Lambda$ on a fibre, rather
than just the degree of $R_i$. Thus the same argument applies
to a pair of rational maps of good reduction satisfying the
displayed modular correspondence whenever this multiplicity is
less than $p+1$. No inverse branch over the supersingular disc
is required. The script \texttt{vertex\_three.py} verifies the
differential substitutions, rational identities, and the
calculation of the two digits at three using exact arithmetic.
\end{remark}

\section{A Bessel calculation on the zero slot class}
\label{sec:zero11}

\begin{introtheorem}[Hyperoctahedra in dimensions divisible by the prime]
\label{th:zero11}
Let $p\ge5$ be prime and $n\ge4$ a multiple of $p$.
For the hyperoctahedral pencil $H_1=1$, and the exact domain
of integral rational continuation at finite geometric residues
is $H_2\ne0$. Every excluded residue first fails modulo $p^3$.
\end{introtheorem}

The challenge is that the first test of
Proposition~11.1\,\cite{P02} is everywhere regular on this
dimension class. We calculate the derivative of the next
correction and exhibit a pole of order at least one at every
root. The argument also gives a partial test for type $A_n$.
In this subsection $S(t)$ denotes the excellent lift, reserving
$s$ for the number of slots.

\begin{proof}
\emph{Step 1. The Bessel series and dimension zero.}
Use $T=t^2$, $V=T^p$, $\theta=T\,d/dT$ and $s=n$.
For $k\ge0$ put $h_k=\sum_{j=1}^k1/j$ and set
\[
 R(z)=\sum_{k\ge0}\frac{z^k}{(k!)^2},\qquad
 Q(z)=\sum_{k\ge0}h_k\frac{z^k}{(k!)^2},\qquad U=Q/R .
\]
Write $\mathcal L_k(P)=(2k)![z^k]P(z)$ and define
\[
 f_s(k)=\mathcal L_k(R^s)=\binom{2k}k L_s(k),\qquad
 D_s(k)=h_{2k}f_s(k)-\mathcal L_k(UR^s).
\]
Put $F_s=\sum_{k\ge0}f_s(k)T^k$,
$G_s=\sum_{k\ge0}D_s(k)T^k$, $g_s=G_s/F_s$ and
$W_s=1+2\theta g_s$. The canonical coordinate is
$t\exp g_s(T)$. Indeed the coefficient of $T^k$ in
$b(a,t)$ from Step 5 of Proposition~12.1\,\cite{P02} is
\[
 (2k+a)!\,[z^k]\left(R^{s-1}
               \sum_{j\ge0}\frac{z^j}{j!(a+j)!}\right).
\]
In the distinguished coordinate the two multiplicities
are $a+j,j$. In each other coordinate they agree.
Differentiating the finite product $(2k+a)!/(a+j)!$
at $a=0$ gives the factor $h_{2k}-h_j$, as claimed.

These definitions extend coefficientwise to integral $s$,
including negative integers. Let $\partial=z\,d/dz$. Then
$\partial^2R=zR$ and $\partial^2Q=zQ+\partial R$ by the
coefficient recurrence. Thus
$\partial(R\partial Q-Q\partial R)=R\partial R$.
Comparison at zero gives
\[
 1-2\partial U=R^{-2},\qquad
 W_0=F_{-2},\qquad
 w_k:=f_{-2}(k),\quad v_k:=\mathcal L_k(U)=-w_k/(2k)
 \quad(k>0),
\]
where $w_0=1$, $v_0=0$. All $w_k$ are integral by polynomial
dependence of $L_s(k)$.
As $p\mid s$, $F_s\equiv1\bmod p$ by the same dependence.
The first Hasse--Witt polynomial, obtained by truncating the
constant terms below degree $p$ in $t$, is therefore one.

\emph{Step 2. A two-digit formula with one extra power.}
Let $h=(p-1)/2$. For $0\le i,d<p$ we have
\begin{equation}\label{eq:zero11block}
 f_s(pi+d)\equiv f_s(i)\{f_s(d)+2pi D_s(d)\}\pmod {p^2}.
\end{equation}
Here $pi$ denotes the product of $p$ and $i$.
For $s$ a positive multiple of $p$ and $d>0$ the same formula
holds modulo $p^3$. The expression $D_s(d)$ is $p$-integral,
since $p$ in $h_{2d}$ is compensated by $\binom{2d}d$
and $U$ is integral through degree $p-1$ at $p$.

First consider $L_s$ for a positive integer $s$. The no-carry
parts of a composition of $pi+d$ are $pu_j+b_j$ with
$\sum u_j=i$, $\sum b_j=d$. The corresponding multinomial
coefficient is, modulo $p^2$,
\[
 \binom{i}{u_1,\ldots,u_s}\binom{d}{b_1,\ldots,b_s}
          \biggl(1+p\Big(ih_d-\sum_j u_jh_{b_j}\Big)\biggr).
\]
To see this, the product of the nonmultiples of $p$ up to
$pu+b$ is $((p-1)!)^u b!(1+puh_b)$ modulo $p^2$.
Each complete block contributes $(p-1)!$ since
$h_{p-1}=0\bmod p$. Square and sum. In the linear correction
each designated low slot gives the same sum, so $\sum_j u_j=i$
produces
\[
 L_s(i)\left[L_s(d)+2pi\left(h_d L_s(d)
                  -(d!)^2[z^d]UR^s\right)\right].
\]
Carry terms have squared weight divisible by $p^2$.
For $d>0$ and $p\mid s$, the net error is actually divisible
by $p^3$. Group the compositions into orbits under the cyclic
permutation of all $s$ slots. If an orbit had size prime to $p$,
the composition would repeat a block a multiple of $p$ times,
impossible since $p\nmid pi+d$. Both the no-carry errors and
the squared carry terms are invariant within each orbit.
Their sums thus gain a further $p$.

The same complete-block calculation gives
\[
 \binom{2pi+2d}{pi+d}
 \equiv\binom{2i}i\binom{2d}d
        \{1+2pi(h_{2d}-h_d)\}\pmod {p^2}.
\]
When $d>h$, the extra multiple of $p$ in the numerator
contributes $2i+1$ after division by the one in $(2d)!$.
The remaining unit factors need only be computed modulo $p$,
and the displayed brace reduces to $2i+1$. Multiplying by the
preceding formula proves~\eqref{eq:zero11block}. For the stronger
precision, the error in this central binomial calculation gains
a factor $p$ from $L_s(pi+d)$, and the cross term of the two
linear corrections gains at least one $p$ from $L_s(i)$ when
$i>0$. Here $\binom{2d}d(h_{2d}-h_d)$ is integral.
Finally the basic congruence extends to $s=-2$ by taking positive
integers tending to $-2$ in $\Zp$, using coefficientwise
polynomial dependence at each index.

\emph{Step 3. The first variation of the logarithmic derivative.}
For $0\le j<p$ define
\[
 \ell_j=\left.\frac{d}{ds}f_s(j)\right|_{s=0},\qquad
 c(k,j)=\binom{2k}{2j},\qquad
 M_j=h_{2j}\ell_j+
       \sum_{b=1}^{j-1}\bigl(1-c(j,b)\bigr)v_b\ell_{j-b}.
\]
Both $\ell_0$ and $M_0$ are zero. The $M_j$ are integral at $p$,
again because $\binom{2j}j$ divides $\ell_j$.
Set $M(T)=\sum_{j<p}M_jT^j$ and
$A(T)=\sum_{j<p}w_j T^j$. We write $\bmod(p^a,T^{p^2})$
for coefficientwise congruences through degree $p^2-1$.
With $s=p b$ the formula we need is
\begin{align}
 W_s(T)&\equiv W_0(T)
    +2p b\{(\theta M)(T)A(V)+A(T)(\theta M)(V)\}
                         \pmod{(p^2,T^{p^2})} .
 \label{eq:zero11variation}
\end{align}
The notation $(\theta M)(V)$ means differentiation before
substitution.

To verify this, write $N=G_s-g_0 F_s$. Multiplying two series
inside $\mathcal L_k$ inserts $c(k,j)$, whereas multiplying
after transformation has no such factor. Hence
\[
 N_k=[T^k]N=h_{2k}f_s(k)+
        \sum_{j=1}^{k-1}(1-c(k,j))v_j f_s(k-j).
\]
For $0\le i<p$ we claim
\begin{align}
 N_{pi}&\equiv bM_i\pmod p,\label{eq:zero11n0}\\
 N_{pi+d}&\equiv p b\{w_i M_d+(b\ell_d-2iv_d)M_i\}
                    \pmod {p^2}\qquad(0<d<p).\label{eq:zero11nd}
\end{align}

Here are the details including the high half of either digit.
Put $\epsilon_i=1$ for $i>h$ and zero otherwise. Then
\[
 f_s(i)\equiv p b\ell_i\pmod {p^{2+\epsilon_i}}\quad(i>0),
 \qquad p v_{pi}\equiv v_i\pmod p\quad(i>0).
\]
The second follows by~\eqref{eq:zero11block} at $s=-2$.
Also $v_{pi+d}\equiv w_i v_d\bmod p$ for $d>0$.
At a positive multiple $pi$,
$f_s(pi)\equiv p b\ell_i\bmod p^{2+\epsilon_i}$.
This last assertion follows from $L_s(pi)\equiv L_s(i)\bmod p^2$
and the central binomial factor, which has valuation $\epsilon_i$
and agrees with $\binom{2i}i$ modulo $p^2$.
In $N_{pi}$ the harmonic term thus gives $bh_{2i}\ell_i\bmod p$
because $h_{2pi}-h_{2i}/p$ is integral. Among the summands only
$j=pa$ can contribute modulo $p$. Use
$c(pi,pa)\equiv c(i,a)\bmod p$ and the two displayed congruences
to obtain~\eqref{eq:zero11n0}.

For $i,d>0$ with $d\le h$ the proof of~\eqref{eq:zero11block}
gives
\[
 f_s(pi+d)\equiv p^2 b\ell_i(b\ell_d-2i v_d)
                                  \pmod{p^{3+\epsilon_i}} .
\]
Indeed $L_s(pi+d)$ is divisible by $p^2$ by the two-digit
calculation for $L_s$. Its error modulo $p^3$ gains
$p^{\epsilon_i}$ from the central binomial. The central binomial
error is itself multiplied by $p^2$. In the bracket of
\eqref{eq:zero11block} one uses $D_s(d)\equiv-v_d\bmod p$.
For $d>h$ the central binomial at $pi+d$ contains at least
$p^{1+\mathbf 1_{\{2i+1\ge p\}}}$ by the carries in doubling.
Thus $f_s(pi+d)$ is divisible by
$p^{3+\mathbf 1_{\{2i+1\ge p\}}}$, enough even when
$h_{2pi+2d}$ has valuation $-2$.

Now take $i,d>0$ and compute $N_{pi+d}/(p b)$ in the sense
of extracting a common factor $p b$ in a congruence modulo
$p^2$, with no division by $b$ required.
The following list gives the contributions modulo $p$ after
that extraction.
\[
\begin{array}{c|l}
 \text{term}&\text{contribution}\\ \hline
 h_{2pi+2d} f_s(pi+d)&h_{2i}\ell_i(b\ell_d-2i v_d)\\
 j=pi&w_i h_{2d}\ell_d\\
 j=pa,\ 1\le a<i&(1-c(i,a))v_a\ell_{i-a}
                                     (b\ell_d-2(i-a)v_d)\\
 pi+d-j=pa,\ 1\le a<i&(1-c(i,a))\ell_a w_{i-a}v_d\\
 pi+d-j=a,\ 1\le a<d&w_i(1-c(d,a))\ell_a v_{d-a}
\end{array}
\]
For the first line use $h_{2pi+2d}-h_{2i}/p\in\Zp$ for $d\le h$.
For $d>h$ both sides contribute zero since then $\ell_d,v_d$
are divisible by $p$. For the second line,
\[
 c(pi+d,pi)=\prod_{a=1}^{2d}(1+2pi/a).
\]
For $d\le h$ it is $1+2pih_{2d}$ modulo $p^2$. For $d>h$
its residue is $1+2i$, and $\ell_d$ has a factor $p$.
In both cases use $-2iv_i=w_i$.
In the third and fourth lines use Lucas' formula for $d\le h$.
For $d>h$ the relevant terms vanish after extraction by the
bounds just proved. In the last line only $a,d-a\le h$ matter.
If $d>h$ here then $c(d,a)$ and $c(pi+d,a)$ both vanish
modulo $p$ by the low digit. For $d\le h$ their reductions
agree as well. Terms with $pi+d-j=a$, $d<a<p$, vanish since
$a+(p+d-a)>2h$, so at least one of $\ell_a,v_{p+d-a}$ is
zero modulo $p$. Finally when neither index is a multiple of
$p$ and $pi+d-j\ge p$, the $f_s$ term has two factors of $p$.
These observations exhaust the sum, including the case
$pi+d-j=pi$ where the factor $1-c(pi+d,pi)$ or $v_d$ vanishes
modulo $p$.

The third and fourth lines combine by replacing $a$ by $i-a$
in the fourth and using $w_a=-2a v_a$. Together with the first
line this gives $(b\ell_d-2i v_d)M_i$. The other two lines give
$w_iM_d$. If $i=0$ the formula follows at once by expanding
$f_s(d)$ to first order. This proves~\eqref{eq:zero11nd}.

Since $F_s\equiv1\bmod p$, we may replace $1/F_s$ by
$1-(F_s-1)$ modulo $p^2$. In degree $pi+d$ for $d>0$ the
correction in $N/F_s$ subtracts exactly $p b^2\ell_d M_i$
by~\eqref{eq:zero11n0} and the divisibility at mixed indices.
Apply $2\theta$ to $N/F_s=g_s-g_0$. For the mixed coefficient
use $-2d v_d=w_d$, and for the coefficient at $pi$ use
\eqref{eq:zero11n0} directly. This proves~\eqref{eq:zero11variation}.

\emph{Step 4. A degree bound on the second correction.}
Write
\[
 e(T)=\frac1p\log(S(t)/t^p)=E(T)+pE_2(T)\pmod {p^2}.
\]
Only powers of $T=t^2$ occur since
$pe=p g_s(T)-g_s(V\exp(2pe))$ determines the coefficients
successively. All coefficients are integral at $p$ by
$S/t^p\equiv1\bmod p$. Put $y=t^{-1}$ and use $A_j,B_j,L_j$
from Proposition~11.1\,\cite{P02}. Since $H_1=1$,
$\bar A_1=y^{p-1}$ and
$\overline{(B_1-y^p A_1)/p}$ is divisible by $y^{p-1}$ if
the first correction has degree at most $h$ in $T$.
We justify this last point before using it.

For $0<d<p$, the coefficient of $e$ at $T^d$ is
$[T^d]g_s$ by the equation just given. It equals $-v_d$
modulo $p$ by~\eqref{eq:zero11nd} and is zero modulo $p$ for
$d>h$. By $S^{-1}\equiv L_1\bmod p^2$, the whole reduction
of $e$ is a polynomial in $T$ of degree at most $p-1$,
since the denominator after removing $y^p$ is $y^{2p-1}$
and the numerator is odd in $y$. Thus we may take
$E=-\sum_{1\le d\le h}v_d T^d$. This proves the divisibility
and gives the integral polynomial
\[
              Z(y)=y^p(1-p E(T))\equiv S^{-1}\pmod {p^2}.
\]
Moreover $\overline{L'_1(y)/p}=y^{p-1}\bar A(T)$ by differentiating
$Z$ and using $1+2\theta E\equiv A\bmod p$. Hence $H_2=\bar A(T)$.

We claim that $\bar A(V)\bar E_2(T)$ is a polynomial of degree at
most $p^2-1$. In fact
\[
                A_2\equiv A_1 A_1(Z)\pmod {p^2}.
\]
To check this, take the first and the $p$th vertex coefficients
of $\mathscr C U_t\equiv\lambda U_S\bmod p^2$.
After multiplying by $-t$, the first gives $A_1\equiv\lambda t/S$
and the second gives $A_2\equiv(\lambda t/S)A_1(S^{-1})$.
Let $Z_0(y)=Z(Z(y))$. Since $L_1(Z)\equiv Z_0\bmod p^2$ we may
now write, modulo $p^4$,
\[
 A_2\{L_2-L_1(Z)\}\equiv
 B_2-A_1 B_1(Z)-(A_2-A_1 A_1(Z))Z_0 .
\]
The right hand side is an odd polynomial of degree at most
$2p^2-1$ in $y$. By~(11.2)\,\cite{P02} and Taylor expansion
it is divisible coefficientwise by $p^3$. After division by
$p^3 y^{2p^2-1}$ its reduction is
\[
 \bar A(V)\bigl(\bar E(T)^2/2-\bar E_2(T)\bigr).
\]
Indeed $\bar A_2=y^{p^2-1}$,
$\overline{L'_1(Z)/p}=y^{p(p-1)}\bar A(V)$ and
$S^{-1}=y^p\exp(-pe)$. Here $p\ge5$ makes the quadratic
exponential truncation valid modulo $p^3$. This proves the
claim since $ph+2h<p^2$.

\emph{Step 5. A pole at every root.}
Put $B(T)=\sum_{d<p}D_{-2}(d)T^d$.
By~\eqref{eq:zero11block} at $s=-2$,
\[
 W_0(T)\equiv A(T)A(V)+2p B(T)(\theta A)(V)
                                          \pmod{(p^2,T^{p^2})}.
\]
Logarithmic differentiation of the canonical-coordinate identity
gives
\[
       W_s(T)=(1+2\theta e(T))W_s(V\exp(2pe(T))).
\]
In degrees below $p^2$ the last factor modulo $p^2$ is
\[
       A(V)+2p b(\theta M)(V)+2p E(T)(\theta A)(V).
\]
Insert this and~\eqref{eq:zero11variation}. On both sides
$2p b A(T)(\theta M)(V)$ cancels. Subtract
$(1+2\theta E)A(V)$ and divide by $2p$.
Suppressing bars on $A,B,E,M$ in the residue field we get
\begin{equation}\label{eq:zero11pole}
 A(V)\theta\bar E_2=
 \left(\overline{\frac{A-1-2\theta E}{2p}}+b\,\theta M\right)A(V)
              +(B-E A)(\theta A)(V).
\end{equation}
The derivation gives the equality first below degree $p^2$.
The left hand side equals $\theta(A(V)\bar E_2)$ and hence has
degree below $p^2$ by Step 4. The right hand side has degree
at most $p-1+ph<p^2$. Thus the identity holds in $\Fp(T)$.

The polynomial $J=B-E A$ has degree at most $p-1$, and
$[T]J=-8-(-2)=-6$ because $w_1=-4$,
$h_2=3/2$ and $v_1=2$. In particular $J\ne0$.
At each root $\rho$ of $A$ the multiplicity lies between one
and $h<p$. Since $\rho\ne0$, the rational function
$(\theta A)/A$ has a simple pole there. Its substitution at
$V=T^p$ has a pole of order $p$ at $\rho$, because the
Frobenius conjugate $\rho^p$ is also a root. Multiplication
by $J$ cannot cancel that pole. Equation~\eqref{eq:zero11pole}
shows that $\theta\bar E_2$ has a pole at $\rho$.
Differentiation preserves regularity at a finite point, so
$\bar E_2$ itself must have a pole there. The same holds at
each preimage under $T=t^2$. A local representative of $S$
modulo $p^3$ at such a point would give a regular
$\bar E_2$ by taking the logarithm, a contradiction.
Step 4 gives a regular first correction, and the ordinary
theorem covers every remaining disc.
\end{proof}

\begin{corollary}[A single possible residue in type $A$]\label{cor:zero11A}
For $p\ge5$, $n\ge4$ and $p^2\mid n+1$ in the $A_n$ pencil,
$H_1=1$. Every finite geometric zero of $H_2$ first fails modulo
$p^3$, with at most one possible exception. That exception must
belong to $\Fp$, and a test below specifies its only possible
value. For every prime $5\le p\le30\,000$ there is no exception,
so the exact domain for all these dimensions is $H_2\ne0$.
\end{corollary}
\begin{proof}
Keep $R,Q,U$ from the proof above, but put $T=t$, $V=T^p$ and
$s=n+1$. Now use
\[
 \mathcal L_k(P)=(k!)^2[z^k]P,\quad f_s(k)=L_s(k),\qquad
 D_s(k)=h_k f_s(k)-\mathcal L_k(UR^s).
\]
In the two homogeneous coordinates of a root $e_i-e_j$ the
positive and negative choices differ by $a$ and $-a$.
Thus the coefficient of $t^k$ in the distinguished vertex
series $b(a,t)$ is
\[
 ((k+a)!)^2[z^k]\,
  R^{s-2}\left(\sum_{j\ge0}\frac{z^j}{j!(a+j)!}\right)^2 .
\]
The two factorial ratios each contribute one harmonic difference
under differentiation at zero. It follows that
$g_s=2\sum_k D_s(k)T^k/\sum_k f_s(k)T^k$
in the formula $q=t\exp g_s$. Since $p\mid s$, the reduction of
the denominator is one and $H_1=1$.

Here it suffices to work at $s=0$ by taking $s=p^j$ with
$j\to\infty$. Indeed at each fixed degree the coefficients of
$g_s$ and the lift defined by $q(S)=q(t)^p$ depend polynomially
on $s$ over $\mathbb Q_p$ by their successive definitions. By
Proposition~\ref{prop:r9interpolation} at $h=2$ all these lifts
for $j\ge2$ agree modulo $p^3$ with the given one on the
ordinary open and hence in the cusp expansion. So the limit
has the same cusp coefficients at this precision. The digit
identities obtained at the cusp therefore determine the same
generic rational functions by injectivity.

Write $w_k=f_{-2}(k)$, $W=1+\theta g_0=\sum w_k T^k$ by
Step 1 above. Define
\[
       A(T)=\sum_{k<p}w_kT^k,\quad B(T)=\sum_{k<p}D_{-2}(k)T^k,
       \quad E(T)=\sum_{k=1}^{p-1}\frac{w_k}{k} T^k .
\]
The multinomial part of Step 2, without the central binomial,
gives for every $i\ge0$ and $0\le d<p$
\[
 w_{pi+d}\equiv w_i(w_d+2pi D_{-2}(d))\pmod {p^2}.
\]
Indeed the complete-block unit calculation is valid at arbitrary
upper index. Carry across the lowest digit alone suffices to
remove a squared multinomial. Without that carry the upper
multinomial, including any carries in higher positions, is kept
exactly. Thus
\[
 W(T)\equiv A(T)W(V)+2p B(T)(\theta W)(V)\pmod{p^2}.
\]
For $e=p^{-1}\log(S/t^p)$ at the limiting dimension the first
correction is $\bar E$. To see this, the congruence
$S^{-1}+\alpha\equiv B_1/A_1\bmod p^2$ and $H_1=1$ show
that $\bar e$ is a polynomial in $T$ of degree at most $2p-1$.
Differentiating $pe=p g_0(T)-g_0(V\exp(pe))$ gives
$1+\theta\bar e=\bar A$ by the last formula for $W$.
Only degree $p$ still needs checking, since the constant term is
zero. Its coefficient in $e$ is $(w_p-w_1)/p\equiv0\bmod p$,
using the congruence at $i=1,d=0$. Also $H_2=\bar A$ by
the derivative calculation with $y=t^{-1}$ in Step 4,
now differentiating $y^p(1-pE(t))$.

Write $e=E+pE_2\bmod p^2$ and suppress bars on $A,B,E$ in
characteristic $p$. In the identity
$W(T)=(1+\theta e)W(V\exp(pe))$ we use $1+\theta E=A$
exactly before reduction. Subtract $A(T)W(V)$, divide by $p$
and reduce. We obtain
\[
 \theta\bar E_2=J(T)\frac{(\theta A)(V)}{A(V)},\qquad
 J=2B-EA ,
\]
since $W(T)\equiv A(T)W(T^p)\bmod p$ gives
$\theta W/W\equiv\theta A/A\bmod p$.
Again all roots of $A$ are nonzero and have multiplicity below
$p$. At a root $\rho$, continuation modulo $p^3$ requires
$(T-\rho)^p\mid J$. As $\deg J\le2p-2$, write
$J=J_0+T^pJ_1$ with both components of degree less than $p$.
The precise cancellation condition for the derivative is
\[
            J_0+\rho^p J_1=0
                         \quad\text{as a polynomial}.
\]
Here $[T]J_0=-4$, from $w_1=-2$, $D_{-2}(1)=-3$ and
$[T]E=-2$. Thus $[T]J_1$ must be nonzero, and
$\rho^p=4/([T]J_1)\in\Fp$ forces $\rho=4/([T]J_1)$.
There can only be this one candidate, and the first
correction always passes.

For the finite assertion the program \texttt{zero\_slot.py}
uses a prime sieve and truncated series through degree $p-1$.
It computes $R^{-1}$ by inversion of a series with constant
term one, then $R^{-2}$, $U$ and $UR^{-2}$ by multiplication
in $\Fp[z]/(z^p)$. Multiplying coefficient $k$ by $(k!)^2$
gives respectively $w_k$, $-w_k/(2k)$ for $k>0$, and the
subtracted term in $D_{-2}(k)$. The test discards $[T]J_1=0$,
then tests the degree-two coefficient of $J_0+\rho J_1$
at the single candidate. If this vanishes it checks the entire
polynomial and $A(\rho)$. No prime in the stated range passes
all these necessary tests.
\end{proof}

\subsection{Analytic variation in the number of coordinates}
\label{sec:r11variation}

We give a method that can eliminate \emph{every} large dimension
at a given prime, including progressions converging to the exceptional
dimensions. The method works with entire symmetric Laurent forms.
The divisibility of a vertex quotient evaluated at each integer
dimension would not by itself give the analytic estimates needed
here.

Write $\mathscr R$ for the $p$-adic completion of
$\Zp[t]_{(p)}$, with residue field $\Fp(t)$. Denote its ring of
restricted series by $\mathscr R\langle X\rangle$. Thus coefficients
in $\mathscr R$ tend to zero in the $p$-adic topology. As before put
$y=t^{-1}$ and $u_n=s_n^{-1}$. When $n$ is a nonnegative integer
less than two, these symbols denote the limits in
Proposition~\ref{prop:wildinterpolation}. Only the two families
of Conjecture~\ref{conj:r9other} are under consideration.

\begin{proposition}[An analytic dimension parameter]\label{pr:r11analytic}
Fix any nonnegative integer $a$. If $p\ge5$, there exists
$V_a\in\mathscr R\langle X\rangle$ such that
\[
       u_{a+pX}=u_a+p^2X V_a(X),\qquad
       V_a(X)\equiv V_a(0)\pmod p .
\]
Both assertions hold as restricted series, with the first formula
interpolating all the indicated integer dimensions.
In particular, writing
$D_a=\overline{(u_{a+p}-u_a)/p^2}\in\Fp(y)$, for every $r\ge1$
and $z\in\Zp$ one has
\begin{equation}\label{eq:r11tangent}
    \overline{\frac{u_{a+p^rz}-u_a}{p^{r+1}}}=\bar zD_a .
\end{equation}
For $p=3$ one has the analytic interpolation
\[
         u_{a+9X}\in y^3+3\mathscr R\langle X\rangle.
\]
\end{proposition}

\begin{proof}
\emph{Step 1. Orbit coefficients and the interpolation variable.}
Put $\rho=1$ for $p\ge5$ and $\rho=2$ for $p=3$. The formal
dimension is $n=a+p^\rho X$. There are $N=n$ coordinates in the
hyperoctahedral case and $N=n+1$ homogeneous coordinates for $A_n$.
In the latter case we take exponents of sum zero and
\[
   g=\left(\sum_i x_i\right)\left(\sum_i x_i^{-1}\right).
\]
Thus the constant coefficient is $N$. In the former case
$g=\sum_i(x_i+x_i^{-1})$. We use the original permutation
symmetry, including independent sign changes for the
hyperoctahedron and simultaneous negation on the exponent lattice
for $A_n$. Define the size of an exponent to be its $\ell^1$ norm
in the former case, and half its $\ell^1$ norm in the latter.
Then $W_m$ is spanned by orbit sums of size at most $m-1$.
An orbit sum uses each distinct monomial once. It is interpreted
as zero in dimensions with too few slots for its nonzero entries.
In any fixed size range there are finitely many orbit types
independent of the dimension.

We use orbit formulas first for large integer $N$, extracting the
coefficient of a specified output vector with $r$ occupied slots.
When multiplying inputs of fixed types, group the assignments by
the number $d$ of additional slots used. Choosing them contributes
$\binom{N-r}{d}$, and for this fixed choice the remaining counts
are integers independent of $N$. If the sum of the input sizes is
$D$, then $d\le D$. Indeed every additional slot must have
absolute contribution at least two before cancellation. The sum
of the absolute contributions is at most $2D$ in either family.
This argument applies to a product of any number of inputs in
one operation, so there is only \emph{one} binomial factor.
The formulas specialize correctly for small dimensions as well,
since when the specified output exists, choices requiring too
many additional slots contribute zero.

We record two refinements. First, after substituting $N=N_0+p^\rho X$,
\begin{equation}\label{eq:r11loss}
  p^{v_p(\lfloor d/p^\rho\rfloor!)}
                  \binom{N-r}{d}\in\Zp[X].
\end{equation}
In the falling factorial numerator at least $\lfloor d/p^i\rfloor$
factors are divisible coefficientwise by $p^i$ for each
$1\le i\le\rho$. Counting these successive contributions and
subtracting $v_p(d!)$ gives the claim. Second, every coefficient
of $g^k$ at a specified output is an integral polynomial in $N$.
Use ordered choices of letters, one signed letter at each position
for the hyperoctahedron, and two ordered lists of letters for
$A_n$. Label the additional slots in order of first appearance.
This replaces the binomial factor by
$(N-r)(N-r-1)\cdots(N-r-d+1)$. This argument also works with one
fixed orbit sum multiplying $g^k$ when all additional slots are
used in the ordered lists. A slot used only in the orbit sum
would have nonzero output there, so the condition is automatic.

\emph{Step 2. A weighted space of forms.}
Put $\mathscr B=\mathscr R\langle X\rangle$. For
$b=t,t^p,t^{p^2},\ldots$ use sequences representing
\[
      Y=\sum_{m\ge1}p^{w(m)}\frac{A_m}{f_b^m},
      \qquad w(m)=\left\lfloor\frac{m-1}{p}\right\rfloor ,
      \quad A_m\in W_m(\mathscr B).
\]
Require the orbit coefficients of $A_m$ to tend uniformly to zero
as $m\to\infty$. Denote this complete module of sequences by
$\mathscr V_b$, with the supremum norm of the coefficients before
the weights. Working with sequences avoids assuming uniqueness of
a partial fraction expansion. Each sequence specializes to an
integral completed rational form at each integer dimension $n\ge2$.

In~(10.5)\,\cite{P02} take $b'=b^p$ and put
$\ell=\lceil m/p\rceil=w(m)+1$. The coefficients of
\[
          J=(f_{b'}(\mathbf x^p)-f_b(\mathbf x)^p)/p
\]
belong to $\mathscr B$. In fact the numerator has integral
polynomial coefficients in $N$ by the ordered-letter argument.
At every sufficiently large integer of the prescribed residue
class it vanishes modulo $p$ by the Frobenius identity. After
substitution $N=N_0+p^\rho X$ only its constant term needs this
check. We now multiply $A_m,f_b^{p\ell-m}$ and $j$ copies of
$J$ in one operation before extraction. At denominator order
$q=\ell+j$ their total size is at most
\[
         m-1+(p\ell-m)+pj=pq-1 .
\]
The output lies in $W_q$. By~\eqref{eq:r11loss} the coefficient
on the output has valuation at least
\[
  w(m)+j-\lambda(q)=q-1-\lambda(q),\qquad
  \lambda(q)=
  \begin{cases}
    v_p((q-1)!),&p\ge5,\\
    v_3(\lfloor(q-1)/3\rfloor!),&p=3.
  \end{cases}
\]
For $q=1,2$ the loss is zero. For every $q\ge3$,
\begin{equation}\label{eq:r11weight}
        q-1-\lambda(q)\ge2+w(q)
\end{equation}
and the difference tends to infinity. For $p\ge5$, check
$3\le q\le5$ directly. For $q\ge6$ use
$\lambda(q)+w(q)\le(q-1)(1/4+1/5)$, which also shows
$q-1-\lambda(q)\ge3+w(q)$ for $q\ge6$ by integrality.
The latter stronger estimate holds for $q=4,5$ as well.
For $p=3$, use $\lambda(q)+w(q)\le(q-1)/2$ and check
$q=3,4$ directly.

Consequently the terms with $q\ge3$ have the form $p^2 Z_b(Y)$
with $Z_b(Y)\in\mathscr V_{b'}$, and the terms with $q=1,2$
are an exact linear combination of $U_{b'}$ and $pE_{b'}$.
Indeed $W_2$ is spanned by $1,g$, and $1/f_{b'}^2=U_{b'}+E_{b'}$.
In column notation, with $I_b(c,d)=cU_b+dE_b$,
\begin{equation}\label{eq:r11transfer}
   \mathscr C Y=I_{b'}\!\left(\operatorname{diag}(1,p)M_b(Y)\right)
                        +p^2 Z_b(Y).
\end{equation}
Here $M_b$ maps into $\mathscr B^2$ and both maps are linear
of norm at most one. Each output order uses only finitely many
input orders. The identity as rational forms holds after every
integer specialization by the original Cartier expansion.

\emph{Step 3. The two columns remain invertible.}
For the two columns $I_b$ the terms of order $q=1$ are integral
polynomials in $N$ by the ordered-letter argument. At order $q=2$,
after removing the one factor $p$, the coefficients are polynomials
with at most one $p$ in the denominator. Indeed there is just
one $J$, and its term containing $f_{b'}(\mathbf x^p)$ can be
pulled through extraction as multiplication by $f_{b'}$.
Multiplication by $g$ again uses the ordered-letter rule.
Thus $M_b I_b$ has constant first row and at most affine second
row modulo $p$ as functions of $X$. After every sufficiently
large integer specialization its determinant is given by the
unit pivot and normalized Wronskian of
(10.6)\,\cite{P02}--(10.7)\,\cite{P02}. These depend modulo $p$
only on the dimension modulo $p$ by
Proposition~\ref{prop:r9interpolation}. In particular the
determinant has the same nonzero value at $X=0,1$ modulo $p$,
using arbitrarily large integers representing these two residues.
It is therefore a constant unit modulo $p$ as a polynomial.
It follows that $M_b I_b$ is invertible over $\mathscr B$.

\emph{Step 4. A projection in the analytic coefficient ring.}
For a sequence of linear maps $P_b:\mathscr V_b\to\mathscr B^2$
of norm at most one, set
\[
 \begin{aligned}
       Q_b(Y)&=M_b(Y)+\operatorname{diag}(p^2,p)P_{b'}Z_b(Y),\\
       \widehat P_b(Y)&=(Q_b I_b)^{-1}Q_b(Y).
 \end{aligned}
\]
All inverses exist by Step 3. Changing the input maps by
multiples of $p^h$ changes $Q_b$ and the inverse by multiples
of $p^{h+1}$. Iteration starting with the zero maps thus converges
uniformly to a fixed sequence, again denoted by $P_b$. We have
$P_b I_b=1$ and
\[
     P_b(Y)\equiv(M_b I_b)^{-1}M_b(Y)\pmod p .
\]
If $P_b(Y)=0$ then $Q_b(Y)=0$ and~\eqref{eq:r11transfer} gives
\[
 \mathscr C Y=p^2\big(Z_b(Y)-I_{b'}P_{b'}Z_b(Y)\big),
\]
whose parenthesis is in the next kernel. Hence at every integer
specialization
\[
          \mathscr C^j\big(Y-I_b P_b(Y)\big)\equiv0\pmod{p^{2j}}
                         \qquad(j\ge0).
\]
This proves the required property without performing a division
on an arbitrary family of functions taking integral values.

\emph{Step 5. The parameter equation.}
Use $u=t^p$ temporarily and write
\[
          (a_0,d_0)^{\mathsf T}
             =\operatorname{diag}(1,p)Q_t(U_t).
\]
By~\eqref{eq:r11transfer},
$\mathscr C U_t-I_u(a_0,d_0)$ is $p^2$ times an element
of the kernel at $u$. Here $a_0$ is a unit by the constant
first Hasse--Witt factor modulo $p$ in the variable $X$.
We likewise have
\[
 U_{u(1+pT)}=U_u+pT E_u+p^2 Z(T),\quad
 Z(T)=\sum_{m\ge3}p^{m-3}T^{m-1}
                        \frac{(ug)^{m-1}}{f_u^m}.
\]
The sequence $Z(T)$ lies in $\mathscr V_u$ since
$m-3\ge w(m)$ for $m\ge3$ and $m-3-w(m)$ tends to infinity.
Its dependence on $T\in\mathscr B$ preserves all congruences.
Writing $(R(T),S(T))^{\mathsf T}=P_u Z(T)$, solve
\[
 T=\frac{d_0}{p a_0}(1+p^2 R(T))-pS(T),\qquad
 \lambda=\frac{a_0}{1+p^2R(T)}
\]
by contraction. The difference
$\mathscr C U_t-\lambda U_{u(1+pT)}$ is now $p^2$ times a
kernel element at $u$, so its specializations satisfy
(12.1)\,\cite{P02}. The generic uniqueness argument in
Proposition~12.1\,\cite{P02} applies over $\mathscr R$.
Thus $s_{a+p^\rho X}=t^p(1+pT(X))$ with $T\in\mathscr B$.
Continuity identifies all limiting dimensions as well.
Taking a reciprocal proves the asserted interpolation for $p=3$.
\emph{Step 6. A Lucas identity with an orbit shift.}
Suppose $p\ge5$, $1\le m\le3$, $1\le k\le3$, and $H$ is a
single orbit sum in $W_m$. Before substituting the formal dimension,
we claim the coefficientwise identity in $\Fp[N]$
\begin{equation}\label{eq:r11orblucas}
 \mathscr C(H f_b^{kp-m})\equiv
              \mathscr C(H f_b^{p-m}) f_{b'}^{k-1}\pmod p .
\end{equation}
The extracted first factor on the right is a scalar.
We include the polynomial argument because a check only at integer
dimensions would allow additional multiples of $N^p-N$.

Fix an output exponent and expand $f_b^{kp-m}$ by choosing $s$
letters of $g$. In the hyperoctahedral case let $u_i,v_i$ count
positive and negative letters in slot $i$ in one multinomial of
total size $s$. In the other case the two lists give two separate
multinomials, each of size $s$. The prefactor in both cases is
$\binom{kp-m}{s}(-b)^s$. For a monomial of $H$ with exponent
$\alpha$, the condition at a hidden slot is
$\alpha_i+u_i-v_i=0$. Group the hidden slots by their triples
$(\alpha_i,u_i,v_i)$, omitting empty triples. A group of size $d_j$
introduces a denominator $d_j!$ in the falling factorial count.
For $\alpha_i\ne0$, the group has at most $2(m-1)\le4$ members.
For $\alpha_i=0$ we have $u_i=v_i>0$. In this case the
multinomial factors contain \emph{two} copies of $d_j!$.
Indeed an unordered collection of $d_j$ equal-sized nonempty
blocks is counted by dividing by $d_j!$. The positive and
negative blocks can each be unordered, even when they belong
to the same multinomial, by taking the two collections separately.
These divisibilities hold simultaneously for the disjoint groups.
Thus a nonunit denominator leaves a factor of $p$ after cancellation,
and the whole term is zero modulo $p$ as a polynomial in $N$.

In each remaining term we can apply Lucas directly. Write
$s=s_0+ps_1$ with $0\le s_0<p$. Then $s_0\le p-m$,
$s_1\le k-1$, and the multinomial assignments have no carries.
Writing $u_{i,0},v_{i,0}$ for the lower digits, extraction requires
\[
   \alpha_i+u_{i,0}-v_{i,0}\equiv0\pmod p .
\]
Its absolute value is at most $(m-1)+(p-m)=p-1$, hence the
integer is zero, at every slot including those of the output.
Only the upper digits supply the output. The lower and upper
lists can now be chosen independently on the same set of slots.
The binomial, multinomial and $b$-factors separate by Lucas and
$b'=b^p$. The counting factorization is a polynomial identity
over the rationals before reduction, by merging the lists slot
by slot for every sufficiently large integer $N$. In the merged
carry-free assignments all multiplicity denominators are units.
Indeed a repeated nonempty hidden triple with $\alpha_i=0$ uses
a positive digit of $u_i$ in a list of digit sum less than $p$.
The unmixed lists have the same property. This justifies reducing
the counting identity in $\Fp[N]$ and proves~\eqref{eq:r11orblucas}.

\emph{Step 7. Linearity of the first variation.}
For the input $H/f_b^m$, $1\le m\le3$, the two terms entering
$M_b$ come from the extracted numerators
\[
   \mathscr C(H f_b^{p-m}),\qquad
   \frac{\mathscr C(H f_b^{p-m}) f_{b'}
                          -\mathscr C(H f_b^{2p-m})}{p}.
\]
Both are integral polynomials in $N$ by~\eqref{eq:r11orblucas}.
Passing from $1$ and the vertex sum to $1,g$ preserves this
property. Consequently $M_b$ on these inputs is constant
modulo $p$ and affine modulo $p^2$ in $X$, and $P_b$ on
these inputs is constant modulo $p$.

For $U_t$, the only possible contribution to $Z_t(U_t)$
modulo $p$ comes from $q=3$ by the stronger inequality in
Step 2. Its numerator, writing $f'=f_{t^p}$, is
\[
  \frac{1}{p^2}\left(
   \mathscr C(f_t^{p-1})(f')^2
    -2\mathscr C(f_t^{2p-1}) f'
    +\mathscr C(f_t^{3p-1})\right).
\]
The expression in parentheses belongs to $p\Zp[N,t]$
coefficientwise by~\eqref{eq:r11orblucas}. The products here
have integral polynomial coefficients by the ordered-letter
argument. Substitution of $N_0+pX$ shows that terms of degree
at least two are divisible by $p$ after the division by $p^2$.
The constant and linear terms are integral by Step 2. It follows
that $P_u Z_t(U_t)$ is affine modulo $p$, since the surviving
inputs have denominator order three. The definition of $Q_t$
now shows that $a_0,d_0/p$ are constant modulo $p$ and affine
modulo $p^2$.

It follows first that $T$ is constant modulo $p$. Then $S(T)$
is constant modulo $p$, since $Z(T)$ modulo $p$ only uses $m=3$,
with coefficients of $(ug)^2$ integral polynomials in $N$.
The contraction equation shows that $T$ is affine modulo $p^2$.
Since $u_{a+pX}=t^{-p}(1+pT)^{-1}$, it is constant modulo
$p^2$ and affine modulo $p^3$. Removing its value at $X=0$
and dividing by $p^2X$ gives exactly the first assertion.
Substitution of $X=p^{r-1}z$ proves~\eqref{eq:r11tangent}.
\end{proof}

\begin{corollary}\label{cor:r11three}
When $p=3$, write $F(X)=u_{a+9X}=u_a+\sum_{j\ge1}c_jX^j$.
Suppose the two values at $X=9,18$ are congruent to $u_a$
modulo $3^5$ and
\[
       F(18)-u_a\equiv 2(F(9)-u_a)\pmod{3^6}.
\]
Then for all $r\ge4$ and $z\in\mathbb Z_3$ one has
\[
 \overline{\frac{u_{a+3^rz}-u_a}{3^{r+1}}}
             =\bar z\,\overline{\frac{F(9)-u_a}{3^5}} .
\]
\end{corollary}
\begin{proof}
All $c_j$ are divisible by three. At $X=9,18$ the tail from
degree three is divisible by $3^7$. The second difference
therefore gives $2\cdot3^4 c_2\equiv0\bmod3^6$, so
$3^2\mid c_2$ and $F(9)-u_a\equiv 9c_1\bmod3^6$.
It follows that $3^3\mid c_1$. At $X=3^{r-2}z$ the quadratic
term has valuation at least $2r-2\ge r+2$, and each higher
term has valuation at least $3r-5\ge r+2$. The linear term
gives the stated formula.
\end{proof}
\subsection{A finite test on a whole disc of dimensions}
\label{sec:r11criterion}

Here is the local argument turning variation into a domain
classification. Let $A,W$ denote the two reduced polynomials
$\bar A_1,W_1$ in the coordinate $y$ as in the proof of
Corollary~\ref{cor:r10classes}. A candidate is a nonzero geometric
root of $AW$. All dimensions in a class modulo $p$ have exactly
the same candidates. The computation will use two auxiliary
dimensions at which we need the \emph{full} lift, including its
values beyond the ordinary locus.

\begin{lemma}\label{lem:r11centers}
At dimension one the interpolated reciprocal is $C_p(y)$ for
the hyperoctahedron and $2+C_p(y-2)$ for $A_1$, with $C_p$
as in Section~7\,\cite{P02}. At the formal dimension zero
for $A_n$ it is $y^p$. In particular all three reciprocals
are regular at each finite unit.
\end{lemma}
\begin{proof}
In dimension one the two Laurent sums are $x+x^{-1}$ and
$2+x+x^{-1}$. The vertex polynomials are, respectively,
$S_j(y)$ and $S_j(y-2)$ with
$S_0(z)=1$, $S_1(z)=z$ and
$S_{j+1}(z)=zS_j(z)-S_{j-1}(z)$. This follows directly by
geometric expansion in $x^{-1}$. Since
\[
 S_{j-1}(w+w^{-1})=\frac{w^j-w^{-j}}{w-w^{-1}},
 \qquad \frac{S_{2j-1}(z)}{S_{j-1}(z)}=C_j(z),
\]
the stated choices solve the two consecutive quotient identities
exactly by $C_i(C_j(z))=C_{ij}(z)$. The quotient congruences
extend to the interpolation limits by continuity, since all
polynomial denominators are generic units. The successive digits
are unique there by the same derivative calculation, whose
reduced factors agree with those at integer dimensions in the
class. This proves the claim at one.

For $A_n$ we give the formal zero calculation at the cusp.
Use the notation $b(Q,t)$ at the end of the proof of
Proposition~12.1\,\cite{P02} and choose the vertex
$e_1-e_{n+1}$. For $l\ge0$ the term at $t^l$ comes from
two lists of length $Q+l$ with multiplicities differing by
$Q(e_1-e_{n+1})$. With $\sum m_i=l$ its contribution is
\[
      \frac{(Q+l)!^2}
      {\prod_i m_i!^2}
      \frac{m_1!}{(m_1+Q)!}
      \frac{m_{n+1}!}{(m_{n+1}+Q)!}.
\]
Each factorial quotient paired with $(Q+l)!$ is a polynomial
in $Q$. Its logarithmic derivative at zero is
$H_l-H_{m_i}$, where $H_j$ here denotes the harmonic number
and $H_0=0$. Summing the two equal contributions gives
\[
 [t^l]F=L_{n+1}(l),\qquad
 [t^l]G=2\sum_{i=0}^l(H_l-H_i)\binom li^2 L_n(l-i).
\]
Both expressions are rational polynomials in the dimension.
At zero the second formula vanishes since only $i=l$ survives.
Thus $q=t\exp(G/F)=t$ at zero. Coefficientwise, forming
the inverse of this normalized series and substituting $q^p$
are polynomial operations on finite lists of coefficients.
The cusp coefficients therefore converge along the same integer
dimensions. This agrees with the interpolation limit because the
ordinary completion on the fixed dimension class maps continuously
and injectively to the integral cusp ring, by its unit denominators
there and reduction at each precision. Hence $s_0=t^p$ as claimed.
\end{proof}

\begin{proposition}[A two-digit criterion]\label{pr:r11criterion}
Let $p\ge5$ and $0\le a<p$. Compute successive digits of $u_a$
and $u_{a+p}$ in the $y$-coordinate, starting at $y^p$ and
using identical coefficientwise lifts of the reduced numerator
and denominator of the common first digit as in the proof of
Corollary~\ref{cor:r10classes}.
Write $e_1$ and $e_2$ for the first and second digits of $u_a$.
The difference of second digits, in the order $a+p$ minus $a$,
is $D_a$ of~\eqref{eq:r11tangent}. At every candidate where
$e_1$ is regular make the following tests.
\begin{enumerate}
 \item For every $c\in\Fp^\times$, the fraction $e_2+cD_a$
 has a pole at the candidate.
 \item If $e_2$ is regular, then $u_a$ admits integral rational
 continuation there and $D_a$ has a pole.
\end{enumerate}
If the tests hold, every integer dimension $n\ge4$ with
$n\equiv a\bmod p$ and $n\ne a$ has exact finite geometric
domain $H_1H_2\ne0$. This includes $n=a$ as well if $a\ge4$
and every candidate has already been excluded by the first
two digits at $a$.
\end{proposition}
\begin{proof}
The first digits agree by Proposition~\ref{pr:r11analytic}.
For $n=a+pz$, $p\nmid z$, the second digit is
$e_2+\bar zD_a$. This proves exclusion by the first test.
For $n=a+p^rz$, $r\ge2$, $p\nmid z$, the first two digits
are unchanged. If both are regular and $u_n$ extended at the
candidate, so would $u_a$ by the second test. The difference
would then be divisible locally by $p^{r+1}$ by saturation.
Its normalized reduction is $\bar zD_a$ by
\eqref{eq:r11tangent}, contradicting the pole. All noncandidates
are covered by Proposition~12.1\,\cite{P02} and the cusp.
\end{proof}

\begin{introtheorem}[All dimensions at the first ten odd primes]
\label{th:r11allvertex}
For every odd prime $p\le31$, every integer $n\ge4$, and
each of the hyperoctahedral and $A_n$ families, the full finite
geometric domain of integral rational continuation is
\[
                        H_1H_2\ne0 .
\]
The statement is uniform in $n$, with no upper bound on the
number of digits of the dimension.
\end{introtheorem}
\begin{proof}
\emph{Step 1. Root tests by division.}
For nonzero polynomials $R,S$ write $R\smallsetminus S$ for
the result of repeatedly dividing $R$ by $\gcd(R,S)$ until
the gcd is constant. Its roots are exactly the geometric roots
of $R$ that do not annul $S$. Use this operation with the
denominator of a \emph{reduced} fraction to retain the points
where that fraction is regular. Set
\[
 Q_0=(AW)\smallsetminus y,\qquad
 Q_j=Q_{j-1}\smallsetminus\operatorname{den}(e_j).
\]
For $p\ge5$, run over the $p$ classes with $0\le a<p$ and
put $h=2$. For $a<2$ use $a+p^2$ for the base and $a+p^2+p$
for the displaced dimension. These replacements preserve the
digits through $p^3$ by Proposition~\ref{pr:r11analytic}.
The computations verify
\[
  \deg\big(Q_1\smallsetminus\operatorname{den}(e_2+cD_a)\big)=0
                   \quad(1\le c<p),\qquad
  \deg\big(Q_2\smallsetminus\operatorname{den}(D_a)\big)=0 .
\]
Whenever $\deg Q_2>0$, the center is $1,2,3$ for the
hyperoctahedron and $0,1,2,3$ for $A_n$. At $2,3$ the additional
test $\gcd(Q_2,A)=1$ holds up to units, so $u_a$ is regular
at all remaining points by Proposition~\ref{prop:alltwo},
Corollary~\ref{cor:alltwo3} and Theorem~\ref{th:r10three}.
For $0,1$ apply Lemma~\ref{lem:r11centers}. Thus
Proposition~\ref{pr:r11criterion} gives the result.

\emph{Step 2. The ternary classes.}
By Corollary~\ref{cor:r10classes} we need only consider
$n\equiv a\bmod 3^5$, with $a=1,2,3$ or $a=0,1,2$ in the
respective families. Put $h=5$. Compute the digits through this
height at $a$, $a+81$, $a+162$, replacing $a$ by $a+729$ if
$a<2$ and using the same shift in all three evaluations.
This is legitimate by Proposition~\ref{prop:r9interpolation}
with $r(5)=6$. The first four digits are identical. Relative
to the base, the last two displaced fifth digits differ from
the base fifth digit by $D$ and $2D$, respectively. We check
these equalities as rational functions, so
Corollary~\ref{cor:r11three} applies with $D$ as the normalized
variation at all higher orders. The checks give
\[
  \deg\big(Q_5\smallsetminus\operatorname{den}(D)\big)=0,
  \qquad \gcd(Q_5,A)=1\quad(a=2,3).
\]
The second condition is asserted only at centers being tested.
Therefore every candidate surviving the first five digits
admits $u_a$ by the same small-dimensional results. Since
$n\ge4$, we have $n\ne a$. Write $n=a+3^rz$ with $r\ge5$
and $z$ a unit. The difference divided by $3^{r+1}$ reduces
to $\bar zD$, excluding continuation as before.

\emph{Step 3. The finite certificate.}
The following are the sums over the tested centers of the
degrees of $Q_0,Q_{h-1},Q_h$, respectively. Degrees retain
the multiplicities left by repeated gcd division.
\[
\begin{array}{r|rrr|rrr}
 &\multicolumn{3}{c|}{\text{hyperoctahedron}}
 &\multicolumn{3}{c}{A_n}\\
 p&Q_0&Q_{h-1}&Q_h&Q_0&Q_{h-1}&Q_h\\ \hline
 3&16&14&14&12&12&12\\
 5&58&50&28&48&40&28\\
 7&142&110&42&105&77&48\\
 11&386&294&80&294&205&70\\
 13&566&432&72&428&297&96\\
 17&1014&766&112&766&525&112\\
 19&1290&970&126&970&666&144\\
 23&1928&1460&132&1452&995&154\\
 29&3126&2352&196&2350&1598&196\\
 31&3578&2690&210&2694&1822&240
\end{array}
\]
The script \texttt{analytic\_vertex.py} implements these
instructions. The input polynomials and the corrections use
exactly the homogeneous formulas of
Corollary~\ref{cor:r10classes}. It computes their coefficient
matrices in blocks of rows and reduces modulo $p^{2h}$
before matrix products. The stored residues are below $2^{31}$
and twice the modulus fits that bound. Every dot product
uses signed 64-bit arithmetic with at most $2p^h$ summands
bounded by $p^{4h}$, and $2p^{5h}<2^{63}$ for every row.
No computation in this table
bounds the exponent $r$ in the dimension. That last quantifier
follows from the two variation formulas.
\end{proof}

The two-digit criterion applies without a bound on $p$.
Verifying its conditions for every remaining prime, or
handling any exceptions by further obstructions, is still
needed for Conjecture~\ref{conj:r9other} in full.

\subsection{Removing the second divisibility condition in type A}
\label{sec:zero11extra}

\begin{introtheorem}\label{th:zero11extra}
All conclusions of Corollary~\ref{cor:zero11A} hold under the
weaker assumption $p\mid n+1$ for $p\ge5$ and $n\ge4$.
In particular, for every prime $5\le p\le30\,000$ and every
such $n$, the exact finite geometric domain is $H_2\ne0$,
with first failure modulo $p^3$ at every excluded residue.
\end{introtheorem}
\begin{proof}
Use the notation of Proposition~\ref{pr:r11analytic}, now with
$N=n+1$ slots and $V=t^p$, $f'=1-Vg$. Here
$H_1=1$ throughout this class and $H_2$ depends only on
$N\bmod p$. We show that the variation of the second logarithmic
correction, after applying $\theta=t\,d/dt$, is regular at every
finite unit. This preserves every pole used in
Corollary~\ref{cor:zero11A}.

\emph{Step 1. The order-three numerator.}
Put $C_k=\mathscr C(f_t^{kp-1})$ for $1\le k\le3$ and set
\[
 \mathcal D= C_1(f')^2-2C_2 f'+C_3,\qquad
 \mathcal F_N=\sum_{d=0}^{p-1}L_N(d)t^d.
\]
The coefficients in fixed orbit types are integral polynomials in
$N$. We will prove the following coefficientwise congruence in
the polynomial variable $N$
\begin{equation}\label{eq:zero11order3}
       \mathcal D\equiv-2p(N^p-N)\mathcal F_N V^2 g\pmod{p^2}.
\end{equation}

For $q=pi+d$ with $0\le i\le k-1$, $0\le d<p$, consider
$\mathscr C(g^q)$ at a fixed output $\beta$ with $r$ occupied slots.
The two lists of length $q$ have multiplicities differing by
$p\beta$. Thus their lower digits in each slot agree.
When there is no carry from the lower digit, write the lists as
$pu_j+b_j,pv_j+b_j$ with $\sum b_j=d$, $\sum u_j=\sum v_j=i$.
Their two multinomial factors multiply, modulo $p^2$, to the product
of the two upper multinomials and the squared lower multinomial times
\[
       1+p\left(2i h_d-\sum_j (u_j+v_j)h_{b_j}\right).
\]
The complete-block argument of Theorem~\ref{th:zero11} gives this
formula. All hidden multiplicity denominators here are units,
since a group of equal nonempty triples uses a positive digit
in a list of digit sum less than $p$. Summing over the lower list
first, using symmetry for each specified slot, gives
\[
             g^i\{L_N(d)+2pi D_N(d)\},
\]
where $D_N$ uses the type A normalization of
Corollary~\ref{cor:zero11A}. The identity of sums follows for
all sufficiently large integer $N$ before reduction of the
displayed weights, hence as a polynomial with $p$-integral
coefficients. In particular $D_N(d)$ has $p$-integral polynomial
coefficients by its series definition for $d<p$.

For a lower carry each multinomial contains a factor $p$.
As in Step 6 of Proposition~\ref{pr:r11analytic}, grouping the
hidden slots by their common multiplicities introduces denominators
$m_j!$, where $m_j$ counts hidden slots used exactly $j$ times
in each list. Only $m_1$ or $m_2$ could reach $p$, since $q<3p$.
If $m_2\ge p$ or $m_1\ge2p$, each multinomial has valuation
at least two, as the lower digits already sum to at least $2p$.
The total loss is at most two. Thus the only terms possibly
surviving modulo $p^2$ have $p\le m_1<2p$, and each multinomial
has precisely one carry.

Remove $p$ hidden singletons from those terms. The remaining
lists are exactly the no-carry lists of length $q-p$.
Conversely any such pair admits this construction for large $N$.
In restoring the group the ratio of the full weight to the
weight on $N-p$ slots, including the assignment counts, is
\[
 (N-r)_{\underline p}
       \frac{(q_{\underline p})^2}{p!\binom{m_1}p},
 \qquad z_{\underline p}=z(z-1)\cdots(z-p+1).
\]
Indeed the ordered choices of the extra slots must be divided
by $p!$ and by the number of ways of marking $p$ of the
$m_1$ singletons. Each list restores the factor $q_{\underline p}$.
Now $\binom{m_1}p\equiv1$, $q_{\underline p}/p\equiv-i$ and
$(N-r)_{\underline p}\equiv N^p-N$ modulo $p$.
Since $(p-1)!\equiv-1$, the ratio reduces modulo $p^2$ to
$-pi^2(N^p-N)$. We need the remaining sum only modulo $p$,
so replacing $N-p$ by $N$ is valid. The additional contribution
to $\mathscr C(g^q)$ is therefore
\[
          -pi^2(N^p-N)L_N(d)g^{i-1},
\]
interpreted as zero at $i=0$.

\emph{Step 2. Summing the weights.}
The binomial identity
\[
 \binom{kp-1}{pi+d}
 =\binom{kp-1}{pi}
   \frac{\binom{(k-i)p-1}d}{\binom{pi+d}d}
 \equiv \binom{k-1}i(-1)^d(1-pk h_d)\pmod{p^2}
\]
follows by complete blocks for the first factor and by expanding
the $d$ unit factors of the quotient. Multiply by $(-t)^{pi+d}$.
For the no-carry terms the resulting sum has the form
\[
 U(f')^{k-1}+(k-1)R(f')^{k-2},
\]
where $U,R$ are independent of $k$ and the second term is zero
at $k=1$. Indeed the term in $k$ splits as $1+(k-1)$, and
$\sum_i i\binom{k-1}i(-Vg)^i=(k-1)(-Vg)(f')^{k-2}$.
These contributions cancel in $\mathcal D$. Products by $f'$
preserve the polynomial congruences by the ordered-letter
argument of Proposition~\ref{pr:r11analytic}.
For the additional terms the sums
$\sum_{i\ge1} i^2\binom{k-1}i(-V)^i g^{i-1}$
are respectively $0,-V,-2V+4V^2g$. Their combination is
$2Vf'-2V+4V^2g=2V^2g$. This proves~\eqref{eq:zero11order3}.

\emph{Step 3. Passing to the lift.}
Compare $N=pb$ with $N'=p^2$, using $\Delta$ for the former
value minus the latter. The difference of the evaluations of
any integral polynomial in $N$ is divisible by $p$.
Consequently~\eqref{eq:zero11order3} gives
\[
           \Delta(\mathcal D/p^2)\equiv 2b V^2 g\pmod p
\]
in orbit coordinates, since $\mathcal F_0=1$ and $g$ on the right
is reduced at $N=0$. In particular the variation depends only
on $V$. By Step 7 of Proposition~\ref{pr:r11analytic} this is
the entire variation of $Z_t(U_t)$ modulo $p$, in its order-three
slot. The projection $P_V$ on those slots is independent of $N$
modulo $p$ in this class, with entries in $\Fp(V)$ by its
reduced matrix formula. Hence the variation of $P_V Z_t(U_t)$
modulo $p$ belongs to $\Fp(V)^2$.

To make the remaining divisions explicit, use $T_*$ for the
parameter called $T$ in Step 5 of that proposition.
Write $(m_1,m_2)^{\mathsf T}=M_t(U_t)$ and
$(z_1,z_2)^{\mathsf T}=P_V Z_t(U_t)$. Then
\[
 a_0=m_1+p^2z_1,\quad d_0/p=m_2+pz_2,\qquad
 T_*\equiv (m_2+pz_2)/m_1-p S(T_*)\pmod{p^2}.
\]
Here $m_1\equiv H_1=1\bmod p$ and $S(T_*)$ in that proof is
unchanged modulo $p$. The $m_i$ are integral polynomials in $N$
with Laurent polynomial coefficients in $t$ by Step 7 there.
Thus
\[
 \overline{\Delta T_*/p}
 =\overline{\Delta m_2/p}-\bar m_2\,\overline{\Delta m_1/p}
                     +\overline{\Delta z_2}
       \ \in\ \Fp[t,t^{-1}]+\Fp(V).
\]
Since the logarithmic correction is
$p^{-1}\log(1+pT_*)\equiv T_*-pT_*^2/2\bmod p^2$,
the left side equals $\Delta\bar E_2$ with the common first
representative of Corollary~\ref{cor:zero11A}.
The operator $\theta$ kills $\Fp(V)$ and preserves Laurent
polynomials. Therefore no pole of $\theta\bar E_2$ at a nonzero
finite residue can disappear under this change of dimension.
The same single-candidate test and finite certificate apply.
\end{proof}

\section{A dimension derivative and four classes at every odd prime}
\label{sec:classes12}

\begin{introtheorem}\label{th:classes12}
For either the hyperoctahedral or the $A_n$ pencil, take $n\ge4$
and an odd prime $p$. If
\[
                       n\bmod p\in\{0,1,2,3\},
\]
the exact finite geometric domain of integral rational continuation is
$H_1H_2\ne0$.
\end{introtheorem}

The proof will also establish a restriction in arbitrary dimension.
It uses the variation of the second digit, even in classes where the
first correction is a polynomial. The key fact is that the pole from
variation in the number of slots can be read from the logarithmic
derivative of the second determinant alone.

\begin{proposition}[Isolation in a dimension class]\label{pr:isolate12}
Let $p\ge5$ and fix $a\bmod p$. Let $\rho$ be a nonzero geometric
root of $H_1H_2$ in that class.
If the first correction is regular at $\rho$, then $H_2(\rho)=0$.
If in addition $p\nmid\operatorname{ord}_\rho H_2$, the difference
of the reciprocal lifts in any two distinct nonnegative dimensions
$n,n'$ in this class, divided by $p^{1+v_p(n'-n)}$, reduces to a
function having a pole of order exactly $p$ at $\rho$ in the
$t$-coordinate. Here dimensions zero and one for type $A$, and
dimension one for the hyperoctahedron, are interpreted by Lemma~\ref{lem:r11centers}. All limiting
dimensions, including hyperoctahedral dimension zero, use
Proposition~\ref{pr:r11analytic}. In particular at most one such
dimension can admit $\rho$.

Every zero of $H_2$ outside $H_1=0$ has multiplicity at most $p-2$.
Consequently, for fixed $p$ and residue class of $n$, all but at most
$\deg H_2$ integer dimensions $n\ge4$ exclude \emph{every} zero of
$H_2$ outside $H_1=0$.
\end{proposition}

\begin{proof}
Use the notation of Proposition~\ref{pr:r11analytic}, with
$\theta=t\,d/dt$ and $V=t^p$. When a derivative is evaluated at
$V$ it is taken before substitution. Write $N$ for the number of
slots and let
\[
 (m_1,m_2)^{\mathsf T}=M_t(U_t),\quad
 A=\bar m_1=H_1,\qquad B=\bar m_2,\qquad
 \Delta=H_2 .
\]
The $m_j$ are integral polynomials in $N$ with Laurent polynomial
coefficients in $t$ by Step 7 of that proposition. Write $\dot A,\dot B$
for reduction of their formal derivatives in $N$ at the chosen class.
Here and below an identity checked by the orbit formulas at large
integer dimensions in the class applies to the reduced matrices at
the center by that same step. This allows formal centers as well.

\emph{Step 1. A projected second derivative.}
Modulo $p$ the matrix $M_t I_t$ and its determinant are
\begin{equation}\label{eq:tangent12matrix}
 \begin{pmatrix} A&\theta A\\ B&A+\theta B\end{pmatrix},
 \qquad \Delta=A^2+A\theta B-B\theta A.
\end{equation}
Indeed $\theta U_t=E_t$ and $\theta$ commutes with extraction
in the Laurent variables. Differentiate the identity for $U_t$ in
\eqref{eq:r11transfer} at the level of rational forms, recalling that
$\theta U_V=p E_V$ and $\theta E_V=p(\theta E)(V)$.
The terms already divisible by $p^2$ still have this divisibility
after differentiation, coefficientwise in the vertex expansion.
Thus $\mathscr C E_t$ has coordinates
$\theta m_1,p(m_1+\theta m_2)$ modulo $p^2$. Apply the same argument
again to $\theta E_t$ to obtain
$\theta^2 m_1,p(2\theta m_1+\theta^2m_2)$ modulo $p^2$.
The unit pivot (10.6)\,\cite{P02} recovers the coordinates from
these congruences, and (10.7)\,\cite{P02} gives the determinant
after division by $p$.
Using $P_t\equiv(M_t I_t)^{-1}M_t\bmod p$ gives
\begin{equation}\label{eq:projection12}
 \overline{P_t(\theta E_t)_2}
 =\frac{A(2\theta A+\theta^2B)-B\theta^2A}{\Delta}
 =\frac{\theta\Delta}{\Delta}.
\end{equation}
The relevant inputs have order at most three, as required for
the reduced matrix formulas.

\emph{Step 2. A polynomial identity in the number of slots.}
Write $f'=1-Vg$, $C_j=\mathscr C(f_t^{jp-1})$,
$\mathcal F_N=\sum_{d=0}^{p-1}\CT(g^d)t^d$ and
$\mathcal D=C_1(f')^2-2C_2 f'+C_3$.
For type $A$ we have \eqref{eq:zero11order3}. For the
hyperoctahedron we claim that, in orbit coordinates,
\begin{equation}\label{eq:oct12}
     \mathcal D\equiv-2p(N^p-N)\mathcal F_N V^2\pmod{p^2}
             \qquad\text{in }\Zp[N,t].
\end{equation}
For every sufficiently large integral $N$ this expression
$\mathcal D$ vanishes modulo $p^2$ since it is the extraction of
$f_t^{p-1}(f_t^p-f'(\mathbf x^p))^2$. It is important to identify
the polynomial before evaluating $N$.

In the coefficient of $C_j$ at a specified output of size $b$, a
word of length $q\le jp-1$ spends at least $pb$ letters on its
net displacement. Each extra slot uses at least two further
letters. Thus the degree in $N$ is at most
$\lfloor(jp-1-pb)/2\rfloor$. The same bound is valid at $b=0$
for the scalar coefficient. In multiplying $C_1$ by $(f')^2$
the degree can increase by at most one, since a constant from two
letters counts $2N$ choices. The scalar part of $C_2$ has degree
at most $p-1$ and remains below $p$ on multiplication by $f'$.
Its size-one part has degree at most $(p-1)/2$ and gains at most
one on multiplication, from choosing a canceled slot. Hence only
the scalar part of $C_3$ can involve degrees at least $p$.

For that part, a constant word has even length $q$ and uses $m_i$
slots with $i$ positive and $i$ negative occurrences. Its term is
\[
 \frac{(N)_{\underline{\sum_i m_i}}\,q!}
            {\prod_i m_i!\prod_i(i!)^{2m_i}},\qquad
              \sum_i i m_i=q/2 .
\]
If $\sum_i m_i\ge p$, then $q=2p+d$ with $0\le d<p$, and no
$i\ge p$ is possible since $q/2<2p-1$. The valuation of $q!$
is two. Only $m_1\ge p$ can give a nonzero term modulo $p^2$.
Remove $p$ of those slots. The ratio of the term to the corresponding
one of length $d$ on $N-p$ slots is
\[
    (N)_{\underline p}\,
       \frac{q_{\underline{2p}}}{p!\binom{m_1}{p}}
       \equiv -2p(N^p-N)\pmod{p^2}.
\]
Indeed the factors $p,2p$ contribute $2p^2$, the others in the
two complete blocks contribute $1$ modulo $p$, and
$\binom{m_1}{p}\equiv1$. The remaining count may use $N$ in place
of $N-p$ modulo $p$. Also
$(-1)^{2p+d}\binom{3p-1}{2p+d}\equiv1\bmod p$.
This accounts for every term of degree at least $p$ modulo $p^2$.
After subtracting the claimed right side, only a polynomial of
degree less than $p$ remains modulo $p^2$. It vanishes at $p$
large integers representing the distinct residues. Their
Vandermonde determinant is a unit, proving \eqref{eq:oct12}.

\emph{Step 3. The complete variation.}
Use $z=(z_1,z_2)^{\mathsf T}=P_V Z_t(U_t)$ and
$T=(s_n/V-1)/p$. The contraction equation in the proof of
Proposition~\ref{pr:r11analytic} gives
\[
 T\equiv\frac{m_2}{m_1}
             +p\left(\frac{z_2}{m_1}-S(T)\right)\pmod{p^2},
 \qquad
 \overline{S(T)}=(B/A)^2
       \overline{P_V\big((Vg)^2/(f')^3\big)_2}.
\]
In particular $\bar T=B/A$ and $\overline{S(T)}$ is constant
in the dimension class. In comparing $n+p$ with $n$, the reduced
projection $P_V$ is unchanged. Only the order-three numerator
$\mathcal D/p^2$ contributes to $Z_t(U_t)$ modulo $p$.
Any discarded polynomial in $p^2\Zp[N,t]$ has equal values
modulo $p$ at $N,N+p$ after division by $p^2$. Since
$(N+p)^p-(N+p)-(N^p-N)\equiv-p\bmod p^2$, and
$N^p-N\equiv0\bmod p$ at integer $N$, the difference of
the two numerators is
\[
 2A(t)V^2\begin{cases}
        g,&\text{type }A,\\
        1,&\text{hyperoctahedral}.
      \end{cases}
\]
Here the orbit basis is fixed, so $g$ in type $A$ depends only
on the residue of $N$ after reduction. The identities
\[
 \frac{2Vg}{(f')^3}=(\theta E)(V)+E_V,\qquad
 \frac{2}{(f')^3}=(\theta E)(V)+3E_V+2U_V
\]
follow by differentiating $E_V=Vg/(f')^2$ in its own argument.
Applying \eqref{eq:projection12} to the difference and dividing by
$A(t)$ gives $V^\kappa(2\kappa-1+(\theta\Delta/\Delta)(V))$,
where $\kappa=1$ in type $A$ and $\kappa=2$ in the
hyperoctahedral case. Finally $u_n=V^{-1}(1+pT)^{-1}$, so the
tangent in \eqref{eq:r11tangent}, written as a function of $t$, is
\begin{equation}\label{eq:tangent12}
 D_a=-\frac{\dot B A-B\dot A}{VA^2}
       -V^{\kappa-1}
                \left(2\kappa-1+\frac{\theta\Delta}{\Delta}(V)\right).
\end{equation}

\emph{Step 4. Pole orders.}
On a unit disc the first correction is regular exactly when $B/A$
is regular there. In this case
\begin{equation}\label{eq:ratio12}
 \frac{\Delta}{A^2}=1+\theta(B/A)
       \equiv\frac{t s_n'(t)}{p s_n(t)}\pmod p .
\end{equation}
Thus a root of $A$ where the first correction is regular must
also annul $\Delta$. The first summand of \eqref{eq:tangent12}
is $-(\dot B-(B/A)\dot A)/(VA)$. Its pole order is at most
$\operatorname{ord}_\rho A\le p-1$ since $A(0)=1$ and
$\deg A\le p-1$. If $p$ does not divide the multiplicity of
$\rho$ in $\Delta$, then $\theta\Delta/\Delta$ has a simple pole
at $\rho^p$ as well. Substitution gives a pole of order $p$,
which survives. Equation~\eqref{eq:r11tangent} now gives the
asserted difference at every depth. If both lifts admitted the
disc, local saturation would make the reduced difference
regular, a contradiction.

At a unit $\rho$ with $A(\rho)\ne0$, divide \eqref{eq:ratio12}
by $t$. In the local coordinate $x=t-\rho$ the coefficient of
$x^{p-1}$ in $(B/A)'$ is zero and that in $1/t$ is $\rho^{-p}$.
This proves the final multiplicity bound. Sum the isolation
conclusion over all such geometric roots.
\end{proof}

The file \texttt{tangent.py} checks \eqref{eq:tangent12} in all
106 classes of the two families at $p=5,7,11,13,17$, comparing
the first two extracted numerators with the dimension difference
of the second vertex digits. No test at a finite list of primes
is needed in the proposition.

\begin{proof}[Proof of Theorem~\ref{th:classes12}]
The prime three is covered by Theorem~\ref{th:r11allvertex}.
Suppose $p\ge5$. Write $a=n\bmod p$ and compare $n$ to the
center $a$. If the center admits a candidate and its multiplicity
in $H_2$ is prime to $p$, Proposition~\ref{pr:isolate12} excludes
that candidate for every $n\ne a$ in the class. If the center's
first correction has a pole, every dimension in the class already
fails modulo $p^2$. We will also need the case when the center
itself first fails modulo $p^3$.

\emph{Step 1. The centers zero and one.}
At zero for the hyperoctahedron use Theorem~\ref{th:zero11}.
At zero for type $A$, the one-slot sum is the constant one,
so $A=(1-t)^{p-1}$. Since $u_0=y^p$, \eqref{eq:ratio12} gives
$\Delta=A^2$. Its sole root has multiplicity $2p-2$ and is
admitted by the center.

At one define $D=1-4t^2$ in the hyperoctahedral family,
$D=1-4t$ in type $A$, and $h=(p-1)/2$. In both cases
$A=D^h$. Indeed, the constant term series for $x+x^{-1}$
is $(1-4t^2)^{-1/2}$ by the central binomial formula.
For $2+x+x^{-1}$ use $(1+x)(1+x^{-1})$ to get
$(1-4t)^{-1/2}$. Taking the $(1-p)$th power gives the first
determinant. For $z=w+w^{-1}$, differentiation yields
\[
 \frac{C_p'(z)}{p}
     =\frac{w^p-w^{-p}}{w-w^{-1}}
     \equiv(z^2-4)^h \pmod p .
\]
By Lemma~\ref{lem:r11centers}, $u_1$ is $C_p(y)$ or
$2+C_p(y-2)$, respectively. The quotient in \eqref{eq:ratio12}
is also $y u_1'(y)/(p u_1(y))$, so it reduces to $D^h$ after
substituting $y=t^{-1}$. Thus $\Delta=D^{3h}$.
Each root is simple in $D$ and $p\nmid3h$. The center admits
all of them, and isolation applies.

\emph{Step 2. The center two.}
By Proposition~\ref{prop:alltwo} the two determinants have
no common roots, the second being the $(p-1)$st power of the
displayed polynomial there. Every first-determinant zero must
therefore fail the first correction. Every second-determinant
zero is admitted by the center and is excluded for other
dimensions by Proposition~\ref{pr:isolate12}.

\emph{Step 3. Roots over the center three.}
Theorem~\ref{th:r10three} and isolation treat every second-
determinant zero outside $A=0$. We need more information at
an $A$-zero since exclusion of the center alone need not
propagate to all nearby dimensions.

Use $y=t^2$ in the hyperoctahedral case and $y=t$ for type $A$,
as in Lemma~\ref{lem:r10pair}. Let $y_*\ne0$ be a zero of
$\mathcal H_i$, the first determinant of the center in this
variable. Take a finite preimage $a_*$ under $r_i$ with
$\bar h_i(a_*)\ne0$, as in the proof of
Theorem~\ref{th:r10three}. Here $a$ denotes the $A_2$ parameter.
Put $A_2(a)=H_{1,2}(a)$ and $\Delta_2=H_{2,2}$ for that
two-dimensional pencil. By \eqref{eq:r10desc}, $A_2(a_*)=0$.
In particular $\Delta_2(a_*)\ne0$ and $a_*$ is different from
$0,1,1/9$.

This is a simple zero of $A_2$. Indeed $P$ satisfies the
second-order equation in Step 3 of the proof of
Lemma~\ref{lem:r10pair}, with coefficients regular at $a_*$.
The reduction $A_2=\bar P/\bar P^p$ satisfies the same equation
since differentiation annihilates the denominator. This identity
holds first at the cusp and hence as a rational identity.
A vanishing order $j$ between two and $p-1$ would leave the
nonzero leading factor $j(j-1)$ from the second derivative.
Larger orders are impossible by the degree bound.

Write $e$ for the local degree of $\bar r_i$ at $a_*$.
By \eqref{eq:r10desc},
$e\operatorname{ord}_{y_*}\mathcal H_i=2$, so $e=1$ or $2$.
Set $d(a)=a r_i'(a)/r_i(a)$ and denote the corresponding second
determinant in the variable $y$ by $\Delta_i$. In the squared
variable the logarithmic derivative of $S_i(y)$ equals that of
$s_3(t)$ since the factors two cancel. Thus the determinant
ratio is a function of $y$ by \eqref{eq:ratio12}. Differentiate
$S_i(r_i(a))=r_i(s_2(a))$ logarithmically and divide by $p$
before reduction. Since $\bar s_2=a^p$, this gives
\[
 \frac{\Delta_i(r_i(a))}{\mathcal H_i(r_i(a))^2}
    =\bar d(a)^{p-1}\frac{\Delta_2(a)}{A_2(a)^2}
                       \quad\text{in }\Fp(a).
\]
Here $d$ reduces to order $e-1$ since $p\nmid e$. Consequently
\[
       e\operatorname{ord}_{y_*}\Delta_i=2+(e-1)(p-1).
\]
For $e=1$ the ratio has a pole and excludes the entire class
already by the first correction. For $e=2$ the multiplicity in
$\Delta_i$ is $(p+1)/2$. Since $t\mapsto y$ is unramified on units,
the same multiplicity holds in $t$. If the first correction has a
pole we are done. Assume henceforth that it is regular.

\emph{Step 4. The second digit at a ramified preimage.}
For the $A_2$ lift write $V=a^p$ and use Step 3 of
Proposition~\ref{pr:isolate12}. In the generic ring,
\[
 s_2(a)\equiv V+p f+p^2 g_*\pmod {p^3},\qquad
 f=V\frac{m_2}{m_1},\qquad
 \bar g_*=V\left(\frac{\bar z_2}{A_2}
                -\overline{S(T)}\right).
\]
The function $\bar f$ has a simple pole at $a_*$. In fact
$\Delta_2=A_2^2+A_2\theta B-B\theta A_2$ is nonzero there,
so $B(a_*)\ne0$. Also $\bar g_*$ has pole order at most two.
To see this, the reduced projection on each of the terms used
in $z_2,S(T)$ has denominator dividing $\Delta_2(V)$ up to
units at $a_*$ by \eqref{eq:tangent12matrix}. The inputs of
$\bar z_2$ are Laurent polynomials in $a$ and those of
$\overline{S(T)}$ have the additional scalar $(B/A_2)^2$.
As $\Delta_2(a_*^p)\ne0$, this proves the bound.

Expand $r=r_i$ by Taylor's formula in the generic ring to get
\[
 r(s_2(a))\equiv r(V)+p r'(V)f+
   p^2\left(r'(V)g_*+\frac{r''(V)}2 f^2\right)\pmod{p^3}.
\]
At $a_*$, $\bar r'(V)$ vanishes to order $p$, while
$\bar r''(V)/2$ is a unit by simple ramification at the
Frobenius conjugate. In the term of order $p$, choose a local
lift $L$ of $\bar r'(V)/A_2$ and write
$r'(V)=m_1 L+pL_1$ with $L_1$ local by saturation.
Then $p r'(V)f=p V m_2L+p^2 L_1 f$. The extra second-digit
term has pole order at most one. The product $\bar r'(V)\bar g_*$
is regular, but $\bar r''(V)\bar f^2/2$ has pole order exactly
two. Thus the second digit of the pullback has a double pole.

This is an intrinsic order after the lower digits have been
lifted locally, since changing such lifts changes the next
digit by a regular function. As $\bar r$ has local degree two,
\eqref{eq:r10desc} implies that the second digit of $S_i$ has
a simple pole at $y_*$. Passing from $S_i$ to $s_3$, and then
to $u_3$, preserves this order. Indeed $t\mapsto y$ is
unramified, and raising a unit to its second power or taking its
reciprocal multiplies the new digit by a unit after subtracting
a compatible local lift.

Finally, if $n\equiv3\bmod p^2$ the second digit of $u_n$
is the same as that of $u_3$. Otherwise their difference has
pole order $p$ by Proposition~\ref{pr:isolate12}. In neither case
can the simple pole just found be canceled. This excludes every
remaining root of the center's first determinant. The ordinary
locus and the cusp are covered by Proposition~12.1\,\cite{P02},
completing the proof.
\end{proof}

\subsection{One residual fibre and the number of exceptional dimensions}
\label{sec:finiteness12}

\begin{proposition}\label{pr:finite12}
Fix $p\ge5$ and a dimension class modulo $p$. Use
$Y=t^\kappa$ with $\kappa=1$ for type $A$ and $\kappa=2$
for the hyperoctahedron. Write $H_2(t)=W(Y)$.
Apart from at most $\deg W$ integer dimensions in the class,
every candidate is excluded, with the possible exception of
one fibre $Y=\lambda$ over $\lambda\in\Fp^\times$. This fibre
requires a zero of $H_1$ and multiplicity exactly $p$ in $W$.
It is absent as an obstruction whenever
\[
 W=W_0+Y^pW_1,\quad \deg W_j<p,\qquad
 W_1(0)=0\quad\text{or}\quad W_1\ne W_1(0)W_0.
\]
For each fibre separately the set of admitting dimensions $n\ge4$
in the class is finite or is the entire class.
For all odd primes $p\le500$ the domain in both families is
$H_1H_2\ne0$ for all but finitely many dimensions. For $p\le31$
there are no exceptional dimensions by Theorem~\ref{th:r11allvertex}.
\end{proposition}

\begin{proof}
\emph{Step 1. Size of the second determinant.}
We compute $A,B$ of \eqref{eq:tangent12matrix} in the coordinate $Y$.
Use the Bessel notation of Theorem~\ref{th:zero11} and
Corollary~\ref{cor:zero11A} with the appropriate normalization for
each family. Then
\begin{align*}
 A&=\sum_{j=0}^{p-1}\bar f_N(j)Y^j,&
 B&=\frac{2}{\kappa}\sum_{j=0}^{p-1}\bar D_N(j)Y^j .
\end{align*}
In the hyperoctahedral case the summands of $A$ past $(p-1)/2$
vanish. We spell out the second formula. Set
$C_2=\mathscr C(f_t^{2p-1})=b_0+b_1g$ with scalar coefficients
$b_i$. Writing the order-two numerator $C_1 f'-C_2$ in the basis
$U_V,E_V$ gives $m_2=-(b_0+b_1/V)/p$. Indeed
$1/(f')^2=U_V+E_V$ and $g/(f')^2=E_V/V$.
For $0\le d<p$, the binomial factors at degrees $d,p+d$ of
$f_t^{2p-1}$, including signs, are respectively
$1-2p h_d$ and $-(1-2p h_d)$ modulo $p^2$ by the calculation
of Theorem~\ref{th:zero11extra}. Here $h_d$ is the harmonic sum.

In type $A$, at integer slot count $N$ the extraction of $g^{p+d}$
is $g(f_N(d)+2pD_N(d))$ modulo $p^2$, by the two-list calculation
in that theorem. The term involving $p(N^p-N)$ vanishes at
integer $N$. Thus after division by $p$ only $2D_N(d)$ remains
in $B$. In the hyperoctahedron, for $d=2j$ the high power
$g^{p+2j}$ has only vertex output after extraction. At $x_1$
the multiplicities of the two letters in slot one are
$p+l_1,l_1$, with $l_i,l_i$ in each other slot, $\sum_i l_i=j$.
Relative to the constant word of length $2j$ the factorial
ratio is
\[
 \frac{(p+2j)!\,l_1!}{(2j)!\,(p+l_1)!}
       \equiv 1+p(h_{2j}-h_{l_1})\pmod{p^2}.
\]
This gives $f_N(j)+p D_N(j)$ and the asserted formula through
$j=(p-1)/2$. For odd $d$, the low scalar is zero and the high
extraction has only a constant term $f_N(j)$ with $2j=p+d$.
This is divisible by $p$ and $D_N(j)\equiv f_N(j)/p\bmod p$
because $h_{2j}$ has just the one nonintegral term and $(2j)!$
is divisible by $p$. This finishes the computation.

Now $W=A^2+\kappa Y(AB'-BA')$ with primes in $Y$.
Thus $W(0)=1$ and $\deg W\le2p-2$ in type $A$, or
$\deg W\le3(p-1)/2$ in the hyperoctahedron. A nonzero
multiplicity divisible by $p$ must be exactly $p$ and can occur
at just one root, fixed by Frobenius. Divisibility by
$Y^p-\lambda$ requires $W_0+\lambda W_1=0$, so
$\lambda=-1/W_1(0)$ and $W_1=W_1(0)W_0$.
This proves the stated test. All other fibres are treated by
Proposition~\ref{pr:isolate12}. At most one dimension for each
root in $Y$ needs to be retained, since the hyperoctahedral lift
is odd by its canonical coordinate and hence admits $t$ exactly
when it admits $-t$.

\emph{Step 2. The dichotomy.}
Work over a finite unramified extension containing the chosen
nonzero residue. Let $\mathscr G$ be the completed generic ring
over this extension and let $\mathscr L$ be its completed local
subring at the residue. This is a closed saturated additive
subgroup. Indeed a local representative generically divisible by
$p$ has zero rational reduction and is divisible by $p$ locally,
also at each finite precision. Iteration shows that the local
topology is the induced topology, so completeness implies
closedness. Hence $\mathscr G/\mathscr L$ is separated and
has no $p$-torsion. Admitting the lift at that residue amounts to
the reciprocal belonging to $\mathscr L$, since its reduction is
a unit there.

The reciprocal in the dimension $a+pX$ is a restricted series
by Proposition~\ref{pr:r11analytic}. If infinitely many distinct
integer dimensions in the class admit the fixed residue, their
$X$-coordinates have a subsequence converging to $x\in\Zp$.
Expand the restricted series at $x$ with coefficients $c_j\in
\mathscr G$. Such a translation preserves restrictedness by the
binomial formula and the convergence of the coefficients to zero.
Closedness gives $c_0\in\mathscr L$. Inductively, if the first
$j$ coefficients are local, subtract the corresponding terms
at each point of the sequence and divide by $(X-x)^j$, omitting
a possible point equal to $x$. The quotient is generically integral
by the expansion and locally integral by saturation, since $X-x$
is a power of $p$ times a unit. Passing to the limit gives
$c_j\in\mathscr L$. All values are therefore local. This proves
the dichotomy.

\emph{Step 3. A finite test only in the prime and residue.}
The program \texttt{isolate.py} checks the polynomial test in
Step 1 for $5\le p\le500$. For each such prime it works modulo
$z^p$, forming $R^N$ and $Q R^{N-1}$ successively by multiplication
by $R$. Scale the coefficients by $j!^2$ or $(2j)!$ as above.
In the high hyperoctahedral range use
$(2j)!/p\equiv-(2j-p)!\bmod p$. The program takes slot counts
$2,\ldots,p-1$ in the hyperoctahedron and $5,\ldots,p-1$ in type
$A$, totaling $21345$ and $21066$ classes, respectively.
No class tested passes both necessary equalities for a residual
fibre. The omitted low-dimensional centers are covered by
Theorem~\ref{th:classes12}. For the remaining type $A$ class
$N\equiv0$ use $A=1$ and Proposition~\ref{pr:isolate12}.
The absolute bound of finitely many dimensions in the statement
therefore follows. This last calculation does not test whether
any isolated dimension actually survives.
\end{proof}

\subsection{An indicial restriction on the residual fibre}
\label{sec:indicial12}

We now give an argument uniform in $p$. Put $r=n\bmod p$ in
$[0,p-1]$. For $r\ge4$ take $N=r$ for the hyperoctahedron and
$N=r+1$ for type $A$. In the latter case $r=p-1$ gives $A=1$
and no common root. Hence assume $N<p$. Write $\nu=4$ for the
hyperoctahedron and $\nu=1$ for type $A$ and set
\[
              P(Y)=\prod_{0\le j<N/2}(1-\nu(N-2j)^2 Y).
\]

\begin{introtheorem}\label{th:indicial12}
Let $p\ge5$, $4\le r<p$ and $N<p$ as above. If the first
correction is regular at a common root $\lambda$ of $A$ and $W$
with $\ord_\lambda W=p$, put $a=\ord_\lambda A$.
Then $1\le a\le(p-1)/2$ and the following alternatives exhaust
the possibilities.
\begin{enumerate}
\item If $a=1$, then $r=4$ and $P(\lambda)=0$.
\item For $a\ge2$ and $P(\lambda)\ne0$, one has $2r\ge p+4$.
\item For $a\ge2$ and $P(\lambda)=0$, one has $2r\ge p+6$,
or $r$ is odd, $3r\ge p+8$ and $2a=p+4-r$.
\end{enumerate}
In particular, for
\[
 r\ge5,\quad
 \begin{cases}
  2r<p+4&\text{if $r$ is even},\\
  3r<p+8&\text{if $r$ is odd},
 \end{cases}
\]
at most $\deg W$ dimensions in this class can fail to have
the exact domain. This last statement also holds for $N=p$
in type $A$ by Proposition~\ref{pr:isolate12}.
\end{introtheorem}

\begin{proof}
\emph{Step 1. Two solutions from the Bessel equation.}
Use $\partial=z\,d/dz$ and the two series $R,Q$ of the proof of
Theorem~\ref{th:zero11}. The identities $\partial^2 R=zR$ and
$\partial^2 Q=zQ+\partial R$ show that $R$ and $R\log z-2Q$
solve the same order-two equation. For any solution $u$ put
\[
 D_0=1,\quad D_1=\partial,\quad
 D_{j+1}=\partial D_j-j(N-j+1)zD_{j-1}\qquad(1\le j\le N).
\]
For $0\le j\le N$ we have
\[
 D_j(u^N)=\frac{N!}{(N-j)!}u^{N-j}(\partial u)^j .
\]
Indeed the term differentiating $(\partial u)^j$ cancels the
second summand of the recursion, leaving exactly the next
falling factorial. At $j=N$ there is no remaining term, so
$D_{N+1}(u^N)=0$. Substitute $u=R+c(R\log z-2Q)$ and take
the constant and linear coefficients in $c$ over $\mathbb Q$.
It follows that $D_{N+1}$ annihilates both $R^N$ and
$R^N\log z-2R^{N-1}Q$.

Write $D_{N+1}=\sum_i z^i P_i(\partial)$.
Let $e=1$ in the hyperoctahedral case and $e=2$ in type $A$,
so $r=N+1-e$. Put $d_k=(2k)!$ or $(k!)^2$, respectively.
Multiply a coefficient of index $k$ by $d_k$. For the
logarithmic solution this operation is applied at $k+x$
to first order in $x$, using
\[
 d_{k+x}=d_k(1+2x h_{2k})\quad\text{or}\quad
 d_k(1+2x h_k)\pmod{x^2}.
\]
Indeed replacing $\log z$ by the coefficient of $x$ in $z^x$
encodes the two solutions as the coefficients of $1,x$ in
$z^x(R^N-2xR^{N-1}Q)$. The quotients $d_{k+x}/d_{k-i+x}$
are products of consecutive factors by the harmonic difference
formula. Their last factors supply $(k+x)^e$ up to a constant.
Dividing each positive-index equation by $(k+x)^e$ yields the
operator in $\delta=Y\,d/dY$ given by
\begin{align*}
 \mathcal D&=\delta^r+\sum_{i\ge1}Y^i P_i(\delta) L_i(\delta),\\
 L_i(s)&=
 \begin{cases}
  2\prod_{j=1}^{2i-1}(2s+j)&\text{for the hyperoctahedron},\\
  \prod_{j=1}^{i-1}(s+j)^2&\text{for type $A$}.
 \end{cases}
\end{align*}
At index zero the new equation holds since $x^r=0$ modulo $x^2$.
The two transformed solutions have regular parts $F_N$ and $2G_N$
in the notation of Theorem~\ref{th:zero11} and its type $A$
analogue. The second solution has logarithmic part $F_N\log Y$.

\emph{Step 2. Reduction including the boundary index.}
Over $\Fp[Y,\ell]$ let $\delta\ell=1$. We claim
\[
                \mathcal D A=\mathcal D(A\ell+\kappa B)=0.
\]
Up to index $p-1$ this follows directly from
Proposition~\ref{pr:finite12}, since $\kappa B$ truncates $2G_N$.
The next row also holds after deleting the input at index $p$.
Indeed $f_N(p)$ is integral by its multinomial formula, and
$pD_N(p)$ for the harmonic coefficients is integral by the same
formula with a harmonic factor whose indices are at most $2p$.
The omitted terms in the two equations are
$p^r f_N(p)$ and $2p^rD_N(p)+rp^{r-1}f_N(p)$, zero modulo $p$.
For a row $k>p$ and a retained index $j=k-i<p$, the type $A$
factor $L_i(j)$ contains $p^2$ as the square of one factor.
Consequently both its value and derivative vanish modulo $p$.
In the hyperoctahedral case the product contains $2p$, and
$j\ge p+1-\lfloor(N+1)/2\rfloor>(p-1)/2$. Its derivative is
multiplied by $[Y^j]A=0$. This treats every remaining row.

\emph{Step 3. The leading coefficients.}
The recursion for $D_{N+1}$ expands over coverings of $N+1$
consecutive positions by singles and adjacent pairs. A single
contributes $\partial$, a pair at positions $j,j+1$ contributes
$-j(N-j+1)z$, with later positions acting on the left. With $i$
pairs, moving all $z$ to the left adds to each single the number
of pairs preceding it, since $\partial z=z(\partial+1)$. Thus
$\deg P_i\le N+1-2i$. Reflecting the covering preserves its
weight and replaces each shift $v$ by $i-v$. Hence
\[
 P_i(-i-s)=(-1)^{N+1-2i}P_i(s).
\]
The factor $L_i$ has degree $2i-e$ and the corresponding
reflection parity. The coefficient of $s^{r-1}$ in the product
is therefore $ri/2$ times that of $s^r$.

To find the leading coefficients of the $P_i$ ignore all the
shifts. The resulting commutative recursion is the expansion by
the last row of the characteristic determinant of
$u\partial_v+zv\partial_u$ on homogeneous polynomials of degree
$N$ in $u,v$. In the monomial basis the products of opposite
off-diagonal entries are $j(N-j+1)z$. On linear forms the
eigenvalues are $\pm\sqrt z$, so products of the two eigenforms
give the eigenvalues $(N-2j)\sqrt z$ for $0\le j\le N$.
Pairing opposite values and using the leading coefficient
$\nu^i$ of $L_i$ gives
\[
           \mathcal D=P(Y)\delta^r+
             \frac r2(\delta P)(Y)\delta^{r-1}
                        +\text{terms of order at most }r-2.
\]
Its leading polynomial has simple roots. Two different positive
values $N-2j$ cannot be equal up to sign modulo $p$, as their
sum is even and strictly between zero and $2p$.

\emph{Step 4. Separation of two local orders.}
By regularity of the first correction, $B/A$ is regular at
$\lambda$. We have $W=A^2(1+\kappa\delta(B/A))$.
Thus $a\le(p-1)/2$. Put $x=Y/\lambda-1$ and evaluate $\ell$
locally by the truncated logarithm
$\ell_0=\sum_{j=1}^{p-1}(-1)^{j-1}x^j/j$.
Then $\delta\ell_0=1\bmod x^{p-1}$. Subtract a constant $c$
from $\ell_0+\kappa B/A$ to make its value zero at $x=0$.
Its derivative under $\delta$ has order $p-2a\le p-2$.
Consequently the first nonzero term through degree $p-1$ is of
degree $p-2a+1$. Multiplication by $A$ gives order $b=p+1-a$.

For exact differentiation keep $f=A\ell+\kappa B-cA$ in the
formal ring over the algebraic closure and let
$v_j=(\delta^j f)(\lambda,0)$. For $j<p$ these values agree
with those computed using $\ell_0$, since the error in its first
derivative has order $p-1$. For $a\ge2$ we obtain
$v_j=0$ for $j<b$ and $v_b\ne0$, as $b<p$.
The same statement with order $a$ holds for $A$.
At any ordinary point an initial string of $r$ zeros for
the derivatives of either solution would force all successive
values to vanish by differentiating its equation. Thus
$a<b\le r-1$ there, and $p+1\le 2r-3$.

At a simple singularity, a first nonzero derivative of order
$d\ge r-1$ forces
\[
           (d-r+1+r/2)\,\delta P(\lambda)=0.
\]
Indeed apply $\delta^{d-r+1}$ to the equation and evaluate at the
point. The term in the derivative of order $d+1$ has zero
coefficient, exactly one differentiation of $P$ gives the
factor $d-r+1$, and all terms of lower order than $d$ vanish.
For $d<p$ the allowed orders are therefore $0,\ldots,r-2$,
and, for odd $r$, the additional order $(p+r-2)/2$.
If both orders are at most $r-2$ then $p+1\le2r-5$.
Otherwise $b=(p+r-2)/2$, so $2a=p+4-r$ and
$a\le r-2$ gives $3r\ge p+8$.

\emph{Step 5. The borderline order $a=1$.}
Here all $v_j$ for $j<p$ vanish. It would be invalid to
infer a nonzero derivative of order $p$ from the order $b=p$
above. Instead $\delta^p-\delta$ is a derivation, zero on $Y$
and equal to $-1$ on $\ell$. Hence
\[
          (\delta^p-\delta)f=-A,\qquad
          v_p=v_1-A(\lambda)=0,\qquad
          v_{p+1}=v_2-(\delta A)(\lambda)\ne0 .
\]
This excludes an ordinary point. The singular calculation with
$d=p+1$ gives $2-r/2=0$ in $\Fp$, hence $r=4$.
The remaining assertions follow from Proposition~\ref{pr:isolate12}
by counting the roots of $W$ in $Y$.
\end{proof}

\begin{proposition}[The fourth-order resonance]\label{pr:four12}
Take $p\ge7$ and $n\equiv4\bmod p$ in either family.
At a nonzero root of $W$ of multiplicity divisible by $p$,
the first correction cannot be regular. Thus no residual fibre of
Proposition~\ref{pr:finite12} is needed in this class.
\end{proposition}
\begin{proof}
We retain the notation of Theorem~\ref{th:indicial12}. In particular
$Y=t^\kappa$, $\delta=Y\,d/dY$, $N=4$ for the hyperoctahedron
and $N=5$ in type $A$. The two solutions in characteristic $p$ are
$A$ and $A\ell+\kappa B$, with $\delta\ell=1$, and
\[
 W=A^2+\kappa(A\delta B-B\delta A).
\]
The issue in order four is the repeated indicial root $1$.
We use the alternating form of the equation to eliminate it.

\emph{Step 1. A polynomial identity for the two solutions.}
The fourth-order operator has the form
\[
             D=\delta^2 P\delta^2+\delta Q\delta+R,
\]
where $P,Q,R$ act by multiplication. Here $Q,R$ are local notation
for coefficient polynomials. For clarity, the rows give the
coefficients $(P_j,Q_j,R_j)$ at $Y^j$ before reduction.
\[
\begin{array}{c|r|rrr}
N&j&P_j&Q_j&R_j\\\hline
4,5&0&1&0&0\\
4&1&-80&-52&-8\\
4&2&1024&1792&768\\
5&1&-35&-28&-5\\
5&2&259&544&285\\
5&3&-225&-900&-900
\end{array}
\]
Indeed in the Bessel recurrence the successive positive lags
for $N=4$ have coefficient polynomials in the input exponent $z$
given by $-2(2z+1)(5z^2+5z+2)$ and $64(z+1)$.
For $N=5$ they are
\[
 -35z^4-70z^3-63z^2-28z-5,\qquad
 259z^2+518z+285,\qquad -225.
\]
Multiplying the $j$th by
$\prod_{i=1}^{2j}(2z+i)/(z+j)$ for $N=4$, or by
$\prod_{i=1}^j(z+i)^2/(z+j)^2$ for $N=5$, gives
$P_j(z+j)^2 z^2+Q_j(z+j)z+R_j$.
The roots of $P$ are simple since its factors are
$1-16Y,1-64Y$ or $1-Y,1-9Y,1-25Y$, respectively.

Write $Z_j=\delta^j A$, $f=A\ell+\kappa B-cA$ for a constant $c$
and $F_j=\delta^j f$. Set
\[
\begin{aligned}
 K={}&P(AF_3-Z_3 F_0-Z_1 F_2+Z_2 F_1)\\
    &+(\delta P)(AF_2-Z_2 F_0)+Q(AF_1-Z_1 F_0).
\end{aligned}
\]
Differentiating and canceling equal terms gives
$\delta K=A Df-f DA=0$. The logarithm and the multiple $cA$
cancel in the alternating expression by
$F_j=Z_j(\ell-c)+jZ_{j-1}+\kappa\delta^j B$, with the middle term
omitted for $j=0$. Hence $K$ is a polynomial in $Y^p$, of degree
in $Y$ at most $2(p-1)+3<3p$. Its constant term is zero.

We also have $[Y^p]K=0$. To justify this extra vanishing, form the
same expression over the rationals with the untruncated transformed
solutions $\mathscr A$ and $\mathscr A\ell+\mathscr B$, taking $c=0$.
There the derivative vanishes and the constant term is zero, so the
expression vanishes identically. In degree $p$, truncation deletes
only the contributions with one input of degree $p$ and the other
of degree zero in the $P_0$ terms. Writing
$a_p=[Y^p]\mathscr A$ and $b_p=[Y^p]\mathscr B$,
the two deleted contributions are
\[
 p^3(a_p\ell+b_p)+3p^2a_p,\qquad -p^3a_p\ell+p^2a_p .
\]
Their sum is divisible by $p$: $a_p$ is integral and $p b_p$
is integral by the multinomial formula, since the harmonic numbers
in this degree have indices at most $2p$. The coefficients retained
through degree $p-1$ are integral and reduce to $A,\kappa B$,
respectively. This proves the extra vanishing. We have proved that
$K$ is a scalar multiple of $Y^{2p}$.

\emph{Step 2. The only possible orders.}
Suppose the first correction $B/A$ is regular at such a root
$\lambda$. Its multiplicity in $W$ is $p$ by the degree
bound in Proposition~\ref{pr:finite12}. Also $A(\lambda)=0$
by Proposition~\ref{pr:isolate12}. Write $x=Y/\lambda-1$,
$a=\operatorname{ord}_\lambda A$, and
\[
 \ell_0=\sum_{j=1}^{p-1}(-1)^{j-1}x^j/j,\qquad
 c=(\kappa B/A)(\lambda),\qquad f_j=F_j|_{\ell=\ell_0}.
\]
Here $\delta=(1+x)d/dx$ and $\delta\ell_0=1-x^{p-1}$.
Since $\delta(\ell_0+\kappa B/A-c)=W/A^2-x^{p-1}$,
regularity gives $2a\le p$. The derivative has order $p-2a$
and the constant of integration is zero. Thus
$\operatorname{ord}_\lambda f_0=p-a+1$ since
$1\le p-2a+1<p$.

For completeness the ordinary indicial bound for $A$ is
$a\le3$. At a simple root of $P$ it is $a\le2$, since
the lowest coefficient is proportional to $a(a-1)^2(a-2)$
and $a<p$. If $a\ge2$, the order $b=p-a+1$ is less than $p$
and at least $p-2\ge5$. For $j<p$, $f_j(\lambda)=\delta^j
f_0(\lambda)$, since
\[
            f_{j+1}=\delta f_j+x^{p-1} Z_j .
\]
Consequently the same indicial bounds hold for $b$: evaluate
$\delta^{b-4}Df$ at the ordinary point or $\delta^{b-3}Df$
at the simple singular point. Both contradict $b\ge5$.
This leaves $a=1$ and $f_0=x^p L(x)$ with $L$ regular.

Put $s=Z_1(\lambda)\ne0$ and $v=Z_2(\lambda)$. The recurrence
for $f_j$ now gives
\[
 f_1=O(x^p),\qquad f_2=s x^{p-1}+O(x^p),\qquad
 f_3=-s x^{p-2}+O(x^{p-1}),\qquad
 f_4=2s x^{p-3}+O(x^{p-2}).
\]
In particular $P(\lambda)=0$ by the equation for $f$, and
$\alpha=(\delta P)(\lambda)\ne0$. We also have $K(\lambda)=0$.
Since $\lambda\ne0$ and $K$ is a multiple of $Y^{2p}$ of degree
less than $3p$ with $\delta K=0$, it follows that $K=0$.

\emph{Step 3. A local relation forced by the logarithm.}
We claim that $\alpha v+Q(\lambda)s=0$. For a multiplication
operator $u$ write $[D,u]A=D(uA)-uDA$. By $DA=Df=0$,
\[
 D f_0=\big([D,\ell_0]-[D,\ell]\big)A.
\]
Only derivatives of the multipliers occur in the commutator, and
$\delta(\ell_0-\ell)=-x^{p-1}$. Since $\delta(x^p)=0$,
division by $x^p$ replaces the first derivative of the difference
by $-1/x$ and its higher derivatives by successive derivatives of
$-1/x$. This is the derivative rule for $\ell-\log x$, where
$\delta\log x=(1+x)/x$ is formal. Thus
\[
       D L=[D,\ell]A-[D,\log x]A .
\]
The left side and the first commutator are regular, so the last
commutator must be regular too. For $u=\log x$, expansion gives
\[
 \begin{aligned}
 [D,u]A={}&
 \delta^2\big(P(2(\delta u)Z_1+(\delta^2u)A)\big)
 +2(\delta u)\delta(P Z_2)+(\delta^2u)P Z_2\\
 &+\delta(Q(\delta u) A)+(\delta u)Q Z_1 .
 \end{aligned}
\]
Both differentiated parentheses are regular since $P$ and $A$
vanish simply. As $\delta^2u=-(1+x)/x^2$, the coefficient of
$x^{-1}$ in the remaining terms is
$2\alpha v-\alpha v+Q(\lambda)s$, proving the claim.

Finally substitute the local expansions into $K$, evaluating the
formal logarithm at $\ell_0$. In the term multiplied by $P$ the two
contributions to degree $p$ are $-\alpha s^2$ from $Af_3$ and
$-\alpha s^2$ from $-Z_1 f_2$. The term multiplied by $\delta P$
contributes $\alpha(s^2-vL(0))$ and the last one contributes
$-Q(\lambda)sL(0)$. Thus
\[
     [x^p]K=-\alpha s^2-(\alpha v+Q(\lambda)s)L(0)
             =-\alpha s^2\ne0 .
\]
This contradicts the identical vanishing of $K$ and proves the
proposition.
\end{proof}

\begin{corollary}\label{cor:fivedozen12}
For each odd prime $p$ the set of dimensions $n\ge4$ with exact
finite geometric domain in both families simultaneously has lower
natural density at least
\[
 \frac{1}{p}\#\{0\le r<p:
   (2\mid r,\ 2r<p+4)\ \text{or}\ (2\nmid r,\ 3r<p+8)\}
             \ge\frac5{12}.
\]
More precisely, for each family in the indicated classes at most $\deg W$ dimensions
per class can fail. For $p\le500$ the lower density is one.
For any fixed finite set $S$ of odd primes the two domains are
simultaneously exact at every prime of $S$ on a set of dimensions
of lower density at least $(5/12)^{\#\{p\in S:p>500\}}$.
For every $p$ and $r$, a residual fibre in
Proposition~\ref{pr:finite12} that admits infinitely many
dimensions requires a multiple root of $A$.
\end{corollary}
\begin{proof}
For $p\le31$ apply Theorem~\ref{th:r11allvertex}. For the larger
primes use Theorem~\ref{th:classes12} in classes $0,1,2,3$,
Proposition~\ref{pr:four12} and the isolation argument in class
four, and Theorem~\ref{th:indicial12} thereafter. For $p\ge5$ write an even class as $r=2j$ and an odd one
as $r=2j+1$. The two inequalities give $4j<p+4$ and $6j<p+5$,
respectively. Thus the total number of classes in the display is
\[
 \left\lceil\frac{p+4}{4}\right\rceil+
 \left\lceil\frac{p+5}{6}\right\rceil\ge\frac{5p}{12}+\frac{11}{6}.
\]
For $p=3$ all three classes occur. The classes are the same for
both families. Deleting the union of the two finite sets of
exceptions in each class preserves density $1/p$ per class.
Proposition~\ref{pr:finite12} gives density one for $p\le500$.
For a finite set of primes choose these classes independently,
taking all classes for $p\le500$. The Chinese remainder theorem
multiplies the proportions. Only finitely many dimensions in
their intersection must still be removed.

A fibre admitting infinitely
many dimensions would have regular first correction and must
pass the multiplicity test. For $r\ge5$ the first case of
Theorem~\ref{th:indicial12} rules out simple roots of $A$,
and for the smaller $r$ the preceding results already give
finiteness.
\end{proof}

\section{Cyclotomic bounds and the second vertex correction}
\subsection{Uniformity in the degree of the cyclotomic field}
\label{sec:simp13uniform}

We sharpen Proposition~\ref{pr:r12split} by counting ideals of small
norm. The two Jacobi sums there use the same algebraic integer
$\alpha$. This gives a single ideal that determines the principal
ideals of both correction factors.

\begin{proposition}[Growing cyclotomic degrees]\label{pr:simp13uniform}
Let $\eta>0$, $\beta\ge0$, and suppose
\[
                  \gamma=\frac1\eta-\frac{\eta}{4}-2\beta>0 .
\]
For $p\ge7$ put $L_p=\log p$ and consider all choices
\[
 \begin{gathered}
   1\le b<a,\quad (a,b)=1,\quad a\mid p-1,\quad
   \varphi(a)\le \eta\sqrt{L_p/\log L_p},\\
   m=b(p-1)/a+t,\qquad
   |t|\le \exp\!\big(\beta\sqrt{L_p\log L_p}\big),\qquad
   5\le m\le p-2 .
 \end{gathered}
\]
Omit the triples $(a,b,t)=(6,5,1),(10,9,1)$.
For each fixed $0<\gamma'<\gamma$, the number of primes up to $X$
for which $2AC=B^2$ at any of the remaining choices is
\[
        O_{\eta,\beta,\gamma'}\!\left(
        X\exp\!\big(-\gamma'\sqrt{\log X\log\log X}\big)\right).
\]
If instead one tests the exact geometric domain and allows failure
of continuation by precision $p^6$, the same bound on exceptional
primes holds including both omitted triples.
\end{proposition}

\begin{proof}
\emph{Step 1. The ideal left after removal of one prime.}
Use the notation of Steps 3 and 4 of Proposition~\ref{pr:r12split}.
Write $d=\varphi(a)$, $G=(\mathbb Z/a\mathbb Z)^\times$,
$\mathcal O=\mathbb Z[\zeta]$ and $\mathfrak p_i=\ker\pi_i$.
The case $a=2$ is covered by the integral slope calculation in
Step 1 of that proof, so we take $a\ge3$ and $d\ge2$.
We keep its exclusion of $p\le d^d$.
For $\alpha=\sum_{j=0}^{d-1}x_j\zeta^j$ there, the sums of squares
over all $a$th roots give
\begin{align*}
 \sum_{i\in G}|\sigma_i\alpha|^2
 &\le \sum_{i=0}^{a-1}\left|\sum_{j=0}^{d-1}x_j\zeta^{ij}\right|^2\\
 &=\sum_{j,k=0}^{d-1}x_jx_k\sum_{i=0}^{a-1}\zeta^{i(j-k)}
   =a\sum_{j=0}^{d-1}x_j^2\le ad\,p^{2/d}.
\end{align*}
The inner sum is zero unless $j=k$, when it equals $a$.
By the arithmetic-geometric mean inequality,
\[
            cp=\prod_{i\in G}|\sigma_i\alpha|
                      \le (ap^{2/d})^{d/2}=a^{d/2}p .
\]
As $\alpha\in\mathfrak p_1$ and $\mathfrak p_1$ has norm $p$,
we have
\[
     (\alpha)=\mathfrak p_1\mathfrak b,\qquad
     \mathfrak b\subset\mathcal O,\qquad
     \mathrm N\mathfrak b=c\le a^{d/2}.
\]
Here $\mathrm N$ denotes the absolute ideal norm.

For a nontrivial Jacobi sum $J$ in the comparison, its set $S$ of
vanishing components has size $d/2$ and the norm of $J$ is $p^{d/2}$.
Thus $(J)=\prod_{i\in S}\mathfrak p_i$, since the right side divides
the left and the norms agree. The same identity holds for $J=1$
using the empty set. From
$\sigma_i^{-1}\mathfrak p_1=\mathfrak p_i$,
$(p)=\prod_{i\in G}\mathfrak p_i$ and
$C_J=J\Pi_{G\setminus S}(\alpha)/p$ we obtain
\[
                     (C_J)=\prod_{i\notin S}\sigma_i^{-1}\mathfrak b .
\]
In particular, for fixed sets $S',S''$ the choice of $\mathfrak b$
determines both ideals $(C_{J'})$ and $(C_{J''})$.

\emph{Step 2. The generators and the ideals.}
For $J\ne1$, $G\setminus S$ contains exactly one index in each pair
$\{i,-i\}$. Complex conjugation exchanges the factors of the pair.
Consequently, for every embedding $\sigma$,
\[
 |\sigma\Pi_{G\setminus S}(\alpha)|^2=cp,\qquad
 |\sigma C_J|^2=p\cdot cp/p^2=c .
\]
For $J=1$ the factor is just $c$. Two possible generators of the
same indicated ideal for the same $\mathfrak b$ therefore have ratio
a unit of modulus one in every embedding. There are at most $8^d$
such units. Indeed partition the circle into eight half-open arcs
of equal length, and record the arc for each embedding. Two distinct
units with identical records would have difference a nonzero
algebraic integer of absolute norm at most
$(2\sin(\pi/8))^d<1$.

For $s>1$ the number of integral ideals of norm at most $M$ is
at most $M^s\zeta_{\mathbb Q}(s)^d$, with $\zeta_{\mathbb Q}$ the
Riemann zeta function. To see this, majorize each term of the
count by $(M/\mathrm N\mathfrak b)^s$ and extend the sum to all
nonzero integral ideals. In its Euler product each rational prime
$\ell$ contributes at most $(1-\ell^{-s})^{-d}$, since at most
$d$ prime ideals lie over $\ell$ and their norms are at least
$\ell$. Take $M=a^{d/2}$ and $s=1+1/\log a$. The integral test gives
$\zeta_{\mathbb Q}(s)\le1+\log a$. Including both generators and
the $a$ choices for $\xi$, the resulting number of triples is at most
\[
             a\,8^{2d} a^{d/2} e^{d/2}(1+\log a)^d .
\]
The sets $S',S''$ are fixed by the slope in the part of the proof
where this counting is used.

If $a$ has $k$ distinct prime factors, the $j$th of them in increasing
order is at least $j+1$. Thus
\[
 \frac ad=\prod_{\ell\mid a,\ \ell\ {\rm prime}}\frac{\ell}{\ell-1}
        \le\prod_{j=1}^k\frac{j+1}j=k+1\le1+\frac{\log a}{\log2}.
\]
This first gives $a=O(d^2)$, by $\log a=O(\sqrt a)$, and then
$a=O(d\log(2d))$ by substitution. The logarithm of the displayed
count of triples is therefore at most
\[
                 \tfrac12 d\log d+O(d\log\log(3d)).
\]

\emph{Step 3. The resulting prime count.}
In Step 4 of Proposition~\ref{pr:r12split}, the bounds on the
degrees and coefficient sums for each fixed triple are unchanged.
The factor for the number of triples in~\eqref{eq:r12splitcount}
can now be replaced by the estimate of Step 2. More explicitly,
for one slope and $|t|\le H$, $H\ge1$, we get at most
\[
 \exp\!\big(\tfrac12 d\log d+O(d\log\log(3d))\big)
 (1+H)^2 X^{1-1/d}\log(2aX(1+H))
\]
possible primes, plus $O(d^d)$ for the small primes set aside in
Step 1. The factors polynomial in $a$ and the factor $3^d$ in the
grid count are included in the error in the exponent. The bounds
for integral slopes and coincident vanishing sets in the first
two steps of that proposition also fit this estimate, with the
two stated omissions.

Put $Y=\log X$, $Z=\sqrt{Y\log Y}$ and $D=\eta\sqrt{Y/\log Y}$.
The degree and offset bounds increase with $p$ for sufficiently
large $p$, so it suffices to take $d\le D$ and $H=\exp(\beta Z)$.
There are $O((D\log(2D))^2)$ possible slopes. The discarded primes
are at most $\exp(O(D\log(2D)))=\exp(o(Y))$ in number. Uniformly
over the slopes,
\begin{align*}
 -Y/d&\le-Z/\eta,\\
 \tfrac12 d\log d+O(d\log\log(3d))
   &\le \tfrac12 D\log D+O(D\log\log(3D))
       =(\eta/4+o(1))Z,\\
 2\log(1+H)&=2\beta Z+O(1).
\end{align*}
The extra logarithmic factor and the number of slopes cost
$\exp(o(Z))$. This gives $X\exp((-\gamma+o(1))Z)$, as required.
For the geometric assertion, apply Theorem~\ref{th:r9tame} in
the nonvanishing cases and Corollary~\ref{cor:centraltwo11} in
the two omitted cases.
\end{proof}

For instance $\eta=1$ permits every fixed $\beta<3/8$ with
$\beta\ge0$. This increases the available degrees at the cost of
a shorter range of offsets than in Proposition~\ref{pr:r12split}.
Both estimates concern split primes. Neither yields a pointwise
exclusion at every prime.

\subsection{Combining the first and last coefficient tests}
\label{sec:simp13spacing}

The leading coefficients at three exceptional positions yield two
polynomials of degree $O(qh)$ in their starting position, where
$h$ is the total gap. The first coefficients yield one polynomial
of degree $O(h)$, independently of $q$. The separation of the two
complex root sets in Proposition~\ref{pr:r12spacing} allows this
smaller polynomial to replace one of the larger ones.

\begin{proposition}[Three positions in a strip]\label{pr:simp13spacing}
If $m,m+i,m+h$ are exceptional in the same strip at $p$, with
$0<i<h$, then
\[
                     \log p\ll qh^2\log(2qh).
\]
For $Q\ge1$ let $M_p(Q)$ count exceptional $m$ for which the
nearest integer to $p/m$ is at least $Q$. Uniformly in $Q$,
\[
 \left(\frac1{\pi(X)}\sum_{7\le p\le X}M_p(Q)^3\right)^{1/3}
 \ll \min\!\left\{X^{3/5}(\log X)^{1/5}Q^{-2/5},
                              (X/Q)^{3/4}\right\}
 \qquad(X\ge7).
\]
All constants are absolute.
\end{proposition}

\begin{proof}
\emph{Step 1. A smaller resultant.}
Use $u_i,f_i$ from Proposition~\ref{pr:r10sparse} and let
\[
 F(X)=X\prod_{t=1}^i(X+t)\prod_{t=1}^h(X+t)
                (u_i(X)f_h(X)-u_h(X)f_i(X)).
\]
That proof shows $F(m)=0\bmod p$, $\deg F=i+h-2$, with
leading coefficient $ih(h-i)$ nonzero modulo $p$.
Expanding the two sums after clearing the denominators gives
$O(h^3)$ products, each of at most $2h+1$ linear factors of
coefficient sum at most $h+1$, times an integer of absolute
value at most two. Thus $\log\|F\|_1=O(h\log(2h))$.

Put $P=P_i(X)$, $R=P_{h-i}(X+i)$ in the notation of Step 3
of Proposition~\ref{pr:r12spacing}. The strip and both gaps
determine these integer polynomials. A triple forces
$P(m)=R(m)=0\bmod p$. Their complex root sets are disjoint,
since the real parts lie in $(-i,0)$ and $(-h,-i)$ respectively.
For each complex root $z$ of $F$, at most one integer $\lambda$
can satisfy $P(z)+\lambda R(z)=0$. Indeed if $R(z)=0$ then
$P(z)\ne0$, and otherwise the only candidate is $-P(z)/R(z)$.
Among $0,1,\ldots,\deg F$ there is consequently a choice for which
\[
       S=P+\lambda R,\qquad
       \mathcal D_{q,\pm,i,h}=\operatorname{Res}_X(F,S)\ne0 .
\]
Take the first such choice to make the construction definite.
The same argument covers a nonzero constant $S$, for which
the resultant is $S^{\deg F}$.

We have $\deg S=O(qh)$ and $\log\|S\|_1=O(qh\log(2qh))$ by
the height calculation for $P,R$. Hadamard's inequality on the
Sylvester matrix, bounding row lengths by coefficient sums, gives
\[
 \log|\mathcal D_{q,\pm,i,h}|
 \le \deg S\,\log\|F\|_1+\deg F\,\log\|S\|_1
 \ll qh^2\log(2qh).
\]
The prime $p$ divides this nonzero integer. More precisely, its
valuation is at least the number of distinct starting positions
of triples with these data. This follows from the independent
evaluations in Corollary~\ref{cor:r12means}, since the reduction
of $F$ is nonzero. When $S$ is constant and divisible by $p$,
its resultant has valuation at least $\deg F$, which suffices too.

\emph{Step 2. The third moment by strip.}
Let $\mathbb E$ denote averaging over primes $X<p\le2X$, initially
for large $X$. In one fixed strip let $T_{p,q}(H)$ count the
triples with total gap $h<H$. Summing the valuations in Step 1
times $\log p$, then dividing by the number of primes and by
$\log X$, gives
\[
 \mathbb E T_{p,q}(H)
 \ll \frac1X\sum_{0<i<h<H}qh^2\log(2qh)
 \ll \frac{qH^4\log(2qH)}X .
\]
For $q\le X^{3/7}$ take
\[
         H=\left\lfloor\left(\frac{X^2}{q^3\log X}\right)^{1/5}
                                             \right\rfloor .
\]
This tends to infinity uniformly and $H\le X/q^2$, because
$q^7\le X^3$. Divide the strip into $O(X/(q^2H))$ intervals of
at most $H$ consecutive positions. The expected triple count is
$O(X/(q^2H))$ since $q^3H^5\log X\le X^2$.
Write $B$ for the number of intervals, $k_j$ for their occupancies
and $M=\sum k_j$. As in Corollary~\ref{cor:r12means},
\[
 M^3\le B^2\sum k_j^3\le B^2(8B+27T_{p,q}(H)).
\]
Taking means and cube roots now gives
\[
     (\mathbb E M^3)^{1/3}
        \ll\frac{X}{q^2H}\ll X^{3/5}(\log X)^{1/5}q^{-7/5}.
\]

\emph{Step 3. Summation.}
If $1\le Q\le X^{3/7}$, the triangle inequality in $L^3$ over
both signs and all $Q\le q\le X^{3/7}$ costs at most the sum of
the last bounds. Use $\sum_{q\ge Q}q^{-7/5}\ll Q^{-2/5}$.
The remaining $q>X^{3/7}$ force $m\ll X^{4/7}$.
Proposition~\ref{pr:r10sparse} on this initial interval bounds
their count pointwise by $O(X^{3/7})$, absorbed since
$X^{3/5}Q^{-2/5}\ge X^{3/7}$.
For any $Q$ the same initial interval argument gives
$M_p(Q)\ll(X/Q)^{3/4}$ because $m\ll X/Q$.
For $Q>X^{3/7}$ this last estimate implies the first bound as well,
by $(X/Q)^{3/4}\le X^{3/5}Q^{-2/5}$.
Both upper bounds increase with $X$ for fixed $Q$. Summing the
unnormalized cubic moments over dyadic intervals and dividing by
$\pi(X)$ gives the claimed estimate, increasing the absolute
constant for bounded $X$ if necessary.
\end{proof}

\subsection{Power residues on the line of remainder one}
\label{sec:simp13torsion}

Assume $p=qm+1$ with $q\ge2$ and $5\le m\le p-2$. Define
\[
 x=2^m,\quad y=3^m\quad\text{in }\Fp,\qquad
 n=\operatorname{lcm}(\ord(x),\ord(y)),\qquad d=\varphi(n),
\]
where the orders are multiplicative. We have $n\mid q$. Retaining
the actual order permits a coefficient test in the variable $q$.

\begin{proposition}\label{pr:simp13torsion}
If $2AC=B^2$ then $p\le (8q^2)^d$. The following stronger
restrictions hold.
\begin{enumerate}
\item If $n\le2$, then $x=-1$, $y=1$, $q$ is even and $m=8q-5$.
\item If $q^d\mid m$, then $q\le2\cdot14^d$. In this divisibility
range there is no exception at any prime when $d\le8$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1. The two signs.}
The adjacent comparison of Proposition~\ref{pr:r11orbits} gives
\[
               (2qx-(q-1))(2q-1)-2q^2y=0\quad\text{in }\Fp .
\]
For $n\le2$ take $x,y$ as the integer signs representing the
residues. The left side is the integer
\[
          L=2(2x-1-y)q^2+(3-2x)q-1.
\]
It is nonzero by reduction modulo $q$. We may assume $m>30000$
by Theorem~\ref{th:r9tame}. Since $|L|<8q^2$, the integer $L/p$
has absolute value less than $8q/m<q-1$, and is congruent to $-1$
modulo $q$. Thus it must equal $-1$. Both choices with $x=1$
give $L>0$. At $x=y=-1$ we have $L=-(4q-1)(q-1)$, whose factors
are smaller than $p$. Therefore $x=-1$, $y=1$, forcing $2\mid q$
and $p=8q^2-5q+1$. This gives the stated value of $m$.

\emph{Step 2. A polynomial of degree at most $2d$.}
Take a primitive complex $n$th root $\zeta$, and reduce it to
a primitive $n$th root in $\Fp$. Choose $0\le i,j<n$ so that
$\zeta^i,\zeta^j$ reduce to $x,y$. Then $\gcd(n,i,j)=1$, since
the generated subgroup has order $n$. Form
\[
 D(Z)=\operatorname{Norm}_{\mathbb Q(\zeta)/\mathbb Q}
 \big(2(2\zeta^i-1-\zeta^j)Z^2+(3-2\zeta^i)Z-1\big)
        =\sum_{k=0}^{2d}c_k Z^k ,
\]
where the norm fixes $Z$. At $Z=q$ the original factor vanishes
under reduction. Hence $p\mid D(q)$. For every conjugate put
$u=\zeta^{is}$, $v=\zeta^{js}$ with $(s,n)=1$. The triangle inequalities
\[
 |(2qu-(q-1))(2q-1)|\ge(q+1)(2q-1)>2q^2,\qquad
 |(2qu-(q-1))(2q-1)-2q^2v|<8q^2
\]
give $0<|D(q)|<(8q^2)^d$.
Each factor in the norm has coefficient sum at most $8+5+1=14$,
so $\sum_k|c_k|\le14^d$. Modulo $2\mathbb Z[\zeta]$ every factor
equals $Z-1$. Therefore $D(Z)\equiv(Z-1)^d\bmod 2$ in
$\mathbb Z[Z]$, since a rational algebraic integer is an integer.
In particular $c_d$ is odd.

\emph{Step 3. Truncating the integer norm.}
Write $c=|c_d|\ge1$ and
\[
 A_0=\sum_{k=0}^{2d}|c_k|+\sum_{k=0}^{d-1}|c_k|,\qquad
 D_0(Z)=\sum_{k=0}^d c_k Z^k .
\]
If $q^d\mid m$ then $p\equiv1\bmod q^{d+1}$, so the signed
integer $K=D(q)/p$ satisfies
\[
 K\equiv D_0(q)\pmod{q^{d+1}},\qquad
 |K|\le q^{d-1}\sum_{k=0}^{2d}|c_k|.
\]
The bound uses $p>q^{d+1}$. Consequently
\[
 c q^d-A_0q^{d-1}\le |D_0(q)-K|\le c q^d+A_0q^{d-1}.
\]
If $q>\max(2c,A_0/c)$, the left bound is positive and the right
one is less than $2c q^d<q^{d+1}$. This contradicts the congruence.
Thus $q\le\max(2c,A_0/c)\le2\cdot14^d$.

\emph{Step 4. The finite part.}
The complete list for $\varphi(n)\le8$ is
\[
 \begin{array}{c|l}
 d& n\\ \hline
 1&1,2\\
 2&3,4,6\\
 4&5,8,10,12\\
 6&7,9,14,18\\
 8&15,16,20,24,30
 \end{array}
\]
Indeed $n$ has at most three distinct prime factors, since
$(2-1)(3-1)(5-1)(7-1)>8$. Thus $n/\varphi(n)\le15/4$ and
checking $1\le n\le30$ suffices.
For each $n$ the program \texttt{simplex\_torsion13.py} forms
all $D$ for the indicated pairs $(i,j)$, discarding duplicate
polynomials. It computes each norm as a resultant with $\Phi_n$,
interpolating from its values at $0,\ldots,2d$ by finite differences.
Indeed $\Delta^hD(0)$ multiplies $\binom Zh$ in this interpolation,
so in the falling factorial basis the coefficient is
$\Delta^hD(0)/h!$. A further evaluation at $2d+1$ checks the result.

For each multiple $q\ge2$ of $n$ up to $\max(2c,\lfloor A_0/c\rfloor)$
set $S=q^{d+1}$ and $V=|D(q)|$. By Corollary~\ref{cor:gpu12}
we need only $p>2^{24}$. Thus $k=V/p$ must satisfy
\[
          1\le k\le\frac{V}{\max(2^{24}+1,S+1)},\qquad
                         k\equiv V\pmod S .
\]
The program enumerates this progression, testing $k\mid V$ and
$V/k\equiv1\bmod S$ before primality. No prime passes these
conditions. There are $370$ polynomials counted separately by
$n$, $21\,145\,761$ tests of a polynomial at an admissible $q$,
and $153\,002$ candidate values of $k$. The counts by $n$ are in
\texttt{simplex\_torsion13.txt}. This computation has no upper
cutoff on the original prime parameter.
\end{proof}

\begin{corollary}[Further affine sections]\label{cor:simp13rays}
In the notation of~\eqref{eq:r10strip} the polynomial $2AC-B^2$
is nonzero throughout
\[
          2\le q\le48,\qquad r\ne1,\qquad q|r|\le2000 .
\]
Here $q|r|$ denotes the product of $q$ and the absolute value of $r$.
There is no restriction on the size of $p$.
\end{corollary}

\begin{proof}
The pair $(q,r)=(2,-1)$ is settled in
Proposition~\ref{pr:r10affine}. For the other pairs, form the
absolute numerator $g$ of $D(q,r)$ in~\eqref{eq:r10divider}
and the rationals $U,V$ of~\eqref{eq:r10criticalpair}. By the
proof of that proposition $g\ne0$. Every possible exceptional
prime divides $g$ and gives a common root of
\[
                       z^q-U,\qquad (2z-1)^q-V .
\]
We may remove from $g$ all prime factors at most $30000$ using
Theorem~\ref{th:r9tame}. The denominators of $U,V$ involve only
prime factors at most $3q|r|\le6000$, by the explicit products.
Hence reduction modulo the residual $g$ is valid.

The script \texttt{simplex\_rays13.py} reuses the rational products
and modular Euclidean algorithm of \texttt{rays.py}. It iterates
over the integer interval $|r|\le\lfloor2000/q\rfloor$ for each
$q$, skipping $0,1$, the pair $(2,-1)$, and noncoprime pairs.
It removes the small primes by repeated division by the gcd with
their product. On encountering a noninvertible leading coefficient
$a$ in a nonzero polynomial, the algorithm splits the modulus into
$\gcd(g,a)$ and $g/\gcd(g,a)$. This preserves every possible prime
and strictly decreases the moduli. A unit leading coefficient permits
ordinary division, which reduces to the same division at every
prime dividing the modulus. A final constant polynomial leaves only
the primes dividing that constant. A zero remainder with nonconstant
last divisor would retain the whole current modulus for further
checking.

Among $8172$ pairs, $6334$ are outside the previous box
$q,|r|\le40$. The calculation returns no surviving modulus, as
recorded in \texttt{simplex\_rays13.txt}. This proves the corollary.
\end{proof}

Neither the restrictions on the two residue orders nor the enlarged
set of affine sections settles Conjecture~\ref{conj:r9simp} for
unrestricted $m$ and $p$.

\subsection{Removing the logarithmic losses in the gap estimates}
\label{sec:simp14}

In the gap resultants a large part of the determinant is forced by
the small primes. Counting that part separately gives a stronger
spacing theorem and removes the powers of $\log X$ in both mean
bounds. We retain the notation of Proposition~\ref{pr:simp13spacing}.

\begin{proposition}\label{pr:simp14main}
Suppose $m,m+i,m+h$ are exceptional in the same strip with
$0<i<h$. Then
\[
                         \log p\ll qh^2\log(2q).
\]
If just two exceptional positions in the first strip have distance
$h>0$, then $\log p\ll h^2$. In particular, as $p$ tends to infinity,
every interval of length $o(\sqrt{\log p})$ in a fixed strip
contains at most two exceptions, and in the first strip at most one.
Uniformly for $X\ge7$ and $Q\ge1$ we have
\begin{align*}
 \left(\frac{1}{\pi(X)}\sum_{7\le p\le X} M_p(Q)^3\right)^{1/3}
 &\ll\min\left\{X^{3/5}Q^{-2/5}(\log(2Q))^{1/5},(X/Q)^{3/4}\right\},\\
 \left(\frac{1}{\pi(X)}\sum_{7\le p\le X}
                      |\mathcal E_p^{(1)}|^2\right)^{1/2}
 &\ll X^{1/2}.
\end{align*}
All implied constants are absolute. At $Q=1$ the cubic mean is
$O(X^{3/5})$.
\end{proposition}

We first record the integer divisibility that makes these bounds
possible. All valuations of polynomials in the following lemma
are the minimum of the valuations of their coefficients.

\begin{lemma}\label{lem:simp14discs}
Let $U,V\in\mathbb Z[X]$ have degrees $n,D$ and nonzero resultant.
Let $\ell$ be a prime and $0\le u\le n/\ell$, $0\le v\le D/\ell$.
Suppose that for each $t=0,\ldots,\ell-1$,
\[
 v_\ell(U(t+\ell Z))\ge u,\qquad
 v_\ell(V(t+\ell Z))\ge v .
\]
Then $v_\ell(\operatorname{Res}(U,V))\ge\ell uv$.
\end{lemma}
\begin{proof}
Write $e=v_\ell(U)$ and $f=v_\ell(V)$. Work in a finite extension
of $\mathbb Q_\ell$ splitting both polynomials with $v_\ell(\ell)=1$.
For a root $\alpha$ put
\[
 w_t(\alpha)=\max\{0,\min\{1,v_\ell(t-\alpha)\}\}.
\]
Let $A_t$ be the sum of these weights over all roots of $U$, with
multiplicities, and let $B_t$ be the analogous sum for $V$.
The minimum coefficient valuation is additive on products.
Indeed, dividing both polynomials by coefficients of minimum
valuation gives two nonzero reductions, whose product is nonzero.
For a linear factor $X-\alpha$ the change of valuation under the
substitution is
\[
 \min\{1,v_\ell(t-\alpha)\}-\min\{0,v_\ell(\alpha)\}=w_t(\alpha).
\]
Consequently $e+A_t\ge u$ and $f+B_t\ge v$.

By the product formula for the resultant, its valuation minus
$De+nf$ is the sum, over pairs of roots $\alpha,\beta$ of $U,V$,
of
\[
 v_\ell(\alpha-\beta)-\min\{0,v_\ell(\alpha)\}
                      -\min\{0,v_\ell(\beta)\}.
\]
Every summand is nonnegative by the ultrametric inequality.
If both weights at $t$ are positive, the two roots are integral
and the summand is at least
$\min(w_t(\alpha),w_t(\beta))\ge w_t(\alpha)w_t(\beta)$.
Each pair can have positive weights at only one $t$.
It follows that
\[
 v_\ell(\operatorname{Res}(U,V))
 \ge De+nf+\sum_t A_t B_t
 \ge De+nf+\ell\max(0,u-e)\max(0,v-f).
\]
If $e\ge u$ or $f\ge v$, the corresponding content term suffices.
Otherwise use $D\ge\ell v$ and $n\ge\ell u$ and expand to
obtain at least $\ell uv+\ell ef$.
\end{proof}

\begin{lemma}\label{lem:simp14blocks}
Suppose $h\ge2$, $q\ge1$, $n\asymp h$, $D\asymp qh$.
For $U,V$ as in Lemma~\ref{lem:simp14discs} put
$\mathcal R=|\operatorname{Res}(U,V)|$. Assume
\[
 \log\mathcal R\le nD\log h+O(nD\log(2q)).
\]
Suppose that, apart from primes dividing a positive integer
$L\le(2q)^{O(1)}$, the hypotheses of the lemma hold with
\[
 u=\max(0,n/\ell-C),\qquad v=\max(0,D/\ell-C)
\]
for a fixed $C\ge1$. Then
\[
                 \sum_{\ell>h}v_\ell(\mathcal R)\log\ell
                          \ll nD\log(2q).
\]
Here and below $\ell$ in such sums runs over primes. The constants
depend only on the constants in the hypotheses.
\end{lemma}
\begin{proof}
For $\ell\nmid L$ the preceding lemma gives
\[
 v_\ell(\mathcal R)\ge\ell uv
              \ge nD/\ell-C(n+D).
\]
Indeed when one of the maxima vanishes the last expression is
nonpositive. We use
\[
   \sum_{\ell\le h}\log\ell=O(h),\qquad
   \sum_{\ell\le h}\frac{\log\ell}{\ell}=\log h+O(1).
\]
For the first bound the primes between $k$ and $2k$ divide
$\binom{2k}{k}\le4^k$, and one sums over powers of two.
For the second, expand $\log(h!)$ by prime powers. The first powers
contribute $h\sum_{\ell\le h}(\log\ell)/\ell+O(h)$ by the first
bound. Higher powers contribute at most
$h\sum_{\ell}(\log\ell)/(\ell(\ell-1))=O(h)$.
Now $\log(h!)=h\log h+O(h)$. Omitting primes dividing $L$ costs
at most $\log L$ in the second sum. Hence
\[
 \sum_{\ell\le h}v_\ell(\mathcal R)\log\ell
 \ge nD\log h-O\big(nD\log(2q)+(n+D)h\big).
\]
Since $(n+D)h\ll nD$, subtraction proves the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:simp14main}]
\emph{Step 1. A criterion for the two estimates on a resultant.}
For a polynomial $P$ let $\|P\|_1$ denote its coefficient sum in
absolute value. We will use polynomials of degree $k$ equal to $n$
or $D$ which are sums of products of linear factors. Each product
consists of a bounded number of strings
\[
                         \prod_{j=1}^{s}(aX+b+j)
\]
with $a\mid L$, with a bounded number of factors possibly deleted.
The lengths after deletion add to $k+O(1)$.
At $X=t+\ell Z$ and $\ell\nmid L$, at least $\lfloor s/\ell\rfloor$
of the factors before deletion have both coefficients divisible
by $\ell$. Thus each product has valuation at least $k/\ell-O(1)$
and so does every integral linear combination. The same argument
works for strings of step prime to $\ell$.

For the upper estimate we will have, for degree $k$,
\[
                       \log\|P(hX)\|_1
                       \le k\log h+O(k\log(2q)).
\]
This follows whenever there are $h^{O(1)}$ terms with integral
multipliers of logarithmic size $O(k\log(2q))$ and the individual
linear factors after scaling have coefficient sum $O(qh)$.
An excess of $O(1)$ factors costs only $O(\log(2qh))$ in the logarithm.
The scaling law and the row norm bound on the Sylvester determinant
give
\begin{align*}
 nD\log h+\log\mathcal R
 &=\log|\operatorname{Res}(U(hX),V(hX))|\\
 &\le D\log\|U(hX)\|_1+n\log\|V(hX)\|_1\\
 &\le 2nD\log h+O(nD\log(2q)).
\end{align*}
This verifies the precise leading constant needed in
Lemma~\ref{lem:simp14blocks}.

\emph{Step 2. Two positions in the first strip.}
By Proposition~\ref{pr:r12spacing} we need only treat $h\ge3$.
Take its two polynomials
\[
 U(z)=\frac{d}{dz}\prod_{j=1}^h w_j,\qquad
 V(z)=\prod_{j=1}^h(9w_j^2-1)-8^h\prod_{j=1}^h w_j^2,
 \qquad w_j=z+2j-1-h .
\]
Their resultant is nonzero by Step 5 of that proof. Here $n=h-1$,
$D=2h$, $q=1$, $L=6$. In $U$ each term deletes one factor. The
strings $3w_j\pm1$ have step six and the $w_j$ have step two.
Thus Step 1 proves both hypotheses. Write $b_p(h)$ for the number
of pairs with this gap. We have $p>h$, and $z=2d+h$ distinguishes
the starting positions. The leading coefficient $h$ of $U$ is a unit.
By the independent evaluations in Corollary~\ref{cor:r12means}
and Lemma~\ref{lem:simp14blocks},
\[
                     \sum_p b_p(h)\log p\ll h^2 .
\]

\emph{Step 3. Three positions in a strip.}
Write $j=h-i$. For fixed $q$, sign and gaps let $b_p(i,h)$ count
all starting positions of triples in this strip. We prove
\[
                 \sum_p b_p(i,h)\log p\ll qh^2\log(2q).
                 \tag{*}
\]
For $h=2$ this follows from the resultant and multiplicity bound
in Step 1 of Proposition~\ref{pr:simp13spacing}. Take $h\ge3$.
Use $U=F$ from that proof, of degree $n=i+h-2\asymp h$.
Indeed if $J_k=\prod_{t=1}^k(X+t)$, then
\[
 u_k=J_k'/J_k,\qquad f_k=J_k''/J_k-k/(X(X+k)).
\]
Consequently
\[
 U=X(J_i'J_h''-J_h'J_i'')
             -hJ_i'\frac{J_h}{X+h}
             +iJ_h'\frac{J_i}{X+i}.
\]
Derivatives of order one and two delete one and two factors
respectively. This proves the criteria of Step 1 for $U$.

We now construct $V$ with products of equal length. This precaution
ensures the lower bound on the valuation even for very unequal gaps.
Use $a,b,c,\beta$ from Proposition~\ref{pr:r12spacing} and define
\[
 K_s(X)=b!^{2s}
     \prod_{\nu\in\{a,c\}}\prod_{t=1}^{\nu s}(\nu X+t)
    -(a!\,c!)^s\prod_{t=1}^{bs}(bX+t)^2 .
\]
Its degree is exactly $2bs$, since $\Lambda>\beta$ by
\eqref{eq:r12laplace} at $x=0$, $h=1$. Every complex root of
$K_s$ satisfies $-s\le\Re X\le0$. This follows from Step 2 of
Proposition~\ref{pr:r12spacing} for the quotient, with the
cancelled factors contributing only real roots in $[-s,0)$.

If $j\ge2$ use $P=K_i(X)$ and $R=K_j(X+i)$. Their only possible
common roots lie on $\Re X=-i$, and there $R$ has none by the
strict boundary inequality for $j\ge2$. If $j=1$, then $i\ge2$.
Use instead $P=K_i(X)/(X+i)^2$ and $R=K_1(X+i)$. The division
just removes the two terminal factors from each product, leaving
their integral constant multipliers. The remaining products
have no root on $\Re X=-i$ individually. Their difference has
none there by the same strict inequality at the left boundary.
Thus $P,R$ are coprime in both cases. They vanish modulo $p$ at
every admissible triple by~\eqref{eq:r12gap}, since $m+i$ is a unit.

Set $D=\max(\deg P,\deg R)\asymp qh$. To raise the shorter polynomial
to degree $D$, multiply it, if the degree difference is $k>0$, by
\[
                   J_k(X)+\mu J_k(X+k).
\]
The two products have disjoint roots. Each root of $U$ excludes at
most one choice of $\mu$, so some $\mu\in\{0,\ldots,n\}$ makes this
factor coprime to $U$. It has degree $k$ because $1+\mu>0$.
Denote the two polynomials so obtained by $P_*,R_*$. No root of
$U$ is a common root of $P_*,R_*$. Consequently some integer
$\lambda\in\{0,\ldots,n+1\}$ yields
\[
                 V=P_*+\lambda R_*,\quad
                 \deg V=D,\quad \operatorname{Res}(U,V)\ne0.
\]
There is at most one excluded value for each root and at most
one more for the leading coefficient.

Take $L=abc$. Each term of $V$ has at most three strings,
with lengths after deletion adding to $D$. The shifts $X+i$
and $X+k$ give constants of size $O(qh)$, since the second shift
occurs only in a monic string. For $s=i,j$ the logarithms of
$b!^{2s}$ and $(a!\,c!)^s$ are $O(qs\log(2q))$.
The terminal factors removed if $j=1$ leave multipliers
$ac$ and $b^2$. The criteria in Step 1 are now verified.
At any admissible triple $p>h$ and the leading coefficient
$ih(h-i)$ of $U$ is a unit. The distinct starting positions
give distinct common roots modulo $p$. The same valuation argument
as in Step 2 proves~$(*)$. The two weighted bounds immediately
imply the individual spacing assertions.

\emph{Step 4. Averaging.}
Write $\mathbb E$ for the mean over $X<p\le2X$ for large $X$.
The prime number theorem gives $\gg X/\log X$ such primes.
In the first strip the expected number of pairs with gap below $H$
is $O(H^3/X)$ by Step 2. Take $H=\lfloor X^{1/2}\rfloor$ and
divide the interval into $B\ll X/H$ blocks of at most $H$
positions. If the occupancies are $k_t$, then
\[
 \left(\sum_t k_t\right)^2\le B\sum_t k_t^2
                \le B\left(B+4\sum_t\binom{k_t}{2}\right).
\]
The mean square is therefore $O(X)$.

For each sign and $q\le X^{3/7}$ take
\[
 H=\left\lfloor\left(\frac{X^2}{q^3\log(2q)}\right)^{1/5}
                                                    \right\rfloor .
\]
Here $H\to\infty$ uniformly and $H\ll X/q^2$. By~$(*)$ the
expected number of triples with total gap below $H$ is
\[
 O\left(\frac{q\log(2q)}{X}\sum_{h<H}\sum_{0<i<h}h^2\right)
          =O\left(\frac{qH^4\log(2q)}{X}\right)
          =O\left(\frac{X}{q^2H}\right).
\]
Using $B\ll X/(q^2H)$ blocks and
$(\sum k_t)^3\le B^2(8B+27\sum\binom{k_t}{3})$
gives cubic mean $O(X^{3/5}q^{-7/5}(\log(2q))^{1/5})$.
The sum over $q\ge Q$ of $q^{-7/5}(\log(2q))^{1/5}$ is
$O(Q^{-2/5}(\log(2Q))^{1/5})$, by grouping
$2^jQ\le q<2^{j+1}Q$. Apply the triangle inequality in $L^3$.
For $q>X^{3/7}$ the pointwise interval estimate of
Proposition~\ref{pr:r10sparse} contributes $O(X^{3/7})$,
absorbed when $Q\le X^{3/7}$. For all $Q$, the same interval
estimate gives $O((X/Q)^{3/4})$, which for $Q>X^{3/7}$ is
$O(X^{3/5}Q^{-2/5})$. Summing the unnormalized moments over dyadic
intervals proves the stated bounds up to $X$.
\end{proof}

\begin{remark}
The argument bounds clusters of exceptional positions. It imposes
no spacing condition on a single exceptional position. The pointwise
assertion of Conjecture~\ref{conj:r9simp} therefore remains separate.
\end{remark}

\subsection{Short intervals about rational multiples of the prime}
\label{sec:simp14rational}

The low coefficient alone gives a spacing theorem without any
restriction to one strip. Write $E_m=(H_m-1)^2-K_m+1/m$ as in
Proposition~\ref{pr:r10sparse}, with $H_m=\sum_{t=1}^m 1/t$ and
$K_m=\sum_{t=1}^m1/t^2$. We first locate the complex roots of
the polynomial from that proposition.

\begin{lemma}\label{lem:simp14real}
Put $J_s(X)=\prod_{t=1}^s(X+t)$ and, for $0<i<h$, put
\[
 F_{i,h}=X(J_i'J_h''-J_h'J_i'')
        -hJ_i'J_h/(X+h)+iJ_h'J_i/(X+i).
\]
Every complex root of $F_{i,h}$ lies in $-h<\Re X<0$.
\end{lemma}
\begin{proof}
Write $j=h-i$, $u_s=J_s'/J_s$ and
$f_s=J_s''/J_s-s/(X(X+s))$. The product rule for
$J_h(X)=J_i(X)J_j(X+i)$ gives
\[
 u_h=u_i+u_j(X+i),\qquad
 f_h=f_i+f_j(X+i)+2u_i u_j(X+i).
\]
The second formula uses $-s/(X(X+s))=1/(X+s)-1/X$.
Set $g_s=f_s/u_s$. It follows that
\[
 F_{i,h}=XJ_i J_i' J_j'(X+i)
                 \big(2u_i-g_i+g_j(X+i)\big).
\]
Here $XJ_iJ_h$ times $u_i u_j(X+i)$ equals the prefactor
$XJ_iJ_i'J_j'(X+i)$.

For $s\ge1$, let $\xi_t$ be the zero of $J_s'$ in
$(-t-1,-t)$ for $1\le t<s$. Rolle's theorem and the degree
show these are all simple. We have
\[
 g_s(X)=\frac{J_s''}{J_s'}-\frac{sJ_s}{X(X+s)J_s'}
       =-\frac{1}{H_sX}+\sum_{t=1}^{s-1}\frac{c_{s,t}}{X-\xi_t},
             \qquad 0<c_{s,t}<1 .
\]
Indeed the pole at $-s$ cancels, the residue at zero is
$-s/(s u_s(0))$, and the function tends to zero at infinity.
At $\xi_t$ use $u_s'(\xi_t)=-\sum_{k=1}^s(\xi_t+k)^{-2}$ to obtain
\[
 c_{s,t}=1-\frac{1/|\xi_t|+1/(\xi_t+s)}
                         {\sum_{k=1}^s(\xi_t+k)^{-2}}.
\]
If $\delta=-\xi_t-t\in(0,1)$, the denominator is at least
$\delta^{-2}+(1-\delta)^{-2}$ and the numerator is at most
$\delta^{-1}+(1-\delta)^{-1}$. This proves the strict bounds.

Suppose $\Re X\ge0$, $X\ne0$, or $\Re X\le-h$. Set
$\epsilon=1$ in the first case and $-1$ in the second, and write
$w(t)=\epsilon\Re(1/(X+t))$. The values used below are nonnegative,
and $w(t)>0$ for $1\le t\le i$. For $1\le t<i$ and
$t<y<t+1$ we have
\[
                         w(y)<w(t)+w(t+1).
\]
To verify this write $w(y)=r/(r^2+(\Im X)^2)$ with
$r=|\Re X+y|$, and let $A,B$ be the two endpoint distances in
increasing order. Then $B=A+1$, $A\ge1$. The ratios to the values
at distances $A$ and $B$ are respectively at most $r/A$ and $B/r$.
Multiplication gives $w(y)^2\le2w(t)w(t+1)$, as claimed.

Using the partial fractions above and $1/H_j\le1$, we now find
\begin{align*}
 \epsilon\Re(2u_i-g_i+g_j(X+i))
 &\ge 2\sum_{t=1}^i w(t)
       -\sum_{t=1}^{i-1}\big(w(t)+w(t+1)\big)-w(i)\\
 &=w(1)>0 .
\end{align*}
All factors in the prefactor are nonzero there, including at $-h$.
Finally $F_{i,h}(0)=i!h!(H_h-H_i)>0$, completing the proof.
\end{proof}

\begin{proposition}\label{pr:simp14centres}
Let $0\le b\le a$, $(a,b)=1$, $p\nmid a$, $M\ge1$.
Consider integer positions in $[5,p-2]$ at distance at most $M$
from $bp/a$.
\begin{enumerate}
\item Three zeros of $E_m$ on the same side of $bp/a$ imply
$\log p\ll M\log(2a)$. Five zeros anywhere in an interval
of length $h$ imply $\log p\ll h^2$, with no restriction on
the centre of that interval.
\item Two exceptional positions in the same strip on the same side
of $bp/a$ imply $\log p\ll qM\log(2aq)$. In the first strip the
conclusion $\log p\ll M\log(2a)$ holds even on opposite sides.
\end{enumerate}
All implied constants are absolute. In particular for any fixed
rational centre and $M=o(\log p)$, there are at most four exceptional
positions in the interval, at most one on each side in any fixed
strip, and at most one in total in the first strip. There is no
splitting assumption on $p$.
\end{proposition}
\begin{proof}
\emph{Step 1. Three and five zeros of the first coefficient.}
For three positions $m,m+i,m+h$ we have $F_{i,h}(m)=0\bmod p$
by Proposition~\ref{pr:r10sparse}. For five positions use their
first three and their last three. These triples overlap at the
third position. Express the two polynomials in the variable of
the first position, translating the second polynomial by the
distance to the third. Lemma~\ref{lem:simp14real} puts all their
complex roots in disjoint open strips. Thus their resultant is
nonzero and divisible by $p$.

Here are the details for unequal degrees. Let $n,D$ be the two
degrees and let $h$ be the distance from the first position to
the fifth. Both degrees are positive and at most $2h$. The linear
strings in Step 3 of Proposition~\ref{pr:simp14main}, including
the translated ones, have coefficient sum $O(h)$ after scaling
$X\mapsto hX$. The row estimate there gives
$\log\mathcal R\le nD\log h+O(h^2)$, since the logarithms of the
multipliers and numbers of terms are $O(\log(2h))$.
Lemma~\ref{lem:simp14discs} gives the same lower estimate
$nD/\ell-O(n+D)$ at every $\ell\le h$. Its sum with weights
$\log\ell$ is at least $nD\log h-O(h^2)$ since $n+D\le4h$.
Now $p>h$, proving the assertion for five zeros.

\emph{Step 2. Evaluation at a rational point.}
Put $x=m-bp/a$ for the first of the positions in a proposed
configuration, and let $h$ be their total span. Thus $|x|\le M$,
$h\le2M$, and $x\equiv m\bmod p$. The centre cannot equal a
position since $p\nmid a$ and $0<m<p$. For three positions on the
same side, $x$ is outside $[-h,0]$, so $F_{i,h}(x)\ne0$ by
Lemma~\ref{lem:simp14real}. For two exceptional positions in a
fixed strip on the same side, the polynomial $K_h$ of Step 3 of
Proposition~\ref{pr:simp14main} likewise satisfies $K_h(x)\ne0$
and $K_h(x)\equiv0\bmod p$.

For two positions in the first strip in either order relative to
the centre, use the variable $d=p-m$ with centre $(a-b)p/a$,
starting with the smaller $d$. Let $y=d-(a-b)p/a$.
By Step 2 of Proposition~\ref{pr:simp14main} both polynomials
$U(2y+h),V(2y+h)$ vanish modulo $p$, and at least one is nonzero
over $\mathbb Q$. Here $h\ge3$ as before.

\emph{Step 3. Height after removing small primes.}
In all cases let $P$ be the polynomial selected in Step 2, of
degree $k\asymp qh$, setting $q=1$ for the first coefficient.
Use $z=x$ or $y$ as appropriate. The integer $I=a^k P(z)$ is
nonzero and divisible by $p$. The string descriptions above,
with the substitution $2y+h$ where appropriate, give
\[
             \log|I|\le k\log M+O(k\log(2aq)).
\]
Indeed each cleared linear factor is $O(aqM)$ and every product
here has exactly $k$ factors. The logarithms of all multipliers
and of the number of terms are $O(k\log(2q))$. Outside primes
dividing $aL$ with $L\le(2q)^{O(1)}$, counting multiples in each
string gives $v_\ell(I)\ge k/\ell-O(1)$. For the first coefficient
one may take $L=1$, and for the first strip $L=6$.
Summing over $\ell\le h$ as in Lemma~\ref{lem:simp14blocks} gives
a contribution at least $k\log h-O(k\log(2aq))$.
Since $p>h$,
\[
 \log p\le k\log(M/h)+O(k\log(2aq))\ll qM\log(2aq),
\]
using $h\le2M$ and $h\log(M/h)\le M/e$. This proves both
assertions.
\end{proof}

\begin{corollary}\label{cor:simp14finite}
For every prime, at most four positions in any interval of
$29$ consecutive integers in $[5,p-2]$ have $E_m=0$. In particular
at most four positions there can be exceptional.
\end{corollary}
\begin{proof}
We give the finite integer test in
\texttt{simplex14\_checks.py}. Translate a proposed configuration
of five positions so that its offsets are $0<i<j<k<h\le28$
together with $0$. There are $\binom{28}{4}=20475$ choices.
For offsets $u<v<w$ write
\[
                 T_{uvw}(X)=F_{v-u,w-u}(X+u).
\]
Every such polynomial vanishes at the initial position modulo $p$.
Consequently $p$ divides each of the three integers
\[
 \operatorname{Res}(T_{0ij},T_{ijk}),\quad
 \operatorname{Res}(T_{ijk},T_{jkh}),\quad
 \operatorname{Res}(T_{0ij},T_{jkh}).
\]
The last one is nonzero by Lemma~\ref{lem:simp14real}.
In the second determinant a simultaneous translation of both
arguments leaves the resultant unchanged, so this test can reuse
the computation on the last four offsets translated by $-i$.

Take the gcd of the first two integers, adjoining the third if
needed. If a candidate survives, intersect by gcd also with
the resultants of pairs from the six polynomials
$T_{0uv}$ for $u<v$ in $\{i,j,k,h\}$. At any stage one may divide
a nonzero gcd repeatedly by its gcd with $500!$ until that divisor
is one, reserving all primes at most $500$ for direct inspection.
The script factors every surviving gcd and checks primality and
the product. Over all $20475$ configurations, the only additional
primes returned are $769,877,1381,2789$.

For each of these four primes and each prime from $7$ through
$500$, initialize $H_0=K_0=0$ and iterate
\[
 H_m=H_{m-1}+m^{-1},\qquad K_m=K_{m-1}+m^{-2}\qquad(1\le m\le p-2).
\]
Retain $m\ge5$ when $(H_m-1)^2-K_m+m^{-1}=0$ in $\Fp$.
For each of the $96$ primes the fifth of any five successive
retained positions exceeds the first by more than $28$. The
interval is empty at smaller primes. The local determinant checks
printed separately by the script are consistency tests independent
of this enumeration.
\end{proof}

\subsection{The full second correction and a third period}
\label{sec:curvature13}

We now test the isolated dimensions in Proposition~\ref{pr:finite12}.
All necessary polynomials have degree linear in $p$. The calculation
also relates the second correction to a third solution of the
differential equation in Theorem~\ref{th:indicial12}.

Let $p\ge5$, $4\le r<p$, $n=r+pb$, $b\ge0$. Write
$\kappa=1$ in type $A$ and $\kappa=2$ for the hyperoctahedron.
In the formulas below $N=r+1$ or $r$, respectively, is the number
of slots at the center. We allow $N=p$ in type $A$. Use
$Y=t^\kappa$, $V=t^p$ and write $A,B,W$ in $Y$ as in
Proposition~\ref{pr:finite12}, so $\Delta(t)=W(t^\kappa)$.
For $0\le j<p$ set
\[
 h_j=\sum_{i=1}^j\frac1i,\qquad k_j=\sum_{i=1}^j\frac1{i^2},
 \qquad
 (R,Q,Z)=\sum_{j=0}^{p-1}\frac{z^j}{j!^2}
                      (1,h_j,2h_j^2+k_j)\quad\text{in }\Fp[z]^3.
\]
Form the four polynomials
\[
 F=R^N,\qquad G=QR^{N-1},\qquad S=Q^2R^{N-2},\qquad J=ZR^{N-1}.
\]
Subscripts on these denote coefficients in $z$. In particular
$F_{p+j}$ is taken before truncation at $p$. For $0\le j<p$
let $d$ be the least residue of $\kappa j$ modulo $p$ and
$m=(d!)^{2/\kappa}$. The following formulas define $C$ and recall
the two preceding polynomials. In the range $\kappa j<p$ put
\begin{align}
 A_j&=m F_j,\qquad B_j=\frac{2m}{\kappa}(h_dF_j-G_j),\notag\\
 C_j&=m\left(\frac{2}{\kappa^2}
    (h_d^2F_j-2h_dG_j+S_j)-\frac{k_d}{\kappa}F_j\right),
       \label{eq:lowC13}\\
 C_{p+j}&=m\big(F_{p+j}+N(J_j-2S_j)\big).\label{eq:highC13}
\end{align}
For $p<2j<2p$ in the hyperoctahedral case put
\begin{equation}\label{eq:oddC13}
 A_j=0,\qquad B_j=-mF_j,\qquad C_j=-m(h_d F_j-G_j).
\end{equation}
All other coefficients of $A,B,C$ are zero. Finally set
\begin{equation}\label{eq:thetaC13}
 \Theta=\frac{C}{A}-\frac{B^2}{2A^2},\qquad
 L=A^3\Theta'=A^2 C'-ACA'-ABB'+B^2 A',
\end{equation}
with primes in $Y$.

\begin{proposition}[A second correction obstruction]\label{th:curvature13}
Let $\lambda\ne0$ be a geometric zero of $W$ whose multiplicity is
prime to $p$. Put $a=\ord_\lambda A$. If the first two corrections
are regular at a preimage of $\lambda$, then $B/A$ is regular and
\begin{equation}\label{eq:flat13}
 \ord_\lambda\big(\Theta+b\lambda^p\big)\ge p-a,
 \qquad \ord_\lambda L\ge p-1+2a .
\end{equation}
In particular the second inequality tests all dimensions in this
class at once. Here regularity of the second correction uses any
local lift of the regular first one.
\end{proposition}

\begin{proof}
\emph{Step 1. Reduction modulo forms whose projection is regular.}
Work first at the center. Write $f'=1-Vg$, $D_i=x_i\partial_{x_i}$,
$K=\sum_i(D_i g)^2$. Then
\[
 \sum_i D_i^2 U_V
    =\frac{V\sum_i D_i^2g}{(f')^2}+\frac{2V^2 K}{(f')^3}.
\]
The reduced projection $\overline{P_V}$ annihilates the left side.
Indeed extraction takes $D_i^2$ to $p^2D_i^2$ after extraction.
In~\eqref{eq:r11transfer} the two coordinates therefore vanish
modulo $p^2$ by the unit pivot, so after the second coordinate is
divided by $p$ both vanish modulo $p$. The formula for $P_V$ in
Step 4 of Proposition~\ref{pr:r11analytic} now applies.
Since $\sum_i D_i^2g=2(g-N)$ in type $A$ and equals $g$ for the
hyperoctahedron, $K/(f')^3$ projects to a combination of $U_V,E_V$
with Laurent polynomial coordinates. For a numerator in the span of
$1,g,g^2,K$, one may thus compute the possibly singular part of
the second coordinate by setting
\[
                           g=1/V,\qquad K=0 .
\]
Indeed the remainder after this evaluation, apart from a multiple
of $K$, is divisible by $f'$ with quotient linear in $g$.
Also $(\theta E)(V)$ has numerator $Vg+(Vg)^2$ over $(f')^3$,
whose value is two. Hence a numerator of value $2c$ contributes
$c\,(\theta\Delta/\Delta)(V)$ up to Laurent polynomial terms,
by~\eqref{eq:projection12}.

Use $\mathcal C_i=\mathscr C(f_t^{ip-1})$ for the three
extracted numerators and set
$\mathcal D=\mathcal C_1(f')^2-2\mathcal C_2 f'+\mathcal C_3$.
We prove that modulo $p$ the numerator $\mathcal D/p^2$ belongs
to the indicated span and has value $2C(Y)$. In computing the value
before division, the first two summands vanish. The span over
$\Zp[t,t^{-1}]$ is saturated. In type $A$ the coefficient of
$x_1x_2/(x_3x_4)$ in $g^2$ is four and in $K$ is zero.
The coefficient of $x_1^2/x_2^2$ in $K$ is two. In the
hyperoctahedron the corresponding monomials $x_1x_2,x_1^2$
give pivots two and one. The remaining pivots for $g,1$ are units.
Thus once membership in the span modulo $p^3$ is proved, the
evaluation divided by $p^2$ is legitimate, since
$p^2\mid\mathcal D$ at integral $N$.

\emph{Step 2. Complete blocks and the upper lists.}
For a length $q=ip+d$, $0\le i\le2$, $0\le d<p$, the signed
binomial factor in $\mathcal C_3$ satisfies
\begin{equation}\label{eq:bin13}
 (-1)^q\binom{3p-1}q
 \equiv (-1)^i\binom2i
   \exp\left(-3ph_d-\tfrac12 p^2(9-6i)k_d\right)
                                                   \pmod{p^3}.
\end{equation}
Here the exponential of a multiple of $p$ is truncated after
degree two. To see this, use
\[
 (ip+d)!\equiv p^i i!\,((p-1)!)^i d!\,
     \exp\left(pi h_d-\tfrac12 p^2i^2 k_d\right)\pmod{p^{i+3}} .
\]
Each full block of units contributes $(p-1)!$ to relative precision
$p^3$, since $k_{p-1}=0\bmod p$ by summation over the field and
$2h_{p-1}\equiv-p k_{p-1}\bmod p^2$ by pairing. Here the harmonic
sums use their rational lifts. For the binomial first take $d=0$
using $\binom{3p-1}{ip}=(3-i)\binom{3p}{ip}/3$, then multiply
by the ratios of the $d$ remaining factors. The same full-block
argument applies at $3p$.

In each slot write the two multiplicities as $pu_l+e_l,pv_l+e_l$
with $0\le e_l<p$, as forced by extraction. In type $A$ these
are entries in two lists of equal length. In the hyperoctahedron
they count the two signs in one list. Without a lower carry,
$\kappa\sum e_l=d$. The lower weight is
$m/\prod_l e_l!^2$. The upper multinomial weights including
their monomials sum to $g^i$. Normalize temporarily by $g^i$
and use brackets for this weighted average. In type $A$ the two
lists of length $i$ have respective weights
$\alpha_l=x_l/\sum x_j$, $\beta_l=x_l^{-1}/\sum x_j^{-1}$.
In the hyperoctahedron the one list of length $i$ uses
$\alpha_l=x_l/g$, $\beta_l=x_l^{-1}/g$. Put $w_l=\alpha_l+\beta_l$.
In both cases
\[
 \sum w_l=2/\kappa,\qquad
 \sum \alpha_l\beta_l=N/g^\kappa,\qquad
 \sum(\alpha_l^2+\beta_l^2)=K/g^2+2N/g^\kappa .
\]
After evaluation the last two sums become $NV^\kappa,2NV^\kappa$,
respectively, and $\sum w_l^2$ becomes $4NV^\kappa$.

By the factorial expansion the remaining multinomial factor is
$\exp(pX+p^2 T/2)$ with
\[
 X=\tfrac2\kappa i h_d-\sum_l(u_l+v_l)h_{e_l},\qquad
 T=-\tfrac2\kappa i^2 k_d+\sum_l(u_l^2+v_l^2)k_{e_l}.
\]
After evaluation $V^i g^i=1$. The sum over $i$ uses weights
$1,-2,1$ by~\eqref{eq:bin13}. The averages through order $p^2$
are polynomials of degree at most two in $i$. Thus this sum
multiplies the quadratic coefficient by two. The extra exponential
in~\eqref{eq:bin13} has constant linear correction and affine
quadratic correction in $i$, so it does not affect that coefficient.

\emph{Step 3. Summing the second moments.}
In the average of $u_l^2$ the coefficient of $i^2$ is
$\alpha_l^2$ since the average itself is
$i\alpha_l+i(i-1)\alpha_l^2$. For a pair of distinct symbols
the product count has average $i(i-1)$ times the two weights
in a single list, or $i^2$ times these weights across two lists.
Thus for $M=\sum_l(u_l+v_l)h_{e_l}$ we obtain
\[
 \langle M\rangle=i\sum_l w_l h_{e_l},\qquad
 [i^2]\langle M^2\rangle=\left(\sum_l w_l h_{e_l}\right)^2 .
\]
By symmetry of the lower weights the single-slot sums for
$h_{e_l},h_{e_l}^2,k_{e_l}$ are $G_j,U_j^*,T_j^*$, say,
where $j=d/\kappa$ is the total lower index and the common factor
$m$ is omitted. We have $2U_j^*+T_j^*=J_j$. A pair of distinct slots
for the product of two harmonic sums gives $S_j$. The sum
for the square in the last display is consequently
\[
       (2/\kappa)^2 S_j+4NV^\kappa(U_j^*-S_j).
\]
Combining this with the linear and constant terms of $X^2$
and the average of $T$, we obtain for the quadratic coefficient
of $\langle (X^2+T)/2\rangle$, summed over the lower lists,
\[
 m\left\{\frac{2}{\kappa^2}(h_d^2 F_j-2h_d G_j+S_j)
 -\frac{k_d}{\kappa}F_j+NV^\kappa(J_j-2S_j)\right\}.
\]
This accounts for~\eqref{eq:lowC13} and the $N$ term of
\eqref{eq:highC13} after the factor two from the difference.
It also proves the asserted span for the no-carry terms before
evaluation. Indeed the two-letter contributions always come from
two upper letters and occur only at $i=2$. Restoring $g^2$
clears their denominators, leaving combinations of $g^2,K$
and $g^{2-\kappa}$. Single-letter averages after the symmetric
lower summation have no denominator.

\emph{Step 4. Lower carries.}
In type $A$ a carry in each list makes
$\sum e_l=p+d$. The upper length is $i-1$ in each list.
The factorial ratio from complete blocks is $p^2 i^2$ modulo
$p^3$, since $((p-1)!)^2\equiv1\bmod p$. With the monomials,
$V^i g^{i-1}$ evaluates to $V$. The resulting quadratic coefficient
after removing $p^2$ is $m V F_{p+d}$. A second carry in each
list already contributes $p^4$.

In the hyperoctahedron one carry means $2\sum e_l=p+d$, so
$j=(p+d)/2$ is an integer. The upper length is $i-1$.
The complete blocks supply $pi(p-1)!$, and the first correction
from the remaining unit factors, averaged and summed over the
lower lists, is $p(i h_d F_j-(i-1)G_j)$ apart from the common
factor $m$. The leading term multiplied by any constant correction
in $i$ drops out of the difference. Since $(p-1)!\equiv-1$
and $V^ig^{i-1}$ evaluates to $V$, the surviving quadratic
coefficient after division by $p^2$ is
$-mV(h_d F_j-G_j)$. Multiplication by $t^d$ gives exactly
\eqref{eq:oddC13}. Two carries mean $2\sum e_l=2p+d$.
The complete blocks supply $p^2 i(i-1)$ modulo $p^3$, and
$V^i g^{i-2}$ evaluates to $V^2$. This gives
$mV^2F_{p+d/2}$, completing~\eqref{eq:highC13}. In each case
the falling factorial is zero for upper lengths that are too
short. These contributions use only $1,g$ before evaluation.
This proves the claim about $\mathcal D/p^2$.

\emph{Step 5. Local division.}
Write $T_*=(s_r/V-1)/p$. In Step 3 of
Proposition~\ref{pr:isolate12} one has
\[
 T_*\equiv\frac{m_2}{m_1}
    +p\left(\frac{z_2}{m_1}-S(T_*)\right)\pmod{p^2},
\]
where $S(T_*)$ here denotes the projected term of that proof.
By the preceding calculation $\bar z_2$ has singular part
$C(\theta\Delta/\Delta)(V)$. The numerator $(Vg)^2$
over $(f')^3$ in $S(T_*)$ has value one, hence contributes
$\tfrac12(B/A)^2(\theta\Delta/\Delta)(V)$ up to regular terms.
Choose a local lift $q$ of $B/A$, possible by the first
correction test. The reduction of
\[
                \frac{m_2-qm_1}{p m_1}
\]
has pole order at most $a$ by local saturation of the numerator.
The same bound holds for the remaining Laurent polynomial
terms after division by $A$. Thus the second digit of $T_*$
equals $\Theta(\theta\Delta/\Delta)(V)$ up to a term of pole
order at most $a$. Passing to $n=r+pb$ adds
$bY^p(\theta\Delta/\Delta)(V)$ up to the same bound
by~\eqref{eq:tangent12}, since the reciprocal second digit
is $-1/V$ times the second digit of $T_*$ up to regular terms.
The logarithmic derivative after substitution has pole order
exactly $p$. The coordinate $Y$ is unramified at the chosen
unit. Since $Y^p-\lambda^p=(Y-\lambda)^p$, regularity gives
the first bound of~\eqref{eq:flat13}. Differentiation lowers
the order by at most one. Multiplying by $A^3$ proves the second.
\end{proof}

\begin{proposition}[A third logarithmic solution]\label{pr:third13}
For the operator $\mathcal D$ of Theorem~\ref{th:indicial12},
including its defining recursion when $N=p$ in type $A$, let
$\delta\ell=1$. In $\Fp[Y,\ell]$ the three functions
\[
 A,\qquad A\ell+\kappa B,\qquad
             A\ell^2/2+\kappa B\ell+\kappa^2 C
\]
are solutions.
\end{proposition}

\begin{proof}
\emph{Step 1. The coefficients below index $p$.}
Use an auxiliary variable $x$ modulo $x^3$. The three solutions
are encoded by the coefficients of $1,x,x^2$ in
\[
    (1+x\ell+x^2\ell^2/2)(A+\kappa xB+\kappa^2 x^2 C).
\]
Conjugating by the first factor replaces $\delta$ by $\delta+x$.
In the Bessel variable $z$ use the operators $D_j$ of the
proof of Theorem~\ref{th:indicial12} and write
$D_{N+1}=\sum_i z^i P_i(\partial)$, $\partial=z\,d/dz$.
In characteristic zero let $R_\infty,Q_\infty$ be the full
series with coefficients as for $R,Q$. Polarize the $N$th
power of $R_\infty+c(R_\infty\log z-2Q_\infty)$.
The coefficients of $c^0,c^1,c^2$ divided respectively by
$1,N,N(N-1)$ give the coefficients of $1,x,x^2$ in
\[
 z^x(R_\infty^N-2xQ_\infty R_\infty^{N-1}
                         +2x^2Q_\infty^2 R_\infty^{N-2}).
\]
All three solve the Bessel power equation. The division is made
before reduction, so it also gives the displayed coefficients
when $N=p$.

Put $e=2/\kappa$ and $d_j(x)=\prod_{u=1}^{\kappa j}(u+\kappa x)^e$.
Multiplying the $j$th coefficient by $d_j(x)$ and dividing
the equation of positive index $k$ by $(k+x)^e$ yields
the operator $\mathcal D$ with $\delta$ replaced by $\delta+x$.
More explicitly, the coefficient equation is
\begin{equation}\label{eq:rec13}
 (k+x)^r v_k(x)+\sum_{i\ge1}P_i(k-i+x)L_i(k-i+x)v_{k-i}(x)=0,
\end{equation}
where negative subscripts are zero and
$d_k(x)/d_{k-i}(x)=(k+x)^e L_i(k-i+x)$. At index zero
$x^r=0$ in the truncated ring. For $\kappa j<p$ the factor
$d_j(x)$ is
$m(1+2h_dx+(2h_d^2-\kappa k_d)x^2)$. For $\kappa=2$ and
$p<2j<2p$ it is $-2mx(1+2h_dx)$ modulo $p$ since the complete
block contributes $(p-1)!\equiv-1$ and $h_{p-1}=0$.
Multiplication gives exactly $v_j=A_j+\kappa x B_j+\kappa^2 x^2 C_j$
at every $j<p$.

The row $k=p$ also holds after reduction. The valuation bounds
for the three unscaled coefficients at $p$ are $-2,-3,-2$.
Indeed a single index $p$ costs two powers from factorials and
at most one more from $h_p$ in the term with $Q_\infty$.
In the $Q_\infty^2$ term both harmonic indices are positive and
less than $p$. The coefficients of $d_p(x)$ have valuations
at least $2,1,0$ respectively. Thus the three coefficients of
$v_p(x)$ have valuations at least $0,-1,-2$.
After multiplication by $(p+x)^r$ each has valuation at least
$r-2>0$. The reduced row is unchanged if we prescribe
$v_p(x)=\kappa^2 x^2 C_p$.

\emph{Step 2. A correction to the unscaled equation.}
We need the following polynomial identity, through and including
degree $2p$,
\begin{equation}\label{eq:corrected13}
 D_{N+1}\big(F+Nz^p(J-2S)\big)=0\bmod z^{2p+1}.
\end{equation}
Work in a logarithmic ring with $\partial u=1$ for an independent
variable $u$. From the definitions, with $T=\partial^2-z$,
\[
 TR=-z^p,\qquad TQ=\partial R,\qquad
 TZ=1+4\partial Q-R-Z_{p-1}z^p.
\]
Indeed $h_{p-1}=0$ and the recurrence for $Z$ uses
$2h_j^2+k_j-(2h_{j-1}^2+k_{j-1})=4h_j/j-1/j^2$.
It follows that
\[
 R_*=R+z^p(Ru^2/2-2Qu+Z),\qquad
 TR_*=-z^{2p}(u^2/2+Z_{p-1}).
\]
Also $v=R+c(Ru-2Q)$ satisfies $Tv=-z^p(1+cu)$.

Here is a direct error calculation for a function $w$ with
$Tw=z^h E(u)$, $p\mid h$. Define
\[
 B_j^* =D_j(w^N)-(N)_{\underline j} w^{N-j}(\partial w)^j
                 \quad (0\le j\le N),\qquad
 B_{N+1}^*=D_{N+1}(w^N).
\]
The recursion gives $B_0^*=B_1^*=0$ and
\[
 B_{j+1}^*=\partial B_j^*-j(N-j+1)z B_{j-1}^*
 +j(N)_{\underline j}w^{N-j}(\partial w)^{j-1}z^h E(u).
\]
Consequently every $B_j^*$ vanishes below degree $h$.
At degree $h$ the last summand propagates to $B_{N+1}^*$ by
$N-j$ differentiations in $u$ because the term multiplied by
$z$ contributes nothing there.

For $R_*$ one has $h=2p$, $[z^0]R_*=1$ and
$[z^0]\partial R_*=0$. Only $j=1$ can contribute and
$N-1\ge3$ differentiations kill the quadratic error.
For $v$ we take the coefficient of $c^2$ at $h=p$. The relevant
polynomial is a scalar multiple of
$[c^2](1+cu)^{N-j+1}c^{j-1}$, zero for $j>3$ and of degree
at most $3-j$ in $u$ otherwise. Again $N-j>3-j$ kills it.
When $N<p$ we may divide this last result by $N(N-1)$ to get
\[
 D_{N+1}(Fu^2/2-2Gu+2S)=0\bmod z^{p+1}.
\]
Subtract $Nz^p$ times the expression inside parentheses from
$R_*^N$. The terms below $z^{2p}$ are exactly $F+Nz^p(J-2S)$,
and the error at $z^{2p}$ has degree at most four in $u$.
Only $\partial^{N+1}$ sees that error through degree $2p$, and
$N+1\ge5$ kills it. This proves~\eqref{eq:corrected13}.
When $N=p$, its argument is simply $R^p$ and
$D_1 R^p=D_2 R^p=0$, so the recursion proves it directly.

\emph{Step 3. The rows above the first block.}
Write $F^*=F+Nz^p(J-2S)$. For $p\le j<2p$, direct multiplication
of the complete blocks gives
\[
 d_j(x)=
 \begin{cases}
 \kappa^2 x^2 ((\kappa(j-p))!)^e,&\kappa(j-p)<p,\\
 0,&\kappa(j-p)>p,
 \end{cases}
 \quad\bmod (p,x^3).
\]
Indeed at $p$ in type $A$ the complete block of units is squared.
In the hyperoctahedron there are two complete blocks of units
and two factors $2x$, or at least three factors $2x$.
Thus~\eqref{eq:highC13} says exactly $v_j=d_j(x) F_j^*$ for
these indices. For $p<k<2p$ multiply~\eqref{eq:rec13} by the
unit $(k+x)^e$. Each summand acquires the common factor $d_k(x)$
after the factorial transfer. Since this factor is divisible by
$x^2$, only the constant term before transfer survives, namely
$F_j^*$ for every input index $j$, also below $p$. The equation
therefore follows from~\eqref{eq:corrected13}.

The last possible row in the hyperoctahedron is at most
$p+(p-1)/2+\lfloor(N+1)/2\rfloor<2p$. In type $A$ at $k=2p$
every retained input is $j=2p-i>p$, since
$i\le\lfloor(N+1)/2\rfloor<p$. The relevant product is
\[
  L_i(j)v_j(x)= x^2 ((j-p)!)^2
                 \prod_{s=1}^{i-1}(j+s)^2\,F_j^*
                =x^2 F_j^* \pmod{(p,x^3)}.
\]
In the first member one may equally write $L_i(j+x)$ since
$v_j$ is divisible by $x^2$. The second equality uses
$((p-1)!)^2=1$ in the field. This is exactly the row $2p$
of~\eqref{eq:corrected13} multiplied by $x^2$, as the diagonal
term there vanishes. For $k>2p$ the product $L_i(j+x)$
at every retained index contains $(2p+x)^2$, which kills
$v_j(x)$. This completes the proof.
\end{proof}

\begin{corollary}[All dimensions through the prime $997$]
\label{cor:allvertex13}
For both vertex families, every odd prime $p\le1000$ and every
$n\ge4$, the exact finite geometric domain is $H_1H_2\ne0$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{th:r11allvertex} for three and
Theorem~\ref{th:classes12} for the classes below four.
For each other class the following two tests in $\Fp[Y]$
suffice.
\begin{enumerate}
\item Write $W=W_0+Y^pW_1$ as in Proposition~\ref{pr:finite12}.
Require $W_1(0)=0$ or $W_1\ne W_1(0)W_0$. This excludes
multiplicity divisible by $p$.
\item Starting with $D=W$, replace $D$ successively by
$\gcd(D,L^{(i)})$ for $i=0,\ldots,p-2$, stopping at degree
zero. Require that degree zero be reached. This excludes every
root of $W$ with $\ord_\lambda L\ge p-1$, since all the
indicated derivatives must vanish at any such root.
\end{enumerate}
Both tests pass for all $75458$ classes in each family.
The certificate \texttt{curvature.py} forms $R^{N-2}$ successively
modulo $z^{2p}$ and multiplies it by $Q^2,ZR,QR,R^2$ to obtain
$S,J,G,F$ to the required precisions. It computes
$W=A^2+\kappa Y(AB'-BA')$ and $L$ by~\eqref{eq:thetaC13}.
Here are the counts and maximum numbers of gcd steps, including
the first step with $L$.
\[
\begin{array}{crrr}
\toprule
p&\text{Classes per family}&\text{Type }A&\text{Hyperoctahedron}\\
\midrule
5\text{--}599&28863&10&5\\
600\text{--}829&25558&5&2\\
830\text{--}1000&21037&6&3\\
\bottomrule
\end{array}
\]
For an independent check, \texttt{check\_curvature.py} evaluates
the third numerator by integer word counts for $5\le p\le19$,
and \texttt{diffcurv.py} checks every coefficient of all three
equations for $5\le p\le31$. Finally, an admitted candidate must
annul $W$ by Proposition~\ref{pr:isolate12}. The two tests now
contradict Proposition~\ref{th:curvature13}. Continuation away
from the candidates was proved in Proposition~12.1\,\cite{P02}.
\end{proof}

\section{A uniform result in every fixed dimension class}
\label{sec:jets13}

Let $r$ represent $n\bmod p$ in $[0,p-1]$. The pairs
$(N,\kappa)$ are $(r,2)$ for the hyperoctahedron and $(r+1,1)$
for type $A$. Keep $Y=t^\kappa$, $\delta=Y\,d/dY$, $P,\mathcal D$
from Theorem~\ref{th:indicial12}.

\begin{introtheorem}\label{th:fixedjets13}
The following assertions hold for the two pencils simultaneously.
\begin{enumerate}
\item For each fixed $r\ge4$ there is an effectively computable
$B(r)$ such that for every prime $p>B(r)$ and every
$n\ge4$ with $n\equiv r\bmod p$ the exact finite geometric domain
is $H_1H_2\ne0$. In particular each fixed dimension has at most
finitely many primes left to check by this assertion.
\item For every odd prime the same domain is exact whenever
$n\bmod p\le12$. In particular every dimension from four to twelve
is covered at every odd prime.
\item For each odd prime the dimensions with exact domain have
lower natural density at least $1/2$. In every class $r$ with
$2r<p+4$ only finitely many dimensions can be exceptional.
\end{enumerate}
\end{introtheorem}

We prove that the first two logarithmic columns are independent
even at a singularity. Regularity of the first two corrections
would force a scalar quadratic expression in three columns to
vanish to order at least $p$. Reconstruction from its derivatives
would then contradict independence.

\subsection{A bilinear test for the first two columns}

\begin{lemma}\label{lem:twocol13}
Suppose $4\le r<p$, $N<p$. At any nonzero geometric point
$\lambda$, the two columns
\[
 \left.(\delta^i A)_{0\le i<r}\right|_\lambda,\qquad
 \left.(\delta^i F)_{0\le i<r}\right|_{Y=\lambda,\ell=0},
 \qquad F=A\ell+\kappa B,\quad \delta\ell=1,
\]
are independent.
\end{lemma}

\begin{proof}
\emph{Step 1. The bilinear expression.}
Write $\mathcal D=\sum_{i=0}^r a_i(Y)\delta^i$ with $a_r=P$.
The reflection of $P_i L_i$ in Theorem~\ref{th:indicial12}
gives $\mathcal D^*=(-1)^r\mathcal D$ for the formal adjoint
$\delta^*=-\delta$, $Y^*=Y$. Indeed
$(Y^i h(\delta))^*=Y^i h(-i-\delta)$. Define
\[
 K(u,v)=\sum_{i=1}^r\sum_{j=0}^{i-1}
          (-1)^j\delta^j(a_i u)\,\delta^{i-1-j}v .
\]
Consecutive terms telescope, giving
$\delta K(u,v)=u\mathcal Dv-(-1)^r v\mathcal Du$.
The form is symmetric for odd $r$ and alternating for even $r$.
Indeed form $K(u,v)+(-1)^r K(v,u)$ in characteristic zero on
independent differential indeterminates. Its derivative is zero.
Comparing the highest derivatives successively forces the
expression to be constant, hence zero by bilinearity. The integral
coefficient identity reduces modulo $p$. The jet matrix $J$
of $K$ has zero entries for total index exceeding $r-1$ and
antidiagonal $(-1)^i P$ in row $i$, starting at zero. Thus
$\det J=\pm P^r$.

\emph{Step 2. Constants of differentiation.}
For even $r$, $K(A,F)$ is logarithm-free since $K(A,A)=0$.
For odd $r$ the coefficient of $\ell^2$ in $K(F,F)$ is $K(A,A)$,
whose derivative is zero. In $\delta K(F,F)=0$ compare the
coefficient of $\ell$ at each power $Y^{jp}$. The Euler derivative of
a polynomial has zero coefficient there. This forces
$2K(A,A)=0$, and the same argument at degree zero
in $\ell$ forces the coefficient of $\ell$ in $K(F,F)$ to vanish.
By symmetry $K(A,F)=0$ as well. In either parity the remaining
expression, $K(A,F)$ for even $r$ or $K(F,F)$ for odd $r$, is
a polynomial in $Y^p$ of degree in $Y$ at most $2(p-1)+\deg P<3p$.

In fact it is a scalar multiple of $Y^{2p}$. First form the same
expression before reduction with the full characteristic-zero
solutions of Theorem~\ref{th:indicial12}. It has derivative zero
and vanishes at the cusp, since the only constant-coefficient
part of $\mathcal D$ there is $\delta^r$ and $r-1>2$.
At degree $p$ truncation deletes just the terms pairing indices
$p,0$ or $0,p$, from $\delta^r$. At least $r-2$ derivatives fall
on the index-$p$ input, since the other logarithm has degree
at most one. For $j$ derivatives on that input the result is
divisible by $p^{j-1}$: its regular coefficient has denominator
dividing $p$ locally, and
$\delta^j(Y^p\ell)=Y^p(p^j\ell+jp^{j-1})$.
All deleted terms therefore vanish modulo $p$. This proves the
claim, also upon replacing $F$ by $F-cA$ for a constant $c$.

\emph{Step 3. The extra order in odd dimension.}
Use $x=Y/\lambda-1$ and let $\ell_0$ be the degree-$(p-1)$
truncated logarithm of $1+x$. For $u=A$ or $u=F-cA$ write
$u_0=u|_{\ell=\ell_0}$. Then
\[
 (\delta^j u)|_{\ell=\ell_0}=\delta^j u_0+O(x^{p-j})
 \qquad(1\le j<p).
\]
This follows by iteration from $\delta\ell_0=1-x^{p-1}$.
By Theorem~\ref{th:indicial12}, a first nonzero derivative of
order $b$ in $[r,p-1]$ is possible only at a simple zero of $P$
for odd $r$, with $b=(p+r-2)/2$. We exclude this order.

At a simple zero set $\alpha=(\delta P)(\lambda)$ and use
$s^{\underline k}=s(s-1)\cdots(s-k+1)$. The coefficient at
$x^{s-r+1}$ in $\mathcal D x^s$ is
\[
 I(s)=\alpha s^{\underline{r-1}}(s-r+1+r/2).
\]
The coefficient at $x^{s+t-r+2}$ in $K(x^s,x^t)$ is the polynomial
\[
 H(s,t)=\frac{I(t)-(-1)^r I(s)}{s+t-r+2}.
\]
Indeed differentiating the lowest possible term gives the numerator
by the identity for $\delta K$. This is a polynomial identity
in two indeterminates, so it applies also when the denominator
specializes to zero. Thus $H(b,b)=I'(b)\ne0$ in odd order, by
differentiating in $t$ before specialization. The extra root is
distinct from $0,\ldots,r-2$.
If $u_0=e x^b+\cdots$, $e\ne0$, the leading term of $K(u,u)$ is
$e^2 I'(b)x^p$ since $2b-r+2=p$. The derivative errors above
do not affect it: in each changed factor they gain at least
$p-b>0$ orders, and the highest coefficient vanishes simply.
Yet $K(u,u)$ is a scalar multiple of $Y^{2p}$ or zero by Step 2.
Such a polynomial vanishing at $\lambda\ne0$ is identically zero,
a contradiction.

\emph{Step 4. The resonance in even dimension.}
Since $A(0)=1$ and $\deg A<p$, the preceding argument shows that
its order $a$ at $\lambda$ is less than $r$. Dependence would
give $f=F-cA$ with its first $r$ jet entries zero. By Step 3 all
entries through index $p-1$ would vanish. Put
$f_0=f|_{\ell=\ell_0}=x^p L(x)$ with $L$ regular.
The identity $(\delta^p-\delta)f=-A$ shows that the first nonzero
formal derivative has order $p+a$. Indeed for $0\le j\le a$,
the entry of index $p+j$ equals that of index $j+1$ minus
$(\delta^j A)(\lambda)$, and $a+1\le r<p$.
An ordinary point is impossible. At a simple zero the indicial
condition at $p+a$ is $a-r+1+r/2=0$ in the residue field.
In odd dimension its representative exceeds $r-1$. Thus $r$ is even
and $a=r/2-1$. The root $a$ of $I$ has multiplicity exactly two.

Take formal logarithms $\delta\ell=1$ and
$\delta\log x=(1+x)/x$. Put $h=\ell-\log x$, so $\delta h=-1/x$.
Write $[\mathcal D,w]A=\mathcal D(wA)-w\mathcal DA$.
Since $\delta(\ell_0-\ell)=-x^{p-1}=x^p\delta h$ and
$\delta x^p=0$, substitution into the equation for $f$ gives
the identity
\[
 x^p\mathcal D L=\mathcal D(f+(\ell_0-\ell)A)
       =[\mathcal D,\ell_0-\ell]A=x^p[\mathcal D,h]A.
\]
This calculation takes place over the Laurent series field with
formal logarithms. The difference $\ell_0-\ell-x^ph$ has zero
derivative, so it acts as a constant in this identity and in the
alternating form below.
Consequently $[\mathcal D,\log x]A$ is regular. We obtain
\[
 \delta K(A\log x,L)= A\log x\,\mathcal D L
                       -L[\mathcal D,\log x]A.
\]
Divide by $1+x$ and take the coefficient of $x^{-1}$ free of
$\log x$. The right side contributes zero. On the left the
ordinary derivative of a Laurent series contributes zero, and the
derivative of $\log x$ contributes exactly $K(A,L)(0)$ in this
local coordinate. Hence $K(A,L)(0)=0$.

Finally $K(A,f)$ is logarithm-free. Substitution in the second
argument, keeping its differentiated logarithms, gives
\[
          K(A,f)=x^p\{K(A,L)-K(A,hA)\}.
\]
Here $K(A,\ell A)$ is regular with zero constant term, since a
derivative must hit $\ell$ and $2a-r+2=0$. On the other hand,
if $A=e x^a+\cdots$, then $K(A,A\log x)$ is regular with
constant $e^2\partial_t H(a,a)=e^2 I''(a)/2\ne0$. This follows
by differentiating in the formal exponent $t$ before specialization.
Terms with an undifferentiated logarithm cancel by alternation.
Thus $K(A,f)$ has order exactly $p$ at $\lambda$, contradicting
Step 2.
\end{proof}

\begin{corollary}\label{cor:half13}
If the first correction is regular at a root of $W$ of multiplicity
$p$, then $2r\ge p+4$ under the hypotheses of
Lemma~\ref{lem:twocol13}.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{th:indicial12} gives initial orders
$a<b=p+1-a$. The case $b=p$ contradicts the independence just
proved. Otherwise both orders are at most $r-1$ by the same
independence. Hence $p+1\le(r-2)+(r-1)$.
With Proposition~\ref{pr:finite12}, the low centres, and $A=1$
in the remaining type $A$ class $N=p$, this proves part 3 of
Theorem~\ref{th:fixedjets13}. There are at least $p/2$ classes in
the indicated range.
\end{proof}

\subsection{Recovering a symmetric matrix from one entry}
Set $d=\deg P=\lfloor(N+1)/2\rfloor$,
$m=r(r+1)/2$ and $q=m-(r\bmod2)$.
The companion equation for a column of derivatives is
$\delta v=Mv$ with $M_{i,i+1}=1$ for $0\le i<r-1$ and last
row $(-a_0,\ldots,-a_{r-1})/P$. Other entries are zero.
On symmetric matrices put
$\mathcal M(S)=MS+SM^{\mathsf T}$, using the independent
entries $S_{ij}$ with $i\le j$ as coordinates. Starting with the
row $L_0(S)=S_{00}$ define
\[
 L_{j+1}=P\delta L_j-j(\delta P)L_j+L_j(P\mathcal M).
\]
The polynomial entries at step $j+1$ are integral of degree at most
$(j+1)d$. On any solution $\delta S=\mathcal M(S)$ the product
rule gives $L_j(S)=P^j\delta^j S_{00}$.
Write $\mathcal L$ for the matrix with rows $L_0,\ldots,L_{q-1}$.
Every maximal minor has degree at most $D=dq(q-1)/2$.

\begin{proposition}\label{pr:minor13}
Suppose $4\le r<p$, $N<p$, $p>D+q+r$ and some maximal minor of
$\mathcal L$ is a nonzero polynomial modulo $p$. Then every
$n\equiv r\bmod p$ has exact domain in this pencil.
\end{proposition}
\begin{proof}
Suppose the lift were admitted at an extra finite geometric point.
The first correction makes it a root of $W$. By
Corollary~\ref{cor:half13} and the bound on $p$, its multiplicity
is prime to $p$. Write $x=Y/\lambda-1$. By the second correction
test of Proposition~\ref{th:curvature13} there is a constant $e$ with
\[
           AC-B^2/2-e A^2=O(x^p).
\]
Indeed $A(\Theta-e)$ vanishes through order $p-1$, and multiplication
by $A$ preserves this property. A scalar times $Y^p$ can be
replaced by its value at $\lambda$ in this congruence.

Use the third solution of Proposition~\ref{pr:third13} and write
\[
       G=A\ell^2/2+\kappa B\ell+\kappa^2(C-e A).
\]
Let $u,v,w$ be the first $r$ Euler jets of $A,F,G$, respectively,
and put $S=uw^{\mathsf T}+wu^{\mathsf T}-vv^{\mathsf T}$.
It satisfies the matrix equation and has rank at most three.
Translation $\ell\mapsto\ell+c$ sends $v$ to $v+cu$ and $w$ to
$w+cv+c^2u/2$. Hence $S$ is independent of $\ell$ by expansion.
It is regular and $S_{00}=2\kappa^2(AC-B^2/2-eA^2)=O(x^p)$.
Every derivative retains the factor $x^p$ in characteristic $p$.
Consequently $\mathcal L(S)=O(x^p)$, even at a zero of $P$.

Choose a nonzero minor $H$. In even dimension the adjugate gives
$HS=O(x^p)$. In odd dimension the missing direction is explicit.
The concomitant relation gives $\delta J=-M^{\mathsf T}J-JM$
by expanding the telescoping identity over the rational function
field. Hence $J^{-1}$ satisfies the symmetric matrix equation.
Its $(0,0)$ entry is zero by the antidiagonal pattern, so
$\mathcal L(J^{-1})=0$. It spans the kernel because $q=m-1$.
Solve the $q$ equations with right side $\mathcal L(S)$ using the
selected columns, putting the other coordinate equal to zero.
By the adjugate formula the resulting matrix $S_*$ has entries
of order at least $p-D$. Thus $S=S_*+hJ^{-1}$ in the local field.

There is a left null vector $z$ for $S$, since $r>3$. Scale it
to be integral with a unit coordinate. From $zSJ=0$ we get
$hz=-zS_*J=O(x^{p-D})$. Thus $h=O(x^{p-D})$, and $J^{-1}$
has pole order at most $r$ because $P$ has simple roots.
In both parities $S(\lambda)=0$. Evaluate at $\ell=0$.
By Lemma~\ref{lem:twocol13} there is a linear functional taking
$u(\lambda)$ to zero and $v(\lambda)$ to one. Applying it in
both slots of $S(\lambda)$ gives $-1$, a contradiction.
\end{proof}

\subsection{Why a nonzero minor always exists in characteristic zero}

\begin{lemma}\label{lem:rankjet13}
For both choices of $(N,\kappa)$ and every $r\ge4$, $\mathcal L$
has rank $q$ over $\mathbb Q(Y)$.
\end{lemma}
\begin{proof}
We work analytically over $\mathbb C$. All the minors themselves
have integral coefficients.

\emph{Step 1. The cusp and the first finite singularity.}
Let $V_0$ be the space of solutions at a base point between zero
and $\rho=(\kappa N)^{-2}$. The pairing $K$ on it is nondegenerate,
since $\det J=\pm P^r$. Monodromy preserves $K$. At zero the
monodromy is a single unipotent block. Indeed substitute
$Y^s\sum_{j\ge0}b_j(s)Y^j$ with $b_0=1$ and solve at positive
indices by dividing by $(j+s)^r$. The other coefficients at index
$j$ have degree at most $r$ in $j+s$, so on $|s|\le1/3$ a fixed
geometric majorant works inductively. The only residual term is
$s^rY^s$. Taking coefficients of $s^0,\ldots,s^{r-1}$ gives a basis
with successive leading logarithms $(\log Y)^i/i!$. Circling zero
translates the logarithm by $2\pi i$. Write the resulting operator
as $\exp T$ and denote its fixed solution with value one at zero
by $a$.

The radius of $a$ is exactly $\rho$. In the hyperoctahedral case
the coefficient of $Y^j$ counts balanced words of length $2j$ in
$2N$ letters. For $N\mid j$ the central multinomial alone is
at least $(2N)^{2j}/(2j+1)^{2N}$, by maximality among the
multiplicity vectors. In type $A$ one counts two words of length
$j$ with matching multiplicities. The same argument gives a lower
bound $N^{2j}/(j+1)^{2N}$ on this subsequence. The unrestricted word
counts give the reverse exponential bounds. Since $\rho$ is the
only possible singularity on this circle, $a$ is singular there.

Put $x=Y/\rho-1$. The space of analytic solutions at $\rho$ has
dimension $r-1$. Indeed the first $r-1$ Taylor coefficients are
free, and at each subsequent index $j\ge r-1$ the coefficient to
divide by is $I(j)\ne0$ from Lemma~\ref{lem:twocol13}, now in
characteristic zero. This recurrence converges locally by the
same majorant argument, since the equation has polynomial
coefficients and $I$ has degree $r$. Any single-valued solution
on a punctured disc would be meromorphic there: its jet system has
a simple pole, so integration radially gives at most polynomial
growth, uniformly from a fixed circle. A pole would give a negative
integer root of $I$, impossible. Thus monodromy $S_0$ around $\rho$
satisfies $\operatorname{rank}(S_0-1)=1$ and $S_0a\ne a$.

\emph{Step 2. The group generated by these two operators.}
Write $u$ for a generator of the image of $S_0-1$. The fixed
hyperplane is $u^\perp$ by invariance of $K$. Consequently
$K(a,u)\ne0$. In the Zariski closure of monodromy we have
$\exp(tT)$ for every complex $t$, since its entries are polynomials
in $t$ and integer powers are present. Differentiating shows that
$T$ is skew-adjoint. Thus $\operatorname{im}T=a^\perp$.
It follows that $u$ generates the single Jordan block, and the
vectors $u(t)=\exp(tT)u$ span $V_0$ by polynomial interpolation.

In even order $K$ is alternating. The rank-one operator $S_0-1$
is a nonzero multiple of $z\mapsto K(u,z)u$, with square zero.
Taking powers and conjugating as above, the Lie algebra contains
all $u(t)^2$ under the identification of the symplectic Lie
algebra with symmetric tensors by $K$. The commutator for $s,t$
is a nonzero multiple of the mixed symmetric tensor whenever
$K(u(s),u(t))\ne0$, by multiplying the two rank-one maps.
The inequality holds on a dense open set since the vectors span.
Polynomial continuation gives every mixed tensor, hence the full
symplectic Lie algebra.

In odd order $K$ is symmetric. Preservation of $K$ in the formula
$S_0 z=z+cK(u,z)u$ gives $cK(u,u)=-2$. Thus $S_0$ is a reflection.
Conjugation gives the reflection $S_t$ in $u(t)$. Differentiating
$S_t S_s$ at $t=s$ gives a nonzero constant multiple of
$u(s)\wedge u'(s)$, where $v\wedge w$ represents the endomorphism
$z\mapsto K(w,z)v-K(v,z)w$. For fixed $s$, conjugate
$u(t)\wedge u'(t)$ by $S_s$ and subtract the original. Up to a
nonzero factor the result is
\[
 u(s)\wedge\{g(t)u'(t)-g'(t)u(t)\},\qquad
                         g(t)=K(u(s),u(t)).
\]
Here $g(s)\ne0$. The vectors in braces span $u(s)^\perp$: a
functional annihilating them has constant value on $u(t)/g(t)$
by differentiation, hence is a multiple of $K(u(s),\cdot)$
because $u(t)$ spans. We have obtained $u(s)\wedge V_0$ for
every $s$ and therefore the full orthogonal Lie algebra.

\emph{Step 3. Counting products of solutions.}
Let $e$ be evaluation at the base point. Any constant linear
relation among the pairwise products of a basis of solutions
gives a quadratic form on $V_0^\vee$ vanishing at $e$ and on its
whole monodromy orbit, by continuation. It therefore vanishes
on the orbit under the algebraic closure of the group in the
Zariski topology. In even order this orbit contains an open set:
the infinitesimal action on a nonzero vector, identifying the dual
via $K$, spans the entire space since the maps
$z\mapsto K(v,z)v$ already give every direction with
$K(v,z)\ne0$. In odd order $e$ is isotropic since
$(J^{-1})_{00}=0$. The infinitesimal action of the wedges spans
$e^\perp$ under this identification. Indeed choose a vector pairing
to one with $e$ and wedge it with any vector perpendicular to $e$.
Thus the orbit contains a relatively open subset of the smooth
part of the null cone, by the submersion theorem. That cone is
irreducible since its quadratic form has rank $r>2$. A quadratic
vanishing on this open subset must be proportional to the defining
quadratic. Hence the dimension of the product space is $m$ in even
order and at least $m-1$ in odd order.

Choose $q$ independent analytic products. Their Wronskian is not
identically zero. Indeed after a constant change of basis they
have distinct vanishing orders at an ordinary point, and the
first coefficient is a nonzero Vandermonde determinant times
their leading coefficients. Using Euler derivatives away from
zero only multiplies this Wronskian by a unit. Each product is
the $(0,0)$ entry of the tensor $(uv^{\mathsf T}+vu^{\mathsf T})/2$ of the two jet solutions $u,v$.
Multiplying row $j$ of the Wronskian by $P^j$ therefore factors
the matrix through $\mathcal L$. Its rank is at least $q$, as
claimed.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:fixedjets13}]
For fixed $r$, form the two integral matrices of
Lemma~\ref{lem:rankjet13}. Select all the columns except, in odd
order, the column $(0,r-1)$. This choice gives a nonzero determinant
$H$ in characteristic zero: in odd order the one-dimensional
kernel is generated by $J^{-1}$, whose entry in that position
is $\pm1/P$. Find any integer $y$ with $H(y)\ne0$ by testing
at most $D+1$ distinct integers. Take $B(r)$ to be the maximum
of $D+q+r$ and $|H(y)|$ for both choices. A prime above this
bound cannot annul either polynomial identically, proving part 1
by Proposition~\ref{pr:minor13}. One can replace $|H(y)|$ by
the gcd of any set of values including a nonzero one.

The two columns at right below are $D+q+r$, with the
corresponding $\kappa$.
\[
\begin{array}{c|r|rr}
 r&q&1&2\\\hline
4&10&149&104\\
5&14&292&292\\
6&21&867&657\\
7&27&1438&1438\\
8&36&3194&2564\\
9&44&4783&4783\\
10&55&8975&7490\\
11&65&12556&12556\\
12&78&21111&18108
\end{array}
\]
For every entry $b$ in either column the gcd of $H(-1),H(1),H(-2)$
has no prime factor greater than $b$. The program
\texttt{jet\_minors.py} gives an integer verification.
It constructs the operator by the recursion for $D_j$ in
Theorem~\ref{th:indicial12}. Each coefficient of $z^i$ at a
single step is multiplied by $\delta+i$, and the paired step
uses the preceding polynomial with a shift by one in $i$.
It then applies the factors $L_i$ of that theorem and checks $P$.
For the jet recursion each pair $(i,j)$ contributes twice, once
by differentiating each index. At the last index it substitutes
$-\sum_{k<r}a_k v_k$ for $P\delta v_{r-1}$. The program evaluates
the resulting rows at the three integers in order, taking the gcd
with the absolute determinant at each step. Repeatedly dividing
out the gcd with $b!$ until it is one removes precisely the prime
factors at most $b$. The remaining integer reaches one by the
third evaluation in every case.

For $p\le1000$ use Corollary~\ref{cor:allvertex13}. For
$1000<p\le b$ use the same two polynomial tests as in that
corollary, restricted to the rows of this table. The programs
\texttt{small\_r.py} and \texttt{high\_r.py} cover $4\le r\le10$
and $11\le r\le12$, respectively. The latter starts the slot
recursion with $R^9$ modulo $z^{2p}$, so the first two extra
slots give $R^{11}$. After applying the threshold of each row
there are $5302$ tests for $\kappa=1$ and $4759$ for $\kappa=2$.
In every case the residual test excludes multiplicity $p$, and
successive gcds with $L,L',\ldots,L^{(p-2)}$ reduce $W$ to a
unit. All these computations are in polynomial rings, so zeros
over the algebraic closure are included. For $r<4$ apply
Theorem~\ref{th:classes12}. This proves part 2.
\end{proof}

The finite thresholds in the table depend on the dimension
representative. For larger representatives the theorem gives
a finite set of primes to examine for each fixed representative,
without a common bound for all representatives. It leaves
Conjecture~\ref{conj:r9other} open in that joint range.

\begin{corollary}\label{cor:grow13}
There is an absolute $c>0$ such that, for sufficiently large $p$,
both domains are exact whenever
\[
            r\le c\left(\frac{\log p}{\log\log p}\right)^{1/5}.
\]
For a given $r\ge4$ the number of primes $p>r$ left by the
minor test, including those below its degree threshold and
$p=r+1$, is $O(r^5)$.
\end{corollary}
\begin{proof}
Use the sum of absolute coefficients for polynomials, summed
over entries for rows. This norm is submultiplicative on
polynomials and $\|\delta f\|\le(\deg f)\|f\|$. Set
\[
       U=(4(N+2))^{2N+5},\qquad V=2(qd+r)U.
\]
Each $a_i$ has norm at most $U$. Indeed there are at most
$2^{N+1}$ coverings in the operator recursion. Each pair costs
at most $(N+1)^2$, each single at most $N+2$, and the product
of the transferred factors $L_i$ costs at most
$2(N+3)^{N+1}$. These estimates also bound $P$.
The sum of norms in any row of $P\mathcal M$ is at most
$2rU$, accounting for the two differentiated indices. Hence
\[
 \|L_{j+1}\|\le(2jd+2r)U\|L_j\|,\qquad
 \|H\|\le\prod_{j<q}\|L_j\|\le V^{q(q-1)/2}.
\]
For the determinant bound, the expansion over permutations is
a sub-sum of the product of the row sums after absolute values
are taken. Thus $\log\|H\|=O(r^5\log(r+2))$. In the indicated
range of $r$, with $c$ sufficiently small, $p$ exceeds both
$\|H\|$ and $D+q+r$ for each choice of pencil. Use
Proposition~\ref{pr:minor13} and the previously treated low classes.

Finally a nonzero integer coefficient of $H$ has at most
$\log\|H\|/\log(D+q+r)$ distinct prime factors above $D+q+r$.
As $D+q+r$ has order $r^5$, adding all smaller primes in both
pencils proves the second assertion.
\end{proof}

\section{A triangular test at the cusp for the symmetric square}
\label{sec:cusp14}

We give a smaller rank certificate and degree bound for
Proposition~\ref{pr:minor13}. Let $4\le r<p$, $N<p$, $e=2/\kappa$,
so $N=r+e-1$. Keep $P,d,m,q,M,\mathcal M,\mathcal L,J$ from
Section~\ref{sec:jets13}. Define
\[
 h=\left\lfloor\frac{r-2}{2}\right\rfloor,\quad
 C_*=rq-m,\qquad B_\kappa(r)=d C_*+r,\qquad
 M_s(j)=\sum_{a_1+\cdots+a_s=j}\binom{j}{a_1,\ldots,a_s}^{\!2}
\]
where the summation indices are nonnegative.

\begin{introtheorem}\label{th:cusp14}
Put $\mathfrak b_r=\prod_{j=1}^h M_{2(r-1-2j)}(j)$.
Both pencils have the same sufficient test for full row rank,
namely $p\nmid\mathfrak b_r$. In either pencil full row rank over
$\Fp(Y)$ and $p>B_\kappa(r)$ suffice for exactness of the finite
geometric domain for every dimension in the class.
Consequently, for each fixed $\varepsilon>0$ and all sufficiently
large odd primes, simultaneous exactness holds for
\[
        r\le(1-\varepsilon)\frac{\log p}{\log\log p}.
\]
For given $r\ge4$ the two tests together leave $O(r^4)$ primes
$p>r$ to check. Above both degree thresholds at most $O(r^2)$
primes remain.
\end{introtheorem}

\subsection{Producing the scalar tests from a deficient rank}
Use rows $\ell_j=P^{-j}L_j$. Their recurrence is
$\ell_{j+1}=\delta\ell_j+\ell_j\mathcal M$.
Work over $K=\Fp((Y))$ with lattice ring $\mathcal O=\Fp[[Y]]$.
If the first $q$ rows are dependent, the first dependent row
belongs to the span of the preceding ones. This span is stable
under $\ell\mapsto\delta\ell+\ell\mathcal M$ by the product rule.
It contains all the rows. Its annihilator is stable under
$\nabla S=\delta S-\mathcal M(S)$ since
\[
 \ell(\nabla S)=\delta(\ell S)-(\delta\ell+\ell\mathcal M)S .
\]
In even order the annihilator is nonzero. In odd order it has
dimension at least two and contains $J^{-1}$ as in the proof of
Proposition~\ref{pr:minor13}. Intersect it with $\operatorname{tr}(JS)=0$
in the odd case. This removes the direction $J^{-1}$ since $r\ne0$
in $\Fp$, and preserves stability since
$\delta\operatorname{tr}(JS)=\operatorname{tr}(J\nabla S)$.
Call the resulting nonzero stable space $E$ in either parity.

The intersection $\Lambda=E\cap\mathcal O^m$ is stable because
$P(0)=1$. Its image $E_0$ at $Y=0$ is nonzero by scaling a
nonzero vector by a power of $Y$. A vector in $\Lambda$ vanishing
through degree $k-1$ belongs to $Y^k\Lambda$, by division inside
$E$. Since $\delta$ kills constant terms, $E_0$ is stable under
$\mathcal M(0)$. Here $M(0)$ is the single upper shift and
$\mathcal M(0)$ is nilpotent, being the sum of two commuting
nilpotents on all matrices. Choose $0\ne S_0\in E_0$ killed by
$\mathcal M(0)$. For every $0\le H<p$ we can lift this initial
value to $S\in\Lambda$ with $\nabla S=O(Y^{H+1})$. Indeed start
with any lift. If $\nabla S=Y^k Z$ for $1\le k\le H$ then
$Z\in\Lambda$. Solve
\[
              (k-\mathcal M(0))v=-Z(0)\qquad(v\in E_0).
\]
The inverse is a finite geometric series divided by $k$.
Adding $Y^k$ times a lift of $v$ cancels the coefficient of
order $k$. The same invertibility in the ambient space gives
uniqueness of the jet modulo $Y^{H+1}$ with prescribed initial value.

Index rows and columns from zero. With $w(x)=(1,x,\ldots,x^{r-1})^{\mathsf T}$
the symmetric matrices killed by $\mathcal M(0)$ have basis
\[
    T_j=[x^{2j}]\,w(x)w(-x)^{\mathsf T},
                  \qquad 0\le 2j\le r-1 .
\]
In fact $S_{a+1,b}=-S_{a,b+1}$, with out-of-range entries zero,
annuls all antidiagonals with $a+b\ge r$ and alternates signs on
each remaining one. Symmetry kills the odd antidiagonals.
At zero the only nonzero entries of $J(0)$ are $(-1)^a$ in
positions $(a,r-1-a)$, since $\mathcal D$ starts with $\delta^r$.
In odd order the trace on the last basis vector is $r$, and it
vanishes on the others. Thus in both parities
$S_0=\sum_{j=0}^h c_j T_j$ with some $c_j\ne0$. The scalar entry
$S_{00}$ must vanish identically since $\ell_0$ annihilates $E$.

\subsection{The diagonal entries as sums of squares}
For the next coefficient identity work first over $\mathbb Q$.
Let $R=R_\infty$, $Q=Q_\infty$ denote the untruncated Bessel
series of Proposition~\ref{pr:third13}. Set
\[
 F(z,x)=R^N\exp(-2xQ/R),\qquad
 d_i(x)=\prod_{a=1}^{\kappa i}(a+\kappa x)^e,\qquad
 f(Y,x)=\sum_{i\ge0}Y^i d_i(x)[z^i]F(z,x).
\]
All coefficients in the series variables are polynomials in $x$.
Let $v(x)$ have entries $(\delta+x)^a f(Y,x)$ for $0\le a<r$.
Then $(\delta+x)v(x)=Mv(x)$ modulo $x^r$. To see this, for
$0\le b<r$ the coefficient
\[
        [x^b]z^xF(z,x)=
              R^{N-b}(R\log z-2Q)^b/b!
\]
is obtained by polarizing the $N$th power in the proof of
Theorem~\ref{th:indicial12}, dividing the coefficient by
$b!\binom Nb$. It solves the Bessel power equation. Apply
\eqref{eq:rec13} now modulo $x^r$, using
$d_k(x)/d_{k-i}(x)=(k+x)^e L_i(k-i+x)$ at positive indices.
The constant-index error is $x^r$. This proves the vector equation.
In particular $[x^{2j}]v(x)v(-x)^{\mathsf T}$ lifts $T_j$
horizontally for $0\le j\le h$, as the two scalar shifts cancel.
Through degree $H<p$ in $Y$ all these expressions reduce modulo
$p$. The only denominators come from $i!$, harmonic sums of
index at most $i$, the exponential through degree $i$ and the
unit series $R$ and $P$, for $i\le H$.

Write $\Psi_l(x)=[Y^l]f(Y,x)f(Y,-x)$. We claim
\begin{equation}\label{eq:triang14}
 \deg_x\Psi_l\le2l,\qquad
 [x^{2l}]\Psi_l=\kappa^{2l}[z^l]R^{\,2(r-1-2l)}
                  \qquad(l\ge0).
\end{equation}
For $0\le i\le l$ the needed factorial shift is
\[
 \frac{d_i(x)d_{l-i}(-x)}{d_l(-x)}
   =\prod_{s=0}^{\kappa l}
        \left(1+\frac{\kappa i}{\kappa x-s}\right)^{e}.
\]
Indeed the uncancelled factors on the right before raising to $e$
have numerators $\kappa x+1,\ldots,\kappa x+\kappa i$ and
denominators $\kappa x-s$ for $\kappa(l-i)<s\le\kappa l$.
Reversing those signs costs $(-1)^{e\kappa i}=1$.
With $\partial=z\,d/dz$ we therefore have
\[
 \frac{\Psi_l(x)}{d_l(-x)}
  =[z^l]F(z,-x)
   \left\{\prod_{s=0}^{\kappa l}
      \left(1+\frac{\partial}{x-s/\kappa}\right)^e\right\}F(z,x).
\]
Conjugation by multiplication by $F(z,x)$ changes $\partial$ to
$\partial+N\partial R/R-2x\partial(Q/R)$. Move the factor
$F(z,x)$ outside the product to the left. It combines with
$F(z,-x)$ to give $R^{2N}$, and the conjugated operators act on $1$.
In the expansion at $x=\infty$ they have no positive powers of
$x$, and each individual first-order factor has constant
operator equal to multiplication by $1-2\partial(Q/R)$.
These operations can be made in the finite ring modulo $z^{l+1}$.
The Wronskian
\[
 R\partial(R\log z-2Q)-(\partial R)(R\log z-2Q)
       =R^2(1-2\partial(Q/R))=1
\]
has zero Euler derivative by the Bessel equation and constant term
one. The constant at infinity of our quotient is thus
$[z^l]R^{2N-2e(\kappa l+1)}$. Since $d_l(-x)$ has degree $2l$
and leading coefficient $\kappa^{2l}$, this proves
\eqref{eq:triang14}.

For $H<p$ define the rectangular matrix
\[
       \mathcal B_H=\big([x^{2j}]\Psi_l(x)\big)_
                       {0\le l\le H,\,0\le j\le h}.
\]
The initial argument shows that deficient rank of $\mathcal L$
forces a nontrivial null vector of $\mathcal B_H$. At $H=h$
the matrix is lower triangular, with diagonal
$\kappa^{2j} M_{2(r-1-2j)}(j)/(j!)^2$ by the multinomial expansion.
The exponents are positive. This proves the first rank criterion.
Even when one diagonal entry vanishes, full column rank for a
larger $H<p$ is sufficient.

\subsection{Poles of the reconstruction minors}

We bound every minor of size $q$ or $q-1$ of the rows
$\ell_0,\ldots,\ell_{q-1}$ simultaneously. Work first in
characteristic zero. Each entry is bounded at infinity, since
$\deg a_i\le d$, $\deg P=d$, and $\delta$ preserves boundedness
there. All finite poles are roots of $P$. At any such root
$\alpha$ row $j$ has pole order at most $j$ by its definition.

At $\alpha$ we can choose $r-1$ formal power series solutions
whose first $r-1$ usual Taylor coefficients are the coordinate
vectors. Indeed with $x=Y/\alpha-1$ the coefficient multiplying
the unknown at index $k\ge r-1$ in degree $k-r+1$ is
\[
 (\delta P)(\alpha)\, k(k-1)\cdots(k-r+2)(k-r+1+r/2).
\]
The first product comes from the two top derivatives, as
$P=(\delta P)(\alpha)x+O(x^2)$ and $a_{r-1}=r\delta P/2$.
It is nonzero by simplicity and $k\ge r-1$. This proves the
assertion recursively without a convergence requirement.
Passing to the first $r$ Euler jets preserves independence at
$x=0$ by triangularity. Their symmetric products give
$r(r-1)/2=m-r$ horizontal symmetric matrices independent at
$x=0$. Complete these to a basis of the lattice over the local
power series ring by adjoining $r$ constant columns. The change
of basis and its inverse are regular.

On the first $m-r$ columns every row is regular, since it
computes an Euler derivative of the scalar entry of a formal
solution. On each of the other $r$ columns the bound $j$ for
row $j$ holds. In a minor each column occurs at most once, so
each product in its expansion has pole order at most
\[
            \sum_{j=q-r}^{q-1}j=rq-r(r+1)/2=C_* .
\]
Expanding the minors after multiplication by the regular inverse
change of basis preserves this bound. Thus for each such minor
$H$, $P^{C_*}H$ is a polynomial of degree at most $dC_*$.
Its coefficients are integral, as can be seen at zero by expanding
the raw rows with $P(0)=1$. Clearing the remaining denominators
gives polynomial identities over $\mathbb Z$, so the very same
bounds apply after reduction.

\begin{proof}[Completion of the proof of Theorem~\ref{th:cusp14}]
Suppose $p>d C_*+r$. Then $2r<p+4$ and
Corollary~\ref{cor:half13} excludes a root of multiplicity $p$.
Use the matrix $S$ of Proposition~\ref{pr:minor13} at a putative
extra point, now writing $x=Y/\lambda-1$. For the raw rows,
$\ell_j(S)=\delta^j S_{00}$ still belongs to $(x^p)$ because
$\delta(x^p)=0$ in characteristic $p$. Choose any nonzero minor
of size $q$ and solve with those columns and the other coordinate,
if present, set to zero. In the adjugate expression multiply
both numerator and denominator by $P^{C_*}$. Each cofactor
becomes a polynomial by the preceding argument. The nonzero
denominator has order at most $dC_*$. Thus the solution $S_*$
has order at least $p-dC_*$. For even $r$, $S=S_*$.
For odd $r$, $S-S_*=gJ^{-1}$, and the integral left null vector
of $S$ with a unit coordinate used in Proposition~\ref{pr:minor13}
gives $\ord_\lambda g\ge p-dC_*$. Since the pole order of
$J^{-1}$ is at most $r$, both cases give $S(\lambda)=0$.
The two independent columns of Lemma~\ref{lem:twocol13}
give the same contradiction as before.

For $1\le j\le h$ the sum of squares is at most the square of
the sum. Thus $1\le M_s(j)\le s^{2j}\le(2r)^r$ for the relevant
$s$. If $r\le(1-\varepsilon)\log p/\log\log p$, then
$r\log(2r)<\log p$ for large $p$ and each factor separately
is smaller than $p$. Also $B_\kappa(r)=O(r^4)<p$.
The low classes are already covered by Theorem~\ref{th:fixedjets13}.
Finally $\log \mathfrak b_r=O(r^2\log r)$. As both thresholds
have order $r^4$, dividing by the logarithm of the larger
threshold bounds the number of distinct prime divisors above it
by $O(r^2)$. Including all primes below gives the stated result.
\end{proof}

\section{Unscaled dimension series and the last possible fibre}
\label{sec:unscaled14}

The dimension variable in Proposition~\ref{pr:r11analytic} ran
through a single residue class. To see higher derivatives after
reduction, we first work with a formal increment $u$ in the number
of slots, and impose $u\in p\Zp$ only when evaluating the series.
The resulting reduction contains a logarithmic derivative in which
Frobenius acts on the parameter and leaves the slot variable fixed.

\begin{proposition}[A uniform bound in the dimension]\label{pr:allfibres14}
Fix an odd prime $p$. In either the hyperoctahedral or the type $A$
pencil, the finite geometric domain is exactly $H_1H_2\ne0$ for
all but finitely many $n\ge4$. For $p\ge5$ at most $2(p-1)$
dimensions per pencil can admit an extra fibre of multiplicity $p$
in $W$. Counting all multiplicities, the number of exceptional
dimensions per pencil is at most
\[
                  p(2p-2)+2(p-1)=2(p^2-1).
\]
In particular the two domains are simultaneously exact on a set
of dimensions of natural density one for each odd prime.
\end{proposition}

We give the proof in three steps. In the notation of
Proposition~\ref{pr:finite12}, $N=n$ and $\kappa=2$ in the
hyperoctahedron, whereas $N=n+1$ and $\kappa=1$ in type $A$.
Put $Y=t^\kappa$, $V=t^p$. Throughout the steps let $p\ge5$.

\subsection{An integral series before restricting the increment}

\begin{lemma}\label{lem:unscaled14}
For every integer $N_0\ge1$ there is a series
$\mathcal T\in\mathscr R[[u]]$ whose values at $u=N-N_0\in p\Zp$
for the integer dimensions $n\ge4$ are $(s_n/V-1)/p$.
\end{lemma}

\begin{proof}
We work over $\mathscr B=\mathscr R[[u]]$ with ideal
$\mathfrak m=(p,u)$ and set $N=N_0+u$. Keep the orbit sums, spaces
$W_m$, and weights $w(m)=\lfloor(m-1)/p\rfloor$ of
Proposition~\ref{pr:r11analytic}. In its sequence module
$\mathscr V_b$, require the coefficients before weighting to tend
to zero $\mathfrak m$-adically. This is complete with the uniform
$\mathfrak m$-adic filtration. We first give the required bound
for the Cartier transfer on a single weighted orbit
$p^{w(m)}H/f_b^m$. Write
\[
 b'=b^p,\qquad \ell=w(m)+1,\qquad
 J=(f_{b'}(\mathbf x^p)-f_b^p)/p.
\]
At denominator order $q=\ell+j$ the numerator is
\begin{equation}\label{eq:unscaledterm14}
 p^{w(m)+j}\binom{\ell+j-1}{j}\,
                 \mathscr C(H f_b^{p\ell-m}J^j).
\end{equation}
Here $H$ has size at most $m-1$ and each exponent of $J$ has
size at most $p$. Thus before extraction the size is at most
$pq-1$ and the result is in $W_q$.

\emph{Divisibility in $J$.}
Its orbit coefficients belong to $\Zp[N,b]$. Only the pure
power $g^p$ needs verification, since all mixed binomial
coefficients are divisible by $p$. At a specified exponent with
$r$ occupied slots use the signed list of $p$ letters in the
hyperoctahedral case and the two lists of $p$ letters in type $A$.
For an additional slot the positive and negative counts agree.
If $m_i$ slots have common positive count $i\ge1$, assigning these
slots costs the factor
\[
 (N-r)_{\underline{\sum m_i}}\Big/\prod_i m_i!,
 \qquad z_{\underline a}=\prod_{h=0}^{a-1}(z-h).
\]
In the hyperoctahedron all denominators are units since each
additional slot consumes two letters. In type $A$ the only
nonunit case is $m_1=p$, costing one power of $p$ while the two
multinomials contribute $(p!)^2$. In all other cases a surviving
multinomial modulo $p$ requires all letters of its list to be
equal. These contributions are precisely $g(\mathbf x^p)$,
including the scalar $N$ in type $A$. This proves integral
polynomial divisibility. We also record that the coefficient in
$J$ of an exponent with $p$ entries $+1$ and $p$ entries $-1$
in type $A$ is divisible by $p$, since its numerator comes only
from $(p!)^2$ in $g^p$.

\emph{Simultaneous assignment of slots.}
In \eqref{eq:unscaledterm14} treat $H$, $f_b^{p\ell-m}$ and
the $j$ copies of $J$ as separate labelled orbit factors. Their
coefficients are integral polynomials by the preceding argument
and the ordered-letter rule in Proposition~\ref{pr:r11analytic}.
Fix the entries of each factor on the occupied output slots.
Group the additional slots by their common vector $\nu$ of entries
across the factors, excluding the zero vector. Each such vector
sums to zero and has at least two nonzero entries. For group
multiplicities $m_\nu$ the assignment count is exactly
\[
            (N-r)_{\underline{\sum m_\nu}}\Big/\prod_\nu m_\nu!.
\]
In a group of size at least $p$ the factor $f_b^{p\ell-m}$
cannot participate, as its size is less than $p$. Thus at least
one $J$ participates. Since a single $J$ has at most $p$
positive and at most $p$ negative units, every such group has
size exactly $p$. It costs one power of $p$.

Let $g_0$ count these groups. Let $j_1$ and $j_2$ count the copies
of $J$ meeting respectively one and two of them. No copy meets
three. A copy meeting two requires the type $A$ pattern with
$p$ positive and $p$ negative entries just considered, gaining
one power of $p$. The orbit $H$ can meet at most $2w(m)$ groups,
by counting its positive and negative units separately. Thus
\[
 g_0\le j_1+2j_2,\qquad
 2g_0\le j_1+2j_2+2w(m),\qquad j_1+j_2\le j.
\]
Subtracting the gains $j_2$ bounds the net loss by both $j$ and
$w(m)+\lfloor j/2\rfloor$. The valuation of
\eqref{eq:unscaledterm14} in polynomial coefficients is at least
\begin{equation}\label{eq:unscaledweight14}
     \max\{w(m),\lceil j/2\rceil\}
                  \ \ge\ \lceil(q-1)/3\rceil .
\end{equation}
For $q\ge2$ this is at least $1+w(q)$, since
$(q-1)/3>(q-1)/p$, and the excess tends to infinity. For $m\le3$
and $q\ge4$ the stronger bound $\lceil(q-1)/2\rceil\ge2+w(q)$
holds, by checking $q=4$ and using
$(q-1)(1/2-1/p)>1$ for $q\ge5$.

\emph{Transfer and contraction.}
As in \eqref{eq:r11transfer} write $I_b=(U_b,E_b)$.
The first two orders give $I_{b'}\operatorname{diag}(1,p)M_b$.
Write the remaining orders as $p Z_b$, so that
\[
 \mathscr C L=I_{b'}\operatorname{diag}(1,p)M_b(L)+p Z_b(L).
\]
The entries of $Z_b$ lie in $\mathfrak m$ after the output weights
are removed. Indeed they are integral by \eqref{eq:unscaledweight14},
and at $u=0$ they are divisible by $p$ by \eqref{eq:r11weight}.
The two estimates refer to the same orbit coefficients, since
the assignment formulas agree at all sufficiently large integer
dimensions and hence as polynomials over $\mathbb Q_p$.
The estimates also give uniform convergence in the output order,
and each order uses finitely many input orders.
The matrix $M_b I_b$ is invertible modulo $\mathfrak m$ by
Step 3 of Proposition~\ref{pr:r11analytic} at the centre.
Consequently
\[
 Q_b=M_b+\operatorname{diag}(p,1)P_{b'} Z_b,\qquad
 P_b=(Q_b I_b)^{-1}Q_b
\]
defines integral maps by simultaneous iteration from zero.
A change of the maps in $\mathfrak m^h$ changes the right sides
in $\mathfrak m^{h+1}$, proving convergence and uniqueness.

For clarity, $P_b$ respects rational identities between inputs of
orders at most three. All such orders have $\ell=1$ in
\eqref{eq:unscaledterm14}. Moving them to the common denominator
$f_b^3$ therefore leaves every extracted numerator unchanged.
One may check this before reduction in each large integer
dimension, giving the orbit polynomial identity. Both $M_b$ and
$Z_b$ respect this operation and hence so does $P_b$.

Put $(a,d)^{\mathsf T}=Q_t(U_t)$. The first entry is a unit by
its reduction $H_1$ at the centre in the generic field. Expand
\[
 U_{V(1+pT)}=U_V+pTE_V+p^2 Z(T),\qquad
 Z(T)=\sum_{m\ge3}p^{m-3}T^{m-1}(Vg)^{m-1}/f_V^m.
\]
All coefficients before weighting are integral and tend to zero
since $m-3-w(m)\to\infty$ and the powers of $g$ have integral
polynomial orbit coefficients. With $(R(T),S(T))^{\mathsf T}
=P_V Z(T)$ the equation
\[
              T=(d/a)(1+p^2R(T))-p S(T)
\]
is a contraction, giving $\mathcal T$. Substitution $u=pX$
maps $\mathscr B$ continuously to $\mathscr R\langle X\rangle$.
After substitution $Z_b$ here is $p$ times the map in
\eqref{eq:r11transfer}; hence both the projected iteration and
the scalar equation agree term by term with Steps 4 and 5 of
Proposition~\ref{pr:r11analytic}. This proves the value assertion.
\end{proof}

\subsection{Reduction of all dimension coefficients}

Take $A=A(N,Y)$ and $B_*=B_*(N,Y)$ from
\eqref{eq:lowC13} and \eqref{eq:oddC13}, keeping $N$ indeterminate.
Only powers through $z^{p-1}$ are used for these two polynomials,
so define $R^N$ there by the finite expansion
$\sum_{i=0}^{p-1}\binom Ni(R-1)^i$ modulo $z^p$, and likewise
for $R^{N-1}$. Both coefficients at $Y^j$ have degree at most
$j$ in $N$. Write
\[
 \theta=\kappa Y\,d/dY,\quad W=A^2+A\theta B_*-B_*\theta A,
 \quad \eta=N^p-N.
\]
At $N=N_0\bmod p$ these specialize to the polynomials of
Proposition~\ref{pr:finite12}. In particular $A(N,0)=W(N,0)=1$.

\begin{lemma}\label{lem:seriesred14}
Modulo $p$, the full series in Lemma~\ref{lem:unscaled14} is
the expansion at $N=N_0+u$ of the rational function
\begin{equation}\label{eq:seriesred14}
 \overline{\mathcal T}=
 \frac{B_*}{A}-
 \eta Y^p\left(c_\kappa+
                  \frac{(\theta W)(N,Y^p)}{W(N,Y^p)}\right),
 \qquad c_1=2,\quad c_2=3.
\end{equation}
The derivative is taken before substituting $Y^p$ and $N$ remains
unchanged in this substitution.
\end{lemma}

\begin{proof}
Put $f'=1-Vg$ and use $\theta=t\,d/dt$ on functions of $t$.
For $L=U_t,E_t,\theta E_t$ let $C_k(L)=\mathscr C(L f_t^{kp})$.
The first three numerators of the transfer are
\[
 D_1=C_1,\qquad D_2=C_1 f'-C_2,\qquad
 D_3=C_1(f')^2-2C_2 f'+C_3 .
\]
Here $D_i$ acts on $L$. By \eqref{eq:unscaledweight14} the orders
$q\ge4$ on these inputs vanish modulo $p^2$ even after removing
the output weights. Both $D_2$ and $D_3$ are divisible by $p$.
For $L=U_t$ the first row of $M_t$ reduces to $A$. Writing
$C_2(U_t)=b_0+b_1g$, the second row reduces to
\begin{equation}\label{eq:unscaledB14}
 B=\overline{-(b_0+b_1/V)/p}=
 \begin{cases}
    B_*-\eta V A,&\kappa=1,\\
    B_*,&\kappa=2 .
 \end{cases}
\end{equation}
To verify the dependence on $N$, in type $A$ the two-list
calculation following \eqref{eq:zero11order3} gives, at length
$p+d$, the additional scalar $-p\eta L_N(d)$ from $p$ hidden
singletons. The signed weight at $p+d$ is $-Vt^d$ modulo $p$.
Summing gives $+p\eta V A$ in $b_0$ modulo $p^2$, hence
$-\eta V A$ in $B$. The remaining terms are those in Step 1
of Proposition~\ref{pr:finite12}. They hold polynomially since
the no-carry lower lists have length less than $p$. In the
hyperoctahedron each hidden slot costs two letters and the
length is at most $2p-1$, so all hidden multiplicity denominators
are units. The same step applies directly. Finally,
\eqref{eq:zero11order3} and \eqref{eq:oct12} give
\[
          D_3(U_t)/p\equiv -2\eta A V^2 g^{2-\kappa}\pmod p .
\]

We detail the differentiation of the transfer because the third
order now contributes to the second row. Put $h=tg/f_t$. From
$\theta f_t^{kp}=-kp h f_t^{kp}$ and $\theta h=h+h^2$ we get
\[
 C_k(\theta^i U_t)\equiv
 \theta^i C_k(U_t)+kp C_k(L_i)\pmod{p^2},\qquad
 L_1=E_t,\quad L_2=E_t+3h^2U_t,\quad i=1,2 .
\]
Indeed the second derivative contributes
$2hE_t+(\theta h)U_t=E_t+3h^2U_t$ after discarding $(kp)^2$.
By \eqref{eq:r11orblucas}, $C_k(L_i)\equiv
C_1(L_i)(f')^{k-1}\bmod p$. Thus the extra terms in
$(D_1,D_2,D_3)$ are $pC_1(L_i)(1,-f',0)$ modulo $p^2$,
which cancel after division by the respective powers of $f'$.
For the other terms set $D_j=D_j(U_t)$ temporarily. Applying
the product rule to the definitions, the numerators arising
from $\theta^i C_k(U_t)$ are, modulo $p^2$,
\[
  \theta^i D_1,\qquad
  \theta^i D_2+i p Vg\,\theta^{i-1}D_1,\qquad
  \theta^i D_3.
\]
For example the first product correction in the third numerator
is $-2D_2\theta f'$ and for $i=2$ it is
$-4(\theta D_2)\theta f'$, up to terms containing $\theta^2 f'$
or $(\theta f')^2$. All these vanish since $\theta f'=-pVg$
and $D_2$ is divisible by $p$. This verifies the formulas in
orbit polynomials. The products by $g$ preserve divisibility by
the ordered-letter argument.

Modulo $p$ write $K(V)=\overline{P_V((\theta E)(V))_2}$, with
the derivative in the argument of $E$. From
\[
 \frac{2Vg}{(f')^3}=(\theta E)(V)+E_V,\qquad
 \frac{2}{(f')^3}=(\theta E)(V)+3E_V+2U_V
\]
and $P_V I_V=1$, the second row of $Q_t(U_t)$ reduces to
\[
         \widetilde B=B-\eta A V^\kappa(2\kappa-1+K(V)).
\]
The entries of the reduction at $V$ belong to
$\Fp(V)[[u]]$, by the same construction with initial argument $V$.
Hence $\theta$ in $t$ kills them. The extra term of the second
numerator above contributes $i\theta^{i-1}A$ to the second row
after division by $p$, since $Vg/(f')^2=E_V$. The three columns
of $Q_t$ on $U_t,E_t,\theta E_t$ therefore reduce to
\[
 \begin{pmatrix}
   A&\theta A&\theta^2 A\\
   \widetilde B&A+\theta\widetilde B&
                         2\theta A+\theta^2\widetilde B
 \end{pmatrix}.
\]
In the determinant of the first two columns, replacing
$\widetilde B$ by $B_*$ makes no change, as their difference
is $A$ times an element killed by $\theta$. Thus the determinant
is $W$. The determinant of the first and third columns is
$\theta W$ by differentiation. Solving for the second coordinate
gives $K(t)=\theta W/W$ and consequently
$K(V)=(\theta W)(N,Y^p)/W(N,Y^p)$. The scalar equation in
Lemma~\ref{lem:unscaled14} gives
$\overline{\mathcal T}=\widetilde B/A$. Combining the two terms
involving $\eta$ using \eqref{eq:unscaledB14} proves
\eqref{eq:seriesred14}.
\end{proof}

\subsection{Counting the exceptional dimensions by divided differences}

\begin{proof}[Proof of Proposition~\ref{pr:allfibres14}]
The prime three is covered by Theorem~\ref{th:r11allvertex}.
Fix $p\ge5$ and one pencil. Define
\[
                    \Phi(N)=[Y^{p-1}]W(N,Y).
\]
The degree bounds on the coefficients of $A,B_*$ give
$\deg_N\Phi\le p-1$. Moreover $\Phi$ is nonzero. At dimension
two Proposition~\ref{prop:alltwo} gives $W=(1-16Y)^{p-1}$ or
$W=((1-Y)(1-9Y))^{p-1}$. In the first case the coefficient
is $16^{p-1}=1$ and in the second it is
$\sum_{j=0}^{p-1}9^j=(9^p-1)/8=1$ in $\Fp$.

Fix a residue $N_0$ admitting a root $\lambda$ of multiplicity
$p$ in $W(N_0,Y)$. Proposition~\ref{pr:finite12} gives
$\lambda\in\Fp^\times$. Split the formal polynomial as
\[
 W=W_0+Y^pW_1,\qquad \deg_Y W_0<p,\qquad \deg_Y W_1\le p-2.
\]
Set $c(N)=W_1(N,0)$ and $D=W_1-cW_0$. Since $W(N_0,Y)$ is
divisible by $Y^p-\lambda$, reducing this split modulo that
factor gives $W_0(N_0,Y)+\lambda W_1(N_0,Y)=0$. Hence
\[
 c(N_0)=-\lambda^{-1},\qquad D(N_0,Y)=0,\qquad
 W_0(N_0,\lambda)\ne0,
\]
the last assertion following from exact multiplicity $p$.
The coefficient $[Y^{p-1}]D=-c\Phi$ is a nonzero polynomial.
Let $j$ be the first nonzero order of $D(N_0+u,Y)$ in $u$,
and write $D_j(Y)=[u^j]D$. Then
\[
        1\le j\le\operatorname{ord}_{N_0}\Phi\le p-1,\qquad
        D_j(0)=0 .
\]

Write $W=(1+cY^p)W_0+Y^pD$. Taking the logarithmic derivative
and using $\theta(Y^p)=0$ gives through order $j$ in $u$
\[
 \frac{\theta W}{W}\equiv
 \frac{\theta W_0}{W_0}
 +u^j\frac{Y^p}{1+c(N_0)Y^p}
       \theta\!\left(\frac{D_j}{W_0(N_0,Y)}\right)
                                      \pmod {u^{j+1}}.
\]
This follows by factoring out $(1+cY^p)W_0$ and using
$(1+z)^{-1}\theta z\equiv\theta z\bmod u^{j+1}$ when
$z\in u^j\Fp(Y)[[u]]$. Every coefficient of the first term
is regular at $\lambda$. The second has a pole there in degree
$j$. Indeed its denominator $1+c(N_0)Y^p$ has order $p$.
If the derivative had order at least $p$, expansion in
$x=Y-\lambda$ would force the coefficients of $x,\ldots,x^{p-1}$
of $D_j/W_0(N_0,Y)$ to vanish, since $\kappa Y$ is a unit
and $1,\ldots,p-1$ are nonzero. For a scalar $e$ we would have
$D_j-e W_0(N_0,Y)=O(x^p)$. Both polynomials have degree less than
$p$, hence they would be equal after scaling. Evaluation at
zero gives $e=0$, contrary to $D_j\ne0$.

Substitution $Y\mapsto Y^p$ now makes the first pole have order
at least $p$ since $\lambda^p=\lambda$. Multiply
\eqref{eq:seriesred14} by $A$. We have $\eta=u^p-u$ at $N_0+u$
and $\operatorname{ord}_\lambda A(N_0,Y)\le p-1$. Consequently
the coefficient of $u^{j+1}$ in $A\overline{\mathcal T}$ has
a pole at $\lambda$. All lower coefficients of the logarithmic
derivative are regular there, and the single factor $A(N_0,Y)$
cannot cancel this pole. The change $Y=t^\kappa$ is unramified
over $\lambda$, so the same pole occurs at each preimage.

We spell out how this bounds integer dimensions. Lift the polynomial
$A(N_0+u,Y)$ coefficientwise to an integral polynomial $\widehat A$
and put $F=\widehat A\mathcal T=\sum_{i\ge0}f_i u^i$.
At a chosen preimage, use the generic ring $\mathscr G$ and its
saturated local subring $\mathscr L$ from Step 2 of
Proposition~\ref{pr:finite12}. Whenever the lift is admitted,
$F(u)$ belongs to $\mathscr L$, since $V$ is a local unit and
division of $s_n/V-1$ by $p$ preserves locality by saturation.
Set $h=j+1$. If there were $h+1$ distinct admitting values
$u_0,\ldots,u_h\in p\Zp$, their divided difference would be
\[
 \sum_{\nu=0}^h\frac{F(u_\nu)}{\prod_{\mu\ne\nu}(u_\nu-u_\mu)}
   = f_h+\sum_{i>h} f_i
       \sum_{\substack{a_0+\cdots+a_h=i-h\\a_\nu\ge0}}
                         u_0^{a_0}\cdots u_h^{a_h}.
\]
For monomials the identity follows by interpolating the powers
of degree at most $h$ and then expanding
$z^h/\prod_{\nu=0}^h(1-u_\nu z)$ in $z$.
It passes to the series by convergence. The right side lies
in $\mathscr G$ and reduces to $\bar f_h$. Clearing the scalar
denominators on the left and using saturation makes the
difference local. This contradicts the pole of $\bar f_h$.
There are therefore at most $1+\operatorname{ord}_{N_0}\Phi$
admitting dimensions at this fibre. In the hyperoctahedral case
oddness of the lift makes the admitting sets for the two
preimages identical.

At most one such fibre occurs per class. Summation over the
classes having such a fibre gives at most
$2\sum_{N_0\in\Fp}\operatorname{ord}_{N_0}\Phi\le2(p-1)$
admitting dimensions. For the other fibres use
Proposition~\ref{pr:finite12}, which costs at most $2p-2$
dimensions for each of the $p$ classes. This proves the bound.
\end{proof}

\begin{corollary}\label{cor:joint14}
For $X\ge4$ and $Z\ge3$, at most $4\sum_{3\le p\le Z}(p^2-1)$
dimensions $4\le n\le X$ fail exactness in at least one pencil
at some odd prime $p\le Z$. In particular simultaneous exactness
holds for a proportion tending to one if $Z=o(X^{1/3})$.
\end{corollary}
\begin{proof}
Take the union over the two pencils and the primes in the bound
of Proposition~\ref{pr:allfibres14}. The sum is at most $4Z^3$.
\end{proof}

The argument bounds the number of possible exceptions in each
class. It does not by itself rule out an individual admitting
dimension in a class where the other tests leave a candidate.

\section{Second corrections in blocks of length \texorpdfstring{\(p\)}{p}}
\label{sec:block14}

\begin{introtheorem}\label{th:linear14}
Fix a prime $p\ge5$. In each class $4\le r<p$ of the dimension,
among extra fibres with multiplicity prime to $p$ in $W$ there
is at most one possible $Y$-value for the hyperoctahedron and at
most three for type $A$. The first lies in $\Fp$ and each of the
latter has degree at most three over $\Fp$. Each geometric
$Y$-value permits at most one dimension. Including all
multiplicities, the total number of dimensions $n\ge4$ where
exactness can fail is at most
\[
 \begin{array}{c|c}
 \text{hyperoctahedron}&3p-6\\
 \text{type }A&5p-14\\
 \text{either pencil}&8p-20
 \end{array}
\]
For each fixed $0\le\gamma<1/2$, a set of dimensions of natural
density one has exact domain in both pencils at \emph{every}
odd prime $p\le\sqrt n(\log n)^\gamma$.
\end{introtheorem}

\begin{proof}
Use the notation of Proposition~\ref{th:curvature13}, including
the case $N=p$ in type $A$. Set $U=A^2$ and $D=2AC-B^2$.
For any polynomial $L$ use the unique decomposition
\[
 L(Y)=\sum_{i=0}^{p-1}Y^i L_{[i]}(Y^p),\qquad
     L_{[i]}(T)=\sum_{j\ge0} [Y^{i+pj}]L(Y)\,T^j .
\]
If $\lambda$ is
admitted and its multiplicity in $W$ is prime to $p$, put
$a=\ord_\lambda A$. Equation~\eqref{eq:flat13} gives
\[
   \ord_\lambda(D+2b\lambda^p U)
     =2a+\ord_\lambda(\Theta+b\lambda^p)\ge p+a .
\]
Since $(Y-\lambda)^p=Y^p-\lambda^p$, reduction modulo this
polynomial is precisely substitution of $T=\lambda^p$ in
each block. All $p$ equations
$D_{[i]}(T)+2bT U_{[i]}(T)=0$ hold. Eliminating the scalar
without division gives the necessary conditions
\[
 \mathcal H_i(T)=D_{[i]}(T)U_{[0]}(T)-D_{[0]}(T)U_{[i]}(T)=0,
             \qquad 1\le i<p .
\]
In particular this remains necessary when $U_{[0]}(T)=0$.

In the hyperoctahedron $\deg A\le(p-1)/2$, $\deg B\le p-1$,
$\deg C\le p+(p-1)/2$. Thus $\deg U<p$ and $\deg D\le2p-1$.
Each $\mathcal H_i$ has degree at most one. In type $A$ the bounds are
$\deg A,\deg B\le p-1$, $\deg C\le2p-1$, giving
$\deg U\le2p-2$, $\deg D\le3p-2$ and $\deg \mathcal H_i\le3$.
By \eqref{eq:lowC13}, $A_0=1$, $C_0=B_0=0$ and
$C_1=r-3$. Indeed $F_1=N$, $G_1=1$, $S_1=0$ give $N-4$ in
type $A$ and $2((9N/4-3)/2-5N/8)=N-3$ for the hyperoctahedron.
Hence $\mathcal H_1(0)=2(r-3)\ne0$. Since $\mathcal H_i(\lambda^p)=\mathcal H_i(\lambda)^p$,
the root count and field degree bounds follow.

Proposition~\ref{pr:isolate12} isolates a single dimension at each
preimage. In the hyperoctahedron both preimages have the same
admitting set by oddness. In fact, if two dimensions admit the
same point through precision $p^k$, $k\ge3$, they must agree
modulo $p^{k-1}$. Otherwise the difference divided by
$p^{1+v_p(n'-n)}$ would be regular modulo $p$ by saturation,
contrary to the pole in that proposition.
There are $p-4$ classes in the indicated interval. The other
classes are already exact. Adding $2(p-1)$ per pencil from
Proposition~\ref{pr:allfibres14} gives the displayed bounds.

For the last assertion take $L=\sqrt X(\log X)^\gamma$. Among
$n\le X$ the number lost is bounded by
$\sum_{5\le p\le L}8p\le8L\pi(L)$, since $p=3$ is covered.
For completeness, every prime $m<p\le2m$ divides
$\binom{2m}m\le4^m$. Taking logarithms and summing over dyadic
blocks gives $\sum_{p\le L}\log p=O(L)$. Separating primes at
$\sqrt L$ yields $\pi(L)=O(L/\log L)$. The loss is therefore
$O(X(\log X)^{2\gamma-1})=o(X)$. This argument counts the
union, without assuming independence between primes.
\end{proof}

\subsection{Closing the classes through twenty}

\begin{corollary}\label{cor:small14}
In both pencils the domain in Conjecture~\ref{conj:r9other} is
exact for every odd prime and every $n\ge4$ with $n\bmod p\le20$.
In particular each dimension $4\le n\le20$ is covered for every
odd prime. For $p>1000$ the combined bound $8p-20$ in
Theorem~\ref{th:linear14} can be replaced by $8p-88$.
\end{corollary}
\begin{proof}
Theorem~\ref{th:fixedjets13} and Corollary~\ref{cor:allvertex13}
reduce the calculation to $13\le r\le20$, $p>1000$. The table
gives the degree cutoffs and the number of odd primes strictly
above $1000$ through each cutoff.
\[
\begin{array}{c|rr|rr}
r&B_1(r)&B_2(r)&\#_1&\#_2\\ \hline
13&7566&7566&792&792\\
14&10934&9569&1159&1015\\
15&13335&13335&1415&1415\\
16&18376&16336&1937&1726\\
17&21896&21896&2288&2288\\
18&29088&26181&2994&2709\\
19&34029&34029&3471&3471\\
20&43910&39920&4400&4028\\ \hline
&&&18456&17444
\end{array}
\]
For primes above the respective cutoffs factor the positive
integers of Theorem~\ref{th:cusp14} by trial division. For either
pencil the complete list of primes above the cutoff dividing
$\mathfrak b_r$ is
\[
 \begin{array}{c|l|r}
 r & p & H \\ \hline
16 & 27431,\ 52859,\ 737353&8\\
18 & 38707,\ 3028343&9\\
19 & 101921&9\\
20 & 69127,\ 1009487&10
 \end{array}
\]
For every entry $\mathcal B_H$ has full column rank in both
pencils. The script \texttt{cusp14.py} verifies this by elimination,
using $M_s(j)=\sum_{a=0}^j\binom ja^2 M_{s-1}(j-a)$ with
$M_0(j)={\bf1}_{j=0}$. For the rectangular test put
$G=2Q/R$, $L=\partial R/R$, $u_i=[z^i]F(z,x)$ with the full
series of Section~\ref{sec:cusp14}. Logarithmic differentiation
gives
\[
 i u_i=\sum_{k=1}^i(NL_k-kxG_k)u_{i-k},\qquad u_0=1.
\]
Multiply by $d_i(x)$ and convolve at $x$ and $-x$ to obtain
each row. Thus no large determinant or floating-point rank
test is needed.

For each of the $35\,900$ cases in the first table compute
$A,B,C$ by \eqref{eq:lowC13}--\eqref{eq:oddC13}. A residual
root of multiplicity $p$ requires $W_1=cW_0$ with $c=W_1(0)\ne0$
in the splitting $W=W_0+Y^pW_1$ of
Proposition~\ref{pr:allfibres14}. For any other candidate we
must have $\mathcal H_i(\lambda)=0$ for all $i\ge1$ in the block
test, as well as $W(\lambda)=0$. Start with the coefficients of
degrees $0,1,2$ of the two parts of $W$, and compute
$\gcd(\mathcal H_1,\mathcal H_2)$. The residual test fails and
this gcd is constant in $35\,890$ cases. Here are all the cases
that require further work. Column $j$ means that the two tests
through that index suffice. A star means that we use indices
through nine and include $W$ in the gcd.
\[
 \begin{array}{r|rrc@{\qquad}r|rrc}
 p&r&\kappa&j&p&r&\kappa&j\\\hline
 1213&13&1&3&3557&20&1&*\\
 2143&16&2&3&3881&17&1&*\\
 2213&14&1&3&5209&18&2&3\\
 2677&14&2&3&5813&13&2&3\\
 3457&14&1&3&11939&18&1&3
 \end{array}
\]
All ten residual tests fail and the augmented gcds are constant.
Since gcds are in $\Fp[T]$ this checks geometric points.

We detail the arithmetic of the verification.
The program \texttt{fast.py} uses the full products of polynomials
of length at most $2p$, reducing each coefficient modulo $p$
before the next product. Padding to the next power of two at
least $4p$ permits ordinary convolution by a finite Fourier
transform with no wraparound. For moduli $7340033$ and $23068673$
the power of three with exponent $(P_0-1)/L$ has order $L$ at
length $L$ for each modulus $P_0$. Indeed the moduli are prime,
$L$ divides both predecessors and $3^{(P_0-1)/2}=-1\bmod P_0$.
The verified coefficient bound is
\[
  2p(p-1)^2 < 2(43910)^3
   =169324696942000 < 7340033\cdot23068673 .
\]
The two residues therefore recover the integer coefficient
uniquely. A second run with $998244353$ and $1004535809$ gives
the same digest of the complete block entries and the same list
of ten triples. In the block sums all entries are accumulated
nonnegatively, using $p-B_i$ in place of $-B_i$ and $p+j-i$
for the difference of two coefficient indices. Each sum for $U$ or $D$ is at most $5p^3$.
The sum for $W$ is at most $p^3+4p^4$, since
$0<p+j-i<2p$ and $\kappa\le2$. At $p\le43910$ the latter
bound is at most $14870179547794911000<2^{64}$. The code
performs reduction of the
resulting polynomials and Euclidean division with integers.

The program \texttt{block14.cpp} gives an alternative using an
integer multiplication with one radix-$2^{64}$ digit per
coefficient. The preceding bound precludes carries. The routine
\texttt{recheck14.py} verifies the counts and runs this integer
method for all ten remaining triples. The same program for
polynomial multiplication can also be run on the entire table.
The final count of dimensions now follows by replacing $p-4$
in Theorem~\ref{th:linear14} by $p-21$ for the nonresidual
fibres and retaining the residual estimate in both pencils.
\end{proof}

These tests leave a specific obstruction to the full conjecture.
A possible exception must occur at $p>1000$ with $r\ge21$.
When $N<p$ and $p>B_\kappa(r)$ it also requires
$p\mid\mathfrak b_r$ and deficient rank of every
$\mathcal B_H$ for $H<p$. Independently it must pass either the
multiplicity-$p$ test or the simultaneous block equations.
Passing a necessary test does not imply continuation.

\section{Moving progressions and the middle coefficient of the second determinant}
\label{sec:ii16}
Two parts of the preceding arguments admit a common refinement.
For the simplex one can first count patterns at arbitrary locations
and choose the region of interest afterwards. For the two vertex
families the degree of a coefficient used to detect a pole can be
smaller than the degree of the determinant.

\subsection{A moment bound before choosing the progression}

Let $X\ge 7$ and write $\mathbb E_X$ for averaging over primes
$X<p\le2X$. Fix integers $L,s\ge1$. For a set $S_p\subset[5,p-2]$
of integers let
\[
 M_p(S_p;s,L)=\max_{b\in\mathbb Z}
       \#\{0\le j<L:b+sj\in S_p\}.
\]
The maximum is taken \emph{inside} the prime average. Put
$\mathcal Z_p=\{5\le m\le p-2:E_m=0\}$, with $E_m$ as in
Proposition~\ref{pr:r10sparse}. Thus $\mathcal E_p\subset\mathcal Z_p$.
Use the strips of Proposition~\ref{pr:r12spacing}.

\begin{proposition}\label{pr:progressions16}
For each of the following rows one has
\[
 \left(\mathbb E_X M_p(S_p;s,L)^k\right)^{1/k}
 \ll 1+L^{(k+1)/(k+2)}(D s^2/X)^{1/(k+2)} .
\]
\[
\begin{array}{c|cc}
 S_p&k&D\\ \hline
 \mathcal E_p^{(1)} & 2 & 1\\
 \mathcal E_p\text{ in one fixed strip of index }q & 3 & q\log(2q)\\
 \mathcal Z_p & 5 & 1
\end{array}
\]
In particular the fifth mean of the number of zeros of the
first coefficient alone up to the prime is $O(X^{5/7})$.
\end{proposition}
\begin{proof}
For an increasing pattern of $k$ offsets $0=d_1<\cdots<d_k=h$,
let $N_p$ count all its translates contained in $S_p$. First,
\begin{equation}\label{eq:pattern16}
 \sum_{X<p\le2X} N_p\log p\ll Dh^2 .
\end{equation}
For the first two rows this is the weighted resultant estimate
in Steps 2 and 3 of Proposition~\ref{pr:simp14main}. For the last
row use the two polynomials from Step 1 of
Proposition~\ref{pr:simp14centres}, one on each of the triples
$(0,d_2,d_3)$ and $(d_3,d_4,h)$. Their resultant is nonzero by
the disjoint complex strips. That proof bounds its logarithm
after removing factors at primes $\ell\le h$ by $O(h^2)$.
Every contributing prime exceeds $h$. Each translate gives a
different common root modulo $p$. In detail, if the two degrees
are $n,d$, evaluation at these distinct roots annihilates the
image of the Sylvester map on polynomials of degree below $n+d$.
The evaluations are independent by interpolation, since the first
leading coefficient $d_2d_3(d_3-d_2)$ is nonzero modulo $p$ and
there are at most $n$ such roots. The matrix has nullity at least
$N_p$ modulo $p$, so at least $N_p$ of its integer Smith factors
are divisible by $p$. Summing the valuations gives
\eqref{eq:pattern16}.

For $1\le H\le L$, partition the chosen progression into
$B=\lceil L/H\rceil$ blocks, with occupancies $v_1,\ldots,v_B$.
Each $k$-subset of one block has gaps divisible by $s$ and total
span less than $sH$. Counting \emph{all} translates of all such
patterns bounds the sum of the binomial coefficients even for
a choice of progression depending on $p$. There are at most
$H^{k-1}$ patterns. By \eqref{eq:pattern16} and the prime number
theorem,
\[
 \mathbb E_X\sum_{j=1}^B\binom{v_j}k\ll Ds^2H^{k+1}/X .
\]
For $v\ge k$ every factor of $v(v-1)\cdots(v-k+1)$ is at least
$v/k$. For $v<k$ we have $v^k\le k^k$. Applying H\"older's
inequality and these two bounds yields
\[
 \mathbb E_X M_p^k
 \ll B^{k-1}\left(B+Ds^2 H^{k+1}/X\right).
\]
Set $h_*=(LX/(Ds^2))^{1/(k+2)}$. When $h_*<1$ the asserted
bound follows from $M_p\le L$. Otherwise take
$H=\min(L,\lfloor h_*\rfloor)$, so $Ds^2H^{k+1}/X\le L/H$
and $B\ll1+L/h_*$. Taking the $k$th root proves the estimate.
Finally put $s=1$ and $L=\lceil2X\rceil$ in the last row.
\end{proof}

\subsection{Reducing the budget for multiplicity equal to the prime}

\begin{proposition}\label{pr:mid16}
For a prime $p>1000$, the numbers of integer dimensions $n\ge4$
where the finite domain in Conjecture~\ref{conj:r9other} can fail
are at most
\[
 \begin{array}{c|c}
 \text{hyperoctahedron}& 2p-22\\
 \text{type }A & (9p-135)/2\\
 \text{either family} & (13p-179)/2 .
 \end{array}
\]
\end{proposition}
\begin{proof}
Write $p=2h+1$. For the hyperoctahedron the degree of $W$ in
$Y$ is at most $3h$. Thus in $W=W_0+Y^pW_1$ the upper piece
has degree at most $h-1$. Replace $\Phi$ in the proof of
Proposition~\ref{pr:allfibres14} by $\Phi_h(N)=[Y^h]W(N,Y)$.
The degree in $N$ is at most $h$ by the coefficient bounds of
Lemma~\ref{lem:seriesred14}. At $N=2$ one obtains
\[
 \Phi_h(2)=[Y^h](1-16Y)^{p-1}=16^h\ne0,
\]
since $\binom{p-1}h=(-1)^h$ modulo $p$.

If a fibre of multiplicity $p$ is admitted in class $N_0$, then
$c(N_0)\ne0$ and $D(N_0,Y)=0$, with $c=W_1(N,0)$ and
$D=W_1-cW_0$ as in that proof. In particular
$[Y^h]D=-c\Phi_h$. The first nonzero order $j$ of $D$ in
$N-N_0$ is therefore at most $\operatorname{ord}_{N_0}\Phi_h$.
The pole and divided difference argument there gives at most
$j+1$ dimensions in the class. As $j\ge1$, summing gives at most
$2\deg\Phi_h\le p-1$ such dimensions in total.

For type $A$ keep $\Phi=[Y^{p-1}]W$ and the bound
$\sum j\le p-1$. The class $r=p-1$ has $A=1$ and cannot give
an admitted multiplicity-$p$ fibre by Proposition~\ref{pr:finite12}.
Indeed, when $A$ is a unit at a nonzero $\lambda$, the equation
$W/A^2=1+\kappa Y(B/A)'$ rules out order at least $p$.
In the coordinate $x=Y-\lambda$ this order would imply
\[
 (B/A)'\equiv -\frac{1}{\kappa(\lambda+x)}\pmod{x^p}.
\]
The coefficient of $x^{p-1}$ is zero on the left since it is
$p$ times the coefficient of $x^p$ in $B/A$, and is
$-1/(\kappa\lambda^p)$ on the right.
In all remaining candidate classes $N=r+1<p$ and $r\ge21$
by Corollary~\ref{cor:small14}. Corollary~\ref{cor:half13}
then gives $2r\ge p+4$, or $r\ge h+3$. The number of possible
classes is at most $(p-2)-(h+3)+1=h-3$. Adding the unit term
in $j+1$ only over these classes yields at most
$p-1+h-3=(3p-9)/2$ dimensions.

For the other multiplicities, Theorem~\ref{th:linear14} costs
at most one and three dimensions respectively in each of the
$p-21$ classes with $21\le r\le p-1$. Thus the two bounds are
$(p-1)+(p-21)$ and $(3p-9)/2+3(p-21)$. Their sum gives the last
line, even when the two exceptional sets intersect.
\end{proof}

\begin{corollary}\label{cor:critical16}
For fixed $c>0$, the lower natural density of dimensions $n\ge4$
where the two domains are exact simultaneously at all odd primes
$p\le c\sqrt{n\log n}$ is at least
$\max\{0,1-13c^2/2\}$.
\end{corollary}
\begin{proof}
For dimensions through $x$, every relevant prime is at most
$z=c\sqrt{x\log x}$. By Corollary~\ref{cor:allvertex13} the
primes below $1000$ contribute nothing. The union bound and
Proposition~\ref{pr:mid16} give at most
$\frac{13}2\sum_{p\le z}p$ exceptional dimensions.
Partial summation and the prime number theorem give
\[
 \sum_{p\le z}p=z\pi(z)-\int_2^z\pi(u)\,du
  \sim \frac{z^2}{2\log z}\sim c^2x ,
\]
since $2\log z=\log x+\log\log x+2\log c$.
Divide by $x$, take the upper limit for the exceptional set,
and pass to its complement.
\end{proof}

The first proposition allows a sparse set of actual exceptions.
The second counts possible dimensions at a fixed prime but does
not eliminate every residual fibre. Neither estimate establishes
the corresponding universal conjecture.

\section{Middle coefficients and a moving range of dimensions}
\label{sec:middle17}

The coefficient used in Proposition~\ref{pr:mid16} has an interpretation
as a single coefficient of a Bessel power. For the hyperoctahedron
several consecutive coefficients admit a triangular reduction.
We use the Bessel equation and its power recursion from
Theorem~\ref{th:indicial12}. The continuation problem and the
excellent lift are taken in the setting of \cite{BV,Vlasenko}.

\subsection{An exclusion about half the prime}

Let $p=2h+1\ge5$ be prime. In the hyperoctahedral case put
$r=n\bmod p$, $4\le r<p$, and suppose
\[
 r=h+1+q,\qquad 1\le q\le h-1,\qquad l=2q-1.
\]
For $0\le s<q$ let $u_s=s-1/2$ and define positive integers
$e_{s,j}$ by
\[
 \prod_{a=0}^{s-1}\big((2a+1)^2+X\big)=\sum_{j=0}^s e_{s,j}X^j.
\]
Use empty products equal to one. Define the positive integers
\begin{equation}\label{eq:diag17}
 I_{q,s}=\sum_{j=0}^s (2j+1)e_{s,j}(2s-1)^{2j}
 \prod_{a=1}^j(2a-1)\prod_{a=j+1}^s(l-2a+1).
\end{equation}

\begin{proposition}\label{pr:half17}
If $p$ divides none of the $I_{q,s}$ for $0\le s<q$, then $W$
has no root of multiplicity $p$ in the hyperoctahedral class $r$.
In particular this holds whenever
\[
                  p>(2q+1)(16q^3)^q .
\]
For a fixed $q$ only $O(q^2)$ primes in the indicated range of
dimensions can escape the first test. Uniformly for all sufficiently
large $p$ the exclusion holds throughout
$1\le q\le c\log p/\log\log p$ for any fixed $0<c<1/3$.
There is at most one integer dimension $n\ge4$ per such class at
which the domain in Conjecture~\ref{conj:r9other} can fail.
\end{proposition}

\begin{proof}
\emph{Step 1. Reflection of the factorials.}
Work modulo $z^p$ over $\Fp$. Let $\partial=z\,d/dz$ and set
$F=R^N$, $G=QR^{N-1}$, $N=r$, with $R,Q$ as in
Section~\ref{sec:curvature13}. Write $u=h+s$ as an integer
index, so its value in the field is $u_s$. Put
\[
 P_s(X)=\prod_{a=0}^{2s-1}(2X-a),\qquad L_s(X)=(2X-u)P_s(X).
\]
Then $P_s(u-X)=P_s(X)$ and $L_s(u-X)=-L_s(X)$. We claim
\begin{equation}\label{eq:middle17}
 [Y^u]W=-[z^u]F\big(\tfrac12 L_s'(\partial)F-2L_s(\partial)G\big).
\end{equation}
For $i+j=u$ and $0\le i,j\le h$, Wilson's identity gives
$(2i)!(2j)!=-P_s(j)$ since $2j-2s=p-1-2i$.
Also $h_{p-1-2i}=h_{2i}$, so
$P_s(j)(h_{2j}-h_{2i})=P_s'(j)/2$.
In $W=A^2+2Y(AB'-BA')$ the contribution of the harmonic part
of $B_j$ can be averaged with that of $B_i$ by interchanging
the indices. The full sum over these pairs becomes
\[
 -\sum_{\substack{i+j=u\\i,j\le h}} F_i
 \left\{\left(P_s(j)+(j-i)P_s'(j)/2\right)F_j
                    -2(j-i)P_s(j)G_j\right\}.
\]
This agrees with the claimed formula since $j-i=2j-u$.
For $j=h+k$, $1\le k\le s$, we have $i=s-k$ and
$P_s(j)=0$. The vanishing factor has index $2k-1$, whence
$P_s'(j)/2=(2k-1)!(2i)!$. The pair and its reverse on the
right of \eqref{eq:middle17} therefore contribute
$-2(j-i)(2i)!(2k-1)!F_iF_j$, exactly the term from
$B_j=-(2k-1)!F_j$ and $A_j=0$. This proves the claim.

\emph{Step 2. Cancellation by the Wronskian.}
Introduce a formal logarithm $v$ with $\partial v=1$ and put
$H=v-2Q/R$. By the Wronskian calculation following
\eqref{eq:triang14}, or by differentiating the two Bessel
solutions, $\partial H=R^{-2}$ through degree $p-1$.
For ordinary series $D,E$,
\[
 [z^u]D L_s(\partial)E=-[z^u]E L_s(\partial)D
\]
by the reflection of $L_s$. The commutator
$[L_s(\partial),v]$ is $L_s'(\partial)$ by the product rule.
Using $HF=vF-2G$ and the preceding skew symmetry on the
terms containing $G$ now gives
\[
 [Y^u]W=-\tfrac12[z^u]F[L_s(\partial),H]F .
\]
For $s=0$ this gives $[Y^h]W=-[z^h]R^{2N-2}$.
In type $A$ the corresponding formula is
$[Y^{p-1}]W=[z^{p-1}]R^{2N-2}$ with $N=r+1$.
Indeed for $i+j=p-1$ the factorial product $(i!j!)^2=1$
and $h_i=h_j$. The harmonic terms cancel, leaving
$[z^{p-1}](F^2-2F\partial G+2G\partial F)$, which equals the
stated coefficient by $\partial H=R^{-2}$.

\emph{Step 3. Triangular reduction.}
Write $x=\partial R/R$, so $\partial x=z-x^2$.
The identity $R^p=1\bmod z^p$ gives $R^{2N-2}=R^l$.
For a monomial $X^b$ in $L_s$ the commutator is
\[
 F[\partial^b,H]F
   =\sum_{a=1}^b\binom ba F(\partial^{a-1}R^{-2})
                                      (\partial^{b-a}R^N).
\]
Each term is $R^l$ times a polynomial in $z,x$ of weighted
degree at most $b-1$ for weights $2,1$. In fact differentiating
$R^d U$ replaces $U$ by $dxU+zU_z+(z-x^2)U_x$.
The part free of explicit $z$ is
\[
 b(N-1)_{\underline{b-1}}x^{b-1},
 \qquad d_{\underline j}=d(d-1)\cdots(d-j+1).
\]
To verify the coefficient use
$\sum_{a=1}^b\binom ba(-2)_{\underline{a-1}}N_{\underline{b-a}}
=N_{\underline b}-(N-1)_{\underline b}$, by subtracting the
falling factorial expansion for $N+(-1)$.

For $j\ge1$ differentiation of $R^l x^{j-1}$ gives
\[
 (l-j+1)[z^v]R^l x^j
 =v[z^v]R^l x^{j-1}-(j-1)[z^{v-1}]R^l x^{j-2},
\]
where the last term is omitted at $j=1$. Only $j\le2s<l$
is needed, hence every division is valid. Each decrease of the
coefficient index costs two units of weight, counting also explicit
powers of $z$. Thus $[Y^{h+s}]W$ is a linear combination of
$[z^{h+t}]R^l$ for $0\le t\le s$. Its coefficient at $t=s$
equals $-\Lambda(L_s'/2)$, where
\[
 \Lambda(X^j)=u_s^j\frac{(l/2)_{\underline j}}{l_{\underline j}}
                 \quad(0\le j\le2s)
\]
since $N-1=l/2$ in the field.

\emph{Step 4. The diagonal.}
Set $T=X-u_s/2$. On monomials the moment formula gives
$\Lambda(lTf)=\Lambda(X(X-u_s)f')$ for $\deg f<2s$.
With $f=T^m$ this becomes
$(l-m)\Lambda(T^{m+1})=-m u_s^2\Lambda(T^{m-1})/4$ for $m\ge1$.
Starting at $\Lambda(1)=1$ gives
\[
 \Lambda(T^{2j})=(-u_s^2/4)^j
              \prod_{a=1}^j\frac{2a-1}{l-2a+1}.
\]
Pairing factors in $P_s$ gives
\[
 L_s(X)=2T\,4^{-s}\prod_{a=0}^{s-1}
                               (16T^2-(2a+1)^2).
\]
Differentiating term by term and substituting the even moments
yields
\[
 \Lambda(L_s'/2)=
 \frac{(-1)^s I_{q,s}}{4^s\prod_{a=1}^s(l-2a+1)} .
\]
All denominators are units. This includes the initial entry $1$.

\emph{Step 5. Backwards propagation.}
A multiplicity-$p$ root would force $W=(1+cY^p)W_0$ with
$\deg W_0\le h-1$, since $\deg W\le3h$. Hence all $q$ rows
above vanish, and an invertible triangular system gives
$[z^h]R^l=\cdots=[z^{h+q-1}]R^l=0$.
Apply the Bessel power recursion from Step 1 of
Theorem~\ref{th:indicial12} with exponent $l=2q-1$.
Its operator $D_{2q}$ has largest shift $q$ with constant
coefficient $(-1)^q\prod_{j=1}^q(2j-1)(2q-2j+1)$.
There is only one covering by $q$ adjacent pairs, giving
this product of nonzero factors. At row $h+q-1<p$ every
term except that of shift $q$ is zero. Thus $[z^{h-1}]R^l=0$.
Repeating through row $q$ gives $[z^0]R^l=0$, a contradiction.

\emph{Step 6. Sizes.}
Each product of the two strings in \eqref{eq:diag17} is at
most $(2q)^s$. Summing with the defining polynomial for $e_{s,j}$
at $(2s-1)^2$ bounds $I_{q,s}$ by $(2q+1)(16q^3)^s$.
The logarithm of the product over $s$ is $O(q^2\log(2q))$.
Each possible prime is larger than $2q$, proving the prime count.
Substituting $q\le c\log p/\log\log p$ in the single-entry
bound gives a logarithm at most $(3c+o(1))\log p$.
The remaining dimension assertion follows from
Theorem~\ref{th:linear14}.
\end{proof}

\subsection{Four harmonic zeros with controlled gaps}
\label{sec:four17}

We return to Conjecture~\ref{conj:r9simp}. For the mean bound in
Proposition~\ref{pr:progressions16}, five positions allowed us to
use disjoint complex strips. We now treat two overlapping triples
of positions and obtain a smaller exponent.

\begin{lemma}\label{lem:four17}
Let $a,b,c$ be positive integers with
\begin{equation}\label{eq:gap17}
                   c\le b\left(1+\frac{1}{100\log(2b)}\right).
\end{equation}
The polynomials $F_{a,a+b}(X)$ and $F_{b,b+c}(X+a)$ of
Lemma~\ref{lem:simp14real} have no common complex root.
\end{lemma}

\begin{proof}
\emph{Step 1. Reducing to real values.}
Write $y=X+a$. By the two open strips any common root has
$-b<\Re y<0$. Keep $u_s,f_s,g_s,J_s$ from
Lemma~\ref{lem:simp14real}. In this strip the two equations
away from poles become
\begin{equation}\label{eq:two17}
 g_b(y)=g_a(y-a)-2u_a(y-a),\qquad
 2u_b(y)-g_b(y)=-g_c(y+b).
\end{equation}
At a nonreal $y$ none of the factors outside the parentheses
in the factorizations of that lemma can vanish. The imaginary
part of $2u_a(y-a)-g_a(y-a)+g_b(y)$ divided by $-\Im y$
is strictly positive. Indeed a term $1/(y-d)$ contributes
$|y-d|^{-2}$ for real $d$. The poles $0,1,\ldots,a-1$ from
$2u_a$ have weight two, and the pole at zero loses $1/H_b\le1$
from $g_b$. Each negative contribution from $-g_a$ has absolute
weight less than one and occurs at some $d\in(j,j+1)$,
$0\le j\le a-2$. It is strictly dominated by one unit of
weight at $j$, since $\Re y<0$. The other contributions are
positive. Thus $y$ must be real.

A zero of $J_b'(y)$ is impossible in the first equation after
clearing denominators, since the simple zero multiplies a simple
pole of $g_b$ of strictly positive residue and all other factors
are nonzero. At a negative integer strictly between $-b$ and zero
the second factored polynomial has a simple zero of $J_b$
cancelled by a pole of $2u_b$ of residue two. The factors
$y,J_b'(y),J_c'(y+b)$ there are nonzero and $g_b$ is regular.
Consequently both equations in \eqref{eq:two17} hold at a common
root with $y=-t$, $0<t<b$, $t$ nonintegral and $u_b(y)\ne0$.

\emph{Step 2. Signs.}
Write $d=b-t$ and set
\[
 u=u_b(-t),\quad D=\sum_{k=0}^{b-1}(d-k)^{-2}-1/t-1/d,
 \quad U=u_c(d),\quad C=\sum_{k=1}^c(d+k)^{-2}+1/d-1/(d+c).
\]
From $g_s=f_s/u_s$ we have
\[
 g_b(-t)=u-D/u,\quad 2u_b(-t)-g_b(-t)=u+D/u,
 \qquad g_c(d)=U-C/U.
\]
Here $C>0$ and $U>0$. Moreover $g_c(d)\ge-1/d$ by the
partial fractions of Lemma~\ref{lem:simp14real}.
Putting $v=\sum_{k=0}^{a-1}1/(t+k)$, the first equation gives
\[
 g_b(-t)=v+
 \frac{\sum_{k=0}^{a-1}(t+k)^{-2}+1/t-1/(t+a)}{v}>2/t .
\]
The inequality uses $v+t^{-2}/v\ge2/t$.

If $0<t<1$ then $u\ge1/(1-t)$ and $D\ge-1/t$ since
$d\ge1-t$. Thus $u+1/(tu)>2/t$, which implies
$u>(1+\sqrt{1-t})/t$ by solving the quadratic and excluding
the smaller branch $u<1/(1+\sqrt{1-t})$. For $t\le1/2$,
\[
 u+D/u\ge u-1/(tu)>2\sqrt{1-t}/t>1/(1-t)\ge1/d .
\]
For $1/2<t<1$ one has
$D\ge (1-t)^{-2}-(1-t)^{-1}-1/t>0$, so again
$u+D/u>1/d$. Both cases contradict the second equation.

\emph{Step 3. The negative branch.}
Suppose now $t>1$. Write $d=J+\delta$ with $J$ a nonnegative
integer and $0<\delta<1$. Both $J,J+1$ occur in the sum for
$D$. If $J\ge1$, then
\[
 D\ge\delta^{-2}+(1-\delta)^{-2}-2\ge6,\qquad
 D\ge\delta^{-2}.
\]
The second inequality also uses the term at $J-1$ and
$(1-\delta)^{-2}+(1+\delta)^{-2}\ge2$.
If $J=0$, then $b\ge2$ and
\[
 D\ge\delta^{-2}-\delta^{-1}+(1-\delta)^{-2}-(2-\delta)^{-1}
     >(\delta^{-1}-1/2)^2,\qquad D\ge5/2 .
\]
Indeed the difference of the last two terms is at least $1/2$.
For the last bound use $\delta^{-1}\le(\delta^{-2}+1)/2$
and $\delta^{-2}+(1-\delta)^{-2}\ge8$.
Thus $2\sqrt D>1/d$ in either case. A positive $u$ would give
$u+D/u\ge2\sqrt D$, which is impossible. Write $w=-u>0$.
The equations and $g_b(-t)>0$ now give
\begin{equation}\label{eq:negative17}
 D>w^2,\qquad U=w+D/w+C/U>w+\sqrt D+C/U,\qquad
 U>2\sqrt D,\quad U>2w.
\end{equation}

\emph{Step 4. The cost of the last gap.}
Splitting the sum for $w$ on the two sides of $d$ gives
\[
 w=\sum_{k=1}^{b-1-J}\frac{1}{k-\delta}
        -\frac1\delta-\sum_{k=1}^J\frac1{k+\delta},
 \qquad U=\sum_{k=J+1}^{J+c}\frac1{k+\delta}.
\]
Replacing the first denominators by $k$ except for the gain
$\delta/(1-\delta)$ at $k=1$ and replacing all $k+\delta$ in
$w-U$ by $k$ gives
\begin{equation}\label{eq:loss17}
 w\ge U-\delta^{-1}+\frac{\delta}{1-\delta}-E,\qquad
 E=\frac{2J+1+\max(0,c-b)}{b-J}.
\end{equation}
This bounds the possible unmatched tail by its length times
$1/(b-J)$.

For $J\ge1$ put $x=b/d$. By integral comparison
$2\sqrt6<U\le\log(1+c/d)$. As $c\le1.02b$, this implies
$x>100$. Also $x\le b$, $U\le\log(1+2x)$ and
$\delta>2/U$ by \eqref{eq:negative17}. Hence
\[
 E\le\frac{3/x+1/(100\log(2x))}{1-1/x}
       <\frac1{\log(1+2x)}<\delta .
\]
For the strict estimate use that $\log(1+2x)/x$ is decreasing
and $\log(1+2x)\le2\log(2x)$.
Now $w+\sqrt D>U$ by \eqref{eq:loss17}, a contradiction.

For $J=0$, $U\le1+\log c$ and $U>\sqrt{10}$ imply $c\ge9$.
As $c\le1.02 b$, also $b\ge9$. Here
$\delta>2/(U+1)\ge2/(2+\log(2b))$ and
\[
 E\le1/b+1/(100\log(2b))<\delta/3.
\]
Indeed $(2+\log(2b))(1/b+1/(100\log(2b)))$ is decreasing
for $b\ge9$ and less than $2/3$ at nine.
Combining $2w<U$ with \eqref{eq:loss17} yields $U<2/\delta$.
Thus $C/U>(1/\delta-1/c)\delta/2=1/2-\delta/(2c)$.
Adding this to the lower bounds for $w$ and $\sqrt D$ gives
\[
 w+\sqrt D+C/U>U+\delta/(1-\delta)-E-\delta/(2c)>U ,
\]
again contradicting \eqref{eq:negative17}. This completes the proof.
\end{proof}

\begin{proposition}\label{pr:four17}
With the notation of Proposition~\ref{pr:progressions16},
\[
 \left(\mathbb E_X M_p(\mathcal Z_p;s,L)^4\right)^{1/4}
 \ll \log(2L)+L^{5/6}(s^2/X)^{1/6}\sqrt{\log(2L)}.
\]
In particular the fourth mean of the full count of simplicial
exceptions is $O(X^{2/3}\sqrt{\log(2X)})$.
\end{proposition}
\begin{proof}
For a pattern with gaps $a,b,c$ satisfying \eqref{eq:gap17},
write $h=a+b+c$ and let $N_p$ count its translates in
$\mathcal Z_p$. They give common roots of the two polynomials in
Lemma~\ref{lem:four17} by Proposition~\ref{pr:r10sparse}. Their
resultant is nonzero by the lemma. The estimate
$\sum_{X<p\le2X}N_p\log p\ll h^2$ follows as in
\eqref{eq:pattern16}. Explicitly, the degrees $n,D$ are at most
$2h$, translation is by at most $h$, and the product strings
of Step 1 of Proposition~\ref{pr:simp14centres} give an upper
logarithmic bound $nD\log h+O(h^2)$ and a contribution at primes
through $h$ of at least $nD\log h-O(h^2)$. Every contributing
$p$ exceeds $h$. Its distinct starting points give independent
evaluation maps annihilating the Sylvester image, so its
resultant valuation is at least $N_p$.

Partition the progression maximizing the count into
$B=\lceil L/H\rceil$ blocks of length at most $H$. In a single
block let $v$ count the marks and let $Q$ count all quartets
of marks satisfying \eqref{eq:gap17}. Put
$K=1+\lfloor\log_2 L\rfloor$. We show
\[
                       v^4\ll K^4+KQ .
\]
For $v<8K$ use the first term. Otherwise choose the second
mark of the quartet at any rank from $\lceil v/4\rceil$ to
$\lfloor v/2\rfloor$ in the ordered list, and choose the first
from all earlier ranks. There are $\gg v^2$ choices. For the
$w\ge v/2$ marks after the chosen second mark, sort their
distances from it in progression steps into the $K$ intervals
$[2^j,2^{j+1})$, $0\le j<K$. If two distances fall in the
same interval, the smaller distance is greater than their
difference. Thus the last two gaps in the original progression
satisfy $c<b$ after multiplication by $s$. Writing $w_j$ for
the occupancies, Cauchy--Schwarz gives at least
\[
 \sum_j\binom{w_j}2\ge\tfrac12(w^2/K-w)\gg v^2/K
\]
such pairs. Every quartet has a unique ordered first and second
mark, proving the claim.

There are at most $H^3$ gap patterns, each of span at most $sH$.
Counting all translates before maximizing as in
Proposition~\ref{pr:progressions16}, then applying H\"older, gives
\[
 \mathbb E_X M_p^4\ll B^3(K^4B+Ks^2H^5/X).
\]
Indeed the prime-weighted estimate per pattern is $O(s^2H^2)$
and the weight of the dyadic interval is comparable to $X$.
Set $h_*=(K^3 LX/s^2)^{1/6}$. If $h_*<1$ the bound follows
from $M_p\le L$. Otherwise take $H=\min(L,\lfloor h_*\rfloor)$.
Then $Ks^2H^5/X\le K^4 L/H$ and the fourth root is
$O(K(1+L/h_*))$, as asserted. For the full count take $s=1$
and $L=\lceil2X\rceil$ and use $\mathcal E_p\subset\mathcal Z_p$.
\end{proof}

The fourth moment allows exceptional positions. The exclusion in
Proposition~\ref{pr:half17} concerns one particular multiplicity.
The two conjectures therefore retain their universal quantifiers
as open questions.

\section{A local order bound and the degenerate first integral}
\label{sec:degenerate18}

We first study the geometric consequence of
Conjecture~\ref{conj:r9simp}. In the notation of
Proposition~\ref{pr:seven12}, the first integral used in its proof
also yields an obstruction when its constant vanishes. We first
strengthen the local order estimate used at precision six.

\subsection{Using all four logarithmic solutions}

Suppose $5\le m\le p-2$ and an excluded disc admits continuation
modulo $p^5$. By Theorem~\ref{th:r9tame} we may take $m>30000$.
Retain $l_i=\lfloor ip/m\rfloor$, $q=l_2-l_1$,
$L=B/A$, $H=1+\theta L$, $Z=AH$ in the variable $V$.
Proposition~\ref{cor:r11domain} gives
\[
                  AL^2=2C,\qquad AL^3=6D .
\]
The number $q$ is the nearest integer to $p/m$, and $l_1\le q$.

\begin{lemma}\label{lem:fourjets18}
At a finite zero of $H$ of order $s$, write $u$ for the order
of $Z$. Then
\[
                 1\le s\le u,\qquad u+2s\le m-5 .
\]
There exists such a zero with $u\le2s$.
\end{lemma}
\begin{proof}
Any finite pole of $L$ of order $d$ occurs at a nonzero root
of $A$ of order at least $3d$. Since $d<p$, the corresponding
pole of $H$ has order $d+1$. Thus $Z$ is a polynomial, of
degree $l_1+q=l_2$ by the growth of $L$ at infinity. As $H$
has growth degree $q$ at infinity, the sum of its finite zero
orders is at least $q$. The sum of the corresponding orders
of $Z$ is at most $l_2\le2q$. This proves the last assertion.

At a zero $\lambda$ of $H$, the function $L$ is regular, $\lambda\ne0$,
and $\operatorname{ord}_\lambda A=u-s$. Put
$x=V/\lambda-1$ and $\ell=\sum_{j=1}^{p-1}(-1)^{j-1}x^j/j$.
Then $\theta\ell=1+O(x^{p-1})$, so $\ell+L-L(\lambda)$ has
order $s+1$ since it vanishes at zero, its derivative under
$\theta$ has order $s$, and $s+1<p$. Consequently
\[
        f=A(\ell+L-L(\lambda))^3
           \quad\text{has order}\quad k=u+2s+3 .
\]
In particular $k\le3l_2+3<p/2$.

Set $n=m-1$ and
$\mathcal P=\theta^n-m^mV\prod_{i=1}^n(\theta+i/m)$.
The coefficient recurrence in the proof of
Corollary~\ref{cor:quarttransport11} gives
\[
 \mathcal P(\theta+Y)(A+BY+CY^2+DY^3)=0\bmod Y^4 ,
\]
where the notation means replacing every $\theta$ by $\theta+Y$.
Indeed the constant row is $Y^n$, the positive rows below $p$
follow by the ratio of consecutive $R_i(Y)$, and the boundary
row vanishes since $l_4<p-1$. Multiplying by
$\exp(Y(\ell-L(\lambda)))$ truncated modulo $Y^4$ changes
$\theta+Y$ back to $\theta$ up to an error $O(x^{p-n})$
in the final equation. The first differentiation introduces
an error of order at least $p-1$, and each of at most $n-1$
further differentiations lowers this order by at most one.
The coefficient of $Y^3$ in the product is $f/6$, by the
two polynomial identities above. Thus $\mathcal P f=O(x^{p-n})$.

If $k\ge n$, let $c$ be the nonzero leading coefficient of $f$.
For $m^m\lambda\ne1$ the coefficient of $x^{k-n}$ in $\mathcal P f$
is $(1-m^m\lambda)c\,k_{\underline n}\ne0$.
For $m^m\lambda=1$ the leading terms of the operator are
$-x\theta^n-(1+x)(n/2)\theta^{n-1}$, so the coefficient of
$x^{k-n+1}$ is $-c\,k_{\underline{n-1}}(k-(m-3)/2)\ne0$.
Here $k_{\underline j}=k(k-1)\cdots(k-j+1)$ and
$0<2k-(m-3)<p$. Both exponents are below $p-n$.
This contradiction proves $k\le m-2$.
\end{proof}

\begin{corollary}\label{cor:fourjets18}
The fourth-coefficient conclusion of
Corollary~\ref{cor:quarttransport11} holds also under the condition
$25(m-5)^2\le16p$.
\end{corollary}
\begin{proof}
Use the zero with $s/u=t\in[1/2,1]$ from
Lemma~\ref{lem:fourjets18}. The double-pole coefficient of
$Q_{42}/H$ calculated in Corollary~\ref{cor:quarttransport11}
satisfies, as an integer,
\[
 0<6u(u-1)+s^2+2s
   <\frac{6+t^2}{(1+2t)^2}(m-5)^2
   \le\frac{25}{16}(m-5)^2 .
\]
The strict inequality follows from $2s-6u<0$, and the rational
factor decreases since its derivative has numerator $2t-24$
over $(1+2t)^3$. Thus the double pole survives reduction.
The other two functions have at most simple poles and are
independent by the cubic test. Apply the independence clause
of Corollary~\ref{cor:quarttransport11}.
\end{proof}

\subsection{Excluding the zero constant}

\begin{proposition}\label{pr:zeroconstant18}
Under the assumptions of Proposition~\ref{pr:seven12}, suppose
$h_4/p\ne0$ and $m^2+1\ne0$ in $\Fp$. Then
$\mu=l_2^2+q^2/2\ne0$ in $\Fp$. In particular whenever these
two additional hypotheses hold and $2l_2^2+q^2$ is divisible
by $p$, the exact domain holds with failure on every excluded
disc by precision $p^7$.
\end{proposition}
\begin{proof}
\emph{Step 1. A restriction at each zero.}
Suppose $\mu=0$. In Step 3 of the proof of
Proposition~\ref{pr:seven12} the scalar
$\gamma_5=-(m^5-m)(h_4/p)/20$ is nonzero. The evaluation at
infinity in Step 4 gives $\gamma_3=0$, as $0<l_2<p$.
Thus $Q_{52}=0$. With $z=\theta H/H$ and $K_0=z^2-2\theta z$,
the derivative identity there gives
\[
      \theta^3 Z+(K_0/2)\theta Z+(\theta K_0)Z/4=0 .
\]
Multiplication by $2Z$ and integration in characteristic $p$ yield
\[
           2Z\theta^2Z-(\theta Z)^2+K_0Z^2/2=0 .
\]
Indeed the left side has zero Euler derivative. It is a polynomial
of degree at most $2l_2<p$ since each finite zero or pole of $H$
is a zero of $Z$ and $K_0$ is bounded at infinity. Its value
at zero is zero.

Divide by $Z^2$, and set $w=\theta Z/Z$. The equation becomes
$2\theta w+w^2+z^2/2-\theta z=0$. At any nonzero point let
$u,s$ now denote the orders of $Z,H$, allowing negative $s$.
In the coordinate $x=V/\lambda-1$ the principal terms are
$u/x,s/x$. Equating double-pole coefficients gives
\begin{equation}\label{eq:indicial18}
                 2u(u-2)+s(s+2)\equiv0\pmod p .
\end{equation}
At every zero of $H$ the integer on the left is positive.
For $u=1$ it equals one, and for $u\ge2$ positivity is immediate.

\emph{Step 2. Consequences for the quotient of two integers.}
Choose the zero in Lemma~\ref{lem:fourjets18} with $t=s/u\ge1/2$.
As $t\le1$, the preceding congruence gives
\[
 p\le 2u(u-2)+s(s+2)
    <\frac{2+t^2}{(1+2t)^2}(m-5)^2
    \le\frac9{16}(m-5)^2 .
\]
The derivative of the rational factor is $(2t-8)/(1+2t)^3$.
Hence $q\le p/m+1/2<(3/4)\sqrt p+1/2$.
If $l_1=q$, then $2l_2^2+q^2=9q^2$ is nonzero modulo $p$.
Thus $l_1=q-1$, $l_2=2q-1$, and
\[
          p=qm-d,\qquad 0<6d<m,\qquad
          9q^2-8q+2=kp
\]
for a positive integer $k$, using \eqref{eq:strip12}.
Since $p>30000$, the upper bound for $q$ gives $k<6$,
and $9q^2\ge p$ gives $q>50$.

Reduction modulo $q$ gives $kd=j q-2$ with $j\ge1$. Substituting
in the equality for $kp$ gives $km=9q-8+j$.
Now $6kd<km$ implies $(6j-9)q<j+4$, impossible for $j\ge2$
and $q>50$. Thus $j=1$. As $k$ divides both $q-2$ and
$9q-7$, it divides $11$. The bound $k<6$ forces $k=1$.

\emph{Step 3. The degree consumed by the poles.}
At a finite pole of $L$ of order $e\ge1$, we have $s=-e-1$
and $u\ge2e-1$. In fact $u\ge e+1$. For $e\ge2$ this follows
from the first inequality, while $e=1,u=1$ would give $-2$
in \eqref{eq:indicial18}. Hence the order of $Z$ consumed by
all these poles is at least the total finite pole order $P$ of $H$.

Take any zero of $H$ and again denote its orders by $s,u$.
Then $s\le q+P$, $u\le l_2-P$ and $s\le u$.
If $s\le q$ this immediately gives
$2u^2+s^2\le 2l_2^2+q^2$. If $s>q$, put $v=s-q$.
Then $u\le l_2-v$, and the function
$2(l_2-v)^2+(q+v)^2$ decreases up to this value of $v$,
since $q+v=s\le u\le l_2-v$. The same bound follows.
Consequently
\[
 0<2u(u-2)+s(s+2)<2u^2+s^2\le 2l_2^2+q^2=p ,
\]
contradicting \eqref{eq:indicial18}.
\end{proof}

\section{Reflection of both blocks of the second correction}
\label{sec:reflect18}

For Conjecture~\ref{conj:r9other}, the multiplicity
condition in Proposition~\ref{pr:mid16} and the second correction
in Theorem~\ref{th:linear14} involve different polynomials. We
give a test independent of the candidate root for the second
correction. In type $A$ it also specifies a digit of the dimension.

Let $p\ge5$, $4\le r<p$, $n=r+pb$, and take $(N,\kappa)=(r,2)$
for the hyperoctahedron and $(r+1,1)$ for type $A$.
Keep the notation of Section~\ref{sec:curvature13} and set
\[
 H=(p-1)/\kappa,\quad U=A^2,\quad D=2AC-B^2,\qquad
 F^*=F+Nz^p(J-2S),\qquad M_i=[z^i](F^*)^2 .
\]
Here $H$ is an integer index. Write $D_i=[Y^i]D$ and likewise
for $U$.

\begin{proposition}\label{pr:reflect18}
In both families
\[
              D_H=0,\qquad U_H=(-1)^{2/\kappa}M_H,\qquad
              D_{p+H}=(-1)^{2/\kappa}M_{p+H}.
\]
If an admitted fibre has multiplicity prime to $p$ in $W$, then
\[
 M_{p+H}+2b M_H=0 .
\]
For the hyperoctahedron this requires $M_{p+H}=D_pM_H$.
In type $A$ if $M_H\ne0$ there are at most two such geometric
$Y$-values in the dimension class, each of degree at most two,
and they require the same $b\bmod p$. When $M_H=0$ and
$M_{p+H}\ne0$ there are none.
\end{proposition}

\begin{proof}
\emph{Step 1. A single formula for both factorial blocks.}
Work modulo $x^3$ in characteristic $p$ and put
\[
 d_i(x)=\prod_{t=1}^{\kappa i}(t+\kappa x)^{2/\kappa},\qquad
 v_i(x)=d_i(x)[z^i](F^*-2xG+2x^2 S).
\]
Then $\sum_i v_i(x)Y^i=A+\kappa x B+\kappa^2x^2 C$.
Below index $p$ this is the expansion in Step 1 of
Proposition~\ref{pr:third13}. At and above $p$ the factorial
factor is divisible by $x^2$, and Step 3 of that proof gives the
stated $C$ term. At and above $2p$ the factor is zero.
Consequently the constant and quadratic coefficients of
$\sum_{i+j=k}v_i(-x)v_j(x)$ are $U_k$ and $\kappa^2D_k$.

If $i+j=H$, reversing signs in the first product gives
\[
 d_i(-x)d_j(x)=\prod_{\substack{-\kappa i\le v\le\kappa j\\v\ne0}}
                         (v+\kappa x)^{2/\kappa}
\]
with the index zero omitted.
Indeed the negative indices are $-\kappa i,\ldots,-1$, and
reversing their signs contributes $(-1)^{2i}=1$.
The remaining $p-1$ indices give each nonzero residue once.
Their product before raising to $2/\kappa$ is
$(\kappa x)^{p-1}-1\equiv-1\bmod x^3$.
Thus the constant coefficient is $(-1)^{2/\kappa}[z^H]F^2$,
and the quadratic coefficient is the same sign times
$4[z^H](FS-G^2)=0$ since $F=R^N$, $G=QR^{N-1}$ and
$S=Q^2R^{N-2}$.

If $i+j=p+H$, include the zero index temporarily as before.
There are now $\kappa+1$ complete blocks of residues. After
omitting the single index zero there remain $\kappa$ multiples
of $p$, giving $(\kappa x)^2$ after exponentiation. The
unit blocks give sign $(-1)^{(\kappa+1)2/\kappa}=(-1)^{2/\kappa}$.
Only the constant inputs $F_i^*,F_j^*$ are used at this order.
This gives the formula for $D_{p+H}$.

\emph{Step 2. The common digit.}
For an admitted root $\lambda\ne0$ of the indicated multiplicity
use Theorem~\ref{th:linear14} with $T=\lambda^p$. The block of
index $H$ in $D+2bT U$ must vanish after substituting $Y^p=T$.
Here $\deg U\le2H<p+H$ and $\deg D\le p+2H<2p+H$.
The equation is therefore $T(D_{p+H}+2bU_H)=0$, proving the
asserted constraint. In the hyperoctahedron $\deg U<p$,
$U_0=1$ and $\deg D<2p$. The block of index zero gives
$T(D_p+2b)=0$ since $D_0=0$.

In type $A$ with $M_H\ne0$ the digit $b\bmod p$ is now fixed.
Use that digit in the single polynomial $D+2bY^p U$.
It has degree at most $3p-2$ and linear coefficient
$2(r-3)\ne0$ by Theorem~\ref{th:linear14}. Each admitted root
has multiplicity at least $p$ in it, since $Y^p-\lambda^p$
vanishes to that order. There can be at most two such roots.
All conjugates have the same multiplicity, proving the field
degree assertion.
\end{proof}

\begin{corollary}\label{cor:joint18}
For $p>1000$, $21\le r<p$, in the hyperoctahedral family the
exact domain holds throughout the class if
\[
      M_{p+H}\ne D_p M_H,\qquad [z^H]R^{2N-2}\ne0 .
\]
The second condition may be dropped whenever the hypotheses of
Proposition~\ref{pr:half17} apply.
\end{corollary}
\begin{proof}
The first condition excludes multiplicity prime to $p$.
Multiplicity $p$ forces $[Y^H]W=0$ by Proposition~\ref{pr:mid16}.
Step 2 of Proposition~\ref{pr:half17} gives
$[Y^H]W=-[z^H]R^{2N-2}$ directly by reflection for every $N$.
Alternatively apply its triangular test. The only remaining
possibility for an excluded point would be a zero of $H_1$
outside $W=0$, already ruled out by the first correction
in Proposition~\ref{pr:isolate12}.
\end{proof}

These tests leave the polynomial assertion of
Conjecture~\ref{conj:r9simp} and the unrestricted necessity
assertion of Conjecture~\ref{conj:r9other} open.

\appendix
\section{Finite arithmetic checks}\label{app:domain19}
\subsection{Geometric residues}
The script \texttt{geometric\_domains.py} uses polynomial gcds to
test the geometric residues in all degrees for the finite list in
Corollary~\ref{cor:geometric46}. The program
\texttt{simplex\_witness.py} checks sample vertex coefficients.
A test at a fixed dimension and prime concerns that pair only.

\subsection{Simplicial digit calculations}
In \texttt{new\_checks} we give additional diagnostics.
The file \texttt{simplicial\_digits.py} verifies the reciprocal
approximations at $(p,m)=(3,4)$ through modulus $3^6$ using
the vertex quotient. It also checks the component of index one
of the third discrepancy for $m=p+1$ and $5\le p\le31$.
The polynomial obtained by taking a logarithmic derivative
in Step 4 of Theorem~\ref{th:simclosed} is tested for $757$
pairs with $p\le127$, and the Legendre identity of
Corollary~\ref{cor:simpfour} is checked for the $30$ odd primes
through $127$. None of these finite checks enters the proof.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P08} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{II_Excellent_Frobenius_EN}.
Selected files in that directory are
\path{new_checks/geometric_domains.py},
\path{new_checks/vertex_digits.py},
\path{new_checks/simplex_witness.py}.
Additional entry points are \path{Verification/R18/II_indicial18.py},
\path{Verification/R18/II_reflection18.py},
\path{Verification/R17/II_middle17.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The computational supplement is stored under
\texttt{II\_Excellent\_Frobenius\_EN} in
\texttt{Five\_Papers\_R14\_Programs\_EN.zip}.
The archived scripts and their logs distinguish exact finite calculations
used in the proofs from numerical examples.
The additional code and logs are in \texttt{Verification/R18}. The README in that directory lists the reproduction commands.

The additional checks in \texttt{Verification/R17} are
\texttt{II\_middle17.py} and \texttt{II\_quartets17.py}.
They test identities and finite ranges independently of the
asymptotic estimates.
The file \texttt{II\_middle\_and\_patterns.py} tests the progression and coefficient arguments on finite samples.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.

\end{document}